\documentclass[10pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage[letterpaper,margin=0.9in,headheight=15pt]{geometry}
\usepackage{adjustbox,fvextra}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  hypertexnames=false,bookmarksdepth=2,
  pdftitle={Permutations destroying arithmetic progressions in finite abelian groups},
  pdfauthor={Axiom Math},
  pdfkeywords={arithmetic progressions, permutations, finite abelian groups, character sums, involutions}}
\newcommand{\repourl}{https://github.com/AxiomMath/progression-destroying-permutations}
\newcommand{\program}[1]{\href{\repourl/blob/main/#1}{\nolinkurl{#1}}}
\title{Permutations destroying arithmetic progressions in finite abelian groups}
\author{Axiom Math}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{headline}[theorem]{Theorem}
\newtheorem{headcor}[theorem]{Corollary}
\newtheorem{headprop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\numberwithin{equation}{section}
\newcommand{\mathscr}{\mathfrak}

\begin{document}

\begin{abstract}
We prove that a finite abelian group $G$ of even order admits a permutation destroying all nontrivial three-term arithmetic progressions if and only if the subgroup $G[2]$ of elements of order dividing two satisfies $|G[2]|^2\le|G|$. This answers a question of Sawhney and Stoner. Together with their theorem in odd order it classifies the finite abelian groups with this property, and in odd order the permutation can be chosen to be an involution with exactly one fixed point. We also prove that the proportion of such permutations of a cyclic group or of an integer interval of length $n$ is $\exp(-\Theta(n))$, and that for every invariant equation $\sum_i a_ix_i=(\sum_i a_i)w$ with at least three positive weights some permutation of $\mathbb Z/n\mathbb Z$ destroys all its nonconstant solutions at every large order $n$. The latter answers a question of Hegarty and Martinsson in the negative. Finally, over a large finite field of odd order $q$, a single such permutation admits $\Omega(q)$ disjoint swaps that can be made independently, and varying the swaps gives $q^{\Omega(q)}$ distinct permutations.
The proof is the product of a human--AI collaboration with AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

Let $G$ be a finite abelian group. A three-term arithmetic progression (AP) in $G$ is an ordered triple $(x,y,z)$ with $x+z=2y$. We allow $x=z$ and call the progression trivial only when $x=y=z$. A permutation $f$ of $G$ is \emph{AP-destroying} if it carries no nontrivial AP to an AP. Equivalently, the graph of $f$, a set of $|G|$ points of $G^2$ meeting every horizontal and every vertical line once, contains no nontrivial AP of $G^2$.

Hegarty~\cite[Conjecture~C]{H} conjectured that the cyclic group $C_n\coloneqq\mathbb Z/n\mathbb Z$ has an AP-destroying permutation if and only if $n\notin\{2,3,5,7\}$. Hegarty and Martinsson~\cite[Theorem~1.1]{HM} proved existence for all sufficiently large $n$, even when both progressions are allowed a fixed window of errors. Elkies and Swaminathan~\cite[Theorem~2]{ES} showed that $(\mathbb Z/p\mathbb Z)^k$ has an AP-destroying permutation if and only if $p$ is odd and $(p,k)\notin\{(3,1),(5,1),(7,1)\}$. Their construction starts from inversion on a finite field and removes the few surviving progressions by interchanging outputs, using counts of rational points on curves to choose the interchanges. Sawhney and Stoner~\cite[Theorems~5 and~21]{SS} applied the same principle to several interacting copies of a field. They proved Hegarty's conjecture, together with existence for every abelian group of odd order greater than seven, and asked~\cite[\S9, Question~23]{SS} which abelian groups of even order admit AP-destroying permutations.

\subsection{Main results}

In even order the progressions with equal endpoints already impose a restriction. Write $G[2]\coloneqq\{g\in G:2g=0\}$. If two different points of the graph are congruent modulo $G[2]\times G[2]$, then either point is the midpoint of the other taken twice. The graph therefore has at most one point in each of the $(|G|/|G[2]|)^2$ cosets, so $|G[2]|^2\le|G|$. Our first theorem shows that this is the only obstruction, and so answers the question of Sawhney and Stoner.

\begin{headline}\label{h:classification}
A finite abelian group $G$ admits an AP-destroying permutation precisely
in the following cases.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $|G|$ is even and $|G[2]|^2\le |G|$.
\item $|G|$ is odd and $G$ is not isomorphic to $C_3,C_5$ or $C_7$.
\end{enumerate}
In the odd case one can require the permutation to be an involution with
exactly one fixed point.
\end{headline}

The even case is Theorem~\ref{th:11}, and the odd case with the condition on fixed points is Theorem~\ref{th:16}. By an involution we mean a self-inverse permutation, so the assertion includes the trivial group. In even order the number of fixed points of an involution is sometimes forced.

\begin{headcor}\label{h:involutions}
For a nontrivial finite abelian $2$-group, an AP-destroying involution
exists if and only if $|G[2]|^2\le |G|$. For any finite abelian group
of even order with $|G[2]|^2=|G|$, such involutions exist and each has
exactly $|G[2]|$ fixed points.
\end{headcor}

These are the $2$-group and equality cases of Theorem~\ref{th:17}. At equality the graph must represent every coset of $G[2]\times G[2]$ exactly once. Interchanging the two coordinates fixes the unique representative in each diagonal coset, and no point in an off-diagonal coset can be fixed. Above equality there are fixed-point-free examples.

\begin{headline}\label{h:fixedfree}
Let $d\ge1$ and let $H$ be abelian of odd order with $2^d<|H|<2^{d+1}$.
Then $C_2^d\times H$ has a fixed-point-free AP-destroying involution if
$H$ is cyclic or elementary abelian of exponent three. The same holds
for arbitrary such $H$ if $d\le10$ or $|H|=2^d+1$.
\end{headline}

These cases are parts~(1) and~(2) of Theorem~\ref{th:18}, since $d=\lfloor\log_2|H|\rfloor$. That theorem also treats $H=C_p$ for primes $p>2^{d+1}$ when $d\ge2$, with a fixed-point-free involution except possibly for the pairs that satisfy only condition~(C) of Section~\ref{aux:F8}.

Without a condition on fixed points, the torsion bound also decides the existence of AP-destroying involutions in groups of small deficit, defined as follows. Write the Sylow $2$-subgroup of $G$ as $C_2^e\times\prod_jC_{2^{a_j}}$ with every $a_j\ge2$, and call $\delta\coloneqq e-\sum_j(a_j-2)$ the \emph{deficit} of $G$. If $H$ is the odd part of $G$, then $|G[2]|^2/|G|=2^\delta/|H|$.

\begin{headcor}\label{h:deficit}
A finite abelian group $G$ of even order and deficit at most $10$
admits an AP-destroying involution if and only if $|G[2]|^2\le|G|$.
\end{headcor}

This is Corollary~\ref{th:deficit10}. Subgroup chains reduce the question at deficit at most $D$ to three finite lists of groups (Theorem~\ref{res:F4:9}), and our constructions cover these lists for $D=10$. Beyond deficit ten the lists contain groups $C_2^d\times H$ with $d\ge11$ and $2^d<|H|<2^{d+1}$, for which Theorem~\ref{h:fixedfree} does not apply to every $H$.

Hegarty and Martinsson observed~\cite[\S4]{HM} that a random permutation of $C_n$ leaves $\Theta(n)$ progressions intact in expectation. If these events were nearly independent, the proportion of AP-destroying permutations would decrease exponentially with $n$, and they left open whether this heuristic can be made rigorous. Hegarty raised the same question for permutations of an integer interval~\cite{HT}. Write $C(n)$ and $M(n)$ for the numbers of AP-destroying permutations of $C_n$ and of $\{1,\ldots,n\}$, respectively, using integer progressions on the interval.

\begin{headline}\label{h:counts}
There is an absolute $b>0$ such that, as $n\to\infty$,
\[
 \exp\bigl(-(1/2+o(1))n\bigr)\le \frac{C(n)}{n!}
 \le \frac{M(n)}{n!}\le \exp(-bn).
\]
\end{headline}

This follows from Theorem~\ref{th:10b}. The middle inequality holds because every integer AP is a cyclic AP. The lower bound holds without any restriction on the divisors of $n$, and Theorem~\ref{th:10b} also counts permutations when the two AP equations are allowed prescribed errors.

The progressions themselves can also be allowed errors. Hegarty and Martinsson asked~\cite[Question~4.1]{HM} for which systems of linear equations permutations destroying all nontrivial solutions exist at all large orders, and the next theorem answers a robust form of this question, with windows of errors growing as a power of the order. Fix a finite nonempty family of integer matrices $A$ with $A\mathbf1=0$, and test each matrix separately. Following Ruzsa~\cite[Definition~1.1]{Ruzsa}, a tuple is \emph{trivial} for $A$ if, for each value in the tuple, the columns indexed by its occurrences sum to zero over the integers. Write $r(m)$ for the largest size of a subset of $\{0,\ldots,m-1\}$ on which every integer solution of each test is trivial, and let $f$ act on tuples coordinatewise.

\begin{headline}\label{h:windows}
Put $\alpha\coloneqq\limsup_{m\to\infty}\log r(m)/\log m$. The following
conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\alpha>1/2$.
\item There exists $\delta>0$ such that, for every sufficiently large $n$,
some permutation $f$ of $C_n$ has the following property. For each test
$A$, a tuple $x$ is trivial whenever all entries of $Ax$ and $Af(x)$
have representatives in $[-n^\delta,n^\delta]$.
\item For each test the sets of columns with zero integer sum are
exactly the unions of the parts of a partition, and for some integer
$B\ge2$ there is a set $D\subseteq\{0,\ldots,B-1\}$ with $|D|>\sqrt B$
on which every solution of each test modulo $B$ is trivial.
\end{enumerate}
Every $0<\delta<\alpha-1/2$ works. If $\alpha<1/2$, even exact avoidance
is possible at only finitely many orders.
\end{headline}

This is Theorem~\ref{th:10a}, which adds a fourth equivalent condition in terms of a single permutation at a single order. Condition~(iii) is a finite certificate, so a single alphabet $D$ establishes $\alpha>1/2$. Indeed, the numbers whose base-$B$ digits all lie in $D$ give $r(m)\gg m^{\log_B|D|}$. The exponent $1/2$ arises because the graph of a permutation of $n$ elements can be encoded by integers of size $O(n^2)$, and it cannot be improved. If some test is nonzero and $L$ is the largest $\ell^1$ norm of a row of a test, two graph points of a permutation with window $E$ cannot lie in one product of two intervals of length $\lfloor E/L\rfloor+1$, and therefore $E=O(L\sqrt n)$.

For weighted averages the window is nearly as large as this bound allows. Suppose that each test is a single row $\sum_ia_ix_i=(\sum_ia_i)w$ with positive integer weights. Then condition~(ii) holds with $n^\delta$ replaced by
\[
 E=\bigl\lfloor\sqrt n\,e^{-C\sqrt{\log n}}\bigr\rfloor,
\]
where $C$ depends only on the weights (Theorem~\ref{res:E1:6} and Corollary~\ref{res:E1:7}). The reason is that vectors of equal Euclidean norm satisfy such an equation only if they all coincide, while the lattice points of a box lie on few spheres about the origin.

For a single linear equation $a_0+\sum_{i=1}^k a_ix_i=0$ with nonzero $a_1,\ldots,a_k$, Hegarty and Martinsson asked~\cite[Question~4.2]{HM} whether permutations of $C_n$ destroying all nontrivial solutions exist for all large $n$ precisely when the equation is not translation invariant or is invariant with $k\in\{2,3\}$. A random permutation preserves $\Theta(n^{k-2})$ solutions in expectation, which suggests that four variables are too many. The following result shows that the answer is negative, and that a permutation destroying such an equation cannot be close to a power map.

\begin{headprop}\label{h:powers}
Fix positive integers $a_1,\ldots,a_s$, $s\ge3$. At every sufficiently
large cyclic order there is a permutation under which only constant tuples
solve
\[
 \sum_{i=1}^s a_i x_i=\Bigl(\sum_{i=1}^s a_i\Bigr)w
\]
both before and after applying the permutation. For each fixed nonzero
integer $k$, at every sufficiently large prime order $p$ every such
permutation $f$ satisfies
\[
 \#\{x\ne t:f(x)\ne u+v(x-t)^k\}\ge(p-1)/4
 \qquad(u,t\in\mathbb F_p,\ v\in\mathbb F_p^*).
\]
\end{headprop}

This is Proposition~\ref{th:10}. Three unit weights give the invariant equation $x+y+z=3w$ in four variables. The exclusion of $t$ makes the second statement valid for negative powers.

\subsection{Independent swaps}

A destroying permutation is usually obtained at the end of a sequence of repairs, and one may ask how much freedom remains once the last progression has disappeared. Two swaps that work separately may create a progression together, and undoing one swap of a working pair may restore a progression. We therefore seek a single permutation together with a family of disjoint swaps for which every choice works, including the empty choice. A family of disjoint input transpositions is \emph{independent} for $f$ if $f\circ\prod_{\tau\in S}\tau$ destroys APs for every subfamily $S$. The \emph{full output} is the permutation obtained from the entire family. One independent family of size $r$ gives $2^r$ permutations but only one full output, and we count distinct full outputs as the family varies with $f$ fixed. Throughout, $F\coloneqq\mathbb F_q$.

\begin{headline}\label{h:cubes}
Fix a finite abelian group $A$. For all sufficiently large $q\equiv1\pmod4$
there is a permutation of $A\times(F,+)$ preserving each row $\{i\}\times F$
that admits $q^{\Omega_A(q)}$ distinct full outputs of independent families
of $\Omega_A(q)$ transpositions in one row. If $A$ is trivial or elementary
abelian of exponent two, the same conclusion holds for all sufficiently
large odd $q$ without the requirement of row preservation.
\end{headline}

This is Corollary~\ref{th:4c} applied to Theorem~\ref{th:4b}. Even on one field the number of full outputs grows faster than the number of subfamilies of any one family. The starting permutation agrees with a scaled inverse outside a bounded number of sites in each row, and one end of each swap can be prescribed.

\begin{headcor}\label{h:anchors}
Fix $A$ as in Theorem~\ref{h:cubes}. For all sufficiently large
$q\equiv1\pmod4$ there is a row-preserving AP-destroying permutation with
$O_A(1)$ marked sites. For any $r=\lfloor c\sqrt q\rfloor$ distinct
unmarked sites, where $c>0$ is sufficiently small in terms of $A$, there
are $q^{\Omega_{A,c}(\sqrt q)}$ distinct full outputs obtained by independently
swapping each of these sites with a partner in its own row. The partners
can avoid any additional $o(q)$ protected sites.
\end{headcor}

This is Corollary~\ref{th:anchors}. The difference between $\sqrt q$ prescribed sites and $q$ free ones comes from the number of parameters available to avoid interactions, not from a change in the character estimate. The counting principle behind both results applies to arrays with prescribed multisets under a finite family of projections. A \emph{trade} changes the record at each site of a nonempty support and preserves every prescribed multiset on that support. We also require the array to avoid specified ordered tuples of records, with repetitions allowed.

\begin{headprop}\label{h:trades}
Start with a valid array. Suppose that after any $j<r$ successive choices
there are at least $N_j>0$ parameter pairs specifying a next trade on a
disjoint support. Require that no forbidden tuple through a new record
can occur even if all original records and all previous and current
insertions are available, subject to one record per site. Suppose that
the ordered choices determine the trades and that each full output admits
at most $d^r$ multisets of parameter pairs. Then there are at least
\[
 \frac{1}{d^r r!}\prod_{j=0}^{r-1}\lceil N_j\rceil
\]
distinct full outputs. Each belongs to a family of $2^r$ valid arrays
obtained by making any subset of its trades.
\end{headprop}

This is Corollary~\ref{th:2a}. When $d$ is bounded and $N_j\ge c_0q^2-C_0((1+j)q+j^2)$ for fixed $c_0,C_0>0$, it gives $q^{\Omega(q)}$ full outputs for $r=\lfloor\epsilon q\rfloor$ with $\epsilon>0$ small. This is why two free sites per trade suffice for Theorem~\ref{h:cubes}.

\subsection{Method of proof}

We count rational points on one curve to rule out completions of a progression on another. Suppose that we want to insert a point $(u,v)$ without making it the midpoint of two points of the hyperbola $xy=C$ in odd characteristic, where $uvC\ne0$. The two abscissas would have to be $u\pm r$, and the ordinate equation becomes
\[
 \frac{C}{u-r}+\frac{C}{u+r}=2v,
 \qquad\text{that is,}\qquad r^2=u^2-Cu/v.
\]
If the right side is a nonsquare, every completion is ruled out at once. A single swap needs several such tests, since either new point can occupy any slot, and each test prescribes a quadratic character value as a function of the swap parameter. We count the parameters satisfying all tests simultaneously by counting points on covers of the parameter line.

The arithmetic question is which patterns of character values can occur. Two discriminants may share roots, so their values need not be independent. Lemma~\ref{th:1} describes the coset of compatible patterns in terms of root multiplicities and leading coefficients, and bounds the error for a single compatible pattern by $Z(\sqrt q+1)$, where $Z$ is the number of distinct geometric roots. The test must exclude zeros as well as nonzero squares. Example~\ref{ex:1381} shows that otherwise a progression can survive, and Section~\ref{sec:A} carries out the two-swap construction of~\cite{ES} with strict tests.

The combinatorial question is which records can occur together. Theorem~\ref{th:2} preserves the multisets of records under prescribed projections, which for a permutation are its inputs and outputs. To make the changes independent we test each new record against both versions of every earlier change. A forbidden tuple in any final selection has a last insertion, and it was tested when that insertion was proposed. With both sites of a swap free we count the remaining conflicts in two parameters, which leaves order $q^2$ choices at each of a linear number of steps. To count permutations rather than histories we bound the number of ways to recover the changes from the final graph.

The classification and the results on involutions combine these constructions, on products of $C_2^d$ with a field and on odd cores, with reductions along subgroups and quotients and with finite verifications at small orders. For involutions we conjugate rather than swap, because conjugation relabels both coordinates in the same way and so preserves the symmetry of the graph. In the power-map problem a single rational point suffices, since its scalar multiples give many preserved tuples and one changed input meets only a bounded number of them. The count on arbitrary cycles requires a different source of multiplicity. A partial permutation is a matching between two copies of the group, and we count legal matchings up to a fixed fraction short of completion. The unused rows and columns are then matched by splitting previously chosen edges, with many choices for each split. This gives a count on the scale of $n!$ even when no useful field structure is available.

\subsection{Relation to previous work}

The repair method goes back to Elkies and Swaminathan~\cite{ES} and was extended by Sawhney and Stoner~\cite{SS} to products of fields. We add an exact description of the compatible character patterns, a test that makes repairs independent of one another, and a count of the distinct outcomes. Simultaneous prescriptions of multiplicative characters occur in the discrete-logarithm formulation of Reis~\cite[Theorems~2.3 and~3.2]{Reis} and in the treatments by covers and square conditions in~\cite[Proposition~4.1]{Berg} and~\cite[Theorem~3]{Slavov}. Costa, Feng and Wang~\cite[Theorems~3.4 and~1.4]{CFW} use character prescriptions to lift designs, and Bors and Wang~\cite[Theorem~1.1.2]{BW} treat simultaneous conditions at fixed index. Our applications require in addition control of the interactions among many changes and of the number of histories giving the same object. We use the Weil estimate in the form of Lidl and Niederreiter~\cite[Theorem~5.41]{LN} and, for the power-map obstruction, the estimate of Aubry and Perret~\cite[Proposition~2.3 and Corollary~2.4]{AP} for possibly singular curves.

The proof is the product of a human--AI collaboration with AxiomProver.

\subsection{Conventions and organization}

We count labelled objects without identifying them under symmetries. Over an odd finite field $\chi$ denotes the quadratic character, extended by $\chi(0)=0$. Each finite verification is stated by its domain, what is tested and the outcome, and the program that carries it out is named by its path in the companion repository~\cite{code}. For existence we give explicit data or deterministic constructions, and for exclusions the entire domain of the exhaustive test.

Section~\ref{sec:1} recalls the extended inverse map and its surviving progressions. Sections~\ref{sec:2} and~\ref{sec:3} develop the count of character patterns and the principle of independent changes, and Sections~\ref{sec:D} and~\ref{sec:4} apply them to reciprocal rows and prove Theorem~\ref{h:cubes}. Section~\ref{sec:A} treats strict tests for the extended inverse map and constructs the conjugated reciprocal permutation used for involutions. Sections~\ref{sec:7} and~\ref{sec:72} concern linear relations and enumeration. Sections~\ref{sec:8}, \ref{sec:11} and~\ref{sec:even-involutions} prove the classification and the results on involutions, and Section~\ref{sec:open} describes the problems that remain open.

\section{The extended inverse map}\label{sec:1}

We recall the constructions of Elkies and Swaminathan~\cite{ES} and of Sawhney and Stoner~\cite{SS}, with the character tests and point counts they rest on.

A \emph{survivor} of a permutation is a nonconstant AP, possibly with equal endpoints, whose image is again an AP. Elkies and Swaminathan \cite[Theorem~2]{ES} proved that the elementary abelian group $C_p^j$, $j\ge1$, admits an AP-destroying permutation if and only if $p$ is odd and $p^j\notin\{3,5,7\}$. Their model for $C_p^j$ is the additive group of $F=\mathbb F_{p^j}$, not the cyclic ring of order $p^j$, and we follow their construction \cite[Lemmas~3--4, Theorem~5 and \S\S{}2.1--2.4]{ES}.

The construction starts from inversion. For $a,a-r,a+r$ nonzero, the equation
\[
 \frac{1}{a-r}+\frac{1}{a+r}=\frac{2}{a}
\]
implies $r^2=0$ in odd characteristic. Extend inversion by zero and interchange the outputs at $0$ and $1$. For characteristic greater than three, the only survivors of this initial permutation, up to reversal, are
\[
 (0,3/2,3)\qquad\text{and}\qquad (1/3,2/3,1).
\]
To destroy them, interchange the outputs first at $3,y$ and then at $1/3,z$. The two swaps require different exclusions, but a sufficient condition for both concerns the same four expressions, which for $u=y$ in the first swap and $u=1/z$ in the second are
\[
 (3-u)(3-9u),\qquad 3(3-u),\qquad (3-u)(27-u),\qquad -u(3-u).
\]
We require each to be a \emph{strict nonsquare}, that is, to have quadratic character $-1$.

The third expression shows why strictness is needed. After the first swap a survivor starting at $y$ with ordinary inputs $y+r,y+2r$ would satisfy
\[
 \frac13+\frac{1}{y+2r}=\frac{2}{y+r},
 \qquad 2r^2+(3y-9)r+y^2-3y=0.
\]
The discriminant is $(3-y)(27-y)$. A double root can itself complete an AP, so it is not enough to exclude nonzero squares. Section~\ref{sec:A} proves the two-swap result with strict tests. In characteristic seven the first strict swap already destroys all survivors, and for the second swap it suffices in every case that any remaining survivor contain $1/3$.

In characteristic three the survivors of the initial permutation have just one \emph{support}, namely $\{-1,0,1\}$. Indeed, the AP equation is now $x+y+z=0$, so every nonconstant solution has three distinct entries. The reciprocal identity excludes triples avoiding $0$ and $1$. In a triple containing $0$ but not $1$, the other entries are opposites, so the images sum to $1$. In a triple containing $1$ but not $0$, the other entries $v,w$ satisfy $v+w=-1$, so the images sum to $-1/(vw)\ne0$. Finally, $0$ and $1$ together force the third entry to be $-1$. The initial permutation permutes this support, so all six orderings survive, forming a single orbit under permutations of the slots, and \cite[Lemma~3]{ES} gives the representative $(-1,0,1)$.

For $q=3^j$ with $j\ge2$, Elkies and Swaminathan \cite[\S{}2.1]{ES} interchange the images at $-1$ and $y$, where $y\notin\{-1,0,1\}$. The sum of the images on the old support becomes $1+1/y\ne0$, so the swap destroys all six orderings. To exclude new survivors it suffices that $y+1$ and $y(y+1)$ be strict nonsquares. Indeed, a triple containing both edited inputs has third input $1-y$ and image sum
\[
 \frac{(y+1)^2}{y(1-y)}\ne0.
\]
A triple containing $-1$ and either $0$ or $1$ has the old support. For a triple containing $y$ and either $0$ or $1$, the respective image sums are $-1/y$ and $-1-1/(y+1)$, both nonzero. In every remaining case involving an edit, the equation is symmetric, so we may put the sole edited input $a$ in the middle. The other two inputs $a\pm r$ have images summing to $2a/(a^2-r^2)$, and cancellation with the new image at $a$ would require
\[
 r^2=y+1\quad\text{if }a=-1,\qquad
 r^2=y(y+1)\quad\text{if }a=y.
\]

No elliptic estimate is needed to count these $y$. On the allowed domain, four times the indicator of the required signs is
\[
 (1-\chi(y+1))(1-\chi(y(y+1)))
 =1+\chi(y)-\chi(y+1)-\chi(y(y+1)).
\]
The right side sums to $q+1$ over $F$ by \cite[Lemma~4]{ES}, since the quadratic has distinct roots, and its sum over the three excluded inputs is $3-\chi(-1)$. Thus exactly $(q-2+\chi(-1))/4>0$ choices pass both tests.

In characteristic greater than three the four tests lead to curves of higher degree. Expanding the product of the sign indicators and removing square factors leaves four cubic terms and a quartic, with roots among $0,1/3,3,27$, so linear and quadratic character sums no longer suffice. For any polynomial $D$ over an odd field, the number of affine points on $Y^2=D(X)$ is
\[
 q+\sum_{x\in F}\chi(D(x)).
\]
For squarefree $D$ of degree $m$, the smooth double cover has one rational point at infinity if $m$ is odd and $1+\chi(\operatorname{lc}D)$ if $m$ is even. Indeed, in the chart $X=1/s$ we rescale $Y$ by $s^{\lceil m/2\rceil}$ and set $s=0$. Thus for $m=3,4$ the elliptic bound in \cite[Theorem~5]{ES} gives an error at most $2\sqrt q$ about $0$ for the cubic sum and about $-\chi(\operatorname{lc}D)$ for the quartic sum.

Two corrections are needed to count parameters on the intended domain. For $D=cS^2G$ we must subtract from the sum for $cG$ its terms at the zeros of $S$. We must also exclude the zeros of every test before interpreting the product $\prod_i(1-\chi(D_i))$, since a zero contributes a factor of one even though the test fails. Coincident roots must be identified, in particular $27=1/3$ in characteristic five.

Sawhney and Stoner \cite[Theorems~5 and~21]{SS} proved that the only cyclic orders without an AP-destroying permutation are $2,3,5,7$, and that every finite abelian group of odd order greater than seven admits one. For the mixed cyclic cases they use
\[
 C_{mp}\cong C_m\times(\mathbb F_p,+),\qquad
 m\in\{2,3,5,7\},\quad p\ge11\text{ prime}.
\]
Their product construction uses scaled reciprocal rows, permutations of the labels and exceptional columns $0,1$. A progression avoiding the exceptional columns can still meet several rows. If its endpoints $a\pm r$ lie in a row of multiplier $C_i$ and its middle term $a$ in a row of multiplier $C_j$, then away from the poles the scalar equation on the images reduces to
\[
 C_i a^2=C_j(a^2-r^2).
\]
A mixed progression can therefore impose a genuine square test before any exceptional values are changed. In \cite[Lemmas~13 and~17]{SS} the products in the indicator expansion have total degree as large as five or six, so the corresponding curves can have genus two.

\section{Character patterns on a parameter line}\label{sec:2}

This section counts the parameters at which given polynomials take prescribed values of a multiplicative character. Before estimating a character sum, we determine which patterns are compatible with the root multiplicities and leading coefficients of the test polynomials. This matters when several tests share a factor.

Let $F=\mathbb F_q$. The group $F^*$ is cyclic \cite[Theorem~2.8]{LN}, so it has a unique subgroup of each order dividing $q-1$, and a subgroup of index $k$ is the kernel of a character of order $k$.

\subsection{Character sums on a line}\label{aux:D13}

We use the Weil estimate in the form given by Lidl and Niederreiter \cite[Theorem~5.41]{LN}. Let $\psi$ be a multiplicative character of exact order $k>1$ on $F^*$, extended by zero. If $D\in F[T]$ is not a scalar times a $k$th power over $\overline F$ and has exactly $w$ distinct roots in $\overline F$, then
\begin{equation}\label{eq:weil}
 \left|\sum_{t\in F}\psi(D(t))\right|\le(w-1)\sqrt q.
\end{equation}
We first count simultaneous strict character values on a line outside a forbidden set, with an error depending on the number of distinct geometric roots rather than on their multiplicities.

Let $\psi$ be a multiplicative character of order $k>1$ on $F$, and let $D_1,\ldots,D_s\in F[T]$ be nonzero. Write $Z$ for the number of distinct geometric roots of their product and let $E\subseteq F$ be a forbidden set. When $k=2$ the field has odd order. Choose $G_1,\ldots,G_r$ from the given polynomials so that their vectors of irreducible factor multiplicities modulo two form a basis for the span of all such vectors. After expressing the dependent signs in terms of these basis signs and the characters of the constants in the square relations, let $A\subseteq\{\pm1\}^r$ be the allowed basis patterns. For $J\subseteq\{1,\ldots,r\}$ put
\[
 u_J\coloneqq2^{-r}\sum_{\sigma\in A}\prod_{j\in J}\sigma_j,
\]
and for nonempty $J$ let $Z_J$ count the distinct geometric roots of $\prod_{j\in J}G_j$.

\begin{lemma}\label{res:D13:1}
Let $R$ count the realizations of the specified condition outside $E$
and the zeros of $\prod_i D_i$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Suppose that for every nonzero vector $(a_i)\in\{0,\ldots,k-1\}^s$,
the product $\prod_i D_i^{a_i}$ is not a scalar times a $k$th power over
the algebraic closure. For any prescribed strict pattern of $k$th roots
of unity,
\[
 R\ge q/k^s-Z(\sqrt q+1)-|E|.
\]
\item For $k=2$, without the independence hypothesis, the count for the
allowed sign patterns satisfies
\[
 R\ge qu_\varnothing-\sqrt q\sum_{J\ne\varnothing}|u_J|(Z_J-1)
            -Z\sum_J|u_J|-|E|.
\]
\item For $k=2$ and $E=\varnothing$, let $Z_F$ be the number of excluded
field zeros. Then
\[
 |R-qu_\varnothing|\le Z_F+\sqrt q\sum_{J\ne\varnothing}|u_J|
                       \left(\sum_{j\in J}\deg G_j-1\right).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Extend the character by zero. For (i), expand the prescribed pattern as a product of cyclic orthogonality indicators. Each coefficient has modulus $k^{-s}$, so completing the sums across the excluded roots contributes at most $Z$ in total. The zero frequency contributes $q/k^s$ to the completed sum. For each nonzero frequency \eqref{eq:weil} applies with at most $Z$ distinct geometric roots. Subtracting at most $|E|$ for the forbidden parameters gives (i).

For (ii), unique factorization gives the square relations over $F$ up to constant factors. Away from the original zeros we can divide in $\{\pm1\}$, so the basis signs determine every dependent sign. The Fourier polynomial
\[
 P(s)\coloneqq\sum_J u_J\prod_{j\in J}s_j
\]
agrees with $1_A(s)$ on the sign cube. For each nonempty $J$ the product of the $G_j$ with $j\in J$ has an irreducible factor of odd multiplicity by independence. Since $F$ is perfect, this product has a geometric root of odd multiplicity, so by \eqref{eq:weil} its complete character sum has absolute value at most $(Z_J-1)\sqrt q$. Completing the Fourier sums separately across the original zeros introduces an error of at most $Z\sum_J|u_J|$. Deleting $E$ now gives (ii).

For (iii), evaluate $P$ on the extended character values at every point of $F$ before deleting any zeros. By multilinearity, at a vector with some zero coordinates the value of $P$ is the average of $1_A$ over all independent replacements of those coordinates by signs. In particular it lies in $[0,1]$. Deleting the $Z_F$ field zeros of $\prod_i D_i$ thus changes the sum by at most $Z_F$. The asserted bound follows from the same complete character sums with $Z_J\le\sum_{j\in J}\deg G_j$. For an empty basis only the constant term occurs.
\end{proof}

\subsection{Compatible patterns}

Without an independence hypothesis, the following lemma determines which patterns occur and counts them.

\begin{lemma}\label{th:1}
Let $\psi$ be a multiplicative character of exact order $k>1$ on $F^*$ and let $D_1,\ldots,D_s\in F[T]$ be nonzero. Write $Z$ for the number of distinct roots of these polynomials in $\overline F$ and $z$ for the number in $F$. A strict parameter $t\in F$ avoids all these roots. Its pattern is $(\psi(D_i(t)))_i\in\Gamma\coloneqq\mu_k^s$, where $\mu_k$ is the group of complex $k$th roots of unity.

Pair $\Gamma$ with $(\mathbb Z/k)^s$ by $a^v\coloneqq\prod_i a_i^{v_i}$. Define
\[
 \begin{aligned}
 N&\coloneqq\left\{v\in(\mathbb Z/k)^s:
 \sum_i v_i\operatorname{ord}_\alpha D_i\equiv0\pmod k
 \ \text{for every geometric root }\alpha\right\},\\
 b&\coloneqq(\psi(\operatorname{lc}D_i))_i,\qquad C\coloneqq bN^\perp,
 \end{aligned}
\]
where $N^\perp$ consists of the $a\in\Gamma$ with $a^v=1$ for every $v\in N$. Every strict pattern lies in $C$.

For a set $A\subset\Gamma$ of permitted patterns put $\rho\coloneqq |A\cap C|/|C|$. For each $\gamma\in(\mathbb Z/k)^s/N$ choose a representative $v$ with coordinates in $[0,k-1]$, taking $v=0$ for the trivial coset, and put
\[
 c_\gamma\coloneqq\frac{1}{|C|}\sum_{a\in A\cap C}(a/b)^{-v}.
\]
For $\gamma\ne0$, denote by $Z_v$ and $z_v$ the numbers of distinct geometric and rational roots, respectively, of $D^v\coloneqq\prod_i D_i^{v_i}$. The number $P$ of strict parameters with pattern in $A$ satisfies
\begin{equation}\label{eq:m:1}
 |P-(q-z)\rho|\le
 \sum_{\gamma\ne0}|c_\gamma|\big((Z_v-1)\sqrt q+z-z_v\big).
\end{equation}
An additional forbidden set reduces the lower bound by at most its cardinality. For a single compatible pattern the error about $q/|C|$ is at most $Z(\sqrt q+1)$, whereas an incompatible pattern never occurs. The list of tests may be empty.
\end{lemma}

\begin{proof}
Write $\widetilde D_i\coloneqq D_i/\operatorname{lc}D_i$. For $v\in N$ the monic product $\prod_i\widetilde D_i^{v_i}$ has every geometric root multiplicity divisible by $k$. Each irreducible over a finite field is separable, so each irreducible factor has exponent divisible by $k$, and the product is a $k$th power in $F[T]$. At any strict parameter the pattern $a$ therefore satisfies $(a/b)^v=1$ for all $v\in N$, as required.

The characters on $N^\perp$ are precisely the restrictions of $a\mapsto a^v$, indexed without repetition by the cosets modulo $N$. Indeed, the sum of a character over a subgroup vanishes unless the character is trivial there, as one sees by translating by an element on which it differs from one. Summing $a^v$ over $a\in\Gamma$ and $v\in N$ in the two orders gives
\[
 |N^\perp|\,|N|=k^s,
\]
since the coordinate geometric sums over $\Gamma$ vanish for every $v\ne0$. Applying the same identity to $N^\perp$ proves $(N^\perp)^\perp=N$ by inclusion and cardinality. The resulting $|N^\perp|$ distinct orthogonal characters form a basis. Expanding $a\mapsto 1_{A\cap C}(ba)$ on $N^\perp$ gives precisely the coefficients $c_\gamma$, with $c_0=\rho$.

For a nontrivial coset, some geometric root of $D^v$ has multiplicity nonzero modulo $k$. Thus $D^v$ is not a scalar times a $k$th power over $\overline F$, and \eqref{eq:weil} gives
\[
 \left|\sum_{t\in F}\psi(D^v(t))\right|\le (Z_v-1)\sqrt q.
\]
On the strict domain the corresponding Fourier term differs from $\psi(D^v(t))$ only by the constant factor $b^{-v}$ of modulus one. Of the $z$ excluded parameters, $z_v$ already contribute zero to the complete sum, and the remaining deletions change it by at most $z-z_v$. Summing the Fourier expansion over the strict domain now gives \eqref{eq:m:1}.

For a compatible singleton each coefficient has modulus $1/|C|$. The change from $(q-z)/|C|$ to $q/|C|$ contributes $z/|C|$, so the total contribution from deletions is at most $z\le Z$, and the square-root terms sum to at most $Z\sqrt q$. The argument includes constant tests, partial powers and composite orders $k$. For an empty list the unique pattern occurs at every parameter.
\end{proof}

\begin{corollary}\label{th:1a}
Let $\psi$ have order $k>1$ on $F^*=\mathbb F_q^*$. For prescribed strict character values on $s$ distinct monic irreducibles $P$ of total degree $b$, the count differs from $q/k^s$ by at most $b(\sqrt q+1)$.

For arbitrary nonzero polynomial or rational tests $D$, delete the zeros and poles of the original data. Fix a generator of $\mu_k$ and write $\ell(D)\in\mathbb Z/k$ for the exponent of $\psi(D(t))$ relative to that generator. For $D=c_D\prod_P P^{v_P(D)}$, compatibility on this domain is determined by substituting
\[
 \ell(D)=\ell(c_D)+\sum_P v_P(D)\ell(P)\pmod k.
\]
Each feasible assignment of the factor labels gives the preceding lower bound, less any further deletions. One may use only the factors in the prescriptions provided all other excluded zeros are counted separately.
\end{corollary}

\begin{proof}
Each monic irreducible has a simple geometric root belonging to none of the others. Hence $N=0$ and $Z=b$ in Lemma~\ref{th:1}. The substitution follows from unique factorization and multiplicativity, including for negative valuations. Associates give a single monic factor, with their scalar labels retained. Even after cancellation we keep all exclusions from the original presentation. Over a small field the lower bound may be nonpositive, so compatibility alone need not give a realizing parameter.
\end{proof}

For example, in odd characteristic the tests $(T,2T^e)$ with $e\ge1$ have exactly $k$ patterns rather than $k^2$, since the first character takes all $k$ values and the second equals $\psi(2)$ times its $e$th power. For independent patterns see Lemma~\ref{res:D13:1} and the general prescription theorem of Reis \cite[Theorem~2.3]{Reis}.

Repeated factors can also make a list of prescribed signs inconsistent, which is why Lemma~\ref{th:4d} excludes the ratios $9$ and $1/9$. Omit just this exclusion and take $F=\mathbb F_{101^4}$ and $D=\{1,9\}$, so that $m=2$ and both ratios are squares. Write
\[
 P_d\coloneqq(1+(1-4d)t)^2-4t,\qquad R_d\coloneqq(t+1-4d)^2-4t.
\]
At $d=9$ the two tests $1-dt,1-t/d$ duplicate the exceptional factors $1-9t,1-t/9$ from the identity ratio. After duplicates are identified, the linear list $t,1-t,1-9t,1-t/9$ has roots $0,1,45,9$, respectively, in the prime subfield. The remaining polynomials are
\[
 P_9=(25t-1)(49t-1),\qquad R_9=(t-25)(t-49),
\]
with roots $97,33$ and $25,49$, respectively. All eight roots are simple and distinct and the degrees are as required, yet the conclusion would require $1-t$ and $1-9t$ to be strict nonsquares, as well as their product
\[
 P_1=(1-3t)^2-4t=(1-t)(1-9t).
\]
The product has positive character, so $A\cap C=\varnothing$, although the proposed lower bound $101^4/256-12(101^2+1)$ is positive.

\subsection{Simultaneous specialization}\label{aux:D7}

When parameters are chosen successively, the shifts carrying prescribed signs must remain distinct after specialization. For use throughout the paper, set
\[
 L_q(s)\coloneqq q2^{-s}-s(\sqrt q+1)\qquad(s\in\mathbb Z,\ s\ge0).
\]
By Lemma~\ref{res:D13:1}(i), this is a lower bound for the number of parameters realizing prescribed quadratic signs on $s$ distinct shifts.

Over an odd finite field $\mathbb F_q$, let $P$ be a nonzero polynomial in ordered variables $x_1,\dots,x_n$. Prescribe strict quadratic-character signs for pairwise nonproportional nonzero homogeneous linear forms, at most $K$ ending in each variable, that is, having it as their last variable. Normalize the last nonzero coefficient of each form to one, adjusting its prescribed sign by the removed scalar. Let $D'$ be the degree of the product of $P$ with all differences of normalized forms ending in the same variable.

\begin{lemma}\label{res:D7:1}
If $q2^{-K}-K(\sqrt q+1)>D'$, one can realize all the prescribed signs
with $P\ne0$. At each successive specialization at least
\[
 q2^{-K}-K(\sqrt q+1)-D'
\]
choices realize the signs due at that step and preserve a chosen nonzero
coefficient of the product in the remaining variables.
\end{lemma}

\begin{proof}
Every difference of normalized forms with the same last variable is nonzero, since the forms are nonproportional, and it involves only earlier variables. The product is therefore nonzero. Specialize the variables in order, maintaining that the product is nonzero as a polynomial in the remaining variables. At the current variable, some coefficient of the expansion in the later variables is a nonzero polynomial in the current variable of degree at most $D'$, and avoiding its zeros excludes at most $D'$ choices. The differences for the forms ending at the current variable have already specialized to nonzero constants, so the corresponding shifts are distinct. With the signs adjusted by the leading coefficients, the monic linear polynomials for these $j\le K$ distinct shifts satisfy the hypothesis of Lemma~\ref{res:D13:1}(i), which with $k=2$ gives at least $L_q(j)\ge L_q(K)$ realizations, since $L_q$ is decreasing. This leaves at least $q2^{-K}-K(\sqrt q+1)-D'$ choices at every step.
\end{proof}

For nonlinear tests one must likewise control the relations under specialization or compute them directly on each specialized list.

\section{Independent changes}\label{sec:3}

This section turns a parameter count into a family of changes that can be selected independently of one another. A repair need only destroy a current forbidden configuration without creating a new one. Independently selectable changes must also allow for the omission of earlier changes, so each insertion is tested against the original records as well as all earlier insertions.

An object is a finite set of records with prescribed multisets of values under a finite family of projections. A \emph{witness} is a forbidden ordered list of at most $a$ records, with repetitions allowed. Whether a list is forbidden depends only on its records, through fixed predicates. A move deletes some records and inserts others with the same multiset under each projection, and the resulting records are required to be legal and distinct.

\begin{theorem}\label{th:2}
Suppose that at each stage Lemma~\ref{th:1} gives a lower bound $P_*$ on the number of choices of one field parameter at the current node, before any further exclusions. Count all further exclusions explicitly.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item Suppose that whenever a witness exists we can choose one and delete one of its records without restoring it. Require that no witness in the new object use an inserted record and that the remaining lower bound be positive at every node reached. Then at most as many moves as there were witnesses initially suffice to remove all witnesses.

\item Start with a witness-free object whose records are partitioned into ordinary records and $M$ marked records. Construct $r$ menus, the $i$th consisting of $b_i$ alternative moves. We may choose one alternative from each menu or leave that menu inactive. Require the supports of distinct menus to be disjoint and individually legal moves from different menus to remain legal in combination. For example, this holds for permutations with disjoint input supports and balanced output projections. Each alternative inserts at most $h$ records.

For each proposed alternative exclude every witness using a current insertion when the other slots may contain any original record, any earlier insertion or any insertion of the current alternative. Retain the original versions of changed records in this test. Several slots may use current insertions, even the same one repeatedly. Joint assignments that cannot occur together may be omitted.

Suppose the character pattern excludes witnesses with one insertion and otherwise ordinary records. Designate a slot and a current insertion in it. For every other slot specify either ordinary status or a particular mark, past insertion or current insertion. Suppose each remaining assignment excludes at most $D$ parameters after solving for all ordinary records. For $R$ predicates of arity $a$, after $j$ alternatives have been installed, a sufficient condition for another choice is
\begin{equation}\label{eq:m:2}
 P_*-E_j-D R a h\,(M+jh+h+1)^{a-1}>0,
\end{equation}
where $E_j$ bounds the exclusions for support, legality and distinctness. For varying arities replace the last term subtracted by
\[
 \sum_{s\ge1}D_s R_s s h(M+jh+h+1)^{s-1},
\]
with $R_s$ predicates of arity $s$ and the corresponding bound $D_s$. In either expression one may replace $jh$ by the actual number of past insertions. If every option, including inactivity, is distinguishable on its menu's support, the completed menus give $\prod_i(1+b_i)$ distinct witness-free outputs.

\item More generally, suppose every history at stage $j$ admits at least $B_j>0$ certified choices and each terminal object has at most $R_*$ encodings by histories. Then there are at least $\prod_j\lceil B_j\rceil/R_*$ terminal objects.
\end{enumerate}
\end{theorem}

\begin{proof}
Every move preserves the projection multisets, so the same is true of any sequence of moves. In part~\textup{(1)}, every surviving witness consists entirely of unchanged records. Its predicate was therefore already satisfied before the move, whereas the targeted witness has lost a record. The witness count decreases by at least one at each move.

For part~\textup{(2)}, fix a predicate. There are at most $ah$ ways to designate a slot and the insertion in that slot. In each of the other $a-1$ slots the ordinary records count as one status, and there are at most $M+jh+h$ individual choices of marked or inserted records. Counting independently in the slots gives an upper bound even for repeated occurrences of a record. Summing the exclusions over assignments and predicates, then adding $E_j$, gives \eqref{eq:m:2}. Grouping the predicates by arity gives the stated variant.

Consider any selection from the completed menus. A witness cannot consist entirely of original records. Among the selected alternatives contributing an insertion to it, take the last one installed. Every other record of the witness was included in the test for that alternative, even if some intervening alternatives are inactive. This contradicts the test. Distinguishability on disjoint menu supports now gives the claimed number of outputs.

For part~\textup{(3)}, the number of histories increases by a factor of at least $\lceil B_j\rceil$ at stage $j$. Dividing the resulting lower bound by the maximal number $R_*$ of histories per object proves the assertion.
\end{proof}

For an array on a finite set of sites, a change on a support $S$ is a \emph{trade} if $1\le |S|\le h$, it changes the base record at every site of $S$, and it preserves on $S$ the multiset of each required projection of the records. The next count uses two parameters for each trade and retains the freedom to vary both of them.

\begin{corollary}\label{th:2a}
Suppose a base array contains no forbidden ordered tuple, repetitions allowed. Assume the following at each length $j<r$ of a legal history of trades.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item For each of $l$ outer parameters, at least $Q$ inner parameters pass the tests for that outer parameter. These tests may specify strict character patterns as in Lemma~\ref{th:1}, with other deletions already subtracted.
\item Removing at most $A_j$ of the resulting pairs suffices to make the new support disjoint from the preceding supports and to exclude any forbidden tuple through a new record, even when the other slots range over all base records, all previous insertions and all current insertions. The prescribed filters apply, and it suffices to check tuples consistent with one record per site. Further restrictions may be included in $A_j$.
\item Given the preceding history, the parameter pair determines the trade. From a full output one can recover its unordered multiset of parameter pairs up to at most $d^r$ possibilities, where $d\ge1$.
\end{enumerate}
If $N_j\coloneqq lQ-A_j>0$ for every $j<r$, the number of distinct full outputs is at least
\begin{equation}\label{eq:m:P}
 \frac{\prod_{j=0}^{r-1}\lceil N_j\rceil}{d^r r!}.
\end{equation}
Each full output is the corner opposite the base in a Boolean $r$-cube of valid arrays. Here validity means the projection and avoidance conditions. Additional exact-type conditions may hold only for nonempty subsets of the trades.
\end{corollary}

\begin{proof}
There are at least $\lceil N_j\rceil$ extensions at every history of length $j$, so induction gives the numerator of \eqref{eq:m:P} as a lower bound for the number of ordered histories. Fix one such full history. For any subset of its trades, use the actual overwrites specified by the history, without recomputing them when some trades are omitted. Each selected trade preserves the projection counts on its own support, and these supports are disjoint. A forbidden tuple would either occur in the base or contain an insertion from a last selected trade, contrary to condition~\textup{(2)}.

Two different subsets differ on some trade. At any site of its nonempty support, one array has the base record and the other has the changed record. Thus the $2^r$ arrays are distinct. For each full output there are at most $d^r$ possible multisets of parameter pairs and at most $r!$ orderings of each. An ordering determines at most one history by condition~\textup{(3)}, proving \eqref{eq:m:P}.
\end{proof}

In particular, suppose $lQ\ge c q^2$ and $A_j\le C((1+j)q+j^2)$ for fixed $c,C,d>0$. Take a sufficiently small fixed $\epsilon>0$ with $C(\epsilon+\epsilon^2)<c/2$ and set $r\coloneqq\lfloor\epsilon q\rfloor$. For $j<r$ we have $A_j\le Cq+C(\epsilon+\epsilon^2)q^2$, so $N_j\ge c q^2/2$ for all large $q$. Using $r!\le r^r$ in \eqref{eq:m:P} gives at least $(c q^2/(2dr))^r$ full outputs.

A repair needs safety only against the records currently retained, whereas a packing of independently selectable trades is tested against every version that could occur. Linear dimension from two parameters comes from excluding $O(q)$ pairs per old record but only $O(1)$ pairs per \emph{pair} of old records, and fixing the first parameter too early would lose this distinction.

The following calculation tests whether an inserted point can occur in a forbidden triple with points of the reciprocal rows.

\begin{lemma}\label{th:3}
Consider labelled points on $xy=C_i\ne0$ over an odd field. Suppose a triple predicate imposes two affine equations, with every slot coefficient nonzero. After fixing one insertion, write the remaining equations as
\[
 aX+a'Y=U,\qquad bC_i/X+b'C_j/Y=V.
\]
A necessary condition for a solution is
\begin{equation}\label{eq:m:3}
 -aVX^2+(UV+abC_i-a'b'C_j)X-bC_iU=0.
\end{equation}
A strict nonsquare discriminant therefore excludes a solution. With only one background point left, the equations $aX=U$, $bC_i/X=V$ require $UV=abC_i$. With none left, both residuals must vanish.
\end{lemma}

\begin{proof}
Substitute $a'Y=U-aX$ and multiply the second equation by $X(U-aX)$, which is nonzero at any valid solution. This gives
\[
 bC_i(U-aX)+a'b'C_jX=VX(U-aX),
\]
equivalently \eqref{eq:m:3}. If the leading coefficient vanishes, the discriminant is a square or zero, so the strict test never excludes such a case. Otherwise a solution would make the discriminant a square or zero by completing the square. Multiplying the two equations for a single remaining point gives the asserted product, and substitution suffices when there are no remaining points.
\end{proof}

The coefficients in the two equations of Lemma~\ref{th:3} need not match, and in applications zero denominators, identities, label filters and repeated occurrences are checked separately. No degree bound on the number of roots applies to an identically zero polynomial, and a nonsquare discriminant does not exclude roots in higher degrees. Over $\mathbb F_5$ the polynomial $X(X^2-2)$ has nonsquare discriminant $32\equiv2$ but has the root zero, because what matters is whether Frobenius fixes a root, not the parity of the permutation it induces.

\section{Reciprocal rows}\label{sec:D}

In this section we change scaled reciprocal rows at a bounded number of sites so that no forbidden triple survives, and we count the parameters that later allow further swaps in these rows. The distinction between strict character prescriptions and tests that allow a zero matters even for a single row.

\subsection{Protected reciprocal rows}\label{aux:D1}

We choose the constants in the reciprocal rows so that a triple of unchanged points already satisfies the required implication. The same choice allows a later swap to move two points off their original hyperbola without creating a new triple.

Let $I$ be a set of $n\ge1$ labels. Consider $T\ge1$ ordered constraints
$(i,j,k;a,b,c)$ with $i,j,k\in I$, not necessarily distinct, and
$a,b,c\in\mathbb F_q^*$ satisfying $a+b+c=0$. Let $\Delta$ be the maximum
number of slots occupied by any one label, counting repetitions. With
$L_q$ as in Section~\ref{aux:D7}, put
\[
 K\coloneqq8\Delta+4n+8,\qquad D_0\coloneqq10^6(n+T+1)^4.
\]

\begin{theorem}\label{res:D1:1}
Suppose $q\equiv1\pmod4$ and $L_q(K)>D_0$. There are permutations $f_i$ of
$\mathbb F_q$ such that for every constraint,
\[
  ax+by+cz=af_i(x)+bf_j(y)+cf_k(z)=0
  \quad\Longrightarrow\quad (i,x)=(j,y)=(k,z).
\]
For some $s_i\in\mathbb F_q^*$ the permutations differ from the maps
$x\mapsto s_i^2/x$, extended by zero, on at most $2n+36T$ sites in total.

In particular, for an abelian group $A$ of order $n$, the conditions
\[
 q\equiv1\pmod4,\qquad L_q(28n+8)>10^6(n+n^2+1)^4
\]
suffice for a row-preserving permutation of $A\times(\mathbb F_q,+)$
destroying all nonconstant ordered three-term progressions, including
those with coincident endpoints. For $q\equiv1\pmod4$ sufficiently large
this holds uniformly over $n\le(\log_2 q)/60$.
\end{theorem}

\begin{proof}
Two counts from Section~\ref{sec:2} are used throughout. By Lemma~\ref{res:D13:1}(i), for $j$ distinct shifts $u$ the number of parameters $t$ at which the values $\chi(t-u)$ take prescribed signs is at least $L_q(j)$, and the empty list admits the whole field. Lemma~\ref{res:D7:1} lets us specialize several parameters in turn, realizing prescribed signs of pairwise nonproportional linear forms while a given polynomial stays nonzero.

We first compute a discriminant. Write $C_i=s_i^2\ne0$, and call a point $(x,C_i/x)$ with $x\ne0$ an ordinary point of row $i$. An arbitrary point $(u,v)$ in row $i$, tested against ordinary points in rows $j,k$, requires
\[
 au+bx+cy=0,\qquad av+bC_j/x+cC_k/y=0.
\]
Substituting $cy=-au-bx$ and multiplying by $-cxy$ gives
\begin{equation}\label{eq:D1:2}
 abv x^2+(a^2uv+b^2C_j-c^2C_k)x+abC_j u=0.
\end{equation}
Its discriminant is
\begin{equation}\label{eq:D1:3}
\begin{gathered}
 (a^2uv-b^2C_j-c^2C_k)^2-4b^2c^2C_jC_k=a^4 C_i^2 (z-r_+)(z-r_-),\\
 z=uv/C_i,\qquad r_\pm=\frac{(b s_j\pm c s_k)^2}{a^2s_i^2}.
\end{gathered}
\end{equation}
We may permute the slots together with their weights in this formula. Ordinary points have $z=1$, and for a swap both products $z=t$ and $z=1/t$ will have to be safe.

We next choose the signs needed for triples of ordinary points. Work first with independent indeterminates $s_i$, required to be nonzero with distinct squares. For three distinct labels the discriminant at $uv=C_i$ is the product of the four forms $a s_i\pm b s_j\pm c s_k$ with independent signs. They represent four different projective classes, that is, classes of linear forms modulo nonzero scalars. Two such sets of classes sharing a member coincide, because their supports match and their coefficient vectors agree up to a common scale, independent sign changes and reordering by label. Their products then differ by a fourth power times a possible sign. Since $\chi(-1)=1$, we can prescribe signs on normalized representatives that make the product negative for each such set, accounting for the original scalar factors, and different sets do not interfere.

For exactly two labels, put the singleton first, so $j=k\ne i$. Up to a nonzero square the discriminant is
\[
 (s_i^2-s_j^2)(s_i^2-\delta^2 s_j^2),\qquad \delta=(b-c)/a,\qquad \delta^2\ne1,
\]
since $(b+c)^2-(b-c)^2=4bc\ne0$. For each unordered pair we prescribe negative character for the first difference of squares, by prescribing opposite signs for its two factors; the orientation does not matter. We require positive character for every second difference, which is automatic for $\delta=0$. Otherwise its two linear factors are distinct and never lie in the first collection, and two second pairs that overlap coincide up to scale and ordering, so that the product changes only by a square and possibly $-1$. More explicitly, after normalizing one fixed label coefficient to one the pair is $s_i\pm\lambda s_j$, and the scalar of the product has square character because reversing the orientation contributes $-\lambda^2$. Hence all normalized second factors can be made positive. These two-label forms do not meet the three-label sets. Finally, for a single row the quadratic at an ordinary point has the root $x=u$ and zero discriminant by $a+b+c=0$. Its leading coefficient is nonzero, so only the allowed constant triple occurs.

The sign tests for a swap must survive the specialization of the variables. For each anchor row $i$, collect the roots \eqref{eq:D1:3} for all occurrences of $i$, together with $0,1$ and the reciprocals of all formally nonzero roots. We require formally nonzero roots to stay nonzero and formally different entries to remain different. After clearing denominators these are nonvanishing conditions on polynomials. Every formal coincidence must be taken into account because a swap requires the sign tests at both reciprocal products. For each $i$ we can assign strict signs $e_i(r)$ to the shifts $t-r$ so that
\begin{equation}\label{eq:D1:5}
 e_i(0)=+1,\quad e_i(1)=-1,\quad e_i(r_+)e_i(r_-)=-1,\quad e_i(1/r)=e_i(r)\quad(r\ne0).
\end{equation}

To see this, classify the roots by the support of the numerator linear form before squaring. If $j=k$, the pair of roots is $\{w,\delta^2w\}$ with $w=s_j^2/s_i^2$, where $w=1$ if $i=j$. We assign $-1$ to $w$ and $+1$ to every $\delta^2w$, which is consistent because $\delta^2\ne1$; among the constant roots, the reciprocal of a nonzero second member is never $1$. If $j\ne k$, both numerator forms have two-label support, even if one label is $i$. Two pairs sharing one squared normalized numerator agree as sets, since flipping one coefficient produces the companion and equal squares of forms agree up to sign. The two roots of a pair are distinct because $4bc\ne0$, and we choose opposite signs on each such pair. Finally, two formally nonzero roots can have product one only if both are constants, because the product of the two linear numerators would be proportional to $s_i^2$, forcing both to be proportional to $s_i$. Thus the extension by reciprocal symmetry causes no further conflicts.

We now carry out the simultaneous specialization. There are at most $4T+2\binom n2$ normalized sign forms for ordinary triples, since the first differences may be included for all pairs, and at most $4\Delta+2(n-1)$ of them involve any fixed variable. Let $P$ be the product of the $s_i$, all differences of their squares and, in each row, the numerators and denominators of the nonzero entries of the root list and the cross differences of formally distinct entries. The list has length at most $4\Delta+2$ (or $4\Delta_i+2$ with the actual slot count $\Delta_i$). Numerators and denominators have degree at most two, and cross differences at most four. All factors are nonzero polynomials by construction. Including the differences required in Lemma~\ref{res:D7:1}, the degree is at most
\[
 n+n^2+4n(4\Delta+2)^2+(4T+n^2)^2 < D_0,
\]
using $\Delta\le3T$. Lemma~\ref{res:D7:1} and the hypothesis $L_q(K)>D_0$ therefore realize the ordinary signs and preserve the whole formal list. For each row Lemma~\ref{res:D13:1}(i) gives at least $L_q(K)$ values of $t$ realizing \eqref{eq:D1:5}. For these $\chi(t)=1$, and for every nonzero root $r$ of~\eqref{eq:D1:3},
\[
 \chi(1/t-r)=\chi(-r)\chi(t-1/r)\chi(t)=e_i(r),
\]
because each nonzero root is a square and $-1$ is a square. For $r=0$ the sign is also preserved. Thus \eqref{eq:D1:3} is a nonsquare at both new products.

We now construct an initial permutation with a bounded number of violations. In each row interchange the outputs of the extended inverse at $0$ and $d_i$, where $d_i\ne0$, and call these two sites special. We choose the $d_i$ so that no forbidden triple consists entirely of special points. Consider a constraint and one of its eight choices of special sites in the three slots. If at least one input is a $d_i$, the weighted input sum is a nonzero linear polynomial unless all slots use the same $d_i$ in the same row, because no nonempty proper subcollection of $a,b,c$ sums to zero; that exception is allowed. If all inputs are zero, the output sum is $aC_i/d_i+bC_j/d_j+cC_k/d_k$, nonzero as a rational function unless all labels coincide, which is again allowed. After clearing denominators we exclude the zeros of these nonzero polynomials and of the $d_i$, of total degree at most $n+24T<D_0$, and Lemma~\ref{res:D7:1} with no prescribed signs gives a choice.

Triples of ordinary points are safe. Each special point $(u,v)$ has exactly one of $u,v$ equal to zero. With one special point, the quadratic \eqref{eq:D1:2} has at most one nonzero root: when $v=0$ its constant term is nonzero, and when $u=0$ its quadratic coefficient is nonzero and one root is zero. With two special points the remaining input is forced. Thus at most $M_0\coloneqq(3\cdot2+3\cdot4)T=18T$ forbidden ordered triples remain, and each of them has an ordinary site.

We remove these triples one at a time. Choose an ordinary site $u$ of a current forbidden triple in row $i$. Interchange its output with that at the ordinary site $ut$ of the same row and call both sites special. We require $t$ to satisfy~\eqref{eq:D1:5} and $ut$ not to be special already; the values $t=0,1$ are already excluded. The new points are
\[
 X=(u,C_i/(ut)),\qquad X'=(ut,C_i/u).
\]
By~\eqref{eq:D1:3} and~\eqref{eq:D1:5}, no forbidden triple consists of one new occurrence and two ordinary occurrences. Every other case excludes at most two values of $t$ for each assignment of the slots to $X$, $X'$, old special points or ordinary status. Suppose first there is one new occurrence and at least one old special point, so that each of the other two points is fixed or ordinary. With $X$, the input equation forces the remaining ordinary input, if present, and hence its output, and the output equation then fixes $1/t$. With $X'$ we reverse the roles of input and output, using the injectivity of ordinary inversion. If both other points are fixed, the varying equation alone suffices. Two copies of the same new point have nonzero combined weight, so a fixed or ordinary third point is handled by the same argument with this combined weight. With one $X$, one $X'$ and a fixed third point, the input equation fixes $t$. With an ordinary third point in row $l$, let $a_1,a_2,a_3$ be the weights at $X$, $X'$ and the third point. Multiplying the forced input and output of the third point gives
\[
 C_i(a_1+a_2t)(a_1/t+a_2)=a_3^2 C_l,
\]
and after clearing $t$ the leading coefficient is $C_i a_2^2\ne0$. Finally, a mixture of $X$ and $X'$ in all three slots would force $u=ut$, since no proper nonempty sum of weights vanishes, and three copies of one point are allowed.

With $S_0=2n+2M_0$, all these exclusions cost at most $S_0+2T(S_0+3)^3<D_0$ values of $t$. Interchanging ordinates within a row preserves its bijectivity, and no new forbidden triple occurs. Every old triple on unchanged sites remains an old triple, while the targeted triple loses a point and no new point participates. Thus the number of forbidden triples decreases, and the process ends after at most $M_0$ interchanges. In total at most $2n+2M_0=2n+36T$ sites change.

For the second assertion take the elements of $A$ as rows and the constraints $(i,j,2j-i)$ with weights $(1,-2,1)$, one for every $i,j$. There are $n^2$ constraints, and each row occurs $n$ times in each of the three slots, counting multiplicities. The permutation $(i,x)\mapsto(i,f_i(x))$ just constructed preserves only constant triples. In particular, when $2j=2i$ but $i\ne j$, a repeated endpoint is \emph{not} discarded as trivial. For the asymptotic assertion, the main term of $L_q(28n+8)$ is at least $2^{-8}q^{1-28/60}$, which dominates both $O(\sqrt q\log q)$ and $O((1+\log q)^8)$.
\end{proof}

\subsection{Repair with permuted columns}\label{aux:D8}

We now let the output label depend on the ordinate and count the parameters excluded by pairs of existing records. In particular, equal output labels need not come from equal input labels.

Let $q>4m+2$ be odd. For each of the $m$ rows $i\in I$ fix
$c_i\in\mathbb F_q^*$, and for each ordinate $y$ let $\pi_y$ permute $I$.
An ordered witness is a nonconstant triple of inputs whose endpoints
have the same input label and the same output label and for which both
field midpoint equations hold. The background consists of the assignments
$(i,x)\mapsto(\pi_{c_i/x}(i),c_i/x)$ for $x\ne0$.

\begin{lemma}\label{res:D8:1}
Suppose the background contains no witness. Suppose also that for each
$i$ there are more than $100m^2(2m+48m^2+1)^2$ choices of
$t\notin\{0,1\}$ for which all four expressions
\[
 (1+(1-4d)t)^2-4t,\qquad(t+1-4d)^2-4t,\qquad 1-dt,\qquad t(t-d)
\]
are strict nonsquares for every $d=c_j/c_i$, $j\in I$. Then there are
row permutations $f_i$ for which
$(i,x)\mapsto(\pi_{f_i(x)}(i),f_i(x))$ has no witness and differs from
the zero-extended reciprocal rows on at most $2m+48m^2$ sites.
\end{lemma}

\begin{proof}
Choose $a_i\ne0$ successively, avoiding the earlier $a_j,2a_j,a_j/2$ and requiring $c_i/a_i\ne c_j/a_j$ for earlier $j$, which excludes at most $4(m-1)+1$ values. Put $f_i(0)=c_i/a_i$, $f_i(a_i)=0$ and $f_i(x)=c_i/x$ otherwise, and mark the two sites $0,a_i$. No witness consists of marked points only. Indeed, equal endpoints require the same column in the middle, and at zero the ordinates are distinct across rows, whereas distinct marked endpoints have midpoint $a_i/2$, which is not a marked column of any row. With two marked slots the two midpoint equations fix the third point, giving at most $12m^2$ witnesses. With one marked slot, let $U,V$ be the residual sides after moving its contributions across, and let $(a,b)$ and $(a',b')$ be the coefficient pairs of the two background points in the input and output equations. Eliminating the second abscissa as $(U-aX)/a'$ gives the necessary equation
\[
 -aVX^2+(UV+abc_i-a'b'c_j)X-bc_iU=0
\]
for background multipliers $c_i,c_j$. It is nonzero, since either the marked ordinate is nonzero and $V\ne0$, or the marked abscissa is nonzero and $U\ne0$. This gives at most another $12m^2$ witnesses. Triples of background points are safe by hypothesis.

Choose a surviving witness and an unmarked point $(i,x)$ in it, $x\ne0$. Interchange the row values at $x$ and $tx$, where $tx$ is unmarked, and mark both sites. In the field equations divide input coordinates by $x$ and output coordinates by $c_i/x$. The new points become $(1,1/t)$ and $(t,1)$. Suppose a new point $(r,1/v)$ is an endpoint, and the middle row is $j$; put $d=c_j/c_i$. The other endpoint has normalized coordinates $(Y,1/Y)$, and the midpoint conditions give
\[
 (Y+v)(r+Y)=4dvY.
\]
For $(r,v)=(1,t)$ and $(t,1)$ the discriminants of this quadratic in $Y$ are the first two expressions of the hypothesis. Suppose instead that a new point $(r,1/v)$ is the midpoint, let $j$ be the common endpoint row, and again put $d=c_j/c_i$. For endpoints of abscissas $r\pm w$ the equation $2/v=2dr/(r^2-w^2)$ gives $w^2=r(r-dv)$, so the squared steps are $1-dt$ and $t(t-d)$, the other two expressions. Hence no witness consists of one new point and two background points.

Let $E$ be the number of old marks. We count the remaining incidences according to how many slots contain new points. If only one slot is new and both other slots are marked, the two marks determine the varying coordinate of the new point. If one of the other slots is ordinary, the mark and the fixed coordinate of the new point determine one coordinate of the ordinary point. Its row product then determines the other coordinate, unless the assignment is impossible. In either case at most one parameter is excluded.

Suppose two slots are new and the third is marked. For distinct new points the abscissa equation determines $t$. For two copies of the same new point the combined coefficient is either $2$ or $-1$, so again at most one value is excluded. If instead the third point is ordinary, two copies of one new point force both coordinates of the ordinary point to agree with those of the new point, and the prescribed row product then fixes $t$. For distinct new points the ordinary coordinates have the form $A+B t$ and $C+D/t$, with all four constants nonzero. Their product has nonzero coefficient $BC$ at $t$, so after multiplication by $t$ the row product equation is a genuine quadratic and excludes at most two parameters.

If all three slots are new, the triple is constant or impossible, since two distinct field elements in one row cannot by themselves form a nonconstant three-term progression. These counts include coincident endpoints. Summing over the assignments of slots excludes at most $m^2(6E^2+12E+12E+24)$ parameters, and the domain of the swap excludes at most $E+2$ more. With $E\le2m+48m^2$ the total is below the assumed number of passing parameters.

No inserted point occurs in a surviving witness. Hence every later survivor is one of the original witnesses and contains a point that is not yet marked, since witnesses with marked points only were excluded at the start. Each interchange removes the targeted witness and creates none, so at most $24m^2$ steps suffice. Each step adds two sites to the original marks, and row bijectivity and the column labeling are preserved.
\end{proof}

\subsection{Compatibility for the ratios}\label{aux:D9}

We now count the parameters that pass the four tests of Lemma~\ref{res:D8:1} simultaneously for a set of ratios. The prescribed signs must agree whenever two tests share a factor.

\begin{lemma}\label{th:4d}
Let $F=\mathbb F_q$ be odd and let $D\subset F^*$ have size $m$ and contain $1$. Suppose every $d\in D$ with $d^{-1}\in D$ is a square. Outside characteristic three suppose also that $D\setminus\{1\}$ contains neither $9$ nor $1/9$. Put
\[
 P_d\coloneqq(1+(1-4d)t)^2-4t,\qquad R_d\coloneqq(t+1-4d)^2-4t.
\]
For each $d\in D\setminus\{1\}$ include $P_d,R_d,1-dt,1-t/d$ in a list. Adjoin $t,1-t$ and, outside characteristic three, $1-9t,1-t/9$. After identifying identical linear factors, assume that the quadratics and linear polynomials have their indicated degrees, that all roots are simple and that distinct polynomials have disjoint geometric root sets. Then at least
\[
 q/2^{4m}-6m(\sqrt q+1)
\]
parameters $t\notin\{0,1\}$ make $P_d,R_d,1-dt,t(t-d)$ all strict nonsquares for every $d\in D$.
\end{lemma}

\begin{proof}
We prescribe signs on the merged list. Let $\chi(t)=\chi(-1)$ and $\chi(1-t)=-1$, and outside characteristic three prescribe positive signs for the two extra factors. In that case $P_1=(1-t)(1-9t)$ and $R_1=9(1-t)(1-t/9)$. In characteristic three we have $P_1=1-t$ and $R_1=t(t-1)$, both negative under the chosen signs. In either case the two midpoint tests for $d=1$ also have negative sign. For each $d\ne1$ prescribe negative signs for $P_d,R_d,1-dt$ and the sign $-\chi(d)$ for $1-t/d$. The last choice gives $\chi(t(t-d))=\chi(-d)\chi(t)\chi(1-t/d)=-1$. The exclusion of the exceptional ratios prevents mergers with the identity tests, and a merger $1-dt=1-t/d'$ occurs only for an inverse pair, when both prescriptions are negative. In characteristic five the two extra factors coincide with one another but request the same sign. There are at most $4m$ polynomials and $6m$ roots, and every nonempty product has a private simple root. Lemma~\ref{res:D13:1}(i) now gives the bound.
\end{proof}

Outside characteristic three the exclusion of $9$ and $1/9$ cannot be dropped, as the example over $\mathbb F_{101^4}$ in Section~\ref{sec:2} shows.

\subsection{Relabeling the columns}\label{aux:D10}

We allow a separate permutation of the row labels in each output column. This freedom lets us treat elementary abelian $2$-groups without imposing row preservation.

\begin{theorem}\label{res:D10:1}
Let $r\ge1$ and $m=2^r$. For an odd prime power $q$ with $\sqrt q>2^{5m+12}(m+1)^8$, there is a permutation of $C_2^r\times(\mathbb F_q,+)$ taking no nonconstant ordered triple with endpoint sum twice the midpoint to another such triple. Coincident endpoints are allowed.
\end{theorem}

\begin{proof}
Identify the set $I$ of rows with $C_2^r$ and use the maps of Lemma~\ref{res:D8:1}. A progression has endpoints in the same row and an unrestricted middle row, because $2C_2^r=0$. Its image is a progression exactly when the output endpoint labels agree and both field midpoint equations hold, so the surviving progressions are exactly the witnesses of Lemma~\ref{res:D8:1}. It therefore suffices to choose the multipliers $c_i$ and the permutations $\pi_y$ so that the background has no witness and the hypotheses of Lemma~\ref{th:4d} hold in every row. Indeed, by the hypothesis $\sqrt q>2^{5m+12}(m+1)^8$, the first term $q/2^{4m}$ of the bound in Lemma~\ref{th:4d} exceeds $2^{m+12}(m+1)^8\sqrt q$, while $100m^2(2m+48m^2+1)^2\le260100m^6$. Thus Lemma~\ref{th:4d} supplies the number of parameters required in Lemma~\ref{res:D8:1}.

For $q\equiv1\pmod4$ use $m$ initially independent variables $c_i$ and choose them to be nonzero squares with $\chi(c_i-c_j)=-1$ for $i\ne j$. Take every $\pi_y$ to be the identity. With ordinary endpoints $a\pm b$ in row $i$ and ordinary middle $a$ in row $j$, the ordinate equation gives
\begin{equation}\label{eq:D10:2}
 (b/a)^2=1-c_i/c_j.
\end{equation}
Here $1-c_i/c_j=(c_j-c_i)/c_j$ has negative character for unequal rows. Thus different rows are excluded, and equal rows force a constant triple.

For $q\equiv3\pmod4$ put $\bar m=m/2$ and use two blocks of multipliers
\[
 1,l,\ldots,l^{\bar m-1};\qquad s,sl,\ldots,sl^{\bar m-1},
\]
with $l$ a nonzero square whose powers in the list are distinct, $s$ a nonsquare, and
\begin{equation}\label{eq:D10:4}
 \chi(1-sl^k)=-1\qquad (-(\bar m-1)\le k\le \bar m-1).
\end{equation}
Every cross-block ratio is a nonsquare and $\chi(1-u^{-1})=\chi(-1)\chi(u)\chi(1-u)$, so \eqref{eq:D10:2} is impossible across blocks. In each fixed row the cross-block ratios all have exponent $+1$ on $s$ or all have exponent $-1$; we require that none be inverse to another, including itself. Within blocks all ratios are squares. For each $k=1,\dots,\bar m-1$ precisely one of $1-l^k$ and $1-l^{-k}$ is a square, and for that one we choose a square root $v$. Join each $y\in F^*$ by an edge to $y(1+v)/(1-v)$. There are no loops since $v\ne0,\pm1$. The resulting graph has maximum degree at most $2(\bar m-1)=m-2$, so it can be colored greedily with colors in $I$. Write $g(y)$ for the color, assign any color at zero, and take
\[
 \pi_y(i)=i+g(y).
\]
Within a block with distinct rows, \eqref{eq:D10:2} forces the two output ordinates to be adjacent, since their quotient is the displayed factor or its inverse. Thus their output rows differ. Because the colors are indexed by \emph{output} columns, every output column still carries its full set of row labels. Equal rows in~\eqref{eq:D10:2} again force constancy.

It remains to justify the genericity requirements and the sizes used to specialize them. In either parametrization each $c_i$ is a monomial of degree at most $m$. In a fixed row the nonidentity ratios are distinct nonconstant Laurent monomials. To check root collisions formally, substitute squares for the independent variables and write $w^2=d$ with $w$ a Laurent monomial of coefficient one. The two roots of $R_d$ are $(1\pm2w)^2$, and those of $P_d$ are their inverses. The binomials $1\pm2w$ are not units of the Laurent polynomial ring, because a unit must be a monomial, as one sees from the extreme terms of a product under a generic exponent ordering. Thus their squares and inverse squares cannot equal monomials, including constants, nor can a square equal an inverse square. Equality of two such squares forces equality of the binomials up to sign, and comparison of constant terms forces the plus sign, hence the same ratio and the same choice of sign. This argument also works in characteristics three and five. The monomial linear roots are distinct after merging formal coincidences, including $9=1/9$ in characteristic five. In the two-block case cross-block inverses do not occur formally, by the exponent of $s$. The pairwise resultants of the formally distinct linear factors ensure that no such coincidence arises upon specialization; to exclude a cross-block ratio equal to its own inverse, note also that $1-dt$ and $1-t/d$ are formally distinct for such a ratio. The pairwise resultants with the exceptional factors likewise enforce the exclusions of $9$ and $1/9$ among nonidentity ratios outside characteristic three. In the independent case all ratios will be squares.

Precisely, we impose the nonvanishing of the product $W$ of the following polynomials: the $c_i$ and their pairwise differences, and for every row the leading coefficients, the quadratic discriminants and all pairwise resultants of the distinct factors in the list of ratio tests, after clearing monomial denominators (using $c_i^2$ for the quadratics, and $c_i$ or $c_j$ for the linear factors with ratios). In the second case we also include $l$, $s$ and all $l^a-l^b$ with $0\le a<b<\bar m$. Through the linear factors these requirements also prevent new inverse coincidences. The formal argument proves $W\ne0$. Each factor polynomial in $t$ has coefficients of degree at most $2m$ in the parameters, and a resultant is a determinant of size at most four. Counting at most $4m$ polynomials per row, their pairs and individual tests, and at most $2m^2+2m+2$ further monomials or differences of degree at most $m$, we obtain
\[
 \deg W\le 1000(m+1)^4.
\]

We specialize one variable at a time and keep $W$ nonzero in the remaining variables by avoiding the roots of one nonzero coefficient polynomial in the current variable, at a cost of at most $\deg W$ choices per step. For the independent variables, the requirements at the current variable $X$ are signs on $X$ and on $X-c_j$ for the previously chosen values. These are distinct shifts because the partial specialization preserves the differences and the nonzero factors. For the two blocks we choose $l$ first, and then $s$ subject to~\eqref{eq:D10:4} and its nonsquare sign. The shifts in $s$ are distinct, provided we also exclude $l^a=1$ for $1\le a\le2\bar m-2$ at the first step, at a cost of at most $m^2$ further values. There are at most $m$ distinct linear tests per step. By Lemma~\ref{res:D13:1}(i) there are at least $q/2^m-m(\sqrt q+1)$ choices, that is, $L_q(m)$, before the polynomial exclusions, more than $1000(m+1)^4+m^2$ by the same lower bound on $\sqrt q$. Thus all the requirements hold simultaneously, and Lemmas~\ref{th:4d} and~\ref{res:D8:1} complete the proof.
\end{proof}

\subsection{A restriction on row preservation}\label{aux:D14}

The relabeling in Theorem~\ref{res:D10:1} matters when $q\equiv3\pmod4$. We show that a bounded number of changes to reciprocal rows does not suffice if every row must be preserved.

\begin{proposition}\label{res:D14:1}
Let $k\ge2$, $q\equiv3\pmod4$ and $q-1>3B$, where $B$ is a nonnegative integer. On each row $i\in C_2^k$ of $C_2^k\times(\mathbb F_q,+)$ take the map $x\mapsto C_i/x$ with $C_i\ne0$, extended by zero. No row-preserving permutation obtained by changing these maps on at most $B$ sites in total destroys all ordered nonconstant three-term progressions.
\end{proposition}

\begin{proof}
Take endpoints in row $i$ and a midpoint in a different row $j$. The row coordinates satisfy both midpoint equations by row preservation and exponent two. For $a\ne0$ and $v\ne\pm1$, the field coordinates $a(1-v),a,a(1+v)$ form a progression. At unedited sites their images form a progression exactly when
\[
 \frac{C_i}{a(1-v)}+\frac{C_i}{a(1+v)}=\frac{2C_j}{a},
 \qquad\text{equivalently}\qquad v^2=1-C_i/C_j.
\]
If $1-C_i/C_j$ is a square, including zero, choose such a $v$. It cannot equal $\pm1$ since $C_i/C_j\ne0$. Each abscissa is a nonzero scalar multiple of $a$, so at most $3B$ values of $a\ne0$ use an edited site. Some $a$ therefore gives a surviving progression, nonconstant even for $v=0$ because $i\ne j$.

Consequently a progression destroyer would require both $1-C_i/C_j$ and $1-C_j/C_i$ to be nonsquares for every pair of different rows. Their quotient $-C_i/C_j$ would be a square, so $C_i/C_j$ would be a nonsquare since $-1$ is a nonsquare. For three distinct rows $i,j,h$, the product $(C_i/C_j)(C_j/C_h)=C_i/C_h$ would then be both a square and a nonsquare.
\end{proof}

\section{Independent swaps}\label{sec:4}

In this section we construct permutations of reciprocal rows that admit large independent families of swaps within one row, first with one site of each swap prescribed and then with both sites free. As in the introduction, a family of disjoint input transpositions is \emph{independent} for a permutation $f$ if $f\circ\prod_{\tau\in S}\tau$ destroys the forbidden triples for every subfamily $S$, and the \emph{full output} is the permutation obtained by using the entire family. When one input of a transposition is prescribed, we call it the \emph{anchor} and the other input its \emph{partner}. The same character conditions work at every unmarked anchor in a row because the relevant discriminants depend on a point only through the product of its coordinates.

\begin{theorem}\label{th:4}
Let $I$ be a set of $n\ge1$ labels. Consider $T\ge1$ ordered constraints $(i,j,k;a,b,c)$, where $i,j,k\in I$ may repeat, $a,b,c\in F^*$ and $a+b+c=0$. Write $\Delta$ for the maximum number of slots occupied by any one label, counting all occurrences. Assume
\[
 q\equiv1\pmod4,\qquad K\coloneqq8\Delta+4n+8,\qquad
 L_q(K)>10^6(n+T+1)^4.
\]
There is a family of row permutations $f_i$ of $F$, called the seed, with at most $M\coloneqq2n+36T$ marked sites in total. Off these sites each $f_i$ agrees with $C_i/x$ extended by zero, for some $C_i\ne0$. For every constraint the seed satisfies
\begin{equation}\label{eq:m:4}
 ax+by+cz=af_i(x)+bf_j(y)+cf_k(z)=0
 \quad\Longrightarrow\quad (i,x)=(j,y)=(k,z).
\end{equation}

Choose any $r$ distinct unmarked nonzero labelled anchors, positive integers $b_1,\ldots,b_r$ and $B$ other protected sites. Set $J\coloneqq\sum_{\nu=1}^r b_\nu$. If
\begin{equation}\label{eq:m:5}
 L_q(K)>M+r+B+J+12T(M+2J+3)^2,
\end{equation}
then at anchor $\nu$ one can offer $b_\nu$ transpositions of outputs with partners in the same row. All partners are distinct and avoid the anchors, marks and protected sites. Every independent choice of at most one transposition per anchor preserves \eqref{eq:m:4}.

If every $b_\nu=1$, then for fixed anchors there are at least
\[
 \left\lceil L_q(K)-M-r-B-J-12T(M+2J+3)^2\right\rceil^r
\]
different final permutations with all $r$ transpositions active as the partners vary.
\end{theorem}

\begin{proof}
For the seed we take the permutations constructed in the proof of Theorem~\ref{res:D1:1}, with $C_i=s_i^2$. We mark the $2n$ sites of the initial interchanges, which include every zero, and the two sites of each of the at most $18T$ repairs, so there are at most $2n+2\cdot18T=M$ marks.

We first obtain a uniform supply of partners. By the proof of Theorem~\ref{res:D1:1}, for each row $i$ at least $L_q(K)$ ratios $t\notin\{0,1\}$ realize the signs \eqref{eq:D1:5}. For each of them $\chi(t)=1$, and since $-1$ and every nonzero root $r$ of \eqref{eq:D1:3} are squares,
\[
 \chi(1/t-r)=\chi\bigl((-r/t)(t-1/r)\bigr)=\chi(t-1/r)
 \qquad(r\ne0).
\]
At the zero shift both $t$ and $1/t$ have positive character. Consequently the discriminant \eqref{eq:D1:3} is a strict nonsquare at both $z=t$ and $z=1/t$, in every slot occupied by row $i$ and against every pair of ordinary points. This count is independent of the anchor's abscissa.

Fix an anchor $(i,u)$. A transposition with partner $(i,ut)$ inserts the two points
\[
 P=(u,C_i/(ut)),\qquad R=(ut,C_i/u).
\]
Their normalized products are $1/t$ and $t$. Hence the ratios just counted exclude every forbidden triple with one new occurrence and two ordinary points, even if we include the full ordinary rows. Since $t\mapsto ut$ is injective, at most $M+r+B+J$ ratios give partners among marked sites, anchors, protected sites or previously chosen partners. Besides the full ordinary rows, we need to retain at most $S\coloneqq M+2J$ fixed records, namely the marked seed records and all earlier insertions.

For each remaining assignment of the slots we show that at most two values of $t$ are forbidden. Suppose first that the triple has one new occurrence and one fixed record, with its last point ordinary. For $P$, the input equation fixes the ordinary input and hence its output, unless the assignment is impossible, and the output equation then fixes $1/t$. For $R$, the output equation fixes the ordinary output and hence its input by injectivity of inversion, and the input equation then fixes $t$. With two fixed records the equation involving the varying coordinate alone suffices.

If two slots contain the same new point, their combined weight is the negative of the third weight and is nonzero. The third point must then agree with that new point in both field coordinates. For a fixed third point this fixes the varying coordinate, and for an ordinary third point its row fixes the product of the coordinates. If instead the two slots contain $P$ and $R$ and the third point is fixed, the input equation determines $t$. For an ordinary third point in row $l$, let the weights at $P,R$ and the third point be $A,B',D$, respectively. Multiplying the two equations for the coordinates of the third point gives
\[
 C_i(A+B't)(A/t+B')=D^2 C_l.
\]
After multiplication by $t$ the leading coefficient is $C_i(B')^2\ne0$, so at most two ratios occur. Finally, three new occurrences are either identical copies, which are allowed, or would force $u=ut$ because no proper nonempty subset of the weights sums to zero.

In \eqref{eq:m:2} there are $T$ predicates of arity three, two insertions and at most two exclusions per assignment. The resulting bound is $2\cdot3\cdot2T(S+3)^2$, precisely the last term in \eqref{eq:m:5}. At each anchor the inverse of the seed row permutation sends the new output to the partner, or to the anchor itself if the menu is inactive. Thus the choices within a menu are distinguishable. When every menu has size one and all swaps are active, the same decoding recovers the complete history in the prescribed order of the anchors. The two counts follow from Theorem~\ref{th:2}.
\end{proof}

For fixed $n,T$ and $B=o(q)$ the conclusion holds eventually for $J\le c\sqrt q$, uniformly in the admissible coefficients, provided $c=c(n,T)>0$ is sufficiently small. Indeed, $\Delta\le3T$, so it suffices to choose
\[
 48Tc^2<2^{-(24T+4n+8)}/2.
\]
Then the quadratic term in $J$ on the right of \eqref{eq:m:5} is at most $48Tc^2q+O(\sqrt q)$, and all other terms there are $o(q)$. The difference between the two sides is therefore bounded below by a positive multiple of $q$. This gives cubes of $\lfloor c\sqrt q\rfloor$ transpositions and $q^{\Omega(\sqrt q)}$ distinct full outputs from the same seed. For abelian groups we obtain the following corollary.

\begin{corollary}\label{th:anchors}
Fix a finite abelian group $A$. For all sufficiently large $q\equiv1\pmod4$ there is a row-preserving AP-destroying permutation of $A\times(F,+)$ with $O_A(1)$ marked sites. For any $r=\lfloor c\sqrt q\rfloor$ distinct unmarked sites, where $c>0$ is sufficiently small in terms of $A$, there are $q^{\Omega_{A,c}(\sqrt q)}$ distinct full outputs obtained by independently swapping each of these sites with a partner in its own row. The partners can avoid any additional $o(q)$ protected sites.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{th:4} with one constraint $(i,j,2j-i;1,-2,1)$ for each ordered pair of labels, as in Theorem~\ref{res:D1:1}; then \eqref{eq:m:4} says precisely that the row-preserving permutation $(i,x)\mapsto(i,f_i(x))$ destroys APs, including those with coincident endpoints. The zero inputs are marked, so every unmarked site is a nonzero anchor, and we take one option per anchor. With $n=|A|$ there are $T=n^2$ constraints and the maximum slot count is $\Delta=3n$, so $K=28n+8$ and the seed has $M=2n+36n^2$ marks. For large $q$ the hypothesis $L_q(K)>10^6(n+T+1)^4$ holds. With $J=r=\lfloor c\sqrt q\rfloor$ and $B=o(q)$, the lower bound inside the ceiling in Theorem~\ref{th:4} is $(2^{-K}-48Tc^2)q+o(q)$, which is positive and of order $q$ for small enough $c$. In particular \eqref{eq:m:5} holds, and raising the bound to the power $r$ proves the assertion.
\end{proof}

The same construction works for prescribed triples of labels with different weights, since Theorem~\ref{th:4} uses, for each constraint, the same nonzero coefficients $a,b,c$ with $a+b+c=0$ in the input and output equations, and it allows several alternatives at each prescribed site. By Theorem~\ref{res:D1:1} the seed for an abelian group of order $n$ exists uniformly for $n\le(\log_2 q)/60$, whereas the menus still require \eqref{eq:m:5}.

\subsection{Swaps with both sites free}\label{sec:41}

The menus of Theorem~\ref{th:4} give exactly $\prod_{\nu=1}^r(1+b_\nu)$ outputs, since the base output at an anchor differs from all the distinct partner outputs. We now count full outputs as the transpositions themselves vary. When both sites vary and a positive proportion of the ratios are available, there are order $q^2$ candidate pairs, while a pair of old records still excludes only a bounded number of candidates.

\begin{theorem}\label{th:4b}
Let $F=\mathbb F_q$ be odd. Suppose the base consists of row permutations $f_i$ equal to $C_i/x$, $C_i\ne0$, outside at most $M$ marked sites in total, with every zero input marked. The output label at ordinate $y$ may be $\pi_y(i)$, where each $\pi_y$ is a fixed permutation of the rows. Suppose the base avoids $T\ge1$ prescribed types of forbidden ordered triples of labelled records. Each type tests
\[
 ax+by+cz=0,\qquad af_i(x)+bf_j(y)+cf_k(z)=0,
 \qquad abc\ne0,\quad a+b+c=0,
\]
possibly with additional fixed filters on the records. No type forbids three copies of a single record.

Fix a row $i_*$ for the swaps and put $C\coloneqq C_{i_*}$. Suppose at least $Q$ ratios $t\notin\{0,1\}$ have the following property for every $u\ne0$. Neither of the points
\[
 P=(u,C/(ut)),\qquad R=(ut,C/u)
\]
in this row belongs to a forbidden triple with two points of the full nonzero reciprocal rows. Set $S_j\coloneqq M+2j$ and
\begin{equation}\label{eq:m:F}
 A_j\coloneqq2S_jq+T\{6S_j^2+12S_jq+24(S_j+1)q\}.
\end{equation}
Then the count \eqref{eq:m:P} holds with $l=q-1$ and $d=2$ whenever $(q-1)Q-A_j>0$ for all $j<r$. Every full output differs from the same base at exactly $2r$ sites by disjoint input transpositions within the chosen row. In particular, if $Q\ge c_\ast q$ for fixed $c_\ast>0$ and $T,M$ are bounded, there are $q^{\Omega(q)}$ such outputs with linear cube dimension.
\end{theorem}

\begin{proof}
Take $u$ as the outer parameter and $t$ as the inner one in Corollary~\ref{th:2a}. Equivalently, use the ordered pair $(u,v)=(u,ut)$ of distinct nonzero inputs. At most $2S_jq$ pairs meet a marked or previously used site. For each remaining pair both records change, since $C/u\ne C/v$. The swap preserves row bijectivity and the multiset of outputs, including the labels, because the relabeling at each ordinate is fixed.

For the safety test we retain all ordinary points, including those no longer present, and count the base exceptions and all previous insertions as old marks, at most $S_j$ in number. We estimate the exclusions for each type separately, allowing repeated slots and ignoring additional label filters in upper bounds. The ratio hypothesis already excludes a single new occurrence with two ordinary points.

For one new occurrence and two old marks, there are at most $6S_j^2$ assignments, from three choices of slot and two choices of new point. The marks force both coordinates of the new point. Knowing $(u,C/v)$ or $(v,C/u)$, with its role specified, recovers the ordered pair $(u,v)$, so each assignment excludes at most one pair. For one new occurrence, one mark and one ordinary point, there are at most $12S_j$ assignments, since we may also choose which of the other slots is ordinary. Once its abscissa is chosen, in at most $q$ ways, the same argument determines the parameter pair.

With two new occurrences there are at most $12(S_j+1)$ assignments. We choose the third slot, choose either new point independently in each of the other two slots, and specify a mark or ordinary status for the third slot. Fix $u$. Two copies of the same new point have nonzero combined weight, so the third point must coincide with it in both field coordinates. An ordinary third point fixes the product $C/t$ or $Ct$ through its row multiplier, whereas a marked third point fixes the varying coordinate. For two different new points and a mark the input equation fixes $t$. For different new points and an ordinary point of multiplier $C_l$, let the weights at $P,R$ and the ordinary point be $A,B,D$. The product of the ordinary coordinates forces
\[
 C(A+Bt)(A/t+B)=D^2C_l.
\]
Multiplication by $t$ gives a quadratic with leading coefficient $CB^2\ne0$. Thus each assignment excludes at most two ratios for each $u$, giving at most $24(S_j+1)q$ pairs. Finally, three new occurrences are either identical or would force $u=v$.

Adding these bounds over the $T$ types gives \eqref{eq:m:F}. Composing the resulting permutation on the left with the inverse of the base recovers the disjoint input transpositions. Only their orientations and order are lost, so the unordered collection of parameter pairs has at most $2^r$ possible encodings. Corollary~\ref{th:2a} gives the count and the cube. For bounded $T,M$ the bound in \eqref{eq:m:F} is $O((1+j)q+j^2)$, whereas $(q-1)Q\ge c_\ast q(q-1)$, and the linear-dimensional conclusion follows from the estimate after Corollary~\ref{th:2a}.
\end{proof}

We apply this count first to weighted constraints with the same coefficients on both sides, and then to APs with an elementary abelian group of exponent two as the label group. In the latter case the congruence $q\equiv1\pmod4$ is not needed, because the output labels may depend on the ordinate.

\begin{corollary}\label{th:4c}
The following two families admit the free choice of sites in Theorem~\ref{th:4b}.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item For $n\ge1$ labels and $T\ge1$ matched weighted constraints as in Theorem~\ref{th:4}, with no additional filters, let $\Delta$ be the maximum number of slots at a label. If
\[
 q\equiv1\pmod4,\qquad L_q(8\Delta+4n+8)>10^6(n+T+1)^4,
\]
then Theorem~\ref{th:4b} applies in any row with $M=2n+36T$ and $Q=L_q(4\Delta+2)$. Only triples identical as labelled inputs survive. In particular, for an abelian label group of order $n$ take all $(i,j,2j-i;1,-2,1)$, so $T=n^2$ and $\Delta=3n$. For fixed $n$ and all sufficiently large such fields the full multiplicity and cube conclusions hold with row preservation.

\item Let $A=C_2^a$, $a\ge1$, and $m\coloneqq2^a$. For odd $q$ with $\sqrt q>2^{5m+12}(m+1)^8$, Theorem~\ref{th:4b} applies to AP destruction on $A\times(F,+)$ with
\[
 T=m^2,\qquad M=2m+48m^2,\qquad Q=q/2^{4m}-6m(\sqrt q+1).
\]
For the trivial group, $m=1$, the same parameters work for all sufficiently large odd $q$. Thus for fixed $m$ the multiplicity and cube conclusions hold eventually even for $q\equiv3\pmod4$, in general without row preservation.
\end{enumerate}
\end{corollary}

\begin{proof}
For part~\textup{(1)} take the seed of Theorem~\ref{res:D1:1} used in Theorem~\ref{th:4}. In each row there are at most $4\Delta+2$ shifts to protect, since each incidence contributes two roots and their nonzero reciprocals, and we include $0,1$. The signs in~\eqref{eq:D1:5} are consistent on this list because the simultaneous specialization in the proof of Theorem~\ref{res:D1:1} preserves all distinctions between formally different shifts. Lemma~\ref{th:1} therefore gives $Q=L_q(4\Delta+2)$, even though the specialization for the seed used the larger $K$. The products of the inserted points divided by the row multiplier are precisely $1/t$ and $t$, so both comparisons are covered. For an abelian group of labels each label occurs $n$ times in each slot. In particular, fixing either endpoint and the middle determines the other endpoint without division by two.

For part~\textup{(2)}, the input endpoint labels must agree because $2A=0$, and the output endpoint labels must likewise agree. Thus the $m^2$ choices of endpoint and middle rows, with equality of the output endpoint labels as a filter, account for all APs, including those with coincident endpoints. For a swap in row $i$, the proof of Lemma~\ref{res:D8:1} shows that the four expressions in that lemma, with $d=C_j/C_i$ for each row $j$, are the discriminants and squared steps that arise when an inserted point is an endpoint or the midpoint of a progression whose other two points lie on the full reciprocal rows. Their strict nonsquare character for every ratio therefore excludes the required triples on the full background.

For $m\ge2$, the multiplier construction in the proof of Theorem~\ref{res:D10:1} gives a witness-free ordinary background and ratio sets satisfying the hypotheses of Lemma~\ref{th:4d}. By Lemma~\ref{th:4d} at least $Q$ ratios in each row pass all four tests. Lemma~\ref{res:D8:1} requires odd $q>4m+2$ and more than $100m^2(2m+48m^2+1)^2$ passing ratios per row, in addition to the witness-free ordinary background, and the proof of Theorem~\ref{res:D10:1} verifies these bounds under the size condition in part~\textup{(2)}. The resulting repaired base has at most $M$ marked sites.

For $m=1$ ordinary inversion is safe, and the ratio list $\{1\}$ satisfies the hypotheses of Lemma~\ref{th:4d} directly, with the two exceptional factors identified in characteristic five. Its lower bound eventually exceeds the fixed threshold of Lemma~\ref{res:D8:1}. In both parts, for fixed parameters, $Q/q$ is bounded away from zero as $q$ grows. Theorem~\ref{th:4b} now gives the stated multiplicity and dimension.
\end{proof}

The relabeling of columns matters in part~\textup{(2)}. For elementary abelian groups of rank at least two, Proposition~\ref{res:D14:1} rules out a uniform bound on the number of edits to \emph{row-preserving} reciprocal maps over fields of order $3\bmod4$, and relabeling at each ordinate lies outside that restriction. Both constructions use matching weights, although the local calculation in Lemma~\ref{th:3} allows different coefficients. The linear cube dimension comes from choosing both sites freely, whereas for prescribed anchors the bound in Theorem~\ref{th:4} is on the square-root scale.

\section{Strict tests and the conjugated reciprocal permutation}\label{sec:A}

We prove the two-swap construction of Elkies and Swaminathan~\cite{ES}
for the additive group of a finite field of characteristic greater than
three with strict character tests, examine the prime-field tables that
accompany it, and replace these tables by conjugates of the seed
permutation, which are involutions with one fixed point.

\subsection{The construction and the strict test}\label{sec:A1}

An ordered AP in an additive abelian group is a triple $(a,b,c)$ with
$a+c=2b$. It is trivial only when it is constant, and its endpoints may
coincide. A \emph{survivor} of a permutation is a nonconstant AP whose
image is an AP. Reversal exchanges the endpoints and fixes the midpoint,
so survivors come in reversal classes. In odd characteristic the entries
of a nonconstant AP are pairwise distinct.

Let $F=\mathbb F_q$ with $q=p^j$, $p>3$ prime and $j\ge1$, and put
$h\coloneqq1/3$. The seed permutation of \cite[(1), before \S2.1]{ES}
is
\[
 f(0)=1,\qquad f(1)=0,\qquad f(x)=1/x\quad(x\notin\{0,1\}).
\]
Write $f_y$ for the permutation obtained from $f$ by swapping its
outputs at $3,y$, and $f_{y,z}$ for the result of then swapping the
outputs at $h,z$. Up to reversal the seed has just the two survivors
$(0,3/2,3)$ and $(h,2h,1)$ (Lemma~\ref{res:D4:1}; cf.\
\cite[Lemma~3]{ES}), and the two swaps are meant to destroy them in
turn. We say that $y$ \emph{passes the first step} if every survivor of
$f_y$ is $(h,2h,1)$ or its reversal.

The tests on the parameters concern the four entries of
\[
 D(u)\coloneqq\bigl((3-u)(3-9u),\ 3(3-u),\ (3-u)(27-u),\ -u(3-u)\bigr),
\]
with $u=y$ for the first swap and $u=w\coloneqq1/z$ for the second. Put
\[
 \begin{aligned}
 E&\coloneqq\{0,h,2h,1,3/2,3\},\qquad
 S\coloneqq E\cup\{-3/2,-3/5,3/7,3/4,5/4,12/7,5,10,11,12\},\\
 T&\coloneqq\{u\in F:\chi(D_i(u))=-1\text{ for }1\le i\le4\},
 \qquad A\coloneqq T\setminus S,
 \end{aligned}
\]
omitting fractions whose denominator vanishes. The elements of $A$ are
the \emph{strictly eligible} first choices. For $y\in A$ let $S'(y)$
consist of $E\cup\{y\}$ and those remaining $z$ for which a survivor of
$f_{y,z}$ contains a site in $\{h,z\}$ and a distinct site in
$\{0,1,3,y,h,z\}$, and let
\[
 S''(y)\coloneqq\{0\}\cup\{1/x:x\in S'(y)\setminus\{0\}\}
\]
be its image under inversion fixing zero.

Elkies and Swaminathan select the first parameter by a positivity test.
With
\[
 \Pi(u)\coloneqq\prod_{i=1}^4\bigl(1-\chi(D_i(u))\bigr),
\]
the first implication in \cite[\S2.2]{ES} (arXiv v3, p.~6, and journal
edition, p.~7, which agree here) derives the first step for $y\notin S$
from equation~(4), that is, from $\Pi(y)>0$. Equations~(9) and~(10) of
\cite[\S2.3]{ES}, in the variables $z$ and $w=1/z$, give the
corresponding test for the second swap outside $S''(y)$, assuming that
the first swap has succeeded. A positive product allows a zero
character value, and a zero can complete a survivor.

\begin{example}\label{ex:1381}
Let $q=1381$ and $y=27$. Cross-multiplication in each entry of $S$
shows that $27\notin S$, and
\[
 D(27)=(236,1309,0,648),\qquad
 \bigl(D_i(27)^{690}\bigr)_{i=1}^4=(-1,-1,0,-1),
\]
so $\Pi(27)=8$. Yet $f_{27}$ maps the AP $(27,9,-9)$ to the AP
$(1/3,1/9,-1/9)=(921,307,1074)$.
\end{example}

Example~\ref{ex:1381} disproves the first implication. The second
implication is not reached, since its hypothesis fails at $y=27$. The
strict test requires instead that $y\in A$, so that all four character
values equal $-1$, and at each stage it removes every zero of the
original arguments in the respective variable, in particular $u=27$. In
characteristics five and seven we check coincident conditions before
merging them and use the undivided equations whenever a denominator
vanishes. With this test the construction succeeds in every field of
characteristic greater than three except those of order
$5,7,11,13,17,29,31,41$, which have no strictly eligible first choice
(Lemma~\ref{th:A.2}). The exceptions reported in \cite[\S2.4]{ES} among
the primes $7<p<1307$ are $11,13,29,31$. For $p>5$ our analytic cutoffs
are $387$ for a first choice and $792$ for the extension of every first
choice (Lemma~\ref{th:A.3}), where \cite[\S\S2.2--2.3]{ES} has $434$ and
$1307$. The classification \cite[Theorem~2]{ES} holds as stated, and we
reprove it in Theorem~\ref{res:D4:7}.

Elkies and Swaminathan also supply, as ancillary files, prime-field
tables for $7<p<1307$, found by a search that tests the progression
equations at the edited sites rather than the character signs. In
Section~\ref{aux:D5} we show that $44$ of the $205$ tables destroy all
progressions. The search tests the second swap at $3,z$ instead of
$h,z$, an error independent of the zero in the character test, and the
same search with the correct test, keeping the recorded first choices,
succeeds at $204$ primes
(Lemma~\ref{th:A.4}). In Section~\ref{aux:D6} we replace the tables by
conjugates of $f$ by one or two transpositions, and show that for every
prime $p>7$ one of them destroys all progressions
(Theorem~\ref{th:A.5}).

\subsection{The two swaps}\label{aux:D4}\label{part:D4:1}\label{part:D4:2}

We determine the survivors of the seed and of each swap under the strict
signs. The \emph{marked} sites of a permutation obtained from $f$ by
swaps are $0$, $1$ and the edited sites. The other points of its graph
have the form $(x,1/x)$ and are called \emph{ordinary}.

\begin{lemma}\label{res:D4:1}
For $p>3$ the survivors of the seed up to reversal are $(0,3/2,3)$ and
$(h,2h,1)$. Consider a swap at $3,b$, $b\notin E$, in a permutation
equal to inversion at both sites, with other marked sites including
$0,1$ off which it is inversion. If $b\in T$, there is no survivor with
just one newly edited site and two ordinary points. If a survivor uses
both edits and one ordinary point then $b=12$ or $3/4$.
\end{lemma}

\begin{proof}
Three ordinary points never form a survivor, since
$1/(v-r)+1/(v+r)=2/v$ forces $r^2=0$. If a seed triple contains both
$0$ and $1$, its third input is $-1$, $2$ or $1/2$, and the image
equations become $1+1/2=0$, $-1=2$ and $1=4$, all impossible for $p>3$.
If it contains just one of $0,1$, that site is not the midpoint, since
the image equations would read $0=2$ and $2/(1-r^2)=0$, respectively.
As first endpoint with step $r$, the input $0$ requires
$1+1/(2r)=2/r$, so $r=3/2$, and the input $1$ requires
$1/(1+2r)=2/(1+r)$, so $r=-1/3$. These give the two stated classes.

Now let $(a,1/c)$, with $(a,c)=(3,b)$ or $(b,3)$, be one edited graph
point, and suppose that the other two points of a survivor are ordinary.
By reversal the edited point is the first endpoint or the midpoint, and
the inputs are $(a,a+r,a+2r)$ or $(a-r,a,a+r)$, respectively. The image
equations reduce as follows:
\[
 \begin{aligned}
 \frac1c+\frac1{a+2r}=\frac2{a+r}
 &\quad\Longrightarrow\quad 2r^2+3(a-c)r+a(a-c)=0,\\
 \frac1{a-r}+\frac1{a+r}=\frac2c
 &\quad\Longrightarrow\quad r^2=a(a-c).
 \end{aligned}
\]
The discriminant of the first quadratic is $(a-c)(a-9c)$. For the two
choices of $(a,c)$, these discriminants and the right sides of the
second equation are precisely the four entries of $D(b)$, and none is a
square when $b\in T$.

For a triple through both edits and an ordinary point, divide the inputs
by $3$ and multiply the outputs by $3$. The edited points become
$(1,1/t)$ and $(t,1)$ with $t=b/3\ne0,1$, and the third point must have
coordinate product $1$. According as the midpoint is the first, second
or third point, this requires
\[
 (2-t)(2/t-1)=1,\qquad (2t-1)(2-1/t)=1,\qquad (1+t)(1+1/t)=4.
\]
After clearing $t$ these become $(t-1)(t-4)=0$, $(t-1)(4t-1)=0$ and
$(t-1)^2=0$, so $b=12$ or $b=3/4$.
\end{proof}

\begin{lemma}\label{res:D4:2}
For $p>3$, the swap of the seed at $3,b$ with $b\notin S$ has no
survivor through the edits involving $0$ or $1$ or both edited sites.
In particular, every $y\in T\setminus S$ passes the first step.
\end{lemma}

\begin{proof}
Lemma~\ref{res:D4:1} handles both edits with an ordinary point. Suppose
first that $p>5$. No three sites in $\{0,1,3,b\}$ form a survivor. The
inputs $0,1,3$ do not form an AP, and neither do the outputs $1,0,1/3$
at $0,1,b$, because a completion of $0,1$ must be $-1$, $2$ or $1/2$.
For the sites $3,b,m$ with $m\in\{0,1\}$, the input equation in midpoint
order $3,m,b$ gives $b=6-m$, $2m-3$, $(3+m)/2$, while the image equation
requires $1/b=(f(m)+h)/2$, $2f(m)-h$, $2h-f(m)$. For $m=0$ this
compares $(1/6,-1/3,2/3)$ with $(2/3,5/3,-1/3)$, and for $m=1$ it
compares $(1/5,-1,1/2)$ with $(1/6,-1/3,2/3)$. No corresponding entries
agree when $p>5$.

Next let $a\in\{3,b\}$ be an edit, $v\in\{0,1\}$ a mark and $x$ an
ordinary input. The input equation gives $x=2a-v$, $2v-a$ or $(a+v)/2$
according as the midpoint is $a$, $v$ or $x$, and the same completion of
the images of $a$ and $v$ must equal $1/x$. For example, with $a=3$ and
$v=0$ the ordinary inputs are $6,-3,3/2$, with required images $2/b-1$,
$2-1/b$, $(1/b+1)/2$. This gives the following necessary equations:
\[
 \begin{array}{cc|ccc}
 \multicolumn{2}{c|}{\text{Sites}}&\multicolumn{3}{c}{\text{Midpoint}}\\
 a&v&a&v&x\\ \hline
 3&0&7b=12&7b=3&b=3\\
 3&1&b=10&b=1&b=1\\
 b&0&2b=-3&5b=-3&b=3\\
 b&1&4b=5&b=5&b=11
 \end{array}
\]
Every defined solution lies in $S$, and in characteristic seven neither
$7b=12$ nor $7b=3$ has a solution.

In characteristic five $E=S=\mathbb F_5$, and we check all triples
involving a mark without dividing by five. If three sites in
$\{0,1,3,b\}$ include $b$, the input equation forces $b\in\mathbb F_5$.
Otherwise they are $0,1,3$, with outputs $1,0,1/b$, and the image
equation forces $1/b\in\mathbb F_5$. With one mark, one edit and one
ordinary site, the edit at $3$ fixes the ordinary input in the prime
field, so the image equation forces $1/b$ into that field. For the edit
at $b$, the ordinary image is in the prime field, hence so is the
ordinary input, and the input equation forces $b\in\mathbb F_5$. Each
possibility contradicts $b\notin S$.

Hence for $y\in T\setminus S$ no survivor of $f_y$ meets an edit, and
every survivor is a seed survivor avoiding $3$ and $y$. The class of
$(0,3/2,3)$ contains $3$. For $p\ne7$ the site $3$ is none of $h,2h,1$
and $y\notin E$, so the class of $(h,2h,1)$ survives unchanged. For
$p=7$ we have $3=2h$, and $f_y$ has no survivor at all.
\end{proof}

\begin{lemma}\label{res:D4:3}
For $p>3$ and fixed $y\in T\setminus S$, the forbidden $w$ from
$S''(y)$ are covered by $S$ and at most $20$ further elements. In
particular, $|S'(y)|\le36$. Any $w\in T$ outside this cover gives an
AP-destroying permutation $f_{y,1/w}$.
\end{lemma}

\begin{proof}
Transpose the graph, which exchanges the two progression equations, and
put $k\coloneqq1/y$. Since $f$ is an involution, $f_y^{-1}$ is $f$ with
outputs swapped at $h,k$, where its values are $y,3$. In the transposed
graph the second swap is at $3,w$ and gives the images $1/w,h$,
respectively. Inversion fixing zero preserves $E$, so the initial
exclusions in $w$ are $E\cup\{k\}$, and the other marked sites are
$0,1,h,k$, distinct because $y\notin E$. For exceptional triples
avoiding $h,k$ the analysis of Lemma~\ref{res:D4:2} applies verbatim,
so their exclusions lie in $S$. Besides $k$ itself, the triples meeting
$h$ or $k$ contribute as follows.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $3$ occurs but $w$ does not, choose a mark in $\{h,k\}$ and
      one of the three midpoint positions. This fixes the third input
      and hence its image, and the image equation then determines $1/w$.
      There are at most six values.
\item If $w$ occurs but $3$ does not, and the other sites are one of
      $h,k$ and an ordinary point, the image of $w$ is $h$. Each choice
      of mark and midpoint position therefore fixes the ordinary image,
      hence the ordinary input and finally $w$. There are again at most
      six values.
\item If $w$ occurs but $3$ does not, and the other two sites are marks
      meeting $\{h,k\}$, there are $\binom42-1=5$ possible pairs. Their
      two images and $h$ are distinct and fixed, and they admit at most
      one midpoint, since two midpoint equations would give three times
      a nonzero difference equal to zero. The input equation then fixes
      $w$.
\item For the sites $3,w,v$ with $v\in\{h,k\}$, put $c=v/3$ and
      $t=w/3$. According as the midpoint is $3,v,w$, the input equation
      gives
      \[
       t=2-c,\qquad t=2c-1,\qquad t=(1+c)/2,
      \]
      respectively, and in each case the image equation requires
      $3f_y^{-1}(v)=c/t$. Discard $t=0$. The three candidate values are
      distinct because $3(c-1)\ne0$, and $c\ne0$ makes $c/t$ injective
      in $t$. Thus at most one value works for each of the two marks.
\end{enumerate}
Consequently $|S''(y)\setminus S|\le1+6+6+5+2=20$, and
$|S'(y)|=|S''(y)|\le|S|+20=36$. For $w\in T$, Lemma~\ref{res:D4:1}
excludes a survivor through one new edit and two ordinary points. In
the original graph a survivor missing both new sites would be a survivor
of $f_y$ missing $h$, which Lemma~\ref{res:D4:2} excludes. Hence
$f_{y,1/w}$ destroys all progressions for every $w\in T$ outside
$S\cup S''(y)$.
\end{proof}

\subsection{Counting strict parameters}\label{part:D4:3}

We bound $|T|$ from below by character sums and deduce the cutoffs
beyond which strictly eligible parameters exist and extend.

\begin{lemma}\label{res:D4:4}
Put $M_q\coloneqq \lfloor2\sqrt q\rfloor$. For $p>5$ one has
\[
 16|T|\ge q+1-5M_q-16,\qquad |T\cap S|\le11.
\]
For $p=5$ one has $8|T|\ge q+1-M_q-4$ and $|T\cap S|\le1$.
\end{lemma}

\begin{proof}
The four entries of $D(u)$ factor as
\[
 9(u-3)(u-h),\qquad -3(u-3),\qquad (u-3)(u-27),\qquad u(u-3).
\]
Away from their roots the four strict tests are therefore equivalent to
the prescriptions $\chi(u-r)=s_r$ given by
\[
 \begin{array}{c|rrrr}
 r&0&h&3&27\\ \hline
 s_r&\chi(-3)&\chi(-3)&-\chi(-3)&\chi(-3)
 \end{array}
\]
For $p>3$ the only possible coincidence among the roots is $27=h$ in
characteristic five, since $81-1=80$, and the two prescriptions then
agree. Let $R$ be the set of distinct roots and $n\coloneqq|R|$, so
$n=4$ for $p>5$ and $n=3$ for $p=5$, and put
\[
 W(u)\coloneqq\prod_{r\in R}\bigl(1+s_r\chi(u-r)\bigr).
\]
Off $R$, the weight $W$ equals $2^n$ on $T$ and zero elsewhere, and $R$
is disjoint from $T$. Hence
\[
 2^n|T|=\sum_{u\in F}W(u)-\sum_{r\in R}W(r).
\]

Each nonempty subproduct $G$ of the distinct monic linear factors has a
simple zero, so it is not a scalar times a square. By
\cite[Lemma~4, (3)]{ES} the linear character sums vanish and the sums
for monic products of two factors equal $-1$. In degrees three and four,
\cite[Theorem~5, (6)]{ES} and integrality give
\[
 \Bigl|\sum_{u\in F}\chi(G(u))+\chi([X^4]G)\Bigr|\le M_q.
\]
For $n=4$ the six pair coefficients in the expansion of $W$ sum to
$3-3=0$, and the four cubic sums contribute at least $-4M_q$. The
quartic has coefficient $-1$, so the correction at infinity in the last
display gives it a contribution of at least $1-M_q$. For $n=3$ the pair
coefficients sum to $-1$, and there is only one cubic. Thus
\[
 \sum_{u\in F} W(u)\ge
 \begin{cases}
 q+1-5M_q,&n=4,\\
 q+1-M_q,&n=3.
 \end{cases}
\]

The factor for $3$ gives $W(0)=0$. If $W(h)>0$, then $\chi(3)=\chi(-3)$
and $\chi(-8/3)=-\chi(-3)$, which imply $\chi(2)=-1$. If $W(3)>0$, then
$\chi(3)=\chi(-3)$ and $\chi(8/3)=\chi(-3)$, which imply $\chi(2)=1$. Thus at
most one of $h,3$ contributes. Each root has weight at most $2^{n-1}$,
so the total weight on $R$ is at most $16$ when $n=4$ and at most $4$
when $n=3$.

At most one element of $E$ belongs to $T$. Indeed, $0,h,3$ are roots.
At $u=1$ the prescribed signs would give $\chi(-3)=1$, $\chi(2/3)=1$ and
$\chi(-2)=-1$, contrary to $\chi(-2)=\chi(-3)\chi(2/3)$. At $u=2/3$ we would
need $\chi(1/3)=\chi(-3)$, hence $\chi(-1)=1$. At $u=3/2$ the factors $u$
and $u-3$ are negatives of one another with opposite prescribed signs,
so $\chi(-1)=-1$ would be necessary. There are at most ten further
entries of $S$, and none beyond $E$ when $p=5$, since then
$S=E=\mathbb F_5$. Combining these estimates proves the lemma.
\end{proof}

\begin{corollary}\label{res:D4:5}
For $p>5$ a first choice exists if $q+1-5M_q>192$ and every such choice
extends if $q+1-5M_q>512$. These conditions hold for all integers
$q\ge387$ and $q\ge792$, respectively. For $p=5$ a first choice exists
from $25$ and the second is guaranteed analytically from $625$.
\end{corollary}

\begin{proof}
A first choice exists when $|A|>0$, and by Lemma~\ref{res:D4:3} every
first choice extends when $|A|>20$. By Lemma~\ref{res:D4:4}, for $p>5$
it suffices that $q+1-5M_q$ exceed $16+16\cdot11=192$ and
$16+16(11+20)=512$, respectively. At $387$ and $792$ the expression is
$193$ and $513$, while at $386$ and $791$ it is $192$ and $512$. From
$388$ and $793$ onward, respectively, the increasing lower bound
$q+1-10\sqrt q$ already exceeds the threshold, because
$197^2>100\cdot388$ and $282^2>100\cdot793$. For $p=5$ the thresholds
for $q+1-M_q$ are $4+8=12$ and $4+8(1+20)=172$, while $q+1-2\sqrt q$
increases from $16$ at $25$ to $576$ at $625$. Characteristic seven uses
the four-factor count and the undivided equations of
Lemma~\ref{res:D4:2}.
\end{proof}

The same argument with coarser exclusion budgets gives cutoffs close to
those of \cite[\S\S2.2--2.3]{ES}. If one charges only exclusion lists of sizes
$16$ and $61$, each containing $0,h,3$, the root weights give the
thresholds $16+13\cdot16=224$ and $16+58\cdot16=944$ for $p>5$. The
integer expression $q+1-5M_q$ is $225$ and $226$ at $429$ and $430$,
and $945$ at $1304$, while the continuous lower bound suffices from
$431$ and $1305$, so these budgets give the cutoffs $429$ and $1304$.
In characteristic five even the larger charge $4+58\cdot8=468$ is met
at $625$.

\begin{lemma}\label{th:A.3}
For $p>5$, the bounds $q\ge387$ and $q\ge792$ suffice, respectively,
for the existence of a strictly eligible first choice and for the
extension of every such choice. For $p=5$ the corresponding bounds are
$q\ge25$ and $q\ge625$.
\end{lemma}

\begin{proof}
This is Corollary~\ref{res:D4:5}, the extension being that of
Lemma~\ref{res:D4:3}.
\end{proof}

\subsection{Strict eligibility and extension}\label{sec:A2}\label{part:D4:4}

We treat the fields of order at most $1307$ by a finite check and
combine it with the cutoffs of Section~\ref{part:D4:3}.

\begin{lemma}\label{res:D4:6}
Among all fields of characteristic $>3$ and order at most $1307$, the fields with $A=\varnothing$ are precisely the following prime fields:
\[
 \begin{array}{c|c|c}
 q&T&T\setminus S\\ \hline
 5,7,11,17,31,41&\varnothing&\varnothing\\
 13&\{10\}&\varnothing\\
 29&\{8,12\}&\varnothing
 \end{array}
\]
Every $y\in T\setminus S$ extends, even with $w\in T\setminus S$
required as well as the contextual exclusions.
\end{lemma}

\begin{proof}
The program \program{D4/register.sage}~\cite{code} computes from the
definitions in each of the $224$ fields of characteristic $p\ge5$ and
order at most $1307$. The nonprime orders among them are
$25,125,625,49,343,121,169,289,361,529,841,961$. In each field it forms
the set of squares, including zero, so that its complement consists
exactly of the strict nonsquares, and finds $A$. For every $y\in A$ it
checks that no survivor of $f_y$ passes through $3$ or $y$, and then
tests $w\in A$ with $z=1/w\notin E\cup\{y\}$ until no survivor of
$f_{y,z}$ passes through $h$ or $z$. At a changed input $s$ the test
runs over the triples $(v,s,2s-v)$ and $(s,v,2v-s)$ with $v\ne s$,
which cover every position of $s$ up to reversal, including triples
through several changed inputs. For $w\in T$, Lemma~\ref{res:D4:1}
rules out a survivor through one new site and two ordinary points, so
the second test is exactly the exclusion of $S''(y)$, and by
Lemma~\ref{res:D4:2} no survivor avoids both new sites. The program is
described in \program{D4/register.md}.

The program reports $224$ fields, $8{,}237$
pairs of a field and an element of $A$, no first choice without an
extension, and $216$ fields with $A\ne\varnothing$. In each of these
$216$ fields the program also checks bijectivity and all ordered
midpoint equations for one witness. At $q=1307$ one strict pair is
$(y,z)=(15,610)$. The set $A$ is empty exactly in the eight fields of
the table, where $T$ is as shown.
\end{proof}

\begin{lemma}\label{th:A.2}
Let $q=p^j$ with $p>3$ prime and $j\ge1$, and let $E,S,T,A$ be as in
Section~\ref{sec:A1}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The first positivity implication of \cite[\S2.2, (4)]{ES} fails.
      For every $y\in A$, however, no survivor of $f_y$ meets $3$ or
      $y$. When $p\ne7$ the survivors are exactly $(h,2h,1)$ and its
      reversal. When $p=7$ there are no survivors.
\item For $y\in A$, let $S'(y)$ and $S''(y)$ be as in
      Section~\ref{sec:A1}. Then
      \[
       |S''(y)\setminus S|\le20,\qquad A\setminus S''(y)\ne\varnothing.
      \]
      Every $w\in A\setminus S''(y)$ makes $f_{y,1/w}$ AP-destroying.
\item The exact exceptions to strict eligibility are
      \[
       A=\varnothing\quad\Longleftrightarrow\quad
       q\in\{5,7,11,13,17,29,31,41\}.
      \]
\end{enumerate}
\end{lemma}

\begin{proof}
Example~\ref{ex:1381} shows that the implication fails, and
Lemma~\ref{res:D4:1} and the proof of Lemma~\ref{res:D4:2} give the rest of~(i). In~(ii), the bound and the
AP-destruction are Lemma~\ref{res:D4:3}. Since $A\cap S=\varnothing$,
the set $A\cap S''(y)$ lies in $S''(y)\setminus S$ and has at most $20$
elements. For $q\le1307$ Lemma~\ref{res:D4:6} shows that
$A\setminus S''(y)\ne\varnothing$, and for larger $q$ we have $|A|>20$
by Corollary~\ref{res:D4:5}. Likewise~(iii) follows from
Lemma~\ref{res:D4:6} for $q\le1307$ and from Corollary~\ref{res:D4:5}
beyond.
\end{proof}

Characteristic seven occurs already at order $49$. In $\mathbb F_7[i]$
with $i^2=-1$, the element $y=6+i$ lies outside $S\subseteq\mathbb F_7$,
and
\[
 D(y)=(4+i,5+4i,6+3i,3+2i).
\]
Under $N(a+bi)=a^2+b^2$ the four norms are $3,6,3,6$, all outside the
squares $\{0,1,2,4\}$ of $\mathbb F_7$. A square has square norm, so
$y\in A$. Here $h=5$, and $f_y$ takes $(5,3,1)$ to $(3,3+3i,0)$, which
is not an AP. At order $7$ itself there is no strict choice.

\subsection{Elementary abelian groups}\label{part:D4:5}\label{aux:D3}

We recover the classification of Elkies and
Swaminathan~\cite[Theorem~2]{ES}. In characteristic three both
progression equations are sum-zero equations, symmetric in the three
slots, and a single swap suffices.

Let $q=3^j$ with $j\ge2$, and define $f$ on $\mathbb F_q$ by the same
formula as before: inversion extended by $0\mapsto0$, with the outputs
at $0$ and $1$ exchanged.

\begin{lemma}\label{res:D3:1}
The only nonconstant ordered triples satisfying
\[
 a-2b+c=f(a)-2f(b)+f(c)=0
\]
are the six orderings of $\{-1,0,1\}$. Exactly $(q-2+\chi(-1))/4$
parameters $t\notin\{-1,0,1\}$ satisfy $\chi(t+1)=\chi(t(t+1))=-1$.
\end{lemma}

\begin{proof}
Both equations are sum-zero equations, and nonconstant input solutions
have three distinct entries. With neither $0$ nor $1$ present, the
reciprocal condition gives $ab+bc+ca=0$, which under $c=-a-b$ implies
$(a-b)^2=0$. With $0$ but not $1$ present, the other two inputs are
opposites and the image sum is $1$. With $1$ but not $0$ present, the
other inputs sum to $-1$, so their reciprocal sum is nonzero, while
$f(1)=0$. The only remaining support is $\{-1,0,1\}$, which $f$
permutes.

Off the three excluded inputs, four times the strict indicator is
$1+\chi(t)-\chi(t+1)-\chi(t(t+1))$. The equation $s^2=t(t+1)$ becomes
$(2t+1-2s)(2t+1+2s)=1$, which has $q-1$ solutions, so the sum of the
last character is $-1$. The other two character sums vanish, since the
quadratic character is nontrivial. The weights at $t=0,-1,1$ are
$0$, $1+\chi(-1)$ and $2-2\chi(-1)$, respectively. Subtract them from
the full sum $q+1$ and divide by four.
\end{proof}

\begin{theorem}\label{res:D4:7}
For prime $p$ and $j\ge1$, $C_p^j$ admits an AP-destroying permutation
if and only if $p$ is odd and $p^j\notin\{3,5,7\}$.
\end{theorem}

\begin{proof}
In characteristic two every triple $(x,v,x)$ with $v\ne x$ survives,
and at order three all orderings of the three elements are APs. Let
$q=3^j$ with $j\ge2$. By Lemma~\ref{res:D3:1} there are
$(q-2+\chi(-1))/4>0$ choices of $y\notin\{-1,0,1\}$ with
$\chi(y+1)=\chi(y(y+1))=-1$. Swap the outputs of $f$ at $-1,y$. The
old support now has image sum $1+1/y\ne0$. A triple with both edits has
third input $1-y$, which is ordinary because $y\notin\{0,\pm1\}$, and
image sum $(y+1)^2/(y(1-y))\ne0$. A triple with $-1$ and either $0$ or
$1$ is the old support, and a triple with $y$ and $0$ or $1$ has image
sum $-1/y$ or $-1-1/(y+1)$, nonzero since $y\ne1$. Otherwise center the
triple at its sole edit $a$. The ordinary image sum $2a/(a^2-r^2)$
cancels the new output only if $r^2=y+1$ at $a=-1$ or $r^2=y(y+1)$ at
$a=y$, and both are excluded.

For $p>3$, Lemma~\ref{th:A.2} gives an AP-destroying permutation
whenever $A\ne\varnothing$, which leaves the orders
$5,7,11,13,17,29,31,41$. The program
\program{D4/small_orders.py}~\cite{code} exhausts all permutations of
$\mathbb F_5$ and $\mathbb F_7$ and finds none. It also verifies
explicit AP-destroying permutations, given as image lists, at
$11,13,17,29,31$, and the swaps $(y,z)=(40,36)$ at $41$, where $14=1/3$.
Its test runs over every midpoint and every distinct first endpoint, so
the exhaustive search proves nonexistence at $5$ and $7$. Identifying
the additive group of $\mathbb F_{p^j}$ with $C_p^j$ gives the
classification.
\end{proof}

\subsection{The prime tables of Elkies and Swaminathan}\label{aux:D5}\label{sec:A3}

The proof of \cite[Theorem~2]{ES} treats the primes $7<p<1307$ other than $11,13,29,31$ by a database of permutations of $\mathbb F_p$, found by a computer search and supplied with the source files of arXiv:1601.07541v3 \cite[\S2.4]{ES}. We use the two files of that version with the following SHA-256 digests.
\begin{center}\small
\begin{tabular}{ll}
\texttt{Database.txt} & \texttt{040bfff8872db691fbc2978dad77b065064cc86d760a2346e562bae4b14103da}\\
\texttt{CheckCode.txt} & \texttt{6daeded1c6943aaae18481e4a1426cc833065323b3eb77feda3aff3cd4d47dc5}
\end{tabular}
\end{center}
Lines $3$--$211$ of the database are the rows for the primes $11\le p\le1303$. Each row gives $p$ together with either a failure mark, which occurs exactly for $p=11,13,29,31$, or the parameters $y,z$ and the images of $f_{y,z}$ at $0,1,\ldots,p-1$. The file \program{D5/sources.md} gives the line references and a reading of the search.

For a permutation $g$ of $\mathbb F_p$ and sites $u,v$, let $I(g;u,v)$ be the assertion that for every $r\in\mathbb F_p^*$ and $t\in\{u,v\}$ both
\[
 2g(t+r)-g(t)-g(t+2r)\qquad\text{and}\qquad 2g(t)-g(t-r)-g(t+r)
\]
are nonzero. The first expression tests an AP starting at $t$ and the second one centered at $t$. Since reversal puts a last occurrence of $t$ first, $I(g;u,v)$ holds exactly when no survivor of $g$ passes through $u$ or $v$. The search runs in ascending order through the candidates for $y$ outside a short exclusion list and accepts the first $y$ with $I(f_y;3,y)$. Keeping this $y$, it accepts the first admissible $z$ that satisfies a second predicate. Because the second swap changes the outputs at $h$ and $z$, this predicate must exclude survivors through $h$ and $z$. The search tests $3$ in place of $h$:
\[
 \begin{array}{c@{\qquad\qquad}c}
 \text{predicate in the search} & \text{correct predicate}\\[2pt]
 I(f_{y,z};3,z) & I(f_{y,z};h,z)
 \end{array}
\]

The smallest prime with a table already gives a failure. At $p=17$ we have $h=6$, and the row gives $y=16$ and $z=5$. The stored permutation $f_{16,5}$ maps the progression $(1,6,11)$ to the progression $(0,7,14)$. This survivor avoids $3$ and $5$, so the predicate in the search holds, but it passes through $h$, so the correct predicate fails. Up to reversal it is the only survivor of $f_{16,5}$, and at $y=16$ no admissible $z$ satisfies the correct predicate.

\begin{lemma}\label{th:A.4}
Of the $205$ prime tables in the database of \cite{ES}, $44$ destroy
APs and $161$ do not. Correcting the second test and restarting only the
second search at the recorded first choices gives $204$ successes.
\end{lemma}

\begin{proof}
The program \program{D5/audit.py}~\cite{code}, run on the source archive by \program{D5/run.sh}, checks the two digests, checks that the prime rows are the $209$ primes $11\le p\le1303$ in increasing order with failure marks exactly at $11,13,29,31$, and checks that every other stored list is a permutation equal to $f_{y,z}$. Evaluating the two predicates of the search directly, it reproduces the four failures and all $205$ stored pairs. It then tests $U(a)+U(c)-2U(b)$ for every stored list $U$, every pair $0\le a<c<p$ and the midpoint $b$ of $a$ and $c$, $54{,}831{,}621$ pairs in all. This lists every survivor class once. The tables of $44$ primes have no survivor, and each of the other $161$ has one, two or three classes, $309$ in all.

Every survivor of a stored table passes through $h$ and avoids $3$ and $z$. Indeed, by $I(f_y;3,y)$ every survivor of $f_y$ is a survivor of $f$ avoiding $3$ and $y$, so by Lemma~\ref{res:D4:1} it lies in the class of $(h,2h,1)$, since the other class contains $3$. A survivor of $f_{y,z}$ missing both $h$ and $z$ would therefore be a survivor of $f_y$ missing $h$, which is impossible, and $I(f_{y,z};3,z)$ excludes $3$ and $z$. Hence the correct predicate rejects exactly the $161$ invalid tables. Finally, the program repeats the second search with the correct predicate at each recorded first choice and tests each resulting permutation over all endpoint pairs. It succeeds at $204$ primes, with the recorded $z$ at the $44$ valid tables and a different $z$ at $160$ others, and exhausts the admissible $z$ only at $p=17$.
\end{proof}

The tables therefore establish the existence of an AP-destroying permutation of $\mathbb F_p$ only at the $44$ primes where they are valid, and the argument of~\cite[\S2.4]{ES} does not cover the other $161$ primes below $1307$. The classification \cite[Theorem~2]{ES} is nevertheless correct as stated. Theorem~\ref{res:D4:7} proves it with strict character tests, which leave only the orders $5,7,11,13,17,29,31,41$ to explicit verification, and Theorem~\ref{th:A.5} gives, for every prime $p>7$, an AP-destroying involution of $\mathbb F_p$ with one fixed point that does not use the tables. The four extension-field tables of the database, at orders $25,125,49,343$, come from a separate selection rule that tests the actual second-swap sites.

\subsection{Replacement involutions}\label{aux:D6}\label{part:D6:1}\label{part:D6:2}\label{sec:A4}

We replace the prime-field tables by conjugates of the seed.
Conjugation preserves the cycle type, so each replacement is an
involution with one fixed point and only the progression test remains.
Conjugating $f$ by a transposition also ties the two swap parameters
together, and the resulting symmetry restricts a survivor in both
coordinates.

A \emph{recipe} is a pair $(p,y)$ or a quadruple $(p,y,a,b)$. It denotes
the permutation $g=\sigma f\sigma^{-1}$ of $\mathbb F_p$, where
$\sigma=(3\ y)$ or $\sigma=(a\ b)(3\ y)$, respectively, with the
rightmost factor acting first even when the supports overlap. Thus $g$
relabels both coordinates of every graph point of $f$ by $\sigma$. For
the $203$ primes $7<p<1307$ with $A\ne\varnothing$ the recipe is
$(p,y)$ with $y$ the least element of $A$, except
\[
 (p,y)=(37,26),\quad(71,23),\quad(409,24),
\]
where $y$ is the second least; the least choices $16,21,17$,
respectively, each give four ordered survivors. For the six primes with
$A=\varnothing$ the recipes are
\[
 (11,1),\quad(13,1),\quad(17,0,0,4),\quad(29,1,1,5),\quad
 (31,1),\quad(41,0,0,32).
\]
For instance, the recipe $(17,0,0,4)$ gives $\sigma=(0\ 4)(3\ 0)$,
and the images of $g$ at $0,\dots,16$ are
\[
 (13,3,9,1,6,7,4,5,15,2,12,14,10,0,11,8,16).
\]

\begin{theorem}\label{res:D6:1}
For every prime $7<p<1307$ the recipe above gives a permutation $g$ of
$\mathbb F_p$ such that $g^2=\mathrm{id}$, with exactly one fixed point,
and
\[
 g(m-r)+g(m+r)\ne 2g(m)\qquad(m\in\mathbb F_p,\ r\in\mathbb F_p^*).
\]
The $209$ recipes cover all primes in the stated interval, the
prime-field range of \cite[\S2.4]{ES}.
\end{theorem}

\begin{proof}
The seed is an involution: it transposes $0$ and $1$, and inversion
preserves the complement and squares to the identity there. Of the
roots $\pm1$ of $x^2=1$, only $-1$ is fixed by $f$, since $f(1)=0$.
Hence $g$ is an involution with the unique fixed point $\sigma(-1)$.
Conjugation does not preserve AP-destruction in general, and the
program \program{D6/replacement_register.py}~\cite{code}, which contains
all $209$ recipes, checks the progression condition directly. It
expands each recipe, checks that the result is a permutation and an
involution, and tests every ordered condition, using no structural
result about the edits and no character test. There are
\[
 \sum_{\substack{7<p<1307\\p\ \mathrm{prime}}}p(p-1)=109{,}665{,}250
\]
such conditions. This exceeds twice the number of pairs in the proof of
Lemma~\ref{th:A.4} by $2{,}008=\sum_{p\in\{11,13,29,31\}}p(p-1)$, the
contribution of the four absent tables.
\end{proof}

The replacements coincide with only two tables of the database. Reading
the verdicts of \program{D5/register.txt} against the $209$ recipes of
\program{D6/replacement_register.py} prime by prime, the $203$ strict
recipes meet $0$ absent, $44$ valid and $159$
invalid tables, and the six direct recipes meet $4$ absent tables and
invalid ones at $17$ and $41$. The four edited sites of each table are
distinct and avoid $0,1$, so a table is $f\tau$ with
$\tau\coloneqq(3\ y)(h\ z)$. Since $f$ and $\tau$ are involutions,
$f\tau$ is an involution exactly when $f\tau f=\tau$. As $f(3)=h$, this
means that conjugation by $f$ takes $(3\ y)$ to $(h\ z)$, that is,
$yz=1$. The only such rows are
\[
 (p,y,z)=(79,20,4),\qquad(199,40,5),
\]
and both agree with their replacements. Every replacement is an
involution, so no other table agrees.

\begin{lemma}\label{res:D6:2}
For a prime $p>7$ and $y\in A$, set $k=1/y$. The conjugate by $(3\ y)$
is obtained by swapping the seed's outputs at $3,y$ and then at $h,k$.
Every surviving ordered nonconstant AP must meet both $\{3,y\}$ and
$\{h,k\}$.
\end{lemma}

\begin{proof}
The set $E$ is closed under inversion fixing zero, so $k\notin E$. Also
$y\ne k$, since $1\in S$ and $D_4(-1)=4$ is a square. As $3\ne h$, the
sites $3,y,h,k$ are distinct. The seed interchanges $3,h$ and $y,k$.
Conjugation by $(3\ y)$ replaces these pairs by $3,k$ and $y,h$, and so
do the two swaps. By Lemma~\ref{res:D4:2}, every survivor of $f_y$
contains $h$, so a survivor of $f_{y,k}$ missing both $h$ and $k$
cannot exist. Since the conjugate $g$ is an involution, the image of a
survivor is a survivor. It meets $\{h,k\}$, so the original triple meets
$g^{-1}(\{h,k\})=\{y,3\}$.
\end{proof}

\begin{lemma}\label{res:D6:3}
In the prime range of Theorem~\ref{res:D6:1} there are $203$ strict
rows. Each uses $y\in A$ with second parameter $w=y$ (second site
$z=1/w$). In $200$ cases $y$ is the least element of $A$ in
least-nonnegative-residue order. The three exceptions use the second
smallest: $(p,y)=(37,26),(71,23),(409,24)$. The six remaining primes
have $A=\varnothing$ and were handled directly.
\end{lemma}

\begin{proof}
The program \program{D6/selection.py}~\cite{code} regenerates every
recipe from the following rule, without using the register. For
$A\ne\varnothing$ it tests the diagonal candidates $y\in A$ in
increasing order, forming $f_{y,1/y}$ by the two output swaps, and checks
the triples $(v,s,2s-v)$ and $(s,v,2v-s)$ for $s\in\{h,k\}$ and all
$v\ne s$. These cover every position of $s$ up to reversal, so by
Lemma~\ref{res:D6:2} the test is complete. A successful diagonal choice
also meets the exclusions of Section~\ref{aux:D4}, because
$k\notin E\cup\{y\}$ and no survivor remains at all. For
$A=\varnothing$ the program tries all $(3\ y)$ with $0\le y<p$, $y\ne3$,
in increasing order, and then all $(a\ b)(3\ y)$ with $0\le a<b<p$ in
lexicographic order of $(y,a,b)$, testing all sites and stopping at the
first success. At the six primes $11,13,17,29,31,41$ the set $T$ is
$\varnothing$, $\{10\}$, $\varnothing$, $\{8,12\}$, $\varnothing$,
$\varnothing$, respectively, and each of its elements lies in $S$ (at
$29$ one has $8=3/4$). The only candidates of rank greater than one are
those at $37,71,409$, so $209-6-3=200$ rows use the least element of
$A$. Both programs are described in \program{D6/notes.md}.
\end{proof}

\subsection{Large primes}\label{part:D6:3}

For primes $p\ge1307$ we bound the number of strictly eligible $y$ whose
conjugate has a survivor and compare it with the count of
Lemma~\ref{res:D4:4}.

\begin{lemma}\label{res:D6:4}
For a prime $p>7$, at most $42$ elements $y\in A$ have a conjugate
$(3\ y) f(3\ y)$ preserving any ordered nonconstant AP.
\end{lemma}

\begin{proof}
A survivor gives three distinct graph points of the conjugate $g$
forming an AP in both coordinates. Write $U^*$ for a point $U$ with its
coordinates exchanged. With $k=1/y$ the four edited points are
\[
 P=(3,k),\qquad Q=(y,h),\qquad P^*=(k,3),\qquad Q^*=(h,y),
\]
and the other points are the marks $(0,1),(1,0)$ and the ordinary
points $(x,1/x)$. By Lemma~\ref{res:D6:2} a survivor contains one of
$P,Q$ and one of $P^*,Q^*$. Transposing the whole triple preserves the
graph and both progression equations. For two prescribed points $U,V$
of the triple, the third is $\alpha U+\beta V$ with
\[
 (\alpha,\beta)\in\{(2,-1),(-1,2),(1/2,1/2)\},
\]
one pair for each midpoint position, and both coefficients are nonzero.
We bound the number of parameters $y$, not of survivors.

If the third point is ordinary, its coordinates have product one. Up to
transposition the pairs are $(P,P^*)$, $(Q,Q^*)$ and $(P,Q^*)$, and the
respective conditions are
\[
 \begin{aligned}
 (3\alpha+\beta k)(\alpha k+3\beta)&=1,\\
 (\alpha y+\beta h)(\alpha h+\beta y)&=1,\\
 (3\alpha+\beta h)(\alpha+\beta y^2)-y&=0,
 \end{aligned}
\]
the last after multiplication by $y$. The first two are quadratics in
$k$ and $y$ with leading coefficient $\alpha\beta\ne0$, and the last has
linear coefficient $-1$. Since inversion is injective, at most
$3\cdot3\cdot2=18$ parameters arise.

If the third point is a mark, transpose if necessary to make it
$(0,1)$, now retaining all four pairs. For $(P,P^*)$ and $(Q,Q^*)$ the
first coordinate must vanish, giving $3\alpha+\beta k=0$ and
$\alpha y+\beta h=0$, with at most one parameter each. For $(P,Q^*)$ the
second coordinate gives $\alpha k+\beta y=1$, and for $(Q,P^*)$ the
first gives $\alpha y+\beta k=0$. After multiplication by $y$ these are
nonzero quadratics. There are at most $3(1+1+2+2)=18$ parameters in
this case.

If all three points are edits, note that $P,Q^*$ have the constant first
coordinates $3,h$, that $Q,P^*$ have the variable first coordinates
$y,k$, and that transposition exchanges these two pairs. After a
transposition if necessary, the triple contains $P$ and $Q^*$, and the
remaining first coordinate, $y$ or $k$, equals $3\alpha+h\beta$. This
allows at most one parameter for each of two choices and three midpoint
positions. Altogether at most $18+18+6=42$ parameters fail.
\end{proof}

\begin{theorem}\label{th:A.5}\label{res:D6:5}
For every prime $p>7$, the additive group of $\mathbb F_p$ admits an
AP-destroying involution with exactly one fixed point. For primes
$p\ge1307$, at least $|A|-42$ values $y\in A$ give such an involution
by conjugating $f$ by $(3\ y)$.
\end{theorem}

\begin{proof}
Theorem~\ref{res:D6:1} handles $7<p<1307$. Let $p\ge1307$. For $y\in A$
the conjugate of $f$ by $(3\ y)$ is an involution with one fixed point,
as in the proof of Theorem~\ref{res:D6:1}, and by Lemma~\ref{res:D6:4}
it destroys all progressions for all but at most $42$ values of $y$. By
Lemma~\ref{res:D4:4},
\[
 16|T|\ge p+1-5\lfloor2\sqrt p\rfloor-16,\qquad |T\cap S|\le11.
\]
Since $\sqrt p\ge36$, we obtain
\[
 16|A|\ge p-10\sqrt p-191\ge36(36-10)-191=745>16\cdot42,
\]
so $|A|-42>0$.
\end{proof}

\section{Linear relations, error windows and power maps}\label{sec:7}\label{sec:E}

We determine which families of invariant linear systems can be destroyed by a permutation of $C_n$ when both defects are only required to be small, and we show that a permutation destroying a weighted average must stay far from every power map. The criterion compares the largest free subset of an integer interval with the square root of its length, because the graph of a permutation of $C_n$ can be encoded by integers of size $O(n^2)$. For weighted averages, equal norms force equality in a real vector average, and integer digits turn this into large free sets. Over a prime field, in the opposite direction, a single nonconstant point on a plane curve gives a whole family of solutions preserved by a power map.

\subsection{Triviality and good permutations}\label{aux:E1}\label{part:E1:1}

Write $C_n=\mathbb Z/n\mathbb Z$, and let $A$ be an integer matrix and $b$ an integer vector. For a tuple $x$ the \emph{equality blocks} are the classes of the relation $i\sim j$ if and only if $x_i=x_j$. The tuple is \emph{trivial} for $A$ if the columns in each equality block sum to zero over the integers, even when the entries of $x$ lie in $C_n$. For a single equation this is Ruzsa's notion of a trivial solution~\cite[Definition~1.1]{Ruzsa}. For a matrix we apply it to all rows at once, with the same equality blocks. A \emph{contraction} of $A$ replaces the columns in each part of a partition of the column indices by their sum. A nontrivial solution of a contraction lifts to a nontrivial solution of $A$ by repeating coordinates, because the column sums on the equality blocks are unchanged.

We ask for a permutation $f$ of $C_n$, acting on tuples coordinatewise, such that $Ax=b=Af(x)$ modulo $n$ implies that $x$ is trivial. If $A\mathbf 1\ne0$, the map $f(x)=x+1$ works for every $n$ larger than the absolute value of a fixed nonzero entry of $A\mathbf 1$. If $A\mathbf 1=0$ and $b\ne0$, the map $f(x)=-x$ works for every $n$ larger than twice the absolute value of a fixed nonzero entry of $b$. In both cases the two equations cannot hold simultaneously. Henceforth $A\mathbf 1=0$ and $b=0$, and we call such matrices \emph{invariant}. A zero matrix imposes no restriction.

Let $\mathcal A$ be a finite nonempty family of invariant integer matrices, possibly of different sizes. We test the matrices separately, imposing all rows of a given matrix simultaneously. Let $L$ be the maximum of $1$ and the $\ell^1$ norms of all rows, and write $[m]\coloneqq\{0,\ldots,m-1\}$. A set of integers is \emph{free} if, for each $A\in\mathcal A$, every integer solution of $Ax=0$ with entries in the set is trivial for $A$. Put
\[
 r(m)\coloneqq\max\{|S|:S\subset[m]\text{ is free}\},\qquad
 \alpha\coloneqq\limsup_{m\to\infty}\frac{\log r(m)}{\log m}.
\]
A permutation $f$ of $C_n$ is \emph{$E$-good} if, for each $A\in\mathcal A$, the tuple $x$ is trivial for $A$ whenever every coordinate of both $Ax$ and $Af(x)$ has a representative in $[-E,E]$. We call $0$-goodness \emph{exact avoidance}. For a single matrix, exact avoidance is the question of Hegarty and Martinsson for systems~\cite[Question~4.1]{HM}.

\subsection{Zero blocks and the square-root threshold}\label{part:E1:2}

The first lemma identifies triviality with constancy on fixed blocks of columns, apart from one degenerate configuration that already rules out exact avoidance.

\begin{lemma}\label{res:E1:1}
For an invariant $A$, either there is a contraction with columns $(u,-u,-u,u)$ for a nonzero integer vector $u$, or there is a partition $P_A$ such that triviality is exactly constancy within each block of $P_A$. In the first case no common free set in $[m]$ has size $s$ with $s(s-1)>2(m-1)$, and no exact avoiding permutation exists for any $n>1$.
\end{lemma}

\begin{proof}
Let $\mathcal Z$ be the family of subsets of column indices with zero column sum, including the full and empty sets. It is closed under complements. If $I,J\in\mathcal Z$ and $I\cap J$ has nonzero sum $u$, then the four Venn regions $I\cap J$, $I\setminus J$, $J\setminus I$ and the complement of $I\cup J$ have sums $u,-u,-u,u$, so none is empty and they give the first alternative. Otherwise $\mathcal Z$ is closed under intersections, and hence under finite unions. The intersection of all members containing a given index, together with complements, shows that the classes of identical membership in all members of $\mathcal Z$ form a partition $P_A$, and that $\mathcal Z$ consists of all unions of its blocks. This proves the assertion about triviality.

In the first case, any two distinct ordered pairs of distinct elements with the same difference give a nontrivial solution, because $x-y=z-w$ has matching multisets $\{x,w\}=\{y,z\}$ only if $x=y$ or the ordered pairs agree. Counting nonzero differences gives the integer bound. In the graph of a permutation there are $n(n-1)$ ordered pairs of distinct points, but only $(n-1)^2$ possible differences, because neither coordinate of a difference vanishes. A collision gives the required nontrivial common solution.
\end{proof}

In the second case we call the blocks of $P_A$ the \emph{canonical blocks} of $A$. The next lemma shows that exact avoidance at order $n$ produces a free set of size $n$ in an interval of length $O(n^2)$, and that a slightly robust version produces more.

\begin{lemma}\label{res:E1:2}
An exact good permutation of order $n$ gives $r((L(n-1)+1)^2)\ge n$. If there is a $2L^2$-good permutation of order $n\ge5$, then $\alpha>1/2$. More generally, $\alpha>1/2$ is equivalent to the following finite certificate: each member has the canonical blocks of Lemma~\ref{res:E1:1}, and for some integer $B\ge2$ there is $D\subset[B]$ with $|D|>\sqrt B$ on which every solution of every $Ax=0$ modulo $B$ is trivial in the integer-block sense.
\end{lemma}

\begin{proof}
Use representatives in $[n]$. Put $H\coloneqq1$ in the exact case and $H\coloneqq2L$ in the robust case, $h\coloneqq\lfloor(n-1)/H\rfloor$ and $M\coloneqq Lh+1$. Encode the graph point at $x$ by
\[
 z(x)\coloneqq\lfloor x/H\rfloor+M\lfloor f(x)/H\rfloor\in[M^2].
\]
All-zero families have $\alpha=1$ and satisfy the certificate trivially, so we omit them and pick a nonzero column in some member. If two distinct graph points had the same code, placing one at that column and the other everywhere else would give a nontrivial tuple whose two row discrepancies have magnitude at most $L(H-1)$, which is impossible. For $H=1$ injectivity is automatic. In particular, $M\ge2$.

If a row on the codes vanishes modulo $M^2$, its lower-digit sum vanishes modulo $M$ and has magnitude at most $Lh=M-1$, hence is zero. Its upper-digit sum then vanishes by the same argument. The original two row discrepancies are bounded by $L(H-1)$, so the code set is free even modulo $M^2$. This proves the exact bound, and it forces $\alpha\ge1/2$ if exact witnesses have unbounded orders. In the robust case $M\le(n+1)/2<n$ and $n(n-1)>2(M^2-1)$ for $n\ge5$, so Lemma~\ref{res:E1:1} gives canonical blocks and the code set is a certificate with $B=M^2$.

Given a certificate, use all strings of $j$ digits from $D$ in base $B$. In an integer solution the bottom digits solve the system modulo $B$, hence are constant on canonical blocks, and their integer contribution is zero. Subtracting and dividing by $B$ repeatedly shows that all digits are constant on the same blocks, which proves freeness. Thus $r(B^j)\ge|D|^j$, and by monotonicity $r(m)\gg_D m^{\log_B|D|}$ for every sufficiently large $m$. Conversely, if $\alpha>1/2$, Lemma~\ref{res:E1:1} gives the canonical blocks, and for arbitrarily large $m$ we have $r(m)>\sqrt{L(m-1)+1}$. Take $B=L(m-1)+1$ and a maximizing set. Its row sums have magnitude less than $B$, so it is a certificate. The same reasoning gives $r(m)\gg_{\mathcal A,\beta}m^\beta$ for all large $m$ whenever $1/2<\beta<\alpha$, by choosing a certificate with $\log_B|D|>\beta$.
\end{proof}

\subsection{Polynomial error windows}\label{part:E1:3}\label{sec:71}

We turn a large free set into a permutation whose two defects may be as large as a power of the order, with no condition on the divisors of $n$. The first lemma is a coloring that converts small nonzero defects into exact zero row sums.

\begin{lemma}\label{res:E1:3}
Assume canonical blocks exist for every member. Fix a positive integer $N$. Suppose $\mathcal D$ is a union of at most $N$ integer intervals of radii at most $R\ge0$ about integer centers. There is a coloring of $\mathbb Z$ with at most $C_{N,L}(R+1)$ colors such that for any row $c$ of any member, if its arguments $z_i$ have the same color within each canonical block of that member and $c\cdot z\in\mathcal D$, then $c\cdot z=0$.
\end{lemma}

\begin{proof}
Take $R$ integral and include the residue modulo $3R+1$ in the color. Since the coefficients sum to zero on each block, $c\cdot z$ is then divisible by $3R+1$, which disposes of intervals with center $d$ satisfying $|d|\le2R$. For each remaining center include in the color the index of the one of $8L$ equal half-open subintervals of $[0,1)$ containing $\{z/(2|d|)\}$. Subtracting the left endpoint separately on each block shows that $c\cdot z/(2|d|)$ is within $1/8$ of an integer. For $|c\cdot z-d|\le R$ the distance would be at least $1/2-R/(2|d|)>1/4$. The number of colors is at most $(3R+1)(8L)^N$.
\end{proof}

\begin{lemma}\label{res:E1:4}
Assume canonical blocks. There is a constant $C_0=C_0(L)$ such that, with $u=\lfloor\sqrt n\rfloor\ge4$, $m=\lfloor u/2\rfloor$ and integer $0\le E\le u$, the condition
\begin{equation}\label{eq:E1:3}
 r(m)^2\ \ge\ C_0(E+1)u\log(2u)
\end{equation}
implies the existence of an $E$-good permutation of $C_n$.
\end{lemma}

\begin{proof}
Write $n=uv+\rho$ with $0\le\rho<u$, so that $u\le v\le u+2$. Arrange $x=a+uy$ in a grid with $a\in[u]$ and $0\le y<v+\epsilon_a$, where $\epsilon_a=\mathbf1_{a<\rho}$. The last row $y=v$ may be empty. Apply a cyclic shift $g(a)$ within each column, followed by a shift $h(Y)$ within each full row, fixing the partial row. We will choose integer shifts of magnitude less than $m$ with $h(v)=0$. Writing $f(x)=a'+uY$, we have
\begin{equation}\label{eq:E1:4}
 Y=y+g(a)-(v+\epsilon_a)b,\qquad a'=a+h(Y)-ud,\qquad b,d\in\{-1,0,1\},
\end{equation}
with $d=0$ on the partial row. These operations are bijective regardless of the choices.

We first describe the possible integer row discrepancies of a near solution. For a row $c$ abbreviate $c\cdot z$ by $[z]_c$. If $[x]_c=kn+w$ with $|w|\le E$, then $|k|\le L+1$, and putting $j=[y]_c-kv$ gives
\[
 [a]_c=k\rho-ju+w,\qquad [y]_c=kv+j,\qquad |j|\le2L+2.
\]
Indeed, $|[a]_c|\le L(u-1)$, so the bound on $j$ follows from the first identity. Let $D_a,D_y$ be the sets of right sides over these ranges, allowing independent choices. The same sets contain $[a']_c$ and $[Y]_c$ for a near solution on the output. Thus \eqref{eq:E1:4} gives
\begin{equation}\label{eq:E1:6}
 [g(a)]_c\in D_g\coloneqq D_y-D_y+v[-L,L]+[-L,L],\qquad
 [h(Y)]_c\in D_h\coloneqq D_a-D_a+u[-L,L],
\end{equation}
where intervals are integer sets, scalar multiplication is pointwise and sums are set sums. In particular, $D_y$ and $D_g$ have cardinality bounded in terms of $L$, while $D_a$ and $D_h$ are unions of boundedly many intervals of radii $E$ and $2E$ respectively.

Fix a free set $S\subset[m]$ of size $s=r(m)$. Each of $[u]$ and $[v+1]$ can be covered by $O(u\log(2u)/s)$ integer translates of $S$. Indeed, for a subset $T$ still uncovered we have $\sum_t|T\cap(S+t)|=s|T|$ over at most $v+1+m$ relevant shifts, so some translate reduces the uncovered count by a fraction at least $s/(v+1+m)$. Iterating and using $1-z\le e^{-z}$, we continue until the count is below one. Assign each point one covering translate as its base color.

Refine the colors on $[u]$ by the coloring of Lemma~\ref{res:E1:3} for $D_a$, and on $[v+1]$ by the coloring for $D_y$. This uses $O_L((E+1)u\log(2u)/s)$ and $O_L(u\log(2u)/s)$ colors respectively. For either domain, if the discrepancies lie in their designated sets for every row of one member and the colors agree within its canonical blocks, then the arguments themselves agree within those blocks. Indeed, Lemma~\ref{res:E1:3} first gives actual integer zero row sums. Subtracting the specified translate separately on each block preserves zero sums and leaves a tuple in $S$. Freeness gives block constancy there, and restoring the translates preserves it.

For $g$ use as labels a largest color class of $S$ under the coloring for $D_g$, of size $\gg_L s$. For $h$ use a largest class of $S$ under the coloring for $D_h$, of size $\gg_L s/(E+1)$. By~\eqref{eq:E1:3} with $C_0$ sufficiently large, we may assign distinct labels to distinct refined colors in the corresponding domains. Subtracting the label at $v$ from every $h$ label ensures $h(v)=0$, and the magnitudes remain less than $m$. Global translation of labels preserves all row sums and equality patterns.

If both input and output are near solutions for a member, \eqref{eq:E1:6} and Lemma~\ref{res:E1:3}, applied before the global translation, force all its integer row sums on each label tuple to vanish. Freeness of $S$ forces each label tuple to be constant within the canonical blocks. By injective labeling and the property of the refined colors, both $a$ and $Y$ are constant within these blocks. The first map in~\eqref{eq:E1:4} is a bijection from inputs to pairs $(a,Y)$, which proves triviality.
\end{proof}

\begin{theorem}\label{th:10a}\label{res:E1:5}
For the family $\mathcal A$ the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\alpha>1/2$.
\item For each matrix there is a partition of its column indices such that the subsets with zero integer column sum are exactly the unions of parts. Moreover, for some integer $B\ge2$ there is a common alphabet $D\subset[0,B)\cap\mathbb Z$ of size greater than $\sqrt B$ on which every solution of each test modulo $B$ is trivial.
\item There is a $2L^2$-good permutation at some order $n\ge5$.
\item For some $\delta>0$ there are $\lfloor n^\delta\rfloor$-good permutations at every sufficiently large order $n$.
\end{enumerate}
When these conditions hold, every fixed $0\le\delta<\alpha-1/2$ works in~\textup{(iv)}. If $\alpha<1/2$, exact avoidance is possible at only finitely many orders.
\end{theorem}

\begin{proof}
If all matrices vanish, every tuple is trivial, $r(m)=m$, every permutation is $E$-good for every $E$, and singleton parts with the full alphabet satisfy~\textup{(ii)}. Assume some matrix is nonzero. The partition in~\textup{(ii)} is the partition into canonical blocks of Lemma~\ref{res:E1:1}, so~\textup{(ii)} is the certificate of Lemma~\ref{res:E1:2}. That lemma therefore gives the equivalence of~\textup{(i)} and~\textup{(ii)} and the implication from~\textup{(iii)} to~\textup{(i)}.

Suppose~\textup{(i)}, fix $0\le\delta<\alpha-1/2$, and take $1/2+\delta<\beta<\alpha$. The canonical blocks exist by Lemma~\ref{res:E1:2}, which also gives $r(m)\gg m^\beta$ for all large $m$. With $u=\lfloor\sqrt n\rfloor$, $m=\lfloor u/2\rfloor$ and $E=\lfloor n^\delta\rfloor$, the left side of~\eqref{eq:E1:3} is $\gg u^{2\beta}$, while the right side is $O(u^{1+2\delta}\log u)$. Lemma~\ref{res:E1:4} gives an $E$-good permutation of $C_n$ for all large $n$, which proves~\textup{(iv)} for every such $\delta$. An $E$-good permutation is $E'$-good for $E'\le E$, and $\lfloor n^\delta\rfloor\ge2L^2$ for large $n$, so~\textup{(iv)} implies~\textup{(iii)}.

Finally, if exact avoidance holds at unbounded orders $n$, Lemma~\ref{res:E1:2} gives $r((L(n-1)+1)^2)\ge n$ for these $n$, and hence $\alpha\ge1/2$.
\end{proof}

The exponent $1/2$ of the window is optimal whenever some member is nonzero. By the two-point argument in the proof of Lemma~\ref{res:E1:2}, at most one graph point of an $E$-good permutation lies in each product of two intervals of length $H=\lfloor E/L\rfloor+1$ in a consecutive subdivision of $[n]$, the last of which may be shorter. Thus $n\le\lceil n/H\rceil^2$, so $H\le n/(\sqrt n-1)$ for $n>1$.

\subsection{Equal norms and weighted averages}\label{part:E1:4}

We use sets of integer vectors of equal norm to construct free sets of almost full size. For positive weighted averages this gives the first part of Proposition~\ref{th:10}.

\begin{theorem}\label{res:E1:6}
Suppose for each member $A$ that whenever vectors $v_i\in\mathbb R^d$ of the same Euclidean norm satisfy $Av=0$ coordinatewise, their exact equality blocks have zero column sums. Require this for all $d$, equivalently for $d$ up to the number of columns, by taking an orthonormal basis of their span. Then for all large $m$,
\[
 r(m)\ge m\exp(-C_1\sqrt{\log m}),
\]
and for all large $n$ one can take $E=\lfloor\sqrt n\exp(-C_2\sqrt{\log n})\rfloor$ in the permutation problem. The constants depend only on $L$.
\end{theorem}

\begin{proof}
Let $d=\lfloor\sqrt{\log m}\rfloor$, $B=\lfloor m^{1/d}\rfloor$ and $q=\lfloor B/(L+1)\rfloor$. Of the $q^d$ vectors in $[q]^d$, at least $q^d/(1+dq^2)$ have a common squared norm. Use their base-$B$ encodings. In a zero integer row sum the bottom digit sum has magnitude at most $L(q-1)<B$ and vanishes modulo $B$, so it is zero. Repetition proves the vector equations, and the hypothesis gives freeness. For large $m$ we have $q\ge m^{1/d}/(4(L+1))$ and $\log(1+dq^2)\le\log(2d)+2\log(m)/d$, which proves the estimate. By Lemma~\ref{res:E1:1} it implies canonical blocks. For $m=\lfloor u/2\rfloor$ as in Lemma~\ref{res:E1:4}, the left side of~\eqref{eq:E1:3} is at least $cn\exp(-2C_1\sqrt{\log n})$, whereas the right side is $O_L((n\exp(-C_2\sqrt{\log n})+\sqrt n)\log n)$. Take $C_2>2C_1$ and apply Lemma~\ref{res:E1:4}.
\end{proof}

\begin{corollary}\label{res:E1:7}
Any finite list of rows
\[
 a_1x_1+\cdots+a_sx_s=(a_1+\cdots+a_s)w,\qquad a_i\in\mathbb Z_{>0},\quad s\ge1,
\]
as separate members, or systems of such rows on subsets of their variables, satisfies the hypothesis of Theorem~\ref{res:E1:6}.
\end{corollary}

\begin{proof}
On equal-norm vectors satisfying the row we have
\[
 \sum_ia_i\|v_i-v_w\|^2=2\Bigl(\sum_ia_i\Bigr)\|v_w\|^2-2\Bigl\langle\sum_ia_iv_i,v_w\Bigr\rangle=0.
\]
All positions used by the row therefore agree, so the sum on each equality block vanishes for that row. This holds for every row.
\end{proof}

The hypothesis of Theorem~\ref{res:E1:6} also holds for systems with no short row consequences. Take $k\ge2d_0+1$ distinct integer nodes $t_i$ with $d_0\ge2$, and an integer matrix whose rational kernel consists of the evaluations at the nodes of polynomials of degree at most $d_0$; one may take a rational basis of the annihilator and clear denominators. By the Vandermonde determinant its real kernel is the analogous real evaluation space, so a vector solution is the evaluation of a vector polynomial $P$. If $\|P(t_i)\|^2$ is constant, then $\|P(t)\|^2$ is constant, since its degree is at most $2d_0<k$. A nonconstant vector polynomial has nonzero squared leading norm, so $P$ is constant. Again by Vandermonde, no nonzero rational row consequence has support at most $d_0+1$. Examples are the five nodes $1,2,4,8,16$ or the six nodes $1,2,4,8,16,32$ with $d_0=2$.

\begin{example}\label{res:E1:8}
An invariant equation with two terms on each side can also satisfy the conditions of Theorem~\ref{th:10a}. For $B=128^{12}$ and any integer $j\ge1$, consider the row
\[
 (1+jB,\ 1,\ 1-jB,\ -3).
\]
Take the base-$128$ encodings of a largest equal-norm layer in $[32]^{12}$. There are at most $1+12\cdot31^2$ possible squared norms, so the layer has size at least $32^{12}/(1+12\cdot31^2)>128^6$. Modulo $B$ the row reduces to $(1,1,1,-3)$. The corresponding signed digit sums have absolute value at most $93<128$, so successive reduction modulo $128$ gives the exact vector average equation. All four vectors coincide by the argument of Corollary~\ref{res:E1:7}.

The original row has no nonempty proper zero subsum. The two terms of magnitude near $jB$ must either both occur or both be absent in a zero subsum. Their sum is $2$, which only the two remaining entries together can cancel. Thus the same layer gives the certificate of Lemma~\ref{res:E1:2} simultaneously for any finite list of these rows.
\end{example}

\subsection{Opposite pairs of columns}\label{part:E1:5}

A contraction whose columns come in opposite pairs of small rank rules out exact avoidance at large primes.

\begin{theorem}\label{res:E1:9}
Suppose an invariant system has a contraction whose columns are
\[
 v_1,-v_1,\ldots,v_s,-v_s,\qquad v_i\ne0,
\]
of rational rank $r_0$. If $s\ge2r_0$ there is no exact avoiding permutation for any sufficiently large prime order. In particular, if a single invariant equation on nonzero coefficients admits a partition into at least two zero-sum blocks, eventual existence fails.
\end{theorem}

\begin{proof}
Work with the contraction. If it has the first alternative of Lemma~\ref{res:E1:1} we are done. Otherwise its canonical blocks are the displayed pairs, since each pair is zero-sum with no proper nonempty zero-sum subset. Write $\Gamma=\{(x,f(x)):x\in\mathbb F_p\}$. Avoidance would imply injectivity of
\[
 \Gamma^s\longrightarrow V\times V,\qquad (P_i)_i\longmapsto\sum_iv_iP_i^{\mathsf T},
\]
where the target consists of two columns in $V=\operatorname{span}_{\mathbb F_p}\{v_i\}$. Indeed, a collision gives a common solution in which the two input coordinates differ in at least one pair. For sufficiently large primes all columns are nonzero and $\dim V=r_0$, by the integer minors. Counting settles $s>2r_0$ and forces a bijection when $s=2r_0$.

For $p>s$ pick a linear functional $\varphi$ on $V$ that is nonzero on every $v_i$, which is possible because the union of the $s$ forbidden hyperplanes has size at most $sp^{r_0-1}$. There is a nonzero $\xi\in\mathbb F_p^2$ for which $P\mapsto\xi\cdot P$ is not bijective on $\Gamma$: take a vector orthogonal to the difference of two distinct points. For each nonzero scalar $a$,
\[
 \sum_{P\in\Gamma}\zeta_p^{a\,\xi\cdot P}\ne0,
\]
where $\zeta_p$ is a primitive complex $p$th root of unity. Indeed, a zero would make the polynomial of multiplicities of the residues a multiple of $1+X+\cdots+X^{p-1}$, which is irreducible by the Eisenstein criterion after $X\mapsto X+1$. Its $p$ coefficients would therefore all equal one, a contradiction. A bijection would make the product of these nonzero sums for $a=\varphi(v_i)$ equal to the sum over $(U,W)\in V\times V$ of $\zeta_p^{\xi_1\varphi(U)+\xi_2\varphi(W)}$, which is zero by the finite geometric series. This excludes equality.

For the single row, group the zero blocks into two nonempty zero-sum sets, and split each into one active index and the remainder. This gives the contraction $(a,-a,b,-b)$ of rank one with $a,b\ne0$. Inactive columns, if present, may be assigned to any block.
\end{proof}

The theorem goes beyond the Sidon obstruction of Lemma~\ref{res:E1:1}. For instance, $(1,-1,2,-2)$ has only the canonical pairs, yet it is ruled out at every sufficiently large prime.

\subsection{Relations among pairs}\label{aux:E4}

We now consider opposite pairs of columns whose directions satisfy a single rational relation. Its coefficients determine the answer, and we use them both to choose the digits of a free set and to control the positions missed by the shifted permutation graph.

Let $A=(v_1,-v_1,v_2,-v_2,v_3,-v_3)$ have integer columns, rational rank two, and every two $v_i$ independent over $\mathbb Q$. Assume the integer zero-sum column subsets are precisely the unions of whole pairs. Fix a nonzero integer relation $\sum_i\lambda_iv_i=0$ with the $|\lambda_i|$ pairwise distinct. Each $\lambda_i$ is nonzero by pairwise independence. A permutation graph $\Gamma\subset\mathbb F_p^2$ is \emph{free} if every solution of $A$ in both coordinates on $\Gamma$ is constant within each opposite pair. By the zero-sum subset hypothesis, this constancy is equivalent to zero integer column sum on every equality block. Values in different pairs need not agree.

\begin{lemma}\label{res:E4:1}
Let $0<a<b<c$ be integers with $\gcd(a,b,c)=1$, and put $B=c(c-1)+1$. If integers $d_1,d_2,d_3$ satisfy $|d_i|\le c-1$ and
\[
 cd_1-ad_3\equiv cd_2-bd_3\equiv0\pmod B,
\]
then all three are zero.
\end{lemma}

\begin{proof}
Negating all three if needed, take $d_3\ge0$. For $(w,t)=(d_1,a)$ or $(d_2,b)$ we have
\[
 -2B<-(2c-1)(c-1)\le cw-td_3\le c(c-1)=B-1.
\]
Thus each defect is either $0$ or $-B$. If one is $-B$, then reducing it modulo $c$ gives $td_3\equiv1\pmod c$, since $B\equiv1\pmod c$. In particular, $d_3$ is invertible modulo $c$. With $t'$ the other coefficient, a zero second defect would give $t'\equiv0\pmod c$, whereas a second defect of $-B$ would give $t'\equiv t\pmod c$. Neither is possible for distinct $a,b$ in $[1,c-1]$.

Consequently both integer defects vanish, so $c\mid ad_3$ and $c\mid bd_3$. Since an integer linear combination of $a,b,c$ is $1$, we get $c\mid d_3$. Its size forces $d_3=0$, and the two equations then give $d_1=d_2=0$.
\end{proof}

\begin{lemma}\label{res:E4:2}
Under the hypotheses of Lemma~\ref{res:E4:1}, let $S=\{0,\ldots,c-1\}$ and for $h\ge1$ let
\[
 T_h=\Bigl\{\sum_{q=0}^{h-1}s_qB^q:s_q\in S\Bigr\}.
\]
If three ordered differences of elements of $T_h$ form a vector in $\mathbb Q(a,b,c)$, the line of rational multiples of $(a,b,c)$, then all three differences vanish. For the three-pair matrix $A$ above this gives
\[
 \alpha(A)\coloneqq\limsup_{m\to\infty}\frac{\log r_A(m)}{\log m}\ \ge\ \frac{\log c}{\log B}>\frac12,
\]
where $r_A(m)$ is the maximum size of an integer free set for $A$ in $\{0,\ldots,m-1\}$.
\end{lemma}

\begin{proof}
Denote the three differences by $d_1,d_2,d_3$. Membership in the line means exactly the two integer equations $cd_1-ad_3=cd_2-bd_3=0$. Reduce these equations modulo $B$ and take the differences of the lowest digits of the six numbers. These differences have magnitude at most $c-1$, so Lemma~\ref{res:E4:1} forces equality of the two lowest digits in each pair. Subtract the lowest digit from each number and divide by $B$. The resulting differences are $d_i/B$, and they still satisfy the two integer equations. Iterating through all $h$ digits proves the first claim.

For an integer solution of $A$, the differences $x_{i,+}-x_{i,-}$ lie in the rational kernel of $(v_1,v_2,v_3)$, which has dimension one and is spanned by $\lambda$. Reorder the three differences by increasing $|\lambda_i|$ and reverse the order of subtraction in those with $\lambda_i<0$. The resulting vector lies in the line of the first claim, so $T_h$ is free for $A$. Only the equivalence of the systems over the rationals is used here.

Since $c\ge3$ and $c\le B<c^2$, distinct digit strings represent distinct integers in $\{0,\ldots,B^h-1\}$, and $r_A(B^h)\ge c^h$. The claimed bound follows along this subsequence.
\end{proof}

\begin{corollary}\label{res:E4:4}
Let $A'=(w_1,-w_1,\ldots,w_s,-w_s)$ have integer columns, with integer zero-sum subsets exactly the unions of the displayed pairs. Suppose $(w_1,\ldots,w_s)$ has rational rank $s-1$ and fix a nonzero integral relation $\mu$. Then exact good permutations exist at unbounded primes if and only if the nonzero $|\mu_i|$ take at least three distinct values. In that case polynomial-window good permutations exist at all sufficiently large cyclic orders.
\end{corollary}

\begin{proof}
Suppose there are three such values. Select one index of each of three different magnitudes, sort the selected magnitudes and divide by their greatest common divisor to obtain $a,b,c$ as in Lemma~\ref{res:E4:1}. In an integer solution all $s$ differences are a common rational multiple of $\mu$ by the rank assumption. On the selected three, reversing subtraction for negative coefficients gives a vector in the line of Lemma~\ref{res:E4:2}. On $T_h$ these three differences vanish, so the common multiple is zero. Thus $T_h$ is free for $A'$ and the same exponent bound holds. The family $\{A'\}$ is integral, invariant by cancellation within pairs, and its canonical blocks are the pairs, so Theorem~\ref{th:10a} proves the positive conclusion.

For each occurring positive magnitude $\sigma$ set $W_\sigma=\sum_{|\mu_i|=\sigma}\operatorname{sgn}(\mu_i)w_i$. This sum selects one column from each of a nonempty set of pairs and no others, so it is nonzero by the zero-sum subset hypothesis. Since $\sum_\sigma\sigma W_\sigma=0$, a single magnitude is impossible. With exactly two magnitudes $\sigma,\tau$, contract the columns selected for $W_\sigma$ and $W_\tau$ and their respective opposites into four parts, adding both columns of every zero-coefficient pair to the first part. The resulting columns $W_\sigma,-W_\sigma,W_\tau,-W_\tau$ form two nonzero opposite pairs of rational rank one. Theorem~\ref{res:E1:9} applies with $2=2\cdot1$ and proves the negative conclusion.
\end{proof}

For the three-pair matrix $A$, primes $p$ not dividing any $\lambda_i$, $V=\mathbb F_p^2$ and a permutation graph $\Gamma\subset V$, put
\[
 D_i=\lambda_i^{-1}(\Gamma-\Gamma),\qquad U_i=\Gamma+\lambda_i(D_j\cap D_k),\qquad\{i,j,k\}=\{1,2,3\},
\]
and let $K=\max_i\|v_i\|_\infty\ge1$. For each $i$ we consider the covering condition $U_i=V$. A window permutation produces a translate of its graph that misses all three sets.

\begin{lemma}\label{res:E4:3}
Let $p\nmid\lambda_1\lambda_2\lambda_3$. Suppose a permutation $f$ of $\mathbb F_p$ is $E$-good for $A$, that is, for any six inputs $x$, if every entry of $Ax$ and $Af(x)$ has an integer representative in $[-E,E]$, the inputs are constant within each pair. Let $t=\lfloor E/K\rfloor<p$, with $E\ge0$. Then its graph $\Gamma$ is free, and for any nonzero $u\in V$ with both coordinates represented in $[-t,t]$,
\[
 (\Gamma+u)\cap\bigcup_{i=1}^3U_i=\varnothing.
\]
In particular, the complement of the union has size at least $p((t+1)^2-1)$.
\end{lemma}

\begin{proof}
Exact solutions satisfy the window hypothesis, and equality of graph inputs implies equality of graph points. This proves freeness. Suppose for some $i$ there were a representation
\[
 M=X_0+u=X+\lambda_iH,\qquad X_0,X\in\Gamma,\quad H\in D_j\cap D_k.
\]
For each $\ell\in\{j,k\}$ choose an ordered pair in $\Gamma$ with difference $\lambda_\ell H$, and use $(M,X)$ as the $i$th pair. The resulting tuple satisfies $A$ in both coordinates, since its vector defect is $(\sum_{\ell=1}^3\lambda_\ell v_\ell)H^{\mathsf T}=0$. Replace only the positive entry $M$ by $X_0$. Now all entries lie in $\Gamma$, and the defect becomes $-v_iu^{\mathsf T}$, whose entries have both coordinates represented in $[-Kt,Kt]\subseteq[-E,E]$. Goodness forces equality within all pairs. Hence $\lambda_jH=0$, so $H=0$, and also $X_0=X$. The representation then gives $u=0$, a contradiction.

For the count, take shifts $w\in\{0,\ldots,t\}^2$ reduced modulo $p$. The translates $\Gamma+w$ are pairwise disjoint, since an intersection for distinct shifts would make the translate by their nonzero difference meet $\Gamma$, which is contained in each $U_i$ because $0\in D_j\cap D_k$. This contradicts the assertion just proved for differences in $[-t,t]^2$. Each nonzero shift gives $p$ missing points.
\end{proof}

\begin{theorem}\label{res:E4:main}
For every sufficiently large prime $p$ there is a free permutation graph $\Gamma$ with
\[
 \bigl(\Gamma+(0,1)\bigr)\cap(U_1\cup U_2\cup U_3)=\varnothing.
\]
In fact, let $a<b<c$ be the three absolute relation coefficients after dividing by their greatest common divisor, and put $B=c(c-1)+1$. For each fixed
\[
 0<\delta<\frac{\log c}{\log B}-\frac12,
\]
the graph can be chosen with at least $p^{1+2\delta}/(4K^2)$ points missing from the union.
\end{theorem}

\begin{proof}
The singleton family $\{A\}$ is finite, nonempty and integral, $A\mathbf1=0$ by cancellation within pairs, and its canonical blocks are the pairs. By Lemma~\ref{res:E4:2} every $\delta$ in the theorem satisfies $\delta<\alpha(A)-1/2$, so Theorem~\ref{th:10a} gives $\lfloor n^\delta\rfloor$-good permutations of $C_n$ at all sufficiently large orders.

Take $n=p$ sufficiently large, omitting the finitely many primes dividing some $\lambda_i$, some $\lambda_i\pm\lambda_j$ with $i\ne j$, or a chosen nonzero two-row minor for some pair of directions. Put $E\coloneqq\lfloor p^\delta\rfloor$. Since $\delta<1/2$ and $K$ is fixed, for sufficiently large $p$ we have
\[
 1\le\frac{p^\delta}{2K}\le t=\Bigl\lfloor\frac{\lfloor p^\delta\rfloor}{K}\Bigr\rfloor=\Bigl\lfloor\frac{p^\delta}{K}\Bigr\rfloor<p.
\]
Lemma~\ref{res:E4:3} gives the asserted translate with $u=(0,1)$, and at least $pt^2\ge p^{1+2\delta}/(4K^2)$ common missing points.
\end{proof}

\subsection{Distance from a fixed power}\label{part:E1:6}

We show that a permutation destroying a positive weighted average with at least three summands disagrees with every translate and rescaling of a fixed power map on a positive proportion of inputs. Rational points on a plane curve give nonconstant solutions whose coordinatewise powers are again solutions. The curve is absolutely irreducible by a special case of B\'ezout's theorem.

\begin{lemma}\label{res:E1:10}
Over an algebraically closed field suppose two relatively prime projective plane forms of positive degrees $e_1,e_2$ meet in a finite set, and at each meeting point their product has a lowest-degree local homogeneous part which is a product of distinct linear forms. If their respective orders there are $m_P,n_P$, then $e_1e_2=\sum_Pm_Pn_P$.
\end{lemma}

\begin{proof}
Choose the line at infinity avoiding the meetings, and the vertical direction at infinity off both curves, off all tangent lines at meetings and off all lines joining two meetings. These are finitely many restrictions over an infinite field. Make the two affine polynomials monic in $y$ by constant rescaling. Their resultant in $y$ is a polynomial in $x$ of degree $e_1e_2$. Indeed, substituting $y=xz$ and dividing the forms by $x^{e_1},x^{e_2}$ divides the resultant by $x^{e_1e_2}$, and the limiting resultant at $1/x=0$ is nonzero because the top parts have no common point at infinity. These facts follow from the product formula for the resultant of monic polynomials, the product of the differences between each root of the first polynomial and each root of the second, which is polynomial in the coefficients by separate symmetry. Its zeros are exactly the projected meetings.

At a meeting translated to the origin, substitute $y=xz$ in the first form and divide by $x^{m_P}$. At $x=0$ the $m_P$ finite tangent slopes are distinct simple roots. Each lifts to a formal series $z(x)$, determining the next coefficient recursively by the nonzero derivative in $z$. Thus the first monic polynomial has $m_P$ factors $y-xz(x)$ over the power series ring, and division leaves a monic factor not vanishing at $(0,0)$, because the order of its original specialization at $x=0$ in $y$ was exactly $m_P$. The same holds for the second form. Each pair of lifted roots from the two sides differs to order exactly one, by the distinct slopes. All remaining resultant factors are units, since the only common specialized root is $0$. The order is therefore $m_Pn_P$.
\end{proof}

\begin{lemma}\label{res:E1:11}
Fix $a,b,c>0$ integral, $S=a+b+c$, and $A=(a,b,c,-S)$. On the projective plane $\sum_iA_iX_i=0$ in $\mathbb P^3$, consider
\[
 F=\sum_iA_iX_i^d\quad(d\ge3),\qquad\text{or}\qquad F=\sum_iA_i\prod_{j\ne i}X_j^d\quad(d\ge1).
\]
For each choice and fixed $d$, over all sufficiently large prime fields this is a reduced absolutely irreducible plane curve of degree $D=d$ or $3d$, respectively.
\end{lemma}

\begin{proof}
Work over the algebraic closure, excluding primes dividing $2abcS$ and taking $p>d+1$. On the open set of nonzero coordinates one can use $\sum_iA_iX_i^k$ with $k=d$ or $-d$, since the cleared denominator is a unit. At a singular point the gradient is proportional to $A$, so the $X_i^{k-1}$ are all equal. Normalize $X_4=1$. For $M=|k-1|$, the only solution of
\[
 a\xi_1+b\xi_2+c\xi_3=S,\qquad\xi_i^M=1
\]
is $(1,1,1)$ for all sufficiently large $p$. Over $\mathbb C$ this follows by taking real parts. The product of $a\xi_1+b\xi_2+c\xi_3-S$ over all triples of $M$th roots of unity other than $(1,1,1)$ is a nonzero integer, since it is invariant under permuting the roots other than $1$ and hence integral by symmetric polynomials in the roots of $(T^M-1)/(T-1)$. The same product reduces correctly for $p\nmid M$, and we omit its prime divisors. At the diagonal point put $X_i=1+z_i$ for $i\le3$ with $az_1+bz_2+cz_3=0$. Up to the nonzero scalar $k(k-1)/2$, before clearing denominators, the tangent quadratic is
\[
 az_1^2+bz_2^2+(az_1+bz_2)^2/c,
\]
whose determinant is $abS/c\ne0$. This is an ordinary double point, and in particular the equation is not identically zero.

For $k=d$ no point with a zero coordinate is singular, since equality of the $(d-1)$st powers would force all coordinates to vanish. For $k=-d$ the boundary consists exactly of the six points $P_{ij}$ with $X_i=X_j=0$, three zeros being impossible. In a local affine chart the vanishing coordinates are local parameters, and the lowest part is a nonzero scalar times $A_iX_j^d+A_jX_i^d$, with $d$ distinct tangent lines, neither coordinate axis among them. Thus the singular locus is finite in either case. A repeated component would consist of singular points. This is impossible, since a plane component of positive degree over an algebraically closed field has infinitely many points: project to a line from a center off the component, so that every fiber line meets it.

Suppose there is a splitting into two factors of degrees $e$ and $D-e$. They meet only at singular points, where the product has distinct tangents. For positive $k$ Lemma~\ref{res:E1:10} gives $e(D-e)\le1$, impossible for $D\ge3$. For negative $k$ let $m_{ij}$ be the order of the first factor at $P_{ij}$, zero if it does not pass through $P_{ij}$. On each line $X_i=0$ its restriction is nonzero and vanishes to order exactly $m_{ij}$ at $P_{ij}$, since that line is not tangent. Hence $\sum_{j\ne i}m_{ij}=e$ and $\sum_{i<j}m_{ij}=2e$. By Lemma~\ref{res:E1:10} and the bound of one at the diagonal,
\[
 e(3d-e)\le1+\sum_{i<j}m_{ij}(d-m_{ij})\le1+2de-(2e)^2/6=1+\tfrac23e(3d-e).
\]
Thus $e(3d-e)\le3$, impossible for $d\ge2$ since $3d-1\ge5$. For $d=1$ all six boundary points are smooth, so Lemma~\ref{res:E1:10} instead gives $e(3-e)\le1$, again impossible.
\end{proof}

\begin{theorem}\label{res:E1:12}
Fix any positive weighted average with at least three summands and any integer $k\ne0$. For every sufficiently large prime $p$, an exact avoiding permutation of $\mathbb F_p$ differs at at least $(p-1)/4$ inputs from any function of the form
\[
 x\longmapsto u+v(x-t)^k\quad(x\ne t),\qquad v\ne0,
\]
regardless of the value at $t$. The lower bound counts disagreements off $t$.
\end{theorem}

\begin{proof}
Partition the summands into three nonempty groups of total weights $a,b,c$, and make the inputs equal within each group. This contracts the row to $A\coloneqq(a,b,c,-a-b-c)$, and nonconstant solutions of the contraction lift to nontrivial solutions of the original row. For $k=2$ the template takes equal values at $t+x$ and $t-x$ for each $x\ne0$, so an injection agrees with it on at most one input of each of these $(p-1)/2$ pairs. In the remaining cases we find $z\in\mathbb F_p^4$ with nonzero entries, not constant, such that $Az=0$ and $Az^k=0$, where $z^k$ is taken coordinatewise. For $k=1$ take $z=(1+b\lambda,1-a\lambda,1,1)$ with $\lambda\ne0$ avoiding the two values that make a coordinate vanish.

For $k\ge3$ or $k\le-1$, consider the curve $Az^k=0$ in the plane $Az=0$, clearing denominators when $k<0$. By Lemma~\ref{res:E1:11}, for all sufficiently large $p$ it is a reduced, geometrically irreducible plane curve defined over $\mathbb F_p$, of degree $D=k$ or $3|k|$. We use the estimate of Aubry and Perret~\cite[Proposition~2.3 and Corollary~2.4]{AP}: for a reduced geometrically irreducible projective curve over $\mathbb F_p$ with arithmetic genus $\pi$ and normalization genus $g$, the number of rational points differs from $p+1$ by at most $2g\sqrt p+\pi-g\le2\pi\sqrt p$. For one homogeneous equation in the plane, the Hilbert polynomial $\binom{m+2}{2}-\binom{m-D+2}{2}=Dm+1-\pi$ gives $\pi=(D-1)(D-2)/2$. None of the four coordinate lines is a component, so at most $4D$ points have a zero coordinate. Deleting also the constant point leaves at least
\[
 p+1-(D-1)(D-2)\sqrt p-4D-1>0
\]
points for large $p$, and any representative $z$ of one of them has the required properties.

For each $\lambda\in\mathbb F_p^*$ the tuple $t\mathbf1+\lambda z$ is a nonconstant solution of the contraction with no entry equal to $t$, and its coordinatewise image under the template is $u\mathbf1+v\lambda^kz^k$, again a solution. The permutation must therefore disagree with the template at some entry of each of these $p-1$ tuples. A given input $x\ne t$ occurs in at most four of them, since in each position the equation $t+\lambda z_i=x$ determines $\lambda$. Hence there are at least $(p-1)/4$ disagreements.
\end{proof}

The results of this section combine into the following statement for weighted averages.

\begin{proposition}\label{th:10}
Fix positive integers $a_1,\ldots,a_s$ with $s\ge3$. For all sufficiently large $n$ there is a permutation of $C_n$ such that the equation
\[
  \sum_{i=1}^s a_i x_i=\Bigl(\sum_{i=1}^s a_i\Bigr)w
\]
holds both before and after applying the permutation only if $x_1=\cdots=x_s=w$.

Fix any nonzero integer $k$. For every sufficiently large prime $p$, every such permutation $f$ of $\mathbb F_p$ satisfies
\[
 \#\{x\ne t:f(x)\ne u+v(x-t)^k\}\ge (p-1)/4
\]
for all $u,t\in\mathbb F_p$ and $v\in\mathbb F_p^*$.
\end{proposition}

\begin{proof}
The coefficients of the row sum to zero, but no nonempty proper subset of them does, because cancelling the negative coefficient requires all the positive ones. A tuple is therefore trivial for the row only if it is constant. By Corollary~\ref{res:E1:7} the row satisfies the hypothesis of Theorem~\ref{res:E1:6}, which gives $E$-good permutations of $C_n$ for all large $n$ with $E=\lfloor\sqrt n\exp(-C\sqrt{\log n})\rfloor$, where $C$ depends only on the $\ell^1$ norm of the row. These permutations are exactly avoiding, which proves the first assertion. The second assertion is Theorem~\ref{res:E1:12}.
\end{proof}

The equation $x+y+z=3w$ has four nonzero coefficients, and the case $a_1=a_2=a_3=1$ of Proposition~\ref{th:10} gives a permutation destroying all its nontrivial solutions at every sufficiently large order. This answers the necessity question of Hegarty and Martinsson~\cite[Question~4.2]{HM} in the negative.

\section{Enumeration on cycles and intervals}\label{sec:72}

We show that the proportion of AP-destroying permutations of $C_n$, and of an integer interval of length $n$, lies between $e^{-(1/2+o(1))n}$ and $e^{-bn}$. For an ordered triple $x$, with repetitions allowed, write
\[
 D(x)\coloneqq x_1-2x_2+x_3,\qquad |z|_n\coloneqq\min_{j\in\mathbb Z}|z-jn|.
\]
For nonnegative integers $s,t$, a permutation $f$ of $C_n$ has \emph{window $(s,t)$} if, for all ordered triples $x$ in $C_n$, with $f$ acting coordinatewise,
\[
 |D(x)|_n\le s,\qquad |D(f(x))|_n\le t
 \quad\Longrightarrow\quad x_1=x_2=x_3.
\]
Denote the number of such permutations by $C_{s,t}(n)$ and set $C(n)\coloneqq C_{0,0}(n)$. All ordered triples are tested, including $(a,c,a)$ with $a\ne c$ at even orders. Write $[n]\coloneqq\{0,\ldots,n-1\}$, and let $M(n)$ be the number of permutations of $[n]$ for which $D(x)=D(f(x))=0$ over the integers implies $x_1=x_2=x_3$. This is also the count on $\{1,\ldots,n\}$. Hegarty and Martinsson~\cite[\S4]{HM} observed that a random permutation of $C_n$ leaves $\Theta(n)$ progressions intact in expectation, and left open whether the resulting heuristic, that $C(n)/n!$ decreases exponentially, can be made rigorous. Hegarty raised the same question for $M(n)/n!$ in~\cite{HT}. Jungi\'c and Sahasrabudhe~\cite[Theorem~10(3)]{JS} proved that $C(p)/p!\to0$ for primes $p$, and their second-moment argument gives $C(p)/p!=O(1/p)$.

A window allows independent changes on both sides of $f$. Let $u,v$ be permutations moving each residue by at most $s/4$ and $t/4$, respectively. If $x$ is an AP and $v\circ f\circ u$ maps it to an AP, then
\[
 |D(u(x))|_n\le s,\qquad |D(f(u(x)))|_n\le t,
\]
because the absolute coefficients of $D$ sum to four. Thus $u(x)$ is constant, and so is $x$. By Hegarty and Martinsson~\cite[Theorem~1.1(ii)]{HM}, every fixed window is available at all sufficiently large orders. The window $(4,0)$ therefore gives a cube of dimension $\lfloor n/2\rfloor$ by disjoint adjacent swaps. More generally, the window $(4(h-1),0)$ allows all permutations within each full block of $h$ consecutive inputs. Hence $C(n)\ge(h!)^{\lfloor n/h\rfloor}$ eventually for every fixed $h\ge2$, and $C(n)^{1/n}\to\infty$.

Growing windows give larger counts. By Corollary~\ref{res:E1:7} and Theorem~\ref{res:E1:6}, applied to the AP row, every sufficiently large order admits a permutation $f$ with window $(E,E)$, where $E=\lfloor\sqrt n\exp(-C\sqrt{\log n})\rfloor$. Let $h$ be the largest even integer at most $1+E/4$. In each full input block of size $h$, choose a perfect matching and transpose the matched pairs. Every submatching works as well. The full matchings give
\[
 ((h-1)!!)^{\lfloor n/h\rfloor}=n^{(1/4-o(1))n}
\]
distinct permutations, all at Hamming distance $h\lfloor n/h\rfloor$ from $f$.

For a larger count, permute the full blocks internally on both sides. The product of an input block and an output block contains at most one point of the graph of $f$, even for short remainder blocks, since two such points with inputs $x\ne y$ would give the triple $(x,x,y)$ with both defects at most $h-1$. The occupied block pairs therefore do not change, and matching the old and new points in each occupied pair recovers both coordinate permutations. Hence
\[
 C(n)\ge(h!)^{2\lfloor n/h\rfloor}\ge n!\exp\bigl(-O(n\sqrt{\log n})\bigr).
\]
Both estimates follow from $\log h=\tfrac12\log n-O(\sqrt{\log n})$, $\log h!=h\log h-h+O(\log h)$ (integrate $\log x$ between successive integers) and $(h-1)!!=h!/(2^{h/2}(h/2)!)$.

Disjoint swaps at a fixed initial permutation cannot reach the exponential scale. They give at most
\[
 \sum_{2j\le n}\binom n{2j}(2j-1)!!\le 2^n n^{n/2}
\]
outputs, by counting all involutions including the identity. By the factorial estimate this is smaller than the lower bound in the following theorem, where the underlying permutation varies. The theorem contains Theorem~\ref{h:counts}.

\begin{theorem}\label{th:10b}
For absolute constants $B,b>0$ and all sufficiently large integers $n$, without any restriction on the prime factors of $n$,
\[
 e^{-Bn}\le\frac{C(n)}{n!}\le\frac{M(n)}{n!}\le e^{-bn}.
\]
The upper bound holds for $n\ge1024$ with $b=1/(32\cdot512^2)$. The lower bound admits the following two refinements.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $\mathcal R$ be a fixed finite nonempty family of primitive integer triples with nonzero entries and sum zero. Assume it is closed under permutations of the slots up to overall sign, with one representative per sign class. Put $d\coloneqq|\mathcal R|$. Let $N_{\mathcal R}(n)$ count the permutations of $C_n$ for which, for every $c\in\mathcal R$,
\[
 c\cdot x=c\cdot f(x)=0\quad\Longrightarrow\quad x_1=x_2=x_3,
\]
using the same row in both equations. Then
\[
 \liminf_{n\to\infty}\frac1n\log\frac{N_{\mathcal R}(n)}{n!}\ge-\frac d6.
\]
For the AP row and its reorderings $d=3$, so the lower rate is at least $-1/2$ for both $C(n)$ and $M(n)$.
\item For absolute constants $A,K>0$ and $w\coloneqq\max(s,t)$,
\[
 \frac{C_{s,t}(n)}{n!}\ge\exp\bigl(-An\log(w+2)\bigr)
 \qquad\bigl(n\ge K(2w+1)^{12}\bigr).
\]
Thus the two-sided exponential scale holds for each fixed window, with constants allowed to depend on the window.
\end{enumerate}
\end{theorem}

For part~\textup{(i)} we stop a random greedy matching a fixed fraction short of a permutation, so that all estimates hold on a compact time interval, and complete it by splits. These final steps have linearly many choices each and can be undone once the unmatched rows and columns are known. The upper bound tests only progressions in a short initial interval, which keeps the cost of injectivity out of the exponent. For part~\textup{(ii)} each input block sends points to $R$ output blocks while every surviving triple is confined to one block pair, and a random choice of which points use which pair makes the constraints sparse.

\subsection{Matchings and local incidences}\label{aux:E2}\label{part:E2:1}

We represent compatible choices of images as a matching and record the incidence bounds needed later.

\begin{theorem}\label{res:E2:1}
Let $\mathcal R$, $d$ and $N_{\mathcal R}(n)$ be as in Theorem~\textup{\ref{th:10b}(i)}. Then
\begin{equation}\label{eq:E2:2}
 \liminf_{n\to\infty}\frac1n\log\frac{N_{\mathcal R}(n)}{n!}\ge -\frac d6.
\end{equation}
For the AP row and its reorderings $d=3$ and $N_{\mathcal R}(n)=C(n)$. There is an absolute $b_1>0$ such that $C(n)/n!\le e^{-b_1n}$ for all sufficiently large $n$. In particular,
\[
 \liminf_{n\to\infty}\frac1n\log\frac{C(n)}{n!}\ge-\frac12,
\]
and $C(n)/n!=\exp(-\Theta(n))$ without any restriction on the prime factors of $n$.
\end{theorem}

Implicit constants in Sections~\ref{aux:E2}--\ref{part:E2:3} may depend on $\mathcal R$. The cells of the board $V=C_n^2$ are input-output pairs, a matching has distinct first and distinct second coordinates, and a line is a row or column of the board. Let $J$ be the least common multiple of all absolute coefficients of the rows in $\mathcal R$, and set
\[
 T(e)\coloneqq\{e'\in V: J(e'-e)=0\}.
\]
These classes have size at most $J^2$. We forbid two distinct matched cells in a class. This handles all nonconstant solutions with a repeated cell, because the coefficient of the cell occurring once annihilates the difference of the two cells. For APs $J=2$, and at even orders the only possible distinct matched mate of $(x,y)$ in its class is $(x+n/2,y+n/2)$, the repeated-endpoint obstruction; at odd orders the class is a singleton.

A \emph{triple} is an unordered three-cell matching admitting an ordering that satisfies a row in $\mathcal R$ as a vector equation in $V$. It is counted once even if several rows are satisfied. Let $L(e,e')$ be the set of third cells in triples through $e,e'$, empty for incompatible or equal cells. For a matching $M$ put
\[
 F_e(M)\coloneqq\bigcup_{g\in M} L(e,g).
\]

\begin{lemma}\label{res:E2:2}
Uniformly in $n$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $|L(e,e')|=O(1)$, $|F_e(M)|=O(n)$, and $F_e(M)$ has $O(1)$ cells on each line.
\item For each $e$ the number of unordered pairs $\{u,v\}$ forming a triple with $e$ is $dn^2/2+O(n)$. Only $O(1)$ such pairs have $v\in T(u)$.
\item If $e'\notin T(e)$, there are $O(1)$ ordered pairs $(u,v)$ for which both $\{e,u,v\}$ and $\{e',u,v\}$ are triples.
\item For fixed $x,y\in C_n$ and $g\in V$, there are $O(1)$ pairs $(u,v)\in C_n^2$ for which $\{(x,v),(u,y),g\}$ is a triple.
\end{enumerate}
\end{lemma}

\begin{proof}
Multiplication by a fixed nonzero integer on $C_n$ has fibers of size at most its absolute value. This bounds the third cell in both coordinates. Prescribing a line of that cell fixes one coordinate of $g$ up to boundedly many possibilities, and $M$ has at most one cell for each such coordinate. This proves~(1). Part~(4) follows by solving in the first coordinate for $u$ and in the second for $v$.

For a fixed row $c_1e+c_2u+c_3v=0$ we have $\gcd(c_2,c_3)=1$, by primitivity and because $c_1=-c_2-c_3$. Thus in each coordinate the map with coefficients $c_2,c_3$ is onto, with exactly $n$ solutions to the prescribed equation. Coincidence of two of the three coordinates on either axis leaves $O(1)$ possibilities on that axis, by the zero row sum and the nonzero remaining coefficient, and hence deletes $O(n)$ ordered pairs. Two different rows have nonproportional last two entries, since otherwise the zero row sums would make the whole rows proportional, and primitive rows are identified up to sign. Their nonzero fixed determinant bounds the common solutions by $O(1)$, because multiplying by the adjugate fixes a nonzero integer multiple of each variable. For identical rows at $e,e'$, common solutions require $c_1(e-e')=0$, which is impossible in~(3). This proves~(3) and justifies summing the $d$ counts at $e$ with an overlap error of $O(1)$. Dividing by two for the order of $u,v$ gives the main term in~(2). Finally, $v\in T(u)$ gives boundedly many differences $v-u$, each fixing $(c_2+c_3)u$ and hence leaving boundedly many choices.
\end{proof}

\subsection{A random greedy matching}\label{part:E2:2}

We show that the main counts in a random greedy matching follow deterministic trajectories. Start with $M_0=\varnothing$. At step $i$ let $A_i$ consist of all cells that can be added to $M_i$ without a line collision, a class collision or a triple. Choose $p$ uniformly in $A_i$ and add it, stopping if no choice exists. Suppressing $i$, the cells removed from $A$ are exactly $A\cap\Omega(p)$, where
\[
 \Omega(p)\coloneqq\{\text{cells on either line through }p\}\cup T(p)\cup F_p(M).
\]
In particular, $e\in\Omega(p)$ if and only if $p\in\Omega(e)$ at a fixed state, and $|\Omega(p)|=O(n)$.

We use the following elementary concentration bound. For a martingale starting at zero with at most $n$ increments bounded in absolute value by $\beta$, the probability of a deviation at least $s$ in absolute value at a prescribed time is at most $2\exp(-s^2/(2n\beta^2))$. Indeed, for a conditionally centered increment, convexity bounds its conditional exponential moment by $\cosh(\lambda\beta)\le e^{\lambda^2\beta^2/2}$, as a comparison of power series shows. Iterate and apply Markov's inequality at $\lambda=s/(n\beta^2)$ for each sign.

\begin{lemma}\label{res:E2:3}
For any fixed $\epsilon_0>0$, stop the process on first reaching $|A|<\epsilon_0 n^2$ or after $n$ choices. With probability $1-o(1)$, at every state up to and including stopping,
\begin{equation}\label{eq:E2:6}
 |F_e(M)\cap F_{e'}(M)|\le n^{1/4}\qquad\text{for all }e'\notin T(e).
\end{equation}
\end{lemma}

\begin{proof}
A specified set of $s$ distinct cells belongs to the stopped matching with probability at most $(1/(\epsilon_0 n))^s$: assign distinct times in at most $n^s$ ways and use the conditional bound $1/(\epsilon_0 n^2)$ successively, taking nonexistent draws as failures. For fixed $e,e'$ as stated, a cell $z$ in the intersection arises from $z\in L(e,g)\cap L(e',g')$ with $g,g'\in M$. The case $g=g'$ accounts for $O(1)$ cells by Lemma~\ref{res:E2:2}(3). For $g\ne g'$, form the fixed simple graph on $V$ joining $g,g'$ whenever such a $z$ exists in either orientation. It has bounded degree, since from $g$ there are boundedly many $z$ and then boundedly many $g'$, by Lemma~\ref{res:E2:2}(1). Each graph edge accounts for $O(1)$ cells $z$. Thus a violation requires the graph induced on the matching to contain $s=\lfloor c n^{1/4}\rfloor$ vertex-disjoint edges for some fixed $c>0$, selected greedily at a loss of at most twice the maximum degree per edge. There are at most $(C n^2)^s/s!$ choices. The probability bound on their $2s$ endpoints gives $(C/\epsilon_0^2)^s/s!$, which is smaller than any inverse polynomial since $s!\ge (s/2)^{\lfloor s/2\rfloor}$. Take a union bound over at most $n^4$ pairs $e,e'$ and use that $F_e(M)$ increases under additions.
\end{proof}

\begin{lemma}\label{res:E2:4}
Fix $0<\delta<1/2$ and put $m=\lfloor(1-\delta)n\rfloor$. With probability $1-o(1)$ the process reaches $m$, and uniformly for $0\le i\le m$, writing $t=i/n$,
\begin{equation}\label{eq:E2:7}
 \begin{aligned}
 |A_i|/n^2 &= q(t)+o(1), & q(t)&=(1-t)^2e^{-dt^2/2},\\
 R_\ell/n &= r(t)+o(1), & r(t)&=q(t)/(1-t),\\
 P_e/n^2 &= \varphi(t)+o(1), & \varphi(t)&=d q(t)^2/2,\\
 H_e/n &= \omega(t)+o(1), & \omega(t)&=dtq(t).
 \end{aligned}
\end{equation}
Here $R_\ell=|A_i\cap\ell|$ is tracked on each unused line $\ell$, $P_e$ counts the unordered pairs in $A_i$ forming a triple with $e$ for every $e\in V$, and $H_e=|F_e(M_i)\cap A_i|$ is tracked whenever $T(e)\cap M_i=\varnothing$, even on used lines.
\end{lemma}

\begin{proof}
Constants in this proof may depend on $\delta$. Write $\theta_i$ for the largest absolute error of the normalized variables $R_\ell,P_e,H_e$ in their stated ranges. Since there are $n-i$ unused rows and all open cells lie on them,
\[
 \bigl||A_i|/n^2-q(t)\bigr|\le (1-t)\theta_i.
\]

Set $\epsilon_0=q(1-\delta)/2$. Stop at $m$, at the first failure of~\eqref{eq:E2:6}, or at the first time with $|A|<\epsilon_0 n^2$. Until stopping, all drift estimates below hold conditionally on the current history. A line variable retires on selection in its line, and an $H_e$ variable retires on selection in $T(e)$. A variable has zero increment on its retiring step and thereafter, and everything is frozen after global stopping. The estimates refer to steps starting with the variable active.

For $e\in A$, both its lines and its class are unused. Since $F_e(M)$ avoids those two lines and $|T(e)|=O(1)$, the probability that $e$ is deleted is
\begin{equation}\label{eq:E2:9}
 \frac{|A\cap\Omega(e)|}{|A|}=\frac{2r(t)+\omega(t)}{nq(t)}+O\Bigl(\frac{\theta_i+n^{-1}}n\Bigr)
 =\frac{\lambda(t)}n+O\Bigl(\frac{\theta_i+n^{-1}}n\Bigr),
\end{equation}
where $\lambda(t)\coloneqq 2/(1-t)+dt$. The denominator estimate uses the stopping threshold. For $e$ on a tracked line $\ell$, the deleting choices on $\ell$ itself are excluded from the increment, which subtracts $R_\ell/|A|$ from this probability. Hence
\begin{equation}\label{eq:E2:10}
 \mathbb E_i\Delta R_\ell=-r(t)\bigl(\lambda(t)-1/(1-t)\bigr)+O(\theta_i+n^{-1}).
\end{equation}
On nonretiring steps the absolute change is bounded, by the intersections of the other lines with $\ell$, Lemma~\ref{res:E2:2}(1) and the class bound.

For each pair $e_1,e_2$ counted by $P_e$, the two cells share neither line. If $e_2\notin T(e_1)$ then $|\Omega(e_1)\cap\Omega(e_2)|=O(1+n^{1/4})$: there are only two cross intersections of their lines, the intersections of lines with the sets $F$ are bounded, and \eqref{eq:E2:6} controls the rest. The $O(1)$ exceptional pairs of Lemma~\ref{res:E2:2}(2) have joint deletion probability $O(1/n)$. The total ordinary joint correction is $O(n^2n^{1/4}/n^2)$. Adding \eqref{eq:E2:9} for the two cells and subtracting the joint probabilities gives
\begin{equation}\label{eq:E2:11}
 \mathbb E_i\Delta P_e=-2\lambda(t)\varphi(t)n+O\bigl(n(\theta_i+n^{-3/4})\bigr).
\end{equation}
The absolute change is $O(n)$, since $O(n)$ cells disappear, each in boundedly many pairs for this $e$.

For $H_e$, the loss of old members has expectation $\lambda(t)\omega(t)+O(\theta_i+n^{-1})$ by~\eqref{eq:E2:9}, with an allowance $O(1/n)$ for ignoring retirements, which have probability $O(n^{-2})$ and lose at most $O(n)$. Before exclusions, the potential gains are the $2P_e$ ordered choices $(p,e_1)$ with $p,e_1\in A$ forming a triple with $e$. Excluding $p\in T(e)$ costs $O(1)$ choices and excluding $e_1\in F_e(M)$ costs $O(n)$, by bounded pair degrees. Excluding $e_1\in T(p)$ costs $O(1)$ by Lemma~\ref{res:E2:2}(2), a shared line being impossible. Excluding $e_1\in F_p(M)$ costs $O(n)$, because for each $g\in M$ both $\{e,p,e_1\}$ and $\{g,p,e_1\}$ must be triples, and $g\notin T(e)$ because $H_e$ is active, so Lemma~\ref{res:E2:2}(3) applies. The remaining choices count exactly the new members for each $p$. The gains therefore have expectation $2P_e/|A|+O(1/n)$, and
\begin{equation}\label{eq:E2:12}
 \mathbb E_i\Delta H_e=2\varphi(t)/q(t)-\lambda(t)\omega(t)+O(\theta_i+n^{-1}).
\end{equation}
On nonretiring steps the gain is $O(1)$, while the loss is $O(1+n^{1/4})$ by~\eqref{eq:E2:6} for $e,p$ and Lemma~\ref{res:E2:2}(1) on the lines of $p$. For this bound the variable must retire on the whole class $T(e)$ and not just at $e$.

Now $q'=-\lambda q$, so $r'=-r(\lambda-1/(1-t))$, $\varphi'=-2\lambda\varphi$ and $\omega'=2\varphi/q-\lambda\omega$. Consequently, for every active normalized variable the conditional drift equals the one-step difference of its comparison function up to $O((\theta_i+n^{-3/4})/n)$, by bounded second derivatives on the fixed interval. All normalized centered increments, frozen as specified, are bounded by $C n^{-3/4}$. The concentration bound with $s=n^{-1/8}$, followed by a union bound over $O(n^2)$ variables and $O(n)$ times, gives simultaneous cumulative centered errors at most $n^{-1/8}$ except with probability $o(1)$. Initial errors are $O(1/n)$ by Lemma~\ref{res:E2:2}. Each variable active at a given state has been active throughout the preceding steps. Thus up to and including the stopping state,
\[
 \theta_i\le C' n^{-1/8}+\frac{C'}n\sum_{j<i}\theta_j
 \le C'n^{-1/8}(1+C'/n)^i,
\]
the last inequality by induction. This excludes stopping for small $|A|$ when $n$ is large, and Lemma~\ref{res:E2:3} excludes the other early stopping event with probability $1-o(1)$. This proves~\eqref{eq:E2:7}, with deterministic error bounds $O_\delta(n^{-1/8})$ on the high-probability event.
\end{proof}

\subsection{Completing the matching by splits}\label{part:E2:3}

We complete the greedy matching to a permutation by splitting matched cells, and we bound the multiplicity of the resulting permutations. Call a cell $a$ \emph{safe relative to} $M$ if $T(a)\cap M=\varnothing$ and $a$ forms no triple with two cells of $M$; this test ignores line occupancy. For fixed $x,y\in C_n$ let $S_{xy}(M)$ count the cells $(u,v)\in M$ for which, with $a=(x,v)$ and $b=(u,y)$, we have $u\ne x$, $v\ne y$, both $a$ and $b$ are safe relative to $M$, $b\notin T(a)$, and $L(a,b)\cap M=\varnothing$. If the row $x$ and the column $y$ are unused, then replacing $(u,v)$ by $a,b$ is legal: the resulting set is a matching, and the tests forbid all new class collisions and triples. Neither test needs the deletion of $(u,v)$ to become true.

\begin{lemma}\label{res:E2:5}
There are constants $c_0>0$ and $B_1<\infty$ depending only on $\mathcal R$ such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For any matching, adding one cell while retaining a matching destroys at most $B_1$ previously counted candidates for any fixed $x,y$. Deleting one cell destroys at most one candidate.
\item For every fixed $0<\delta<1/2$, with probability $1-o(1)$ the matching at step $m$ of Lemma~\ref{res:E2:4} exists and $S_{xy}(M_m)\ge c_0 n$ for all $x,y$.
\end{enumerate}
\end{lemma}

\begin{proof}
When $p$ is added, the only newly unsafe cells are in $T(p)\cup F_p(M)$, at most a fixed number $B_0$ per line by Lemma~\ref{res:E2:2}. Each possible $a$ on row $x$ occurs for at most one candidate (distinct $v$), and likewise for $b$ on column $y$. New failures of the test through $p\in L(a,b)$ affect only boundedly many candidates by Lemma~\ref{res:E2:2}(4). This gives $B_1$. Deletion only relaxes the safety and joint tests for the remaining cells.

For~(2) we first bound the rate at which candidates are lost. Condition on a state satisfying the estimates~\eqref{eq:E2:7} with their deterministic error bounds. For a safe $a$, whose class has not been hit, the probability that it becomes unsafe on adding a random open $p$ is at most
\[
 \frac{|T(a)|+H_a}{|A|}\le \frac{dt+o_\delta(1)}{n}.
\]
Here and below $o_\delta(1)$ tends to zero for each fixed $\delta$. This estimate uses $H_a$ on a possibly occupied line. Apply it to both $a$ and $b$ and add $|L(a,b)|/|A|=O_\delta(n^{-2})$. Thus for $n$ sufficiently large depending on $\delta$, the expected loss is at most $\gamma S_{xy}(M)/n$, where $\gamma\coloneqq2d+2$ is independent of $\delta$.

For births we only need the first $\lfloor\alpha n\rfloor$ steps, for a fixed small $\alpha>0$. After $i$ additions at most $B_0i$ cells per line are unsafe. Of the $n^2$ possibilities $p=(u,v)$, at most $2B_0 i n$ have either proposed cross cell unsafe relative to $M_i$. Exclude also the possibilities with $J(u-x)=0$ or $J(v-y)=0$, at a cost of $O(n)$ possibilities. This gives the crosses distinct lines and prevents class collisions among the crosses and $p$. Neither cross forms a triple using $p$, as it shares a line with $p$. The remaining test $L(a,b)\cap M_i=\varnothing$ excludes $O(i)$ choices by Lemma~\ref{res:E2:2}(4). At most $C i n$ cells lie outside $A_i$, since $|\Omega(p)|=O(n)$ at each earlier step with a uniform constant $C$. Thus for a sufficiently small fixed $0<\alpha<1/4$ and all large $n$, at least $n^2/2$ possibilities are open and become candidates on selection, so a birth has conditional probability at least $1/2$ in this initial period.

Write $S_i=S_{xy}(M_i)$ and $l=\lfloor\alpha n\rfloor$. Stop at the first failure of the deterministic error bounds in Lemma~\ref{res:E2:4}, at $m$, or when the open set is empty. Before stopping,
\[
 \mathbb E_i(S_{i+1}-S_i)\ge \tfrac12\mathbf1_{i<l}-\gamma S_i/n.
\]
The centered increments $\xi_{i+1}$ of the stopped process are bounded by $2(B_1+1)$ by~(1). With probability $1-o(1)$ there is no early stop and, simultaneously for all $x,y$, the absolute value of $\sum_{i<m}(1-\gamma/n)^{m-1-i}\xi_{i+1}$ is at most $n^{2/3}$, by the concentration bound applied with deterministic weights in $[0,1]$ and a union bound. Iterating the inequality on that event gives
\[
 S_m\ge \tfrac l2(1-\gamma/n)^n-n^{2/3}\ge c_0 n,
\]
for example with $c_0=\alpha e^{-2\gamma}/8$ for large $n$, using $\log(1-z)\ge-2z$ on $[0,1/2]$. This constant does not depend on $\delta$.
\end{proof}

\begin{lemma}\label{res:E2:6}
Suppose a legal matching of size $m=n-k$ satisfies $S_{xy}\ge c_0 n$ for all $x,y$ and $(1+2B_1)k\le c_0 n/2$. Each such matching admits at least $(c_0 n/2)^k$ completion histories by splits. Among all such initial matchings and histories, each final permutation occurs at most $\binom nk^2$ times.
\end{lemma}

\begin{proof}
Order the unused rows $x_1,\ldots,x_k$ and columns $y_1,\ldots,y_k$ increasingly in the representatives $0,\ldots,n-1$, and at step $j$ split any candidate for $x_j,y_j$; the other unused rows and columns remain unused. By Lemma~\ref{res:E2:5}(1) one split costs at most $1+2B_1$ candidates for any future pair, which proves the branching estimate. Given the two initial unused sets and the final matching, undo the steps in reverse. At step $j$ the cell in row $x_j$ identifies $v$ and the cell in column $y_j$ identifies $u$; they are distinct in every actual history. Remove both and restore $(u,v)$. This recovers the history and the starting matching, even if inserted cells were split again, so only the two unused sets need be guessed.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{res:E2:1}]
To prove~\eqref{eq:E2:2}, fix $\delta>0$ small enough that $\delta<1/2$ and $(1+2B_1)\delta<c_0/2$, and take $n$ sufficiently large. With $m=\lfloor(1-\delta)n\rfloor$ and $k=n-m$, Lemmas~\ref{res:E2:4} and~\ref{res:E2:5} hold jointly with probability $1-o(1)$. Every ordered greedy history on this event has probability $\prod_{i<m}|A_i|^{-1}$, where the per-step relative error is uniformly $o_\delta(1)$ because $q$ is bounded away from zero. Since the event has probability $1-o(1)$, the number of such histories is at least
\[
 e^{-o_\delta(n)}\prod_{i<m} n^2 q(i/n)
 = e^{-o_\delta(n)}\Bigl(\frac{n!}{k!}\Bigr)^2
     \exp\Bigl(-\frac d2\sum_{i<m}(i/n)^2\Bigr).
\]
The sum is at most $n\int_0^1 t^2\,dt=n/3$. At most $m!$ histories yield any one matching. Lemma~\ref{res:E2:6} now gives, with $c=c_0/2$,
\[
 N_{\mathcal R}(n)\ge e^{-dn/6-o_\delta(n)}
 \frac{(n!/k!)^2(cn)^k}{m!\binom nk^2}
 = e^{-dn/6-o_\delta(n)}m!(cn)^k
 \ge e^{-dn/6-o_\delta(n)} n! c^k,
\]
where the last inequality uses $n!/m!\le n^k$. The lower limit at this fixed $\delta$ is at least $-d/6+\delta\log c$. Since $c$ does not depend on $\delta$, letting $\delta\to0$ proves~\eqref{eq:E2:2}, and the case $d=3$ is the lower bound for $C(n)$.
\end{proof}

\subsection{An upper bound on cycles}\label{part:E2:4}

We prove the upper bound in Theorem~\ref{res:E2:1} by a packing argument.

\begin{lemma}\label{res:E2:7}
A uniform random permutation of $C_n$ has probability at most $e^{-b_1n}$ of preserving no ordered AP on three distinct inputs, for an absolute $b_1>0$ and all sufficiently large $n$.
\end{lemma}

\begin{proof}
There are $N_0=n(n-\gcd(2,n))$ ordered input APs with distinct entries, given by a midpoint and a difference not annihilated by two. Each survives with probability $N_0/(n)_3$, where $(n)_3=n(n-1)(n-2)$. Hence their surviving count $X$ has expectation $N_0^2/(n)_3=\Theta(n)$. Let $Y$ be the number of edges of the graph on the surviving ordered APs that joins APs with intersecting input supports. A site lies in $O(n)$ ordered APs, and two specified distinct sites lie together in $O(1)$, by assigning slots and solving for the third, with at most two solutions. Thus the pairs of potential APs meeting in $1,2,3$ sites number $O(n^3),O(n^2),O(n^2)$, respectively. In the first two cases expose the three images of the first AP and all but one of the fresh images of the second. Given that the first survives, the remaining image has at most two acceptable values out of at least $n-4$, so the joint probability is $O(n^{-2})$. For identical supports, which covers reversal and alternative midpoints, use only the bound $O(1/n)$. Thus $\mathbb E Y=O(n)$.

Let $Z$ be the maximum number of surviving APs with pairwise disjoint supports. Ordering the vertices of the graph randomly and retaining the vertices preceding all their neighbors gives an independent set of expected size $\sum_v(1+\deg v)^{-1}\ge X^2/(X+2Y)$ by Cauchy--Schwarz, with value zero for the empty graph. Hence $X\le\sqrt{Z(X+2Y)}$, and another application of Cauchy--Schwarz gives $\mathbb E Z\ge (\mathbb E X)^2/\mathbb E(X+2Y)\ge c_1 n$ for an absolute $c_1>0$ and large $n$. Transposing two images changes $Z$ by at most two: discard from an optimal packing the at most two supports meeting the changed inputs, and argue also in reverse. Reveal the images successively. Transposing labels gives a bijection between the conditional completions at any two possible next images, so the martingale of conditional expectations of $Z$ has increments bounded by two, and the concentration bound in Section~\ref{part:E2:2} gives $\Pr(Z=0)\le 2\exp(-c_1^2 n/8)$. This implies the claim after decreasing the constant.
\end{proof}

A cyclic destroyer has $Z=0$, so Lemma~\ref{res:E2:7} completes the proof of Theorem~\ref{res:E2:1}. The same argument applies on the integer interval, which has $\Theta(n^2)$ ordered APs with distinct entries (take midpoints in the middle half and positive differences at most $n/4-1$).

\subsection{Two conditional probability estimates}\label{aux:E3}\label{part:E3:1}

We bound the probability of an event conditional on the avoidance of other events, from above and from below.

\begin{lemma}\label{res:E3:1}
Let $\mathcal E$ be a finite indexed family of events with a simple graph on the indices, neighbor sets $\Gamma(A)$, and $p_A=\Pr(A)$. Write $F_S=\bigcap_{B\in S}\overline B$. Assume
\begin{equation}\label{eq:E3:4}
 \Pr(A\mid F_S)\le p_A
 \quad\text{for } S\subseteq\mathcal E\setminus(\{A\}\cup\Gamma(A))
 \text{ whenever }\Pr(F_S)>0.
\end{equation}
If $0\le x_A<1$ and $p_A\le x_A\prod_{B\in\Gamma(A)}(1-x_B)$ for every $A$, then all $F_S$ have positive probability, $\Pr(A\mid F_S)\le x_A$ for $A\notin S$, and for $U\subseteq S$,
\begin{equation}\label{eq:E3:5}
 \Pr(F_S)\ge \Pr(F_U)\prod_{B\in S\setminus U}(1-x_B).
\end{equation}
\end{lemma}

\begin{proof}
Induct on $|S|$ for positivity and the conditional upper bound. For $S=\varnothing$ use $p_A\le x_A$. For nonempty $S$, positivity follows by adding its last avoidance to a smaller set. For $A\notin S$ put $T\coloneqq S\setminus\Gamma(A)$. If $T=S$, use \eqref{eq:E3:4}. Otherwise, adding the events of $S\setminus T$ one at a time, the induction hypothesis gives $\Pr(F_S\mid F_T)\ge\prod_{B\in S\setminus T}(1-x_B)$. Consequently
\[
 \Pr(A\mid F_S)\le \frac{\Pr(A\mid F_T)}{\Pr(F_S\mid F_T)}
 \le \frac{p_A}{\prod_{B\in S\setminus T}(1-x_B)}\le x_A.
\]
This finishes the induction, and the same multiplication gives~\eqref{eq:E3:5}.
\end{proof}

\begin{lemma}\label{res:E3:2}
Suppose the events depend on subsets of a family of independent variables and are adjacent exactly for intersecting supports. If the weights satisfy Lemma~\ref{res:E3:1} and $\sum_{B\in\Gamma(A)}x_B\le 1/2$ for every $A$, then for $A\notin S$,
\begin{equation}\label{eq:E3:7}
 \Pr(A\mid F_S)\ge p_A-2\sum_{B\in S\cap\Gamma(A)}\Pr(A\cap B).
\end{equation}
\end{lemma}

\begin{proof}
Disjoint supports give \eqref{eq:E3:4} with equality. Set $T\coloneqq S\setminus\Gamma(A)$. Conditional on $F_T$, the event $A$ has probability $p_A$. Removing the outcomes in which some $B\in S\setminus T$ occurs, and using $\Pr(F_S\mid F_T)\le1$, gives the lower bound $p_A-\sum_{B\in S\setminus T}\Pr(A\cap B\mid F_T)$. For each such $B$ let $U=T\setminus\Gamma(B)$. Every event in $U$ is supported outside both $A$ and $B$. Thus
\[
 \Pr(A\cap B\mid F_T)\le \Pr(A\cap B)\frac{\Pr(F_U)}{\Pr(F_T)}
 \le 2\Pr(A\cap B),
\]
since \eqref{eq:E3:5} bounds the inverse ratio below by $\prod_{H\in T\setminus U}(1-x_H)\ge 1-\sum_{H\in\Gamma(B)}x_H\ge1/2$.
\end{proof}

\subsection{An upper bound on intervals}\label{part:E3:2}

We prove the upper bound of Theorem~\ref{th:10b} on the interval, where fewer triples are excluded than on the cycle.

\begin{lemma}\label{res:E3:3}
For $n\ge1024$, $M(n)/n!\le e^{-bn}$ with $b=1/(32\cdot512^2)$.
\end{lemma}

\begin{proof}
Put $m\coloneqq \lfloor n/256\rfloor$ and take independent uniform $Z_i\in[n]$ for $i\in[m]$. Consider the collision events $Z_i=Z_j$ for $i<j$, and the triple events $Z_i-2Z_j+Z_k=0$ over the integers for $i<j<k$ in $[m]$ with $i+k=2j$. A collision has probability $1/n$. A triple event has probability between $1/(2n)$ and $1/n$: the endpoints have equal parity with probability $(\lceil n/2\rceil^2+\lfloor n/2\rfloor^2)/n^2\ge1/2$, and then the required middle value is unique in $[n]$. Distinct events have distinct supports, since an increasing input progression has a unique midpoint. For two events, choose a variable belonging to just one of them. Given all other variables, which determine the other event, its equation has at most one solution, even for the middle variable, because the test is over the integers. Hence the joint probability is at most $1/n^2$.

At most $m$ collision events and $3m$ triple events involve a given position, as one sees by fixing its slot and, for triples, the positive step. Thus the support graph has degree at most $12m$. With $x_A=2/n$, the neighbor weight sums are at most $24m/n\le 1/2$, so each neighbor product is at least $1/2$ and Lemmas~\ref{res:E3:1} and~\ref{res:E3:2} apply. By~\eqref{eq:E3:7}, every triple event $A$, conditional on the avoidance of any set of other events, has probability at least
\[
 \frac1{2n}-\frac{24m}{n^2}\ge\frac1{4n}.
\]
Condition first on the avoidance of all collisions. This gives exactly the restriction of a uniform permutation, since every injection has $(n-m)!$ extensions. Then require the avoidance of the triple events in succession, retaining the collision conditions. There are
\[
 \sum_{j=1}^{\lfloor(m-1)/2\rfloor}(m-2j)=\bigl\lfloor(m-1)^2/4\bigr\rfloor\ge \frac{m(m-2)}4\ge \frac{m^2}8
\]
such events, as $m\ge4$. Interval destroyers avoid them all, so
\[
 \frac{M(n)}{n!}\le \Bigl(1-\frac1{4n}\Bigr)^{m^2/8}\le\exp\Bigl(-\frac{m^2}{32n}\Bigr)\le e^{-n/(32\cdot512^2)},
\]
using $m\ge n/512$. Only triples of distinct inputs were tested.
\end{proof}

\subsection{A regular block support}\label{part:E3:3}

We inflate a window permutation on block indices to an $R$-regular bipartite graph of allowed block pairs.

\begin{lemma}\label{res:E3:4}
There is an absolute integer $m_*\ge25^3$ such that for every integer $R\ge2$, putting $m=m_*R^6$, there is a simple $R$-regular bipartite graph on two copies of $C_m$, containing a specified perfect matching, with the following property for any three edges $(i_\nu,j_\nu)$, repetitions allowed:
\begin{equation}\label{eq:E3:11}
 |D(i)|_m,\ |D(j)|_m\le5\quad\Longrightarrow\quad
 (i_1,j_1)=(i_2,j_2)=(i_3,j_3).
\end{equation}
\end{lemma}

\begin{proof}
Apply Theorem~\ref{res:E1:6} to the single invariant row $(1,-2,1)$, whose only nonempty zero subsum is the whole row, so that triviality means constancy. Its equal-norm hypothesis holds: for $v_2=(v_1+v_3)/2$ the identity $\|v_1-v_3\|^2=2\|v_1\|^2+2\|v_3\|^2-4\|v_2\|^2$ gives $v_1=v_3$ under equal norms. The available window $\lfloor\sqrt m\exp(-C\sqrt{\log m})\rfloor$ is at least $m^{1/3}$ for all sufficiently large $m$, since $m^{1/6}\exp(-C\sqrt{\log m})\to\infty$. Fix $m_*$ so that this holds and Theorem~\ref{res:E1:6} applies for every $m\ge m_*$. Let $\pi$ be the resulting window destroyer at $m=m_*R^6$.

Put $\tau\coloneqq \lceil\log_2 R\rceil$. Choose $R$ different shifts, including zero, from
\[
 \Bigl\{6\sum_{j=0}^{\tau-1}\epsilon_j3^j:\epsilon_j\in\{0,1\}\Bigr\}\subseteq[0,H],\qquad H=3(3^\tau-1)\le9R^2.
\]
There are $2^\tau$ choices, and $5+2H\le25R^2\le m^{1/3}<m$. For shifts $g_1,g_2,g_3$ with $|D(g)|_m\le5$ we have $|D(g)|\le5$ as integers, since $|D(g)|\le2H<m-5$. Divisibility by six then gives $D(g)=0$. After division by six, the endpoint sum and twice the midpoint both have carry-free ternary expansions. In every digit the two endpoint bits must therefore equal the middle bit, so the shifts coincide.

Take all edges $(i,\pi(i)+g)$ modulo $m$ for the chosen shifts. They form $R$ disjoint perfect matchings, with the zero shift distinguished. Under the hypotheses of~\eqref{eq:E3:11}, $|D(\pi(i))|_m\le5+2H\le m^{1/3}$, so all $i_\nu$ coincide. Then $|D(g)|_m=|D(j)|_m\le5$, which forces equal shifts.
\end{proof}

\begin{lemma}\label{res:E3:5}
Let $w\ge0$ be integral, $W=2w+1$, $R=400W$, and $m=m_*R^6$ as in Lemma~\ref{res:E3:4}. For $n\ge4m^2$ write $n=mk+\ell$ with $0\le\ell<m$. There are partitions of the two copies of $[n]$ into intervals $I_i,I'_j$ indexed in order by $[m]$, of lengths $k$ or $k+1$, and integral capacities $t_e$ on the edges of Lemma~\ref{res:E3:4}, satisfying
\begin{equation}\label{eq:E3:13}
 \lfloor k/R\rfloor\le t_e\le 2k/R,
 \qquad \sum_{e\ni i}t_e=|I_i|,\qquad \sum_{e\ni j}t_e=|I'_j|
\end{equation}
on the respective sides. For any permutation using only allowed block pairs, any triple with both cyclic defects at most $w$ in norm lies in a single cell $I_i\times I'_j$ of its graph and has both integer defects at most $w$ in absolute value.
\end{lemma}

\begin{proof}
Make any $\ell$ input blocks long, and make precisely their distinguished matching partners long on the output side. Give every edge $\lfloor k/R\rfloor$ units, and then give each matched edge the remaining common deficit of its ends, which is either $k\bmod R$ or one more. The extra is at most $R\le k/R$ since $k\ge4m\ge R^2$, which proves~\eqref{eq:E3:13}.

Write $x_\nu=ki_\nu+v_\nu$ with $0\le v_\nu\le k+m$, allowing for long blocks before the current one. If $D(x)=hn+\epsilon$ with $|\epsilon|\le w$, then $|h|\le2$ since $|D(x)|\le2(n-1)$ and $w<n$. Thus
\[
 k\bigl(D(i)-hm\bigr)=h\ell+\epsilon-D(v),\qquad
 |D(i)-hm|\le 2+(4m+w)/k\le5,
\]
using $w\le m$ and $k\ge4m$. The same applies on the output side, wherever the long blocks occur. By~\eqref{eq:E3:11} the triple uses one cell. The range within each block is at most $k$, so each ordinary defect has magnitude at most $2k<n-w$, as $m\ge4$ and $w\le k$. It can be within $w$ of a multiple of $n$ only at zero. In particular, for $w=0$ every nonconstant witness, including one with a repeated endpoint at even order, has three distinct points.
\end{proof}

\subsection{Counting within the support}\label{part:E3:4}

We show that an exponential fraction of the permutations with prescribed capacities have window $(w,w)$.

\begin{lemma}\label{res:E3:6}
In the setting of Lemma~\ref{res:E3:5} let $\mathcal P$ denote the set of all permutations using exactly the prescribed capacities. Then
\begin{equation}\label{eq:E3:15}
 |\mathcal P|\ge n!(4\mathrm e mR)^{-n}.
\end{equation}
Assign to each edge $e$ a disjoint set of $t_e$ labelled tickets, each available at both ends of $e$. Independently at each block choose a uniform bijection from its points to its incident tickets, and join input and output points with the same ticket. The resulting permutation is uniform on $\mathcal P$. For events specifying consistent partial bijections in this product space, \eqref{eq:E3:4} holds with adjacency for sharing any point or any ticket within a common block bijection.
\end{lemma}

\begin{proof}
The capacities permit fixed partitions of the points of each block among its incident edges. Even with these partitions fixed there are $\prod_e t_e!$ distinct permutations, obtained by matching the two bins of each edge arbitrarily. For $t\ge1$, $\log(t!)\ge\int_1^t\log x\,dx\ge t\log t-t$. Since $t_e\ge k/(2R)\ge n/(4mR)$, $\sum_e t_e=n$ and $n!\le n^n$, this proves~\eqref{eq:E3:15}. For any given permutation in $\mathcal P$, label its $t_e$ pairs on each edge bijectively by the tickets of the edge. This specifies both families of block bijections uniquely and gives exactly $\prod_e t_e!$ preimages, independently of the permutation.

To condition on an event $A$, force its specified pairs one by one in their respective bijections. For $u\mapsto v$, swap the image of $u$ with the current occupant of ticket $v$, if they differ. No previously forced pair is disturbed. If $\mu$ points remain free before a step, each resulting bijection has $\mu$ preimages: undo the step by swapping the image of $u$ with that of any of the $\mu$ formerly free points, including $u$ itself. Starting from independent uniform bijections thus gives exactly the conditional law. Each removed pair touches $u$ or $v$ in that block, so no already occurring nonneighbor of $A$ can be destroyed. For a set $S$ of nonneighbors, avoidance after forcing therefore implies avoidance before forcing. This proves $\Pr(F_S\mid A)\le\Pr(F_S)$, which is equivalent to \eqref{eq:E3:4} whenever the condition there is defined.
\end{proof}

\begin{lemma}\label{res:E3:7}
With the parameters of Lemma~\ref{res:E3:5}, at least $e^{-n}|\mathcal P|$ members of $\mathcal P$ are counted by $C_{w,w}(n)$.
\end{lemma}

\begin{proof}
Use the ticket experiment of Lemma~\ref{res:E3:6}. For $a=2,3$ put $D_2(z)=z_1-z_2$ and $D_3=D$. On each edge $e=(i,j)$ specify an ordered $a$-tuple of distinct points in $I_i$, one of distinct points in $I'_j$, and an ordered $a$-tuple of distinct tickets of $e$, and require both point tuples to have $|D_a|\le w$ over the integers. The bad event is that each block bijection sends its specified tuple to the specified ticket tuple in that order. By Lemma~\ref{res:E3:5} these events cover all nonconstant witnesses. With three distinct inputs use $a=3$. With two, the defect is up to sign the difference of the two values or twice that difference, on both sides, so use $a=2$; for $w=0$ there are no events of arity two.

Writing $(v)_a=v(v-1)\cdots(v-a+1)$, the probability before forgetting ticket labels is
\[
 p_A=\frac{1}{(|I_i|)_a(|I'_j|)_a}\le \frac4{k^{2a}},
\]
since $k\ge8$ gives $(k)_a\ge k^a/2$ for both arities. Each block contains at most $W(2k)^{a-1}$ eligible ordered tuples, and at most $aW(2k)^{a-2}$ containing a prescribed point. Indeed, choose the slot of the prescribed point if present, leave one other slot to solve for, and choose all remaining values and one of the $W$ integer defects; the last coefficient is nonzero, so there is at most one integer solution. For a fixed point in a fixed block, the number of events of arity $a$ using it is at most
\[
 R\cdot aW(2k)^{a-2}\cdot W(2k)^{a-1}\cdot(2k/R)^a.
\]
For a fixed ticket in a fixed block bijection its edge is determined, and the corresponding bound is
\[
 \bigl[W(2k)^{a-1}\bigr]^2\cdot a(2k/R)^{a-1}.
\]
In either case the sum of the event probabilities of arity $a$ is at most $4a\,2^{3a-3} W^2 k^{a-3}/R^{a-1}$. Adding the contributions of the two arities gives
\[
 \rho=\frac{64W^2}{kR}+\frac{768W^2}{R^2}\le \frac{832}{400^2}.
\]
An event ranges over at most twelve point or ticket coordinates, counting the two sides separately, so its neighbor probability sum is at most $12\rho<1/8$. Thus $x_A=2p_A\le1/2$ gives neighbor products at least $1-24\rho\ge1/2$, and Lemmas~\ref{res:E3:6} and~\ref{res:E3:1} apply. Summing over input points alone already counts every event at least once, so $\sum_A p_A\le n\rho$. Since $\log(1-u)\ge-2u$ for $0\le u\le1/2$,
\[
 \Pr(\text{no bad event})\ge\prod_A(1-2p_A)\ge\exp(-4n\rho)\ge e^{-n}.
\]
The constant fiber size in Lemma~\ref{res:E3:6} transfers this bound to the fraction of successful labelled permutations.
\end{proof}

\begin{theorem}\label{res:E3:main}
There are absolute $b,B>0$ and $N$ such that for every integer $n\ge N$,
\begin{equation}\label{eq:E3:2}
 e^{-Bn}\le \frac{C(n)}{n!}\le \frac{M(n)}{n!}\le e^{-bn}.
\end{equation}
In fact, for $w=\max(s,t)$ there are absolute $A,K$ such that
\begin{equation}\label{eq:E3:3}
 \frac{C_{s,t}(n)}{n!}\ge \exp\bigl(-A n\log(w+2)\bigr)
 \qquad\bigl(n\ge K(2w+1)^{12}\bigr).
\end{equation}
In particular, for each fixed pair of windows the two-sided exponential scale still holds, since $C_{s,t}(n)\le C(n)$.
\end{theorem}

\begin{proof}
Lemmas~\ref{res:E3:6} and~\ref{res:E3:7} give $C_{s,t}(n)\ge C_{w,w}(n)\ge n!\exp[-n(1+\log(4\mathrm e mR))]$. Here $m=m_*R^6$ and $R=400(2w+1)$, so $4m^2=4m_*^2\,400^{12}(2w+1)^{12}$ and $1+\log(4\mathrm e mR)\le A\log(w+2)$ for an absolute $A$. This proves~\eqref{eq:E3:3}. For~\eqref{eq:E3:2} take $w=0$, $B=1+\log(4\mathrm e m_*400^7)$ and $N=\max(1024,4m_*^2\,400^{12})$, and use Lemma~\ref{res:E3:3}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:10b}]
Every integer witness is a cyclic witness under the identification of $[n]$ with $C_n$, and enlarging the window adds tests, so $C_{s,t}(n)\le C(n)\le M(n)$. Part~\textup{(i)} is~\eqref{eq:E2:2}. Reordering the slots does not change the AP condition, so $N_{\mathcal R}(n)=C(n)$ with $d=3$, which gives the lower rate $-1/2$ for $C(n)$ and $M(n)$; any fixed $B>1/2$ works for all large $n$. The upper bound for $n\ge1024$ with $b=1/(32\cdot512^2)$ is Lemma~\ref{res:E3:3}. Part~\textup{(ii)} is~\eqref{eq:E3:3} in Theorem~\ref{res:E3:main}.
\end{proof}

\section{Abelian groups of even order}\label{sec:8}\label{sec:F}

We prove that a finite abelian group $G$ of even order admits an AP-destroying permutation if and only if $|G[2]|^2\le|G|$, where $G[2]\coloneqq\{x\in G:2x=0\}$. The condition is necessary because a progression may have equal endpoints. Constructions on subgroups and quotients reduce its sufficiency to the groups $C_2^d\times C_p$ with $d\ge2$ and $p>2^{d+1}$ prime. For these groups an interval construction handles $p\le 4^d$, a filter modulo $756$ handles large $p$, and a finite check based on recolored reciprocal rows handles the remaining pairs.

Throughout this section a finite abelian group is \emph{good} if it admits an AP-destroying permutation, that is, a permutation $f$ with $f(x)+f(z)\ne 2f(y)$ whenever $x+z=2y$ and $x\ne y$. The case $x=z$ is included, as in the ordered condition of Sawhney and Stoner~\cite[Question~23]{SS}. We write $C_s=\mathbb Z/s\mathbb Z$, $K\coloneqq G[2]$ and $J\coloneqq 2G$, and for the elementary abelian group $E=C_2^d$ we put $Q\coloneqq 2^d$. The programs cited below are in the companion repository~\cite{code}.

We use the following published results. By Sawhney and Stoner~\cite[Theorems~5 and~21]{SS}, $C_s$ is good for every positive integer $s\notin\{2,3,5,7\}$, and every finite abelian group of odd order greater than seven is good. By the structure theorem, a finite abelian group has a subgroup of each order dividing its order, obtained by choosing prime-power orders inside its cyclic prime-power factors.

\subsection{Torsion and the first interval}\label{aux:F1}\label{part:F1:1}\label{part:F1:2}\label{part:F1:3}\label{part:F1:4}

We prove that the torsion condition is necessary, characterize the AP-destroying permutations at equality, prove sufficiency in the range $1\le|G|/|G[2]|^2<2$, and reduce the remaining groups to products of an elementary abelian $2$-group and a group of prime order. Precisely, Theorem~\ref{res:F1:10} shows that the assertion
\begin{equation}\label{eq:F1:2}
 G\text{ is good}\quad\Longleftrightarrow\quad |G[2]|^2\le |G|
\end{equation}
for all finite abelian groups of even order is equivalent to goodness of the groups
\begin{equation}\label{eq:F1:3}
 C_2^d\times C_p,\qquad d\ge2,\quad p\text{ prime},\quad p>2^{d+1}.
\end{equation}
In one direction we specialize~\eqref{eq:F1:2} to the groups~\eqref{eq:F1:3}. In the other we pass from a subgroup and its quotient to the ambient group.

\begin{lemma}\label{res:F1:1}
Every good group satisfies $|G[2]|^2\le |G|$. If equality holds, $G$ has an AP-destroying involution.
\end{lemma}

\begin{proof}
Put $m\coloneqq|K|$. Doubling maps $G$ onto $J$ with kernel $K$, so $|J|=|G|/m$. Distinct $x,y$ in one $K$-coset give the AP $(x,y,x)$, so their images lie in different $K$-cosets. Thus $m\le |G|/m$.

At equality $|J|=m$. Put $I\coloneqq J\cap K$ and $s\coloneqq|I|$. Since $|J+K|=m^2/s$, we have $[G:J+K]=s$. Label an element by $(u,v,w,z)$, adding selected representatives for $G/(J+K)$, $J/I$, $K/I$ and an element of $I$, respectively. These labels are unique because $(J+K)/I$ is the internal direct sum of $J/I$ and $K/I$. Use common index sets of size $s$ for $u,z$ and of size $m/s$ for $v,w$. The involution
\[
 (u,v,w,z)\longmapsto(z,w,v,u)
\]
has input and output $J$-coset labels $(u,w)$ and $(z,v)$, and $K$-coset labels $(u,v)$ and $(z,w)$. Thus for either subgroup distinct elements of one coset map to distinct cosets. Distinct endpoints of an AP differ by a nonzero element of $J$, so their images do not. With coincident endpoints the midpoint differs from them by a nonzero element of $K$, which likewise precludes preservation. Equality forces $|G|$ to be a power of two, since $K$ is elementary abelian. At strict inequality the separation of $J$-cosets alone is impossible, because $|J|>m=[G:J]$.
\end{proof}

\begin{lemma}\label{res:F2:1}
Goodness requires $|K|^2\le |G|$. In case of equality, a permutation is AP-destroying exactly when its graph is a transversal both modulo $K\times K$ and modulo $J\times J$. Such a permutation always exists.
\end{lemma}

\begin{proof}
Two distinct graph points in a common coset of $K^2$ give a forbidden repeated-endpoint triple. Hence $|G|\le (|G|/|K|)^2$, with a transversal at equality. If two distinct graph points are congruent modulo $J^2$, their sum belongs to $J^2$, so its halves form one coset of $K^2$, which at equality contains a graph point; this gives a nonconstant graph AP. Conversely, the endpoints of any AP are congruent modulo $J^2$, since $G/J$ has exponent two. At equality $|J|=|K|=m$, so $J^2$ also has $m^2=|G|$ cosets. Thus the transversal property modulo $J^2$ forces the endpoints of a graph AP to coincide, and then the transversal property modulo $K^2$ forces the midpoint to coincide with them. The involution constructed in the proof of Lemma~\ref{res:F1:1} has both transversal properties.
\end{proof}

The following is Hegarty's extension lemma~\cite[Lemma~3.5]{H}, also stated in~\cite[Theorem~20]{SS}. In particular, direct products of good groups are good, and the trivial group is good.

\begin{lemma}\label{res:F1:2}
If $H\le G$ and $H,G/H$ are good, then $G$ is good.
\end{lemma}

\begin{proof}
Choose a section $s:G/H\to G$ and AP-destroying permutations $a$ of the quotient and $b$ of $H$. Send $s(t)+h$ to $s(a(t))+b(h)$. This is bijective. A preserved AP projects to a constant AP by the choice of $a$. Subtracting the common representative in input and output would give a nonconstant preserved AP for $b$.
\end{proof}

\begin{lemma}\label{res:F1:3}
For $t\ge1$, $C_2^t\times C_{2^{t+3}}$ is good.
\end{lemma}

\begin{proof}
Label the elementary coordinate by $t$ bits $i$, and write the cyclic coordinate in bits $x_0,\ldots,x_{t+2}$, least significant first. The output elementary coordinate consists of $x_1$ followed by $x_3,\ldots,x_{t+1}$ (the latter list may be empty). Its cyclic coordinate $X$ has bits
\[
 X_0=x_{t+2},\quad (X_1,\ldots,X_t)=i,\quad X_{t+1}=x_0,\quad X_{t+2}=x_2.
\]
This permutes the bits. In a preserved AP the input endpoints have the same elementary coordinate and cyclic parity, and likewise the output endpoints. This forces the input endpoints to agree in every bit except possibly $x_2$.

For coincident endpoints, the input midpoint differs only in elementary bits and possibly $x_{t+2}$. Any nonzero such difference changes an output cyclic bit of index $0,\ldots,t$, which prevents the agreement modulo $2^{t+2}$ required for a repeated-endpoint AP. Otherwise the input cyclic endpoints differ by $\pm4$, so the midpoint has the same parity as both endpoints. The output endpoints differ only in their top bit, hence by $2^{t+2}$ modulo $2^{t+3}$. Every output midpoint would then differ from the first output endpoint by $2^{t+1}$ modulo $2^{t+2}$, toggling bit $t+1$. But this bit copies the unchanged input parity.
\end{proof}

\begin{lemma}\label{res:F1:4}
Let $G=P\times O$ with $P$ its nontrivial $2$-primary part and $O$ of odd order $n$. Put $|P|=2^a$, $|P[2]|=2^r$, and let $d=2r-a$ be the deficit of $G$. If $d\le0$, $G$ is good for every $O$. If $d>0$, $n<2^d$ rules out goodness, and goodness of $C_2^d\times O$ suffices for goodness of $G$.
\end{lemma}

\begin{proof}
Write $P=C_2^e\times\prod_j C_{2^{k_j}}$ with $k_j\ge2$. Then $d=e-\sum_j(k_j-2)$. Attach up to $k_j-2$ elementary factors to each cyclic factor until either the elementary factors or the capacities are exhausted. A block $C_2^t\times C_{2^k}$ with $k-t-2=0$ is good by Lemma~\ref{res:F1:1}. At $k-t-2=1$ use Lemma~\ref{res:F1:3} for $t\ge1$ and \cite[Theorem~5]{SS} for $C_8$ otherwise. At $k-t-2\ge2$ the subgroup $C_2^t\times C_{2^{t+2}}$ is good by Lemma~\ref{res:F1:1}, and the quotient is cyclic of order $2^{k-t-2}\ge4$, good by~\cite[Theorem~5]{SS}. Lemma~\ref{res:F1:2} applies. This proves the result for $2$-groups and leaves exactly $d$ elementary factors if $d>0$. The obstruction follows from Lemma~\ref{res:F1:1}, since $|G|/|G[2]|^2=n/2^d$.

For $d\le0$ we may append $O$ directly if $n=1$, or if $n>7$ by~\cite[Theorem~21]{SS}. Otherwise $n=3,5,7$ and $O$ is cyclic. If $e>0$, remove one elementary factor. The remaining $2$-group has parameter $d-1\le0$ and is good by the first paragraph, and the removed factor times $O$ is cyclic of even order $2n\ge6$. If $e=0$, combine one cyclic factor of order $2^k\ge4$ with $O$ into a cyclic factor of order $2^kn$; the remaining factors are cyclic of $2$-power order at least four. Each cyclic factor is good by~\cite[Theorem~5]{SS}, so their product is good by Lemma~\ref{res:F1:2}.
\end{proof}

\begin{lemma}\label{res:F1:5}
Let $E$ be elementary abelian of exponent two and size $m$, and $H$ abelian of odd order $n$. Suppose an $m\times m$ array on $n$ symbols has cells containing either a single arc $x\to y$ or the two arcs $x\leftrightarrow y$, always with $x\ne y$. Require every symbol once as a source in each row and once as a target in each column, and no directed arc repeated anywhere. Then $E\times H$ is good.
\end{lemma}

\begin{proof}
Identify both the row and the column sets with $E$, and the symbols bijectively with $H$, in arbitrary order. An arc $x\to y$ in cell $(i,j)$ means $(i,x)\mapsto(j,y)$. The row and column requirements give a bijection. A preserved AP would have equal elementary coordinates at its two ends in input and in output, hence both endpoint arcs in one cell. With identical endpoints the midpoint must use the identical arc, since doubling is bijective on $H$, and uniqueness of arcs forces a constant AP. With distinct endpoints the arcs are reversed, so the midpoint would require a loop at $(x+y)/2$, which is absent.
\end{proof}

For $1\le\ell<m$ let $D(m,\ell)$ denote an array satisfying the requirements of Lemma~\ref{res:F1:5} on $2m-\ell$ symbols that are split into $m$ \emph{core} symbols and $m-\ell$ \emph{extra} symbols, with no arc joining two extras. This definition makes sense also when $2m-\ell$ is even.

\begin{lemma}\label{res:F1:6}
$D(4,\ell)$ exists for $\ell=1,2,3$ and $D(8,\ell)$ exists for $\ell=1,3,5,7$.
\end{lemma}

\begin{proof}
We first construct $\ell=3$ at both sizes and $\ell=7$ at size eight. Label the core, the rows and the columns by the binary vector space $V$ of size $m$. Take a linear map $\theta$ with $\theta$ and $I+\theta$ invertible: in dimensions two and three use multiplication by the residue of $X$ modulo $X^2+X+1$ and $X^3+X+1$, respectively. Neither polynomial vanishes at $0$ or $1$, so $X$ and $X+1$ are units. Let $U$ consist of the nonzero vectors of a subspace of size $\ell+1$. Choose a permutation $\pi$ of $U$ such that the $u+\pi(u)$ are distinct and nonzero, using the same multiplication construction on that subspace. Give each $u\notin U$ a distinct extra $e_u$. At row $i$, column $j$ put $u=i+\theta j$ and $x=u+j$, and use
\begin{equation}\label{eq:F1:6}
 x\to\pi(u)+j\quad(u\in U),\qquad x\leftrightarrow e_u\quad(u\notin U).
\end{equation}
In each row $x$ runs over the core since $I+\theta$ is invertible, and $u$ runs over $V$ since $\theta$ is invertible. In each column $u$ runs over $V$, and the core targets run over $V$ because $\pi$ extended by the identity is a permutation. Every extra occurs once in the required role in each row and column. The difference of a core-only arc identifies $u$, and its source then identifies $j$; in a double cell the extra identifies $u$ and its core partner identifies $j$. Hence no arc repeats.

The other four arrays follow. In hexadecimal, \texttt{+xy} denotes $x\leftrightarrow y$ and \texttt{-xy} denotes $x\to y$. Symbols start at zero. The extras are the last $m-\ell$ symbols, except in $D(4,1)$, where they are $2,3,6$.

\medskip\noindent\begin{minipage}[t]{.3\linewidth}
$D(4,1)$
\begin{Verbatim}[fontsize=\scriptsize]
-01 +13 +24 +56
+46 -02 +35 +12
+25 +06 -10 +34
+03 +45 +16 -20
\end{Verbatim}
\end{minipage}\hfill
\begin{minipage}[t]{.3\linewidth}
$D(4,2)$
\begin{Verbatim}[fontsize=\scriptsize]
+15 +34 -05 -24
-40 +25 +03 -12
-04 -21 +14 +35
+23 -50 -42 +01
\end{Verbatim}
\end{minipage}\hfill\null

\medskip\noindent\begin{minipage}[t]{.46\linewidth}
$D(8,1)$
\begin{Verbatim}[fontsize=\scriptsize]
+2e +68 +79 +3c +1a +5d +4b -08
-80 +4e +5b +69 +7c +3a +2d +01
+5c -09 +6e +7d +3b +48 +19 +2a
+4d +23 -90 +18 +5e +0c +7a +6b
+6a +7b +2c -0a +49 +1e +58 +3d
+1b +0d +38 +45 -a0 +29 +6c +7e
+78 +1c +4a +2b +6d -0b +3e +59
+39 +5a +1d +0e +28 +67 -b0 +4c
\end{Verbatim}
\end{minipage}\hfill
\begin{minipage}[t]{.46\linewidth}
$D(8,5)$
\begin{Verbatim}[fontsize=\scriptsize]
+19 +58 +4a -67 -27 -0a -39 -76
-a0 +47 +59 +38 -16 -65 -28 -09
-63 -2a +78 +49 +5a -02 -3a -1a
-25 -52 -36 +6a +48 +79 -17 -07
-a2 -81 -73 -05 +29 +46 +35 -18
-04 -90 -82 -72 -a3 +13 +26 +45
+68 -93 -a1 -71 -51 -08 +14 +23
+7a +69 -80 -50 -40 -30 -20 +01
\end{Verbatim}
\end{minipage}

\medskip\noindent The program \program{F1/arc_tables.py} checks every incidence condition for these four arrays and finds $28$, $24$, $120$ and $88$ distinct arcs, respectively, so no arc repeats.
\end{proof}

\begin{lemma}\label{res:F1:7}
If $b$ is a power of two at least four and $D(b,k)$ exists with $1\le k<b$, then $D(4b,k+3c)$ exists for every integer $0\le c\le b$.
\end{lemma}

\begin{proof}
Write $V'=\mathbb F_2^{\log_2 b}$ and $V''=\mathbb F_2^2$, and put $V=V'\oplus V''$. On $V'$ take an automorphism $S$ with $I+S$ invertible: split the dimension into twos and threes and use the maps of Lemma~\ref{res:F1:6} on each summand. On $V''$ use the dimension-two map $R$, and on $V$ use $\theta=S\oplus R$. Denote the nonzero members of $V''$ by $z_1,z_2,z_3$. The $b$ triples
\[
 \big((v,z_1),(Sv,z_2),((I+S)v,z_3)\big),\qquad v\in V',
\]
partition $V\setminus V'$, where $V'$ is identified with $V'\oplus0$: each position runs through its whole coset once. Each triple sums to zero. Select any $c$ triples, let $U$ be their union and let $\pi$ cycle each selected triple. The differences $u+\pi(u)$ are exactly the elements of $U$, without repetition.

Use rows, columns and core labels in $V$. With $u=i+\theta j$ and $x=u+j$, fill only the cells with $u\notin V'$ by~\eqref{eq:F1:6}, using a distinct extra $e_u$ for each $u\notin V'\cup U$. The missing cells form four $b\times b$ blocks indexed by $h\in V''$: column coordinate in $V''$ equal to $h$ and row coordinate equal to $Rh$. In such a block the missing core sources in each row are precisely $V'\times\{h\}$, since $x$ ranges bijectively over the core in the full row and for $u\in V'$ its $V''$-coordinate is $h$. In each such column the missing core targets are also $V'\times\{h\}$, since $\pi$ permutes $U$ and the other indices outside $V'$ are fixed in the core target formula. Each outside extra is already used once as a source in each row and once as a target in each column.

Fill block $h$ with a copy of $D(b,k)$ using $V'\times\{h\}$ as core and the same $b-k$ fresh extras in all four blocks. This completes every row and column. Inside arcs cannot repeat across blocks since each touches its own core. An inside core-only arc has difference in $V'$, whereas the outside core-only arcs have differences in $U$, and the two sets of extras are disjoint. Outside arcs do not repeat, by the recovery of $u,j$ in Lemma~\ref{res:F1:6}. No arc joins two extras, and the total number of extras is $(3b-3c)+(b-k)=4b-(k+3c)$, as required.
\end{proof}

\begin{theorem}\label{res:F1:8}
For $Q=2^d$, $d\ge1$, and every odd-order abelian group $H$ of order $Q<n<2Q$, the group $C_2^d\times H$ is good.
\end{theorem}

\begin{proof}
For $Q=2$ the only group is $C_6$, which is good by~\cite[Theorem~5]{SS}. For $Q=4^j$, $j\ge1$, the arrays $D(Q,\ell)$ exist for all $1\le\ell<Q$: start at four and apply Lemma~\ref{res:F1:7}, since the integer intervals $[1+3c,b-1+3c]$ for $0\le c\le b$ cover $[1,4b-1]$ when $b\ge4$. For $Q=8\cdot4^j$, $j\ge0$, they exist for all odd $1\le\ell<Q$: start at eight and use even $c=0,2,\ldots,b$ in Lemma~\ref{res:F1:7}. Consecutive starts differ by six, so the odd integers in the shifted intervals cover all odd lengths when $b\ge8$. Now $\ell=2Q-n$ is odd and lies in $[1,Q-1]$, and Lemma~\ref{res:F1:5} applies.
\end{proof}

\begin{lemma}\label{res:F1:9}
For every nontrivial odd-order finite abelian $H$, $C_2\times H$ is good.
\end{lemma}

\begin{proof}
Let $p$ be the least prime divisor of $|H|$. If $|H|/p>7$, take the subgroup $C_2\times C_p$, cyclic of even order $2p\ge6$, and the odd quotient of order $|H|/p$. Both are good by~\cite[Theorems~5 and~21]{SS}, so Lemma~\ref{res:F1:2} applies. Otherwise $|H|/p$ is $1,3,5$ or $7$. If $H$ is cyclic, so is $C_2\times H$, of even order $2|H|\ge6$, and~\cite[Theorem~5]{SS} applies. By the structure theorem the remaining groups are $H=C_p^2$ for $p=3,5,7$. For these the program \program{F1/square_certificates.py} lists explicit permutations of $C_2\times C_p^2$ and checks them on every ordered pair of a first term and a distinct midpoint, which includes repeated endpoints.
\end{proof}

\begin{theorem}\label{res:F1:10}
With $P,O,n,d$ as in Lemma~\ref{res:F1:4}, the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The torsion bound is necessary, and it is sufficient for every abelian $2$-group and whenever $d\le1$.
\item The bound is sufficient throughout $1\le |G|/|G[2]|^2<2$.
\item For $d\ge1$ it is sufficient if $\Omega(n)\ge d$, where prime factors are counted with multiplicity. More generally it suffices that $n=\prod n_i$ and $d=\sum d_i$ with each $d_i\ge1$ and each pair satisfying either $d_i=1, n_i>1$ or $2^{d_i}<n_i<2^{d_i+1}$.
\end{enumerate}
Moreover, \eqref{eq:F1:2} holds for all finite abelian groups of even order if and only if all groups~\eqref{eq:F1:3} are good.
\end{theorem}

\begin{proof}
The first two statements follow from Lemmas~\ref{res:F1:1}, \ref{res:F1:4}, \ref{res:F1:9} and Theorem~\ref{res:F1:8}, since the ratio is $n/2^d$ and $n$ is odd. For the factorization assertion, choose a subgroup chain of $O$ with successive quotient orders $n_i$, taking subgroups of the specified orders successively in the quotients. Alongside it use a flag in $C_2^d$ whose successive quotients have dimensions $d_i$. Each product section is covered by Lemma~\ref{res:F1:9} or Theorem~\ref{res:F1:8}. Apply Lemma~\ref{res:F1:2} repeatedly and then Lemma~\ref{res:F1:4}. When $\Omega(n)\ge d$, group the prime factors into $d$ nonempty parts.

The groups~\eqref{eq:F1:3} satisfy the bound, which proves one direction of the equivalence. Suppose now that all groups~\eqref{eq:F1:3} are good. By Lemma~\ref{res:F1:4} it suffices to treat $C_2^d\times O$ with $d\ge1$ and $n>2^d$. We induct on $n$. Lemma~\ref{res:F1:9} and Theorem~\ref{res:F1:8} dispose of $d=1$ and of $n<2^{d+1}$, respectively. If $d\ge2$, $n>2^{d+1}$ and $n$ is prime, apply~\eqref{eq:F1:3}. Otherwise let $p$ be the smallest prime dividing the composite $n$, and put $n'\coloneqq n/p\ge p$. If $p<2^d$, take $k=\lfloor\log_2 p\rfloor$, so that $1\le k\le d-1$ and $2^k<p<2^{k+1}$. Then
\[
 n'>2^{d+1}/2^{k+1}=2^{d-k}.
\]
If $p>2^d$ take $k=1$; then $p>2^k$ and $n'\ge p>2^{d-k}$. In both cases take the subgroup $C_2^k\times C_p$ and the quotient $C_2^{d-k}\times(O/C_p)$. Both odd orders are smaller than $n$ and both groups satisfy their bounds, so induction and Lemma~\ref{res:F1:2} apply.
\end{proof}

\subsection{Labeled supports and offset classes}\label{aux:F2}

We first lift AP-destroying permutations along a cyclic factor of $2$-power order, for later use with involutions in Section~\ref{sec:11}. We then describe AP-destroying permutations of $C_2^d\times H$, for $H$ of odd order, by labeled supports, and construct them from classes of offsets whose pairwise sums avoid the doubled offsets. These constructions serve the interval construction of Section~\ref{aux:F3} and the involutions of Sections~\ref{sec:11} and~\ref{sec:even-involutions}.

\begin{lemma}\label{res:F2:2}
For an abelian group $B$, even $n$ and $u\ge1$, goodness of $C_n\times B$ implies goodness of $C_2^u\times C_{2^u n}\times B$.
\end{lemma}

\begin{proof}
Put $m\coloneqq 2^u$. Label $C_2^u$ by $u$-bit words, also read as integers in $[0,m)$. Write $\oplus$ for bitwise XOR and $\epsilon(z)$ for parity. Given an AP-destroying permutation $(z,b)\mapsto(w,c)$ of the base, send
\[
 (i,\,x+m z,\,b)\longmapsto \big(x\oplus\epsilon(z),\ (i\oplus\epsilon(w))+m w,\ c\big),\qquad 0\le x<m.
\]
The output determines $w,c$ and hence $z,b$, then $i,x$. In a surviving triple the two endpoints agree in $i$, in the output elementary label, and in both cyclic parities. Since $m$ is even, equality of the endpoint input parities and of $x\oplus\epsilon(z)$ gives equality of the endpoint values of $\epsilon(z)$ and then of $x$. Likewise the endpoint values of $\epsilon(w)$ and the output low digits agree. In each cyclic coordinate the endpoints therefore have the same residue modulo $2m$, and reducing the midpoint equation modulo $2m$ forces the middle low digit modulo $m$ to be that common low digit. Cancelling all low digits and dividing by $m$ gives both base equations modulo $n$, with the $B$-equations unchanged. The base triple is constant. The common low output digit now gives a common $i$, proving constancy.
\end{proof}

\begin{lemma}\label{res:F2:4}
Let $H$ be odd abelian of size $h$ and $Q=2^d$, $d\ge1$. An AP-destroying permutation of $C_2^d\times H$ is equivalent to a simple $Q$-regular bipartite support $S\subseteq H\times H$ with ordered labels $(i,j)$ on its edges from two $Q$-element alphabets, such that:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item at each source all first labels occur and at each target all second labels occur;
\item two distinct edges with the same label pair have coordinatewise midpoint outside $S$.
\end{enumerate}
\end{lemma}

\begin{proof}
An edge $(x,y)$ labeled $(i,j)$ means $(i,x)\mapsto(j,y)$. Repeated endpoints forbid duplicate edges, because doubling kills the two labels and is invertible on $H$. Condition~(1) is bijectivity. The two elementary endpoint labels of a surviving triple must agree in each coordinate, with no restriction on the middle labels. For distinct endpoints this gives exactly condition~(2).
\end{proof}

\begin{lemma}\label{res:F2:6}
Suppose $H$ is odd abelian of order $h$ and $D\subset H$ has $Q$ elements, partitioned into classes $T$ of size $t\ge h/Q$ such that the midpoint of any two distinct elements of the same class is outside $D$. Then $C_2^d\times H$ is good for $Q=2^d$.
\end{lemma}

\begin{proof}
Use the edges $x\to x+u$ for $u\in D$. Allocate disjoint first-label palettes of size $t$ to the classes. Within a class $T$ index the offsets by $0,\ldots,t-1$ and all $x$ by $0,\ldots,h-1$, and give an edge the label in the palette indexed by the sum of its two indices modulo $t$. This is bijective at each source, and each pair $(i,u)$ occurs at most $\lceil h/t\rceil\le Q$ times. Make a bipartite multigraph between the targets $y=x+u$ and the pairs $(i,u)$, one edge per original edge. Its maximum degree is $Q$, so it has a proper $Q$-edge-coloring: pad the two sides to equal size, pair missing degree slots to make it regular, then repeatedly take perfect matchings, which exist by Hall's condition after counting incident edges. Use these colors for $j$. Equal label pairs on distinct edges now have different offsets in a common class. Their midpoint has offset outside $D$, so the conditions of Lemma~\ref{res:F2:4} hold.
\end{proof}

The construction arranges that the only dangerous coincidences of endpoint labels occur between distinct shifts of one class. Bijectivity then becomes a problem of edge coloring a bipartite graph.

\begin{lemma}\label{res:F11:2}
Let $E=C_2^d$ have size $Q=2^d$, $d\ge1$, and let $A$ be finite abelian of odd order $m$. Suppose $D\subseteq A$ has size $Q$ and is partitioned into blocks $B$ such that
\[
 m\le Q|B|,\qquad u,v\in B,\ u\ne v\ \Longrightarrow\ u+v\notin 2\cdot D\coloneqq \{2w:w\in D\}.
\]
Then $E\times A$ has an AP-destroying permutation.
\end{lemma}

\begin{proof}
Label $E$ by $D$ using any bijection. For each $a\in A$ choose a permutation $s_a$ of the labels preserving each block so that for fixed $i$ and $u\in B$ at most $Q$ rows $a$ satisfy $s_a(i)=u$. For instance, enumerate the rows from zero and rotate each block in its own cyclic enumeration by the row number; each frequency is then at most $\lceil m/|B|\rceil\le Q$.

Make one edge per input $(i,a)$, from the left vertex $(i,s_a(i))$ to the right vertex $b=a+s_a(i)$. Left degrees are at most $Q$. For fixed $b$ and each $u\in D$ there is exactly one edge at $b$ of shift $u$: take $a=b-u$ and $i=s_a^{-1}(u)$. Thus right degrees are $Q$.

Properly color these edges by $Q$ colors labeled by $E$. Insert the edges in order. If the same color is free at both ends, use it. Otherwise let $\alpha$ be free at the left end and $\beta$ free at the right end, and interchange $\alpha,\beta$ on the alternating component starting at the left end. This component is an isolated vertex or a path starting with $\beta$, since each color has degree at most one and $\alpha$ is absent there. It cannot reach the right end, because a path there has odd length and would arrive by $\beta$. Thus $\beta$ becomes free at both ends.

Send $(i,a)$ to $(j,b)$, where $j$ is the color of its edge. Every $b$ sees all $Q$ colors once, so this is a bijection. In any input AP the endpoints have the same $E$-label $i$; write their odd coordinates as $a_1,a_2$ and that of the middle as $a_0$. For the image to be an AP the endpoint colors must coincide. If the endpoints are distinct, their edges cannot have the same shift, since they would then meet at a left vertex. Their distinct shifts $u,v$ lie in one block, whereas the image AP in $A$ and $a_1+a_2=2a_0$ would force $u+v=2w$ for the middle shift $w\in D$. If the endpoints coincide, then $a_1=a_2=a_0$ since $m$ is odd, so nonconstancy requires a different middle label. The permutation $s_{a_0}$ gives a different shift there, whose double is different since $m$ is odd. Both cases contradict preservation.
\end{proof}

\begin{lemma}\label{res:F11:3}
Lemma~\ref{res:F11:2} applies whenever $Q<m<2Q$, with no structure assumption on the odd abelian group $A$. If $A=C_m$, it applies throughout $Q<m\le Q^2$.
\end{lemma}

\begin{proof}
In the first range select $Q/2$ pairs $\{u,-u\}$ of nonzero elements and take each pair as a block. This is possible since inversion on $A\setminus\{0\}$ has no fixed points and $m-1\ge Q$. The sum of a pair is zero, which is not in $2\cdot D$.

For the remaining cyclic range choose $2\le k\le d$ minimal with $m\le 2^k Q$, so that $m>2^{k-1}Q$ since $m$ is odd. Write $R=3^{k-2}$ and $L=Q/2^{k-2}\ge4$, and let $P_0$ consist of the $(k-2)$-digit base-three integers with digits in $\{0,1\}$, including leading zeros ($P_0=\{0\}$ for $k=2$). Form the blocks of integers
\[
 B_a=\{c+Rz:c\in P_0,\ z\in\{a,-a,a+1,-a-1\}\},\qquad a=1,3,\ldots,L/2-1.
\]
Each has size $2^k$, their union has size $Q$ by unique residues $c$ and disjoint high parts, and the total span is $RL+(R-1)/2$. Twice this span is less than $m$: for $k=2$ it is $2Q$, and for $k\ge3$ it is less than $(2+1/L)RL\le(9/4)RL$, while $2^{k-1}Q=2(4/3)^{k-2}RL\ge(8/3)RL$. Hence reduction modulo $m$ is injective here, and any relation $u+v=2w$ in the reduced set holds over the integers.

Reducing that integer equality modulo $R$, the low parts satisfy $c_1+c_2=2c_3$, since both sides lie in $[0,R-1]$. There are no ternary carries, so each digit forces all three corresponding digits to be equal. Within one block, two different high parts are then either opposite or of different parity, so their average is zero or nonintegral, neither of which is a permitted high part. This gives the required condition on shifts, and $m\le 2^kQ$ gives the degree bound.
\end{proof}

\subsection{Filters and the last finite strip}\label{aux:F3}\label{part:F3:1}\label{part:F3:2}\label{part:F3:3}\label{part:F3:4}\label{part:F3:5}

We prove that $C_2^d\times C_p$ is good for every $d\ge2$ and every prime $p>2Q$. An interval construction covers $p\le Q^2$, a filter by residues modulo $756$ reduces large $p$ to the interval construction, and a finite check covers the primes in between.

Use the integers $0,\ldots,Q-1$ as names for the elements of $E=C_2^d$. Arithmetic on names, when permuting the labels, is modulo $Q$ and not addition in $E$. The equation in $E$ for a progression says precisely that its endpoint labels agree. Thus a nonconstant progression that survives has the same input labels at its endpoints, the same output labels at its endpoints, and satisfies both scalar midpoint equations. This includes the repeated-endpoint case.

\begin{lemma}\label{res:F3:1}
For $d\ge2$ and every integer $m\ge Q$, there is a bijection on $E\times[0,m)$ destroying nonconstant progressions when both scalar midpoint equations are over the integers. Here and throughout, intervals used as finite sets contain only integers. For odd $Q<m\le Q^2$ there is also such a bijection with both equations modulo $m$.
\end{lemma}

\begin{proof}
For $m=Q$, interchange the scalar coordinate and the name of the label. Equal input and output endpoint labels then force identical endpoints, and the two integer equations force both scalar coordinates of the middle graph point to equal those at the endpoints. This determines the whole point.

Let $Q<m\le Q^2$. Take $Q$ distinct offsets in $C_m$, partitioned into classes of sizes $s\ge m/Q$ such that two distinct members of a class never sum to twice a chosen offset modulo $m$. Use all edges $x\mapsto x+u\pmod m$ for the chosen $u$, and assign labels as in the proof of Lemma~\ref{res:F2:6} with $C_m$ in place of $H$. Each class receives a palette of $s$ input labels, and an edge receives the label indexed by $x$ plus the index of its offset modulo $s$. At each source all labels occur, and each pair (input label, offset) occurs at most $\lceil m/s\rceil\le Q$ times. The output labels are a proper $Q$-edge-coloring of the bipartite multigraph joining these pairs to the targets, which has maximum degree $Q$; the alternating-path argument in the proof of Lemma~\ref{res:F11:2} constructs one. Every target has degree $Q$ and therefore receives each label once, so this is a bijection. Distinct edges with equal endpoint label pairs have different offsets in the same class, and subtracting the two scalar equations modulo $m$ would contradict the condition on offsets. For identical endpoint edges the integer equations force identical middle scalar coordinates, as do the equations modulo $m$ when $m$ is odd. No two edges have the same two scalar coordinates, which proves constancy.

It remains to choose the classes. For $Q<m\le2Q$, use $Q/2$ disjoint pairs $\{u,-u\}$ with $2u\ne0$. There are enough elements, $m-1\ge Q$ for odd $m$ and $m-2\ge Q$ for even $m$, and the sum $0$ of a pair is not twice a chosen offset. For $2Q<m\le Q^2$, take the least $k\ge2$ with $m\le2^kQ$, so that $k\le d$ and $2^{k-1}Q<m$, by minimality when $k\ge3$ and by the hypothesis $2Q<m$ when $k=2$. Use the blocks $B_a$ of Lemma~\ref{res:F11:3}. Its proof uses only these two inequalities on $m$, so two distinct members of a block never sum to twice a chosen offset modulo $m$, and each block has $2^k\ge m/Q$ elements.

For the general interval result we induct on $m$, using the preceding cases as bases. For $m>Q^2\ge4Q$ write $m=4b+r$ with $0\le r<4$. The residue classes modulo $4$ in $[0,m)$ have $b+1$ elements for residues in $[0,r)$ and $b$ otherwise, all at least $Q$. The permutation of $C_4$ with image list $(0,1,3,2)$ destroys all nonconstant progressions: for step $\pm1$ the output defect is odd at every middle, and for step $2$ the images of opposite points have different parities. It preserves $[0,r)$ for $r=0,1,2$; for $r=3$ translate its outputs by $1$, taking the excluded input $3$ to $3$. Use the resulting permutation on residues, and inside matched residue classes use the inductive interval bijection on labels and quotient indices. The two scalar equations modulo $4$ force all three input residues to be equal, hence all output residues. Subtracting the common residue and dividing by $4$ in each coordinate leaves the exact integer equations for the inductive bijection.
\end{proof}

\begin{lemma}\label{res:F3:2}
Set $T\coloneqq 756=7\cdot4\cdot27$. There is a permutation $\pi$ of $C_T$ with the following properties:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item $\pi(s)\equiv3s\pmod7$, and simultaneous exact progressions modulo $T$ for $s$ and $\pi(s)$ are constant.
\item For every $0\le r<T$ coprime to $T$ there are integers $0\le F_s\le37$ with
\[
 F_s-F_{s-r}=\mathbf1_{s<r}-\mathbf1_{\pi^{-1}(s)<r}.
\]
\end{enumerate}
Comparisons use least nonnegative representatives, and subscripts are modulo $T$.
\end{lemma}

\begin{proof}
The three components of $\pi$ modulo $7,4,27$ are $3s$, $s+v_{s\bmod7}$ and $h_{s\bmod27}+u_{s\bmod4}$, respectively, for explicit lists $v,u,h$ given in \program{F3/wrap_filter.py}. Since $h$ is a permutation of $C_{27}$, as the program checks, this triangular form makes $\pi$ a permutation and gives the first congruence. For the second property, take partial sums of the right side in the cyclic order $0,r,2r,\ldots,(T-1)r$ and subtract the minimum; the total is zero, so the differences also hold across the join. The program checks that $\pi$ destroys every progression, testing each ordered pair of a middle and a distinct first term, and finds that the resulting $F_s$ lie in $[0,37]$ for all $216$ units $r$.
\end{proof}

\begin{lemma}\label{res:F3:3}
For every integer $p$ coprime to $756$ with $p\ge756\max(Q,74)$, the group $E\times C_p$ is good.
\end{lemma}

\begin{proof}
Write $p=bT+r$ and apply Lemma~\ref{res:F3:2}. Use the representatives $[0,p)$ for inputs. For outputs, in residue $s$ modulo $T$ replace the first $F_s$ representatives $y=s+Tj$, $0\le j<F_s$, by $y+p$. This is possible since $b\ge74$ and $F_s\le37$, and it still gives exactly one representative of each element of $C_p$. Each residue class of the new output representatives is a consecutive progression of step $T$: we removed a prefix and appended, from residue $s-r$, the first $F_{s-r}$ terms starting at the least integer $\ge p$ congruent to $s$. Its new size is
\[
 b+\mathbf1_{s<r}-F_s+F_{s-r}=b+\mathbf1_{\pi^{-1}(s)<r}.
\]
Thus input residue $a$ matches output residue $\pi(a)$ in size. On each matched pair use the bijection of Lemma~\ref{res:F3:1} on labels and zero-based indices in these two progressions; both lengths are at least $Q$. This defines a bijection.

For a preserved progression the two scalar defects on representatives are $kp$ and $lp$ with $|k|\le1$ and $|l|\le2$, since inputs lie in $[0,p)$ and outputs in $[0,p+37T)$, and $2(p+37T)\le3p$. Output residues are three times input residues modulo $7$, so $l\equiv3k\pmod7$ by coprimality. Neither $3$ nor $-3$ has a representative in $[-2,2]$ modulo $7$. Hence $k=l=0$. Now Lemma~\ref{res:F3:2}(1) forces all input residues modulo $T$ to be equal, and so all output residues. Subtracting the respective starts and dividing by $T$ turns the exact equations on representatives into exact equations on indices, and Lemma~\ref{res:F3:1} forces constancy.
\end{proof}

Because the output representatives change with the residue, $\pi$ need not preserve initial segments, and only the output defect can reach $\pm2p$.

\begin{lemma}\label{res:F3:4}
Let $p>3$ be prime and let $c_i$ $(0\le i<Q)$ be distinct nonzero members of $\mathbb F_p$. Put $n\coloneqq p-1$, choose a generator $g$ of $\mathbb F_p^*$ and an integer $s$, and write $[z]_n$ for the least nonnegative residue. Define
\[
 e(y)=[s\log_g y]_n,\qquad C(y)=\lfloor Q e(y)/n\rfloor\quad(y\ne0),\qquad C(0)=0.
\]
Suppose the following conditions hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every ratio $\rho=c_j/c_i$ such that $1-\rho=v^2\ne0$, set $z=e((1+v)/(1-v))$. Require $Q\min(z,n-z)\ge n$. Either square root suffices; $v\ne\pm1$ since $\rho\ne0$.
\item Choose $b_i\ne0$ and set $a_i=c_i/b_i$. Each of the lists $(a_i)$ and $(b_i)$ has distinct entries and contains no ordered pair with one entry equal to $-2$ times the other. Require $C(b_i)\ne0$.
\item For every $i,j$ put $w=4c_j/c_i-1$. If $w\ne0$, require $C(b_i/w)\ne C(b_i)$ and $C(wb_i)\ne0$.
\end{enumerate}
Then $E\times C_p$ is good.
\end{lemma}

\begin{proof}
Use the scalar row permutations
\[
 f_i(0)=b_i,\qquad f_i(a_i)=0,\qquad f_i(x)=c_i/x\quad(x\ne0,a_i),
\]
which interchange two values of the zero-extended reciprocal. At $(i,x)$ output $y=f_i(x)$ and the label named $i+C(y)\pmod Q$. Each $y$ occurs once per row, and the label translation is a permutation, so this is bijective. At fixed $x$ the $f_i(x)$ are all distinct: use distinct $b_i$ at zero, and distinct $c_i$ together with at most one zero ordinate elsewhere. Thus equal endpoints force the very same middle point since $p$ is odd, which rules out repeated-endpoint progressions.

For distinct endpoints let their row be $i$ and the middle row $j$. Equal output endpoint labels require equal $C$-values. Call the points $(0,b_i)$ and $(a_i,0)$ special in row $i$, writing only scalar coordinates. Two distinct special endpoints have different colors. If both endpoints are ordinary, a special middle would force either opposite abscissae or opposite ordinates, each implying the other for reciprocals of a common multiplier, whereas a special point does not have both coordinates zero. With an ordinary middle of abscissa $x\ne0$, the endpoint abscissae are $x(1\pm v)$ with $v\ne0,\pm1$. Equating the output mean gives
\[
 \frac{c_i}{2x}\Bigl(\frac1{1+v}+\frac1{1-v}\Bigr)=\frac{c_j}{x},\qquad\text{so}\qquad 1-v^2=c_i/c_j.
\]
The ratio of the endpoint ordinates in some order is $(1+v)/(1-v)$, and $c_i/c_j$ is among the tested ratios. The circular distance of the two $e$-values is therefore at least $n/Q$, whereas equal colors would put them in one half-open interval of length $n/Q$.

Finally let one endpoint be special and the other ordinary, with ordinate $y\ne0$ and abscissa $c_i/y$. With an ordinary middle, the product of the two endpoint-coordinate sums must be $4c_j$. For the special endpoint $(0,b_i)$ this reads $(c_i/y)(b_i+y)=4c_j$, so $wy=b_i$; for $(a_i,0)$ it reads $(a_i+c_i/y)y=4c_j$, so $y=wb_i$. In both cases $w=0$ is impossible, and condition~(iii) forbids equal colors. With a special middle, its zero coordinate must differ from that of the special endpoint, since the ordinary endpoint has neither coordinate zero. For the endpoint $(0,b_i)$ and the middle $(a_j,0)$ one obtains $y=-b_i$ and $2a_j=-a_i$. For the endpoint $(a_i,0)$ and the middle $(0,b_j)$ one obtains $c_i/y=-a_i$ and $2b_j=-b_i$. These violate condition~(ii).
\end{proof}

The integer $s$ need not be a unit, and $Q$ need not divide $p-1$. Neither the multiplier ratio $c_i/c_j$ nor the ordinate ratio need be a square: for $p=23$ and $v=2$ both equal the nonsquare $-3$. Because the label translation depends on the output ordinate, this construction is not one of the row-preserving permutations excluded by Section~\ref{aux:D14}.

\begin{lemma}\label{res:F3:5}
For $d\ge2$ and every prime $Q^2<p<756\max(Q,74)$, the group $E\times C_p$ is good.
\end{lemma}

\begin{proof}
We have $Q\le512$, since $Q\ge1024$ would give $Q^2\ge756\max(Q,74)$. For $p=17,19$ only $Q=4$ occurs, and \program{F3/direct_witnesses.py} gives explicit permutations of $C_2^2\times C_p$ and checks every nonconstant triple. For $p\ge23$ the program \program{F3/reciprocal.c} takes $c_i=g^{it}$ for a step $t$, searches in a fixed order over the step, the scale $s$ and the $b_i$, and verifies every hypothesis of Lemma~\ref{res:F3:4} on the data it finds; a separate account of its arithmetic is in \program{F3/reciprocal-audit.md}. It succeeds for every pair $(Q,p)$ in the range. The numbers of pairs with $p\ge23$ are as follows, $55{,}753$ in all, and with the two direct cases the strip has $55{,}755$ pairs. The largest trial index needed is $219$.
\begin{center}
\begin{tabular}{r@{\qquad}rr}
\hline
$Q$ & $p\equiv1\pmod4$ & $p\equiv3\pmod4$ \\
\hline
4 & 2827 & 2844 \\
8 & 2822 & 2839 \\
16 & 2806 & 2819 \\
32 & 2747 & 2760 \\
64 & 2554 & 2561 \\
128 & 3705 & 3710 \\
256 & 5456 & 5459 \\
512 & 4925 & 4919 \\
\hline
\end{tabular}
\end{center}
\end{proof}

\begin{theorem}\label{res:F3:main}
For every $d\ge2$, $Q=2^d$ and every prime $p>Q^2$, the group $C_2^d\times C_p$ is good.
\end{theorem}

\begin{proof}
Here $p\ge17$ is coprime to $756$. Lemma~\ref{res:F3:3} applies for $p\ge756\max(Q,74)$, and Lemma~\ref{res:F3:5} covers the remaining primes.
\end{proof}

\begin{corollary}\label{res:F3:6}
A finite abelian group $G$ of even order admits an AP-destroying permutation if and only if $|G[2]|^2\le |G|$.
\end{corollary}

\begin{proof}
Necessity is Lemma~\ref{res:F1:1}. For sufficiency, by Theorem~\ref{res:F1:10} it is enough to consider the groups $C_2^d\times C_p$ with $d\ge2$ and $p>2Q$ prime. The odd cyclic case of Lemma~\ref{res:F3:1} covers $2Q<p\le Q^2$, and Theorem~\ref{res:F3:main} covers $p>Q^2$.
\end{proof}

\subsection{The classification}\label{sec:81}

We collect the results of this section in the following theorem, which is the even case of the classification stated in the introduction.

\begin{theorem}\label{th:11}
A finite abelian group $G$ of even order admits an AP-destroying permutation if and only if
\[
 |G[2]|^2\le |G|,\qquad G[2]\coloneqq\{x\in G:2x=0\}.
\]
At equality, a permutation destroys APs precisely when its graph is simultaneously a transversal modulo $G[2]\times G[2]$ and modulo $2G\times2G$. In this case one can choose the permutation to be an involution.
\end{theorem}

\begin{proof}
The first assertion is Corollary~\ref{res:F3:6}. The characterization at equality is Lemma~\ref{res:F2:1}, and Lemma~\ref{res:F1:1} provides an AP-destroying involution.
\end{proof}

Theorem~\ref{th:11} answers Question~23 of Sawhney and Stoner~\cite[\S9]{SS}, who asked for a characterization. For the groups $C_2^d\times C_p$ the proof uses elementary constructions and finite checks rather than the character estimates of Section~\ref{sec:2}; the reduction to these groups relies on the results of~\cite{SS} for cyclic groups and groups of odd order, which rest on counting points on curves.

\section{Involutions of odd order}\label{sec:11}\label{aux:F4}

This section proves that a finite abelian group of odd order admits an
AP-destroying involution with exactly one fixed point unless it is
isomorphic to $C_3$, $C_5$ or $C_7$ (Theorem~\ref{th:16}). Swapping two
outputs of an involution destroys the symmetry of its graph about the
diagonal, so we change involutions by conjugation, which relabels both
coordinates in the same way. The transpose of a surviving progression then
survives too, and this restricts which changed points can occur together.
The reductions and large-prime constructions apply in either parity and
are used again for even order in the next section.

Write $E_d\coloneqq C_2^d$. A \emph{solution} on a finite abelian group
$G$ is a map $f\colon G\to G$ with
\[
 f^2=\mathrm{id},\qquad f(m-r)+f(m+r)\ne2f(m)\quad(m\in G,\ 0\ne r\in G),
\]
including the $r$ with $2r=0$. The number $F$ of fixed points has the
parity of $|G|$, since the other points pair up. The trivial group has the
identity solution, and in odd order we seek $F=1$. We use the cutoffs
\[
 U(m)\coloneqq(m+1)^{1000(m+1)^2},\qquad B(2)\coloneqq2^{29},\qquad
 B(m)\coloneqq U(m)\quad(m>2).
\]

\subsection{Products and lifts}\label{part:F4:1}

We combine solutions on a subgroup and its quotient, and list the groups
with explicit solutions.

\begin{lemma}\label{res:F4:1}
For $N\le G$, solutions on $G/N$ and $N$ give a solution on $G$, with
fixed counts multiplied. For a finite abelian $D$, even $n>0$ and $u\ge1$,
a solution on $C_n\times D$ gives one on $E_u\times C_{2^u n}\times D$
with fixed count multiplied by $2^u$.
\end{lemma}

\begin{proof}
In section coordinates the map of Lemma~\ref{res:F1:2} is
$(t,h)\mapsto(a(t),b(h))$, with $a,b$ the quotient and subgroup solutions.
It squares to the identity and proves the count, and
Lemma~\ref{res:F1:2} proves avoidance without a splitting requirement. For the lift of Lemma~\ref{res:F2:2} write the cyclic
coordinate as $x+2^u z$ with $0\le x<2^u$, the base solution as
$(z,b)\mapsto(w,c)$, and the elementary coordinate as $i$. The lift acts
on the auxiliary pair by
\[
 (i,x)\longmapsto\bigl(x\oplus\epsilon(z),\ i\oplus\epsilon(w)\bigr),
\]
where $\epsilon$ is parity on $C_n$ and $\oplus$ is bitwise exclusive or on
$u$ bits. Reversing the base arrow interchanges the parities, so the two
auxiliary arrows cancel. Only fixed base points contribute, and they allow
every $x$, with unique $i$. Avoidance is Lemma~\ref{res:F2:2}.
\end{proof}

\begin{lemma}\label{res:F4:2}
Decompose $G=P\times H$, $H$ odd, and write
$P=E_e\times\prod_j C_{2^{a_j}}$, $a_j\ge2$. Let
$d\coloneqq e-\sum_j(a_j-2)$ be the deficit of $G$. Necessarily $|H|\ge2^d$. At equality
$F=|G[2]|$ for any solution and a solution exists. For nontrivial $P$ and
$d\le0$ a solution exists for every odd $H$ for which either a solution
exists on $H$, or $H$ has a subgroup of order $s\in\{3,5,7\}$ with
solvable quotient (meaning here that the quotient has a solution). For
$d>0$ a solution on $E_d\times H$ suffices.
\end{lemma}

\begin{proof}
With $K=G[2]$, two distinct elements $x,y$ of a $K$-coset cannot map to
one $K$-coset, by the test $(x,y,x)$. Thus $|K|^2\le|G|$, precisely the
stated inequality. At equality Lemma~\ref{res:F2:1}
supplies an involution, and the graph of any solution meets every product
of two $K$-cosets exactly once. In each diagonal product its unique point
is fixed by transposition, and all fixed points arise in this way. There
are $|G|/|K|=|K|$ diagonal products.

Allocate $\min(e,\sum_j(a_j-2))$ elementary factors among the cyclic
factors with quotas $0\le u_j\le a_j-2$. The bases $C_{2^{a_j-u_j}}$ have
solutions: every exponent at least two is a sum of twos and threes, so we
may apply Lemma~\ref{res:F4:1} along the cyclic subgroup chain, using
$C_4$ from Lemma~\ref{res:F2:1} and $C_8$ from Lemma~\ref{res:F4:3}. By
the lift, or doing nothing when $u_j=0$, each assigned block has a
solution. The remaining factor is $E_{\max(d,0)}\times H$. If $d\le0$ and
we must incorporate a subgroup $C_s$ of $H$, there is at least one cyclic
block since $P\ne1$. In its base chain adjoin $C_s$ to the first section
of order $4$ or $8$, using $C_{4s}$ or $C_{8s}$ from
Lemma~\ref{res:F4:3} and coprimality. The lift allows this odd factor.
Finish by the quotient and Lemma~\ref{res:F4:1}.
\end{proof}

\begin{lemma}\label{res:F4:3}
The following have solutions, with $F=1$ at odd order and $F=0$ at even
order:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item All types of orders given by products of two or three members of
 $\{3,5,7\}$, repetitions allowed.
\item $C_8$, $C_{2s},C_{4s},C_{8s}$ for $s=3,5,7$ (the $C_8$ is needed
 just once); $C_2\times H$ for every type of order $|H|$ a product of two
 such small primes.
\item $C_{sp}$ for $s=2,3,5,7$ and primes $7<p\le67$; also
 $E_2\times C_5,E_2\times C_7,E_3\times C_9,E_3\times C_3^2$.
\end{enumerate}
\end{lemma}

\begin{proof}\label{cert:F4:matchings}
Solutions on all $114$ groups are listed and checked in
\program{F4/matchings.py} \cite{code}: involutivity, the fixed count and
all $2\,870\,798$ ordered choices of unequal first and middle terms, and all checks pass. To see that the list in
part~\textup{(1)} is complete, consider the multiplicities of the prime
factors. Two equal factors give the cyclic and elementary abelian groups.
Three equal factors give the three types corresponding to the partitions
of $3$. A repeated factor together with a different prime gives two
types, whereas distinct prime factors give only the cyclic group. Thus
there are $3\cdot2+3=9$ types with two factors and $3\cdot3+6\cdot2+1=22$
with three, for a total of $31$ odd types.
\end{proof}

\begin{lemma}\label{res:F4:4}
For $m=2^d$, $d\ge1$, every odd $H$ of order $m+1$ gives a
fixed-point-free solution on $E_d\times H$.
\end{lemma}

\begin{proof}
Name the points of $H$ by the $m$ labels and $\infty$; use every directed
nonloop arc. Between finite names $i\ne j$, label $i\to j$ by
$(j,i)$; label both directions between $i$ and $\infty$ by $(i,i)$. Each
source has all first labels and transposition reverses the ordered labels,
giving an involution. The only repeated cells contain reverse arcs, whose
midpoint lies on the absent diagonal. Lemma~\ref{res:F2:4} applies since
the support is simple and $H$ is odd, and there are no fixed points.
\end{proof}

\subsection{Three-colorings separating multiplicative shifts}\label{part:F4:2}

The colored system in Section~\ref{part:F4:3} needs a three-coloring of
$\mathbb F_p^*$ separating each point from its images under finitely many
multipliers that satisfy no short multiplicative relation.

\begin{lemma}\label{res:F4:5}
Let $R\ge1$, $N=100R^2$. If nonzero $\rho_1,\ldots,\rho_R\in\mathbb F_p$
have no relation $\prod\rho_j^{b_j}=1$ with $0<\max|b_j|\le N$, one can
color $\mathbb F_p^*$ with three colors so that $x$ and $\rho_j x$ always
differ in color.

For indeterminates $s_1,\ldots,s_m$, $R=\binom m2$, orient each unordered
pair once, and take
\[
 v_{ij}^2=1-s_i^2/s_j^2,\qquad \rho_{ij}=(1+v_{ij})/(1-v_{ij}).
\]
Over any field of characteristic $>7$, one nonzero polynomial in the
$s_i$ of degree at most $4^R(2N+1)^R\,2RN$ can be protected to ensure the
no-relation assertion simultaneously for every orientation and every root
choice at specializations with nonzero distinct squares.
\end{lemma}

\begin{proof}
Average $\prod_j((1-\operatorname{Re}\psi(\rho_j))/2)^N$ over the
multiplicative characters $\psi$ of $\mathbb F_p^*$. By orthogonality on the cyclic group $\mathbb F_p^*$ and the relation
hypothesis, the only contributing Fourier term has all frequencies zero.
Thus the average is
$\bigl(4^{-N}\binom{2N}{N}\bigr)^R\ge(2N+1)^{-R}>(3/4)^N$. The last
inequality follows from $(4/3)^{100R}>201R^2$, true at $R=1$ and preserved
on incrementing $R$ since the left side grows by more than fourfold. For
some character each factor before raising to $N$ exceeds $3/4$, so each
$\psi(\rho_j)$ has argument strictly between $1/3$ and $2/3$ of a turn.
Color $x$ by the half-open third containing $\psi(x)$.

For the polynomial assertion put $w_{ij}^2=s_j^2-s_i^2$, so
$\rho_{ij}=(s_j+w_{ij})/(s_j-w_{ij})$. The square classes of these
radicands in the rational function field are independent, because the
prime $s_j-s_i$ has odd multiplicity in this pair only. Consequently each
sign of $w$ may be flipped alone. Indeed, inductively the previous square
roots generate a field with independent flips and with the squarefree
monomials as a basis. A square root of the next radicand in that field
would be an eigenvector of all flips, hence a scalar times a single basis
monomial, contradicting independence. This also proves the induction step
by adjoining the next root. A nonzero relation vector cannot give an
identity: flipping a participating sign would give
$\rho_{ij}^{2b_{ij}}=1$, impossible since $w_{ij}/s_j$ has nonconstant
square and is recovered from $\rho_{ij}$. Clear the relation by cross
multiplication with positive and negative exponents on opposite sides,
obtaining a nonzero difference of products of degree at most $RN$ in
$s,w$. Multiply over all $2^R$ flips; the product is even in every $w$ and
becomes a nonzero polynomial in $s$ of degree at most $2^R RN$. Multiply
over at most $2^R$ orientations and $(2N+1)^R$ nonzero vectors. All
denominators are units at the indicated specializations.
\end{proof}

\subsection{Scalar rows and backgrounds}\label{part:F4:3}

We choose the multipliers of several reciprocal rows over $\mathbb F_p$
and a supply of parameters for the later repairs.

Let $m\ge2$ and $M=m+1$, and for Lemmas~\ref{res:F4:6}
and~\ref{res:F4:7} let $p>U(m)$ be prime. A \emph{scalar row} $i$ is a
graph on $\mathbb F_p^2$, and each of its points carries the row name $i$
even when coordinates agree. Triples of row-tagged points are ordered endpoint, middle,
endpoint, and both coordinates must satisfy the progression equation. An
identical tagged triple is always allowed, and every other triple passing
the tests of the system in use is forbidden. In the \emph{odd system}, with $m=2$ and row names
$A,B$, the tested row patterns are the two constant patterns and
$(B,A,B)$, $(A,B,B)$, $(B,B,A)$. In the \emph{plain even system}, used
when $p\equiv1\pmod4$ or $m=2$, the tested patterns are $(i,k,i)$ for all
$i,k$. In the \emph{colored even system}, used when $p\equiv3\pmod4$ and
$m\ge4$, all patterns are tested, but only when the two endpoints
$(i,x,y)$ and $(j,z,w)$ have identical pairs of labels
$(\pi_x(i),\pi_y(i))=(\pi_z(j),\pi_w(j))$. Each $\pi_x$ is a permutation of
the $m$ names, fixed before the repairs.

Write $c_i$ for pairwise distinct nonzero multipliers, and call the
hyperbola $xy=c_i$ the background of row $i$. Throughout, $(a,b,c)$ is a
permutation of the weights $(1,-2,1)$. A point $(x,y)$ with product
$xy=c_iz$ in a slot of weight $a$, with remaining weights $b,c$ and rows
$j,k$, can be completed by two background points only if
\begin{equation}\label{eq:F4:6}
 D(z)=(a^2 c_i z-b^2c_j-c^2c_k)^2-4b^2c^2c_jc_k
\end{equation}
is a square, zero included, when both coordinates of the given point are
nonzero. Indeed, substituting the other abscissa $(-ax-bX)/c$ and clearing nonzero
denominators, the remaining abscissa $X$ of row $j$ satisfies
\[
 ab y X^2+(a^2xy+b^2c_j-c^2c_k)X+ab c_j x=0.
\]

\begin{lemma}\label{res:F4:6}
For each indicated system there are multipliers, and in the colored case
labels, such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The backgrounds have no forbidden triple. For the odd system $c_A$
 is a square.
\item In each row $i$ more than $10^{10} M^{12}$ parameters $t\ne0,1$ give
 strict nonsquares in~\eqref{eq:F4:6} at \emph{both} $z=t,1/t$ for all the
 tested row patterns containing the anchor at this slot, ignoring the color
 restriction.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $\eta\coloneqq\chi(-1)$. First handle all cases except the plain even system with
$p\equiv3\pmod4$ and $m=2$. Put $c_i\coloneqq \nu s_i^2$ with independent
parameters $s_i$ to be specialized; $\nu=1$ except in the colored case,
where it is any nonsquare.

For three background points with endpoint rows $i,j$ and middle row $k$
the relevant discriminant is
\begin{equation}\label{eq:F4:8}
 (c_i+c_j-4c_k)^2-4c_i c_j.
\end{equation}
It follows from the two coordinate equations by solving for the ratio of
the endpoint abscissas, or from~\eqref{eq:F4:6}. In one row the only
solutions are constant: if the middle abscissa is $u$ and the
endpoints are $u\pm r$, equating reciprocal means gives $r^2=0$.

In the odd system require $\chi(s_A^2-s_B^2)=-1$,
$\chi(s_A^2-9s_B^2)=1$. The mixed discriminants are $16c_A(c_A-c_B)$ and
$(c_A-c_B)(c_A-9c_B)$, both nonsquares. In the plain even case with $\eta=1$ require $\chi(s_i^2-s_j^2)=-1$ for each unordered pair; both
orientations have the same sign, and~\eqref{eq:F4:8} is a nonsquare for
equal endpoint rows and a different middle row.

In the colored case require~\eqref{eq:F4:8} nonsquare whenever $i\ne j$. These requirements are independent sign choices on homogeneous
linear forms in the following precise sense. For $k=i$ the expression
divided by $\nu^2$ is $(s_j^2-s_i^2)(s_j^2-9s_i^2)$. Assign the first
differences arbitrarily in one orientation, using $\eta$ when reversing, and prescribe the signs of the pair $s_j\pm3s_i$ so that the
product is negative. These forms have private projective classes for each
ordered pair since $p>10$. For three distinct indices the product factors
as the four forms $2s_k\pm s_i\pm s_j$ with both signs independent. The
support and the position of the coefficient of absolute value two
distinguish these sets of four up to exchanging the endpoint names, since
in characteristic $>10$ scaling cannot move that position, and no such
class has two-label support. Thus we may prescribe one negative and three
positive signs on each such set. All these instructions, also in the
other cases, account for scalar multiples by using the signs of the forms
as displayed and one representative per projective class.

It remains in the colored case to exclude two endpoints in the same row
$i$ with middle row $k\ne i$. For a solution with middle abscissa $u\ne0$
the endpoint abscissas must be $u(1\pm v)$ with $v^2=1-c_i/c_k$. For each
unordered pair exactly one orientation is possible, since the two
expressions $1-c_i/c_k$ and $1-c_k/c_i$ have ratio a negative square.
Protect the polynomial of Lemma~\ref{res:F4:5}, and use its three-coloring
$g$ for these ratios $\rho=(1+v)/(1-v)$; it also separates their inverses.
The two abscissas share a square class since their product is
$u^2c_i/c_k$; so do their ordinates, with the opposite class since $c_i$ is
a nonsquare. Index the names by $\mathbb Z/m$, and let $\pi_x$ be the
identity at zero and on squares and translation by $g(x)\in\{0,1,2\}$ on
nonsquares. In whichever coordinate the endpoints are nonsquares their
colors differ, ruling out equal label pairs.

We specify the further protected factors before specializing. For each
row $i$ the two roots of~\eqref{eq:F4:6} are
\[
 r_\pm=(b s_j\pm c s_k)^2/(a^2s_i^2).
\]
Collect all such roots, $0$, $1$, and the inverses of formally nonzero
roots. Protect denominators, nonzero numerators and every cross difference
between formally distinct entries, as well as the $s_i$ and the
differences of their squares. In each row prescribe signs
$e(r)=\chi(t-r)$ as follows. Put $e(0)=\eta$ and
$e(1)=-\eta$. For $j=k$ the pairs of roots are $\{w,0\}$ or $\{w,9w\}$ with
$w=s_j^2/s_i^2$, and we put $e(w)=-\eta$, $e(9w)=\eta$, including when
$w=1$. For $j\ne k$ give opposite signs to the two roots. Different such
pairs are disjoint or identical: the numerator has two-label support,
equality of normalized squared forms forces equality up to sign before
squaring, and flipping one coefficient then identifies the companion.
Finally put $e(1/r)=e(r)$ for nonzero roots. A product of two nonzero
original roots equal to one forces their numerator linear forms both to be
proportional to $s_i$, by unique factorization. Hence only constants need
checking, and $1,9,1/9$ present no conflict.

These choices work at $t$ and $1/t$: every nonzero root is a square and
$\chi(1/t-r)=\chi(-r)\chi(t) e(1/r)=e(r)$, and at zero inversion also
preserves the sign. The leading factor in~\eqref{eq:F4:6} is a square. All
formal comparisons just made hold over the field in use.

There are at most $10M^3$
original linear sign forms, at most $12m^2+2$ entries per row in the
protected lists (three possible anchor slots, and two roots and their
inverses for each choice of remaining rows), and cross differences have
cleared degree at most four. Apart from Lemma~\ref{res:F4:5} the total
protected degree, including the normalized linear differences of
Lemma~\ref{res:D7:1}, is below $10^5 M^7$. In Lemma~\ref{res:D7:1} at
most $30M^2$ forms have a given last variable: even counting every
incident triple of names with its four factors gives at most $12m^2$
besides the two-label terms. The degree from Lemma~\ref{res:F4:5} is at
most $M^{40M^2}$, since $R\le m^2$, $N\le100m^4$ and $M\ge3$. Thus
Lemma~\ref{res:D7:1} applies. After specialization, Lemma~\ref{res:D13:1}
applies to the distinct linear shifts in each row, which have at most
$30M^2$ simple private roots. In both applications the lower bound
$p2^{-30M^2}-30M^2(\sqrt p+1)$ exceeds
$M^{40M^2}+10^5M^7+10^{10}M^{12}$: for $p>M^{1000M^2}$ it exceeds
$p^{3/4}$, as one sees by dividing by $p^{3/4}$ and using $2\le M$. This
proves the asserted supplies when all multipliers lie in one square class.

In the exceptional plain case $m=2$ and $\eta=-1$, choose multipliers
$1,g$ with $\chi(g)=\chi(1-g)=-1$. Then also $\chi(1-1/g)=-1$, and the
backgrounds pass. Here the square roots of the multipliers need not lie in
the field. In an anchor row let $h$ be the other multiplier divided by its
own, so $h=g$ or $1/g$. After discarding square factors, the
identity-row tests in~\eqref{eq:F4:6} are $z(z-1)$ and $(z-1)(z-9)$. The
two additional tests are $z(z-h)$ and $R_h(z)=(z+1-4h)^2-4z$ (anchor
middle and anchor endpoint). Put $P_h(t)=t^2R_h(1/t)$ and use the signs
\begin{gather*}
 \chi(t)=\eta,\quad\chi(1-t)=-1,\quad \chi(1-9t)=\chi(1-t/9)=1,\\
 \chi(1-ht)=-1,\quad \chi(1-t/h)=-\chi(h),\quad
 \chi(P_h)=\chi(R_h)=-1.
\end{gather*}
Direct multiplication gives all four strict negative tests at both
arguments (for instance $\chi(t(t-h))=\eta\chi(-h)(-\chi(h))=-1$). The
linear roots $0,1,9,1/9,h,1/h$ are distinct after excluding
$g=\pm1,9,1/9$. The quadratic roots are $(1\pm2\sqrt h)^2$ and their
reciprocals, which are irrational and simple since $h$ is a nonsquare. The
two pairs are disjoint unless one root is $\pm1$ or their product
$(1-4h)^2$ is one, which is excluded by irrationality or by omitting
$h=1/2$ (and $h\ne0$). Applying Lemma~\ref{res:D13:1} first to the two
linear tests on $g$ minus these exclusions in both directions, then to the
eight polynomials with disjoint simple root sets (at most ten roots),
gives the supply by the same budget.
\end{proof}

\subsection{Conjugate trades}\label{part:F4:4}

We make the rows involutions with one fixed point and remove forbidden
triples one at a time by conjugating a row by a transposition.

\begin{lemma}\label{res:F4:7}
Under the hypotheses of Lemma~\ref{res:F4:6} the rows can be made graphs
of involutions $h_i$ of $\mathbb F_p$, each having exactly one fixed point,
with no forbidden triple in the prescribed system.
\end{lemma}

\begin{proof}
Begin with the reciprocal pairs. In a square row $c_i=s_i^2$ use the three
marked points
\[
 (0,s_i),\quad (s_i,0),\quad (-s_i,-s_i),
\]
retaining the other reciprocal points; in the exceptional plain case take
$s_i=1$ in its square row. In a nonsquare row choose $a_i\ne0$, put
$b_i=c_i/a_i$ and use the marks
\[
 (0,a_i),\quad (a_i,0),\quad (b_i,b_i),
\]
removing the reciprocal pair on $a_i,b_i$. Thus all rows are involutions
with one fixed point, and every unmarked point belongs to an unmarked
two-cycle. The marks are closed under transposition.

We require that, \emph{even ignoring colors}, no three marks satisfy both
progression equations except identical tagged triples. In square rows
include the following factors in the protected polynomial of
Lemma~\ref{res:F4:6} before specialization. For
each nonidentical ordered triple of square marks choose one nonzero
coordinate defect as a linear form. Such a form exists: within one row
$(0,1),(1,0),(-1,-1)$ contain no nonconstant progression in characteristic
$>3$ (the first two lie on $x+y=1$, the third does not), and for several
rows a singleton row has a nonzero
coordinate with its own variable and nonzero coefficient. There are at
most $27m^3$ extra linear factors, absorbed in the $10^5M^7$ degree budget,
since the lists and linear differences above cost at most
$4m(12m^2+2)^2+10m^2+(10M^3)^2$. In the exceptional plain case the only
square row works by itself.

Now treat the $a_i$ of nonsquare rows as independent variables. For
a triple involving at least one such row, a coordinate defect is a nonzero
Laurent polynomial unless the triple is identical. Indeed, a given mark in
such a row contributes a private monomial in some coordinate ($a_i$ on the
corresponding axis or $c_i/a_i$ on the diagonal), whose coefficient is
nonzero since no nonempty proper subset of the three weights sums to zero.
Clearing denominators in one such defect per triple and protecting the
$a_i$ gives degree at most $4(3m)^3+m<p$. A nonzero product of total
degree less than $p$ has a nonzero evaluation, by successive univariate
coefficient preservation. This proves the requirement.

Initially every forbidden triple has a mark and an unmarked point. For
each row pattern there are at most $3\cdot3\cdot2$ triples with one mark,
by the quadratic before~\eqref{eq:F4:6}: if one coordinate vanishes the
polynomial is still nonzero, since the leading and constant coefficients
cannot both vanish. Two marks force the third point, giving at most
$3\cdot9$ further triples. Thus there are at most $45m^3$ ordered
violations.

Take an unmarked point $(u,v)$ of a current violation in row $i$, with
$uv=c_i$, $u\ne v$, and a supplied parameter $t$ with $ut$ unmarked and
different from $u,v$. Since the old unmarked cycles are
reciprocal pairs, this gives four distinct sites. Conjugate the row by the
transposition of $u$ and $ut$, and mark the four resulting points
\begin{equation}\label{eq:F4:13}
 (u,v/t),\quad (v,ut),\quad (v/t,u),\quad (ut,v).
\end{equation}
Their products are $c_i/t$ and $c_it$, so~\eqref{eq:F4:6} forbids a triple
with one new and two unmarked occurrences. No other row or label rule
changes. We bound the losses from the remaining triples. Call
the first two points in~\eqref{eq:F4:13} vertical (fixed abscissa) and the
last two horizontal. A varying coordinate is a nonzero multiple of $t$ or
of $1/t$.

For one new occurrence, an old mark and an unmarked point, the fixed
coordinate of the new point forces that coordinate of the unmarked
point, and then its other coordinate by the reciprocal equation, or gives
impossibility; the varying coordinate then fixes $t$. With two old marks
the varying coordinate also fixes $t$. For two new occurrences with an old
mark, a coordinate has just one varying term if the orientations are
opposite. In the same orientation the varying terms are a multiple of $t$
and a multiple of $1/t$, or combine with nonzero weight if the same point
occurs twice. Thus at most two parameters are lost.

For two new occurrences with weights $a,b$ and an unmarked third point of
weight $c$, the product of their weighted
coordinate sums must equal $c^2 c_j\ne0$, where $j$ is the row of the
third point. In the same orientation the constant sum either vanishes
(impossible) or multiplies a nonconstant Laurent polynomial as in
the previous case. In opposite orientations, after interchanging
coordinates or slots, the product is $(A+B t^e)(C+D t^f)$ with
$A,B,C,D\ne0$ and $e,f\in\{1,-1\}$. For $e=f$ its extreme coefficient is
$BD$, and for $e=-f$ the two nonconstant coefficients are $BC$ and $AD$.
After clearing powers of $t$, at most two roots are lost in every case.
For three new occurrences, if both orientations occur then one coordinate
has just one varying term. Otherwise only two point types occur, with
distinct fixed coordinates, and no proper nonempty subset of the weights
sums to zero, so only the allowed identical triple remains.

This includes repeated slots and uses no independence between a point and
its transpose. With $E$ old marks in all, each row pattern has
at most $(E+5)^3$ assignments of slot statuses (a specific old mark, one of
the four new points, or unmarked). Each assignment involving a new point
excludes at most two parameters, except the impossible case with two
unmarked occurrences and the allowed identity. There are at most $E+2$
further exclusions from the partner condition. Throughout
$E\le3m+4\cdot45m^3$, so $2m^3(E+5)^3+E+2<10^{10}M^{12}$, and a parameter
remains by Lemma~\ref{res:F4:6}. Every surviving violation predates the
trade, contains no inserted point, and has an unmarked point since the
original marks alone were safe. The selected violation disappears, so at
most $45m^3$ steps suffice. Conjugation keeps the fixed count.
\end{proof}

\begin{lemma}\label{res:F4:7a}
The conclusion of Lemma~\ref{res:F4:7} holds also at $m=2$ for all primes
$p>2^{29}$.
\end{lemma}

\begin{proof}
For $m=2$ the proofs of Lemmas~\ref{res:F4:6} and~\ref{res:F4:7} work for $p>2^{29}$ with the following smaller bounds, in place of the
cutoff and the supply of Lemma~\ref{res:F4:6}\textup{(2)}.

There are at most four linear forms in the square-root parameters (the
factors of the two differences in the odd case, or of one in the plain
case). Even with the extra conditions on marked triples from
Lemma~\ref{res:F4:7}, the protected degree is below $30000$: the lists have
at most $50$ entries per row, and one can use
$4\cdot2\cdot50^2+10\cdot 2^2+\binom42+6^3$. Thus
$p/16-4(\sqrt p+1)>30000$ suffices for Lemma~\ref{res:D7:1}. The
exceptional case uses only two signs for $d$ and at most ten additional
exclusions. The degree for the nonsquare marks is at most $4\cdot6^3+2$.

We need at most ten character tests with at most sixteen roots for each
switch. Indeed, the one-row signs use the four shifts $0,1,9,1/9$. For the
odd system at anchor $A$ the mixed patterns have both remaining rows equal
to $B$, which adds at most the four shifts $h,9h,1/h,1/(9h)$, where
$h=c_B/c_A$. At anchor $B$ there are three mixed roles up to endpoint
reversal: endpoint with middle $A$, endpoint with middle $B$, and middle
with endpoints in different rows. For each role require a negative sign on
the monic root-pair quadratic at $t$ and on its reciprocal-root monic
quadratic at $t$. This works because the two
roots are nonzero squares, so at $1/t$ the factor removed is a square. The
three original pairs are identical or disjoint by the two-label argument
of Lemma~\ref{res:F4:6}, and their inverse pairs are disjoint from all
originals and from the one-row shifts by the same formal comparisons and
protection. After merging identical pairs, these at most six quadratic
tests and the four linear ones have private simple roots. In the plain
case with one square class there is only the extra midpoint pair
$\{0,h\}$ and one mixed endpoint pair, together with inverses, using at
most two extra shifts and two quadratics. The exceptional case already
uses at most eight tests with ten roots. Thus Lemma~\ref{res:D13:1} gives
at least
\[
 p/1024-16(\sqrt p+1)>153000
\]
parameters in each row. Both displayed lower bounds increase from
$2^{29}$ on, as one sees by writing them as quadratics in $\sqrt p$.

There are at most five ordered patterns, hence $E\le6+4\cdot45\cdot5=906$
old marks. For one new occurrence and at least one mark, choose the new
slot and point, the marked slot and mark, and the last row. The fixed
coordinate determines the last point \emph{even when it is marked}, since
the retained part of each row is a partial bijection independent of $t$
apart from deletions (we use the full old graph for an upper bound). This
excludes at most $3\cdot4\cdot2\cdot E\cdot2=48E$ values. With two new
occurrences choose the other slot, the two new points, and either one old
mark or the unmarked row; this excludes at most $2\cdot3\cdot16(E+2)$
values by Lemma~\ref{res:F4:7}. Three new occurrences exclude at most
$2\cdot4^3$. Including the partner exclusions, the total is at most
$E+2+48E+96(E+2)+128\le131692<153000$.
\end{proof}

\begin{theorem}\label{res:F4:8}
For primes $p>B(2)$ each $C_s\times C_p$, $s=3,5,7$, has a solution with
$F=1$. For $d\ge1$, $m=2^d$ and primes $p>B(m)$, $E_d\times C_p$ has a
solution with $F=m$.
\end{theorem}

\begin{proof}
Use Lemma~\ref{res:F4:7a} for two rows and Lemma~\ref{res:F4:7} otherwise.
In the odd system use the following involutions $\sigma$ of the first
factor, given by their lists of images:
\[
 C_3:(0,2,1),\qquad C_5:(0,2,1,4,3),\qquad C_7:(0,3,5,1,6,2,4).
\]
Apply $\sigma$ to the first coordinate, $h_A$ to the scalar over $0$, and
$h_B$ over every other element. Since $\sigma$ preserves these row types,
the map squares to the identity, and only the row over $0$ can supply a
fixed point. For $s=5,7$ the nonconstant progressions preserved by
$\sigma$ are, up to endpoint reversal, exactly $(j,0,s-j)$ with
$1\le j\le(s-1)/2$; for $s=3$ all three choices of middle occur. The
program \program{F4/sigma_survivors.py} confirms these short lists. Thus
every nonconstant projected survivor gives a mixed pattern forbidden by
Lemma~\ref{res:F4:7}, even if scalar coordinates repeat, and a constant
projection leaves the one-row test.

In the even systems, let $\pi_x$ be the identity throughout in the plain
case. On the group use the graph arrows
\[
 (\pi_x(i),x)\longmapsto (\pi_y(i),y),\qquad y=h_i(x).
\]
They give one image per input, and the reverse arrow is present because
$h_i$ is an involution. Each row contributes precisely one fixed point. In
$E_d$ the progression equation means equality of the endpoint labels, both
for inputs and for outputs. Thus every surviving triple would be among the
scalar tests, coincident endpoints included, and only identical tagged
points are allowed.
\end{proof}

\subsection{Reduction to finite lists}\label{part:F4:5}

Subgroup chains reduce existence to finite lists of groups.

\begin{theorem}\label{res:F4:9}
Fix an integer $D\ge1$. For finite abelian groups of even order and
deficit $d\le D$, the bound $|G[2]|^2\le |G|$ suffices for an
AP-destroying involution if and only if there is such an involution on
every group in the following lists:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $C_{2p}$ for primes $67<p\le B(2)$;
\item $E_d\times H$ for $2\le d\le D$ and every odd abelian type $H$ with
 $2^d+1<|H|<2^{d+1}$, omitting the cases of Lemma~\ref{res:F4:3};
\item $E_d\times C_p$ for $2\le d\le D$ and primes $2^{d+1}<p\le B(2^d)$.
\end{enumerate}
For odd order, existence on every finite abelian group other than
$C_3,C_5,C_7$ is equivalent to existence on all $C_{sp}$ with
$s\in\{3,5,7\}$ and $67<p\le B(2)$ prime. This equivalence holds both with
one fixed point required throughout and with no fixed-count condition
throughout.
\end{theorem}

\begin{proof}
The listed groups belong to the class tested, so the tests are necessary. For sufficiency we use chains of subgroups with prescribed
successive quotient orders whose product is the group order. Subgroups of every order
dividing the group order exist, by choosing subgroups of the cyclic
prime-power factors. Choose the first
subgroup and continue in the quotient, taking inverse images. Only the
orders are prescribed, so when an order admits several types we need all
of them. Lemma~\ref{res:F4:1} combines solutions on the successive
quotients and multiplies their fixed counts.

Call $3,5,7$ small primes and count prime factors with multiplicity. In
odd order, if there are at least two small factors, group them into pairs
and triples; Lemma~\ref{res:F4:3} handles every such section. Every
individual prime factor larger than seven gives a section with a solution
with one fixed point by Theorem~\ref{th:A.5}. If there is just one
small factor $s$ and a larger prime factor $p$, group them together. This
section is cyclic of order $sp$. Use Lemma~\ref{res:F4:3} for $p\le67$,
the odd test list for $67<p\le B(2)$ and Theorem~\ref{res:F4:8} for
$p>B(2)$. This proves both odd-order implications, with the identity for
the trivial group.

A lone small prime with no other factor gives an obstruction even for
arbitrary permutations. Indeed, translate the output to normalize
$f(0)=0$, which preserves every progression equation. For $n=3,5,7$ and
every permutation $(b_1,\ldots,b_{n-1})$ of $1,\ldots,n-1$, with $b_0=0$
and indices modulo $n$,
\[
 \prod_{m=0}^{n-1}\prod_{r=1}^{n-1}
 \bigl(b_{m-r}+b_{m+r}-2b_m\bigr)\equiv0\pmod n,
\]
as the complete enumeration \program{F4/small_primes.py} shows; since $n$
is prime this means that some factor vanishes.

Now take $G=P\times H$ of even order as in Lemma~\ref{res:F4:2}. For
$d\le0$, if $|H|$ has exactly one small factor $s$, absorb a subgroup of
order $s$ into a cyclic $2$-block by that lemma. The odd quotient then has
only larger prime factors. In every other case the unconditional odd
constructions just given apply to $H$ itself. Thus no odd test-list
hypothesis is needed in the even-order reduction.

For $d>0$ the torsion bound gives $n=|H|>2^d$ by parity, and
Lemma~\ref{res:F4:2} reduces the problem to $E_d\times H$. For $d=1$, if
there is one small factor or at least three, combine one of them with
$C_2$. If there are exactly two, combine both with $C_2$.
Lemma~\ref{res:F4:3} applies in either case, leaving zero or at least two
small factors in the odd quotient. If there are no small factors, take any
prime factor $p$ of $n$ together with $C_2$ and use Lemma~\ref{res:F4:3},
list~\textup{(i)} or Theorem~\ref{res:F4:8} according to the size of $p$.
The remaining factors are all larger than seven.

In every positive rank a prime divisor $p>B(2^d)$ of $n$ suffices without
any test-list hypothesis. If $n/p$ has zero or at least two small
factors, use Theorem~\ref{res:F4:8} on $E_d\times C_p$ and the odd
construction on the quotient. If it has exactly one small factor $s$, use
$C_2\times C_s$ for one dimension and combine the remaining $d-1$
dimensions with $C_p$. For $d=1$ use Theorem~\ref{th:A.5} on $C_p$
alone. For $d>1$ use Theorem~\ref{res:F4:8}, since
$B(2^{d-1})\le B(2^d)$. All remaining prime factors exceed seven.

Finally induct on $n$ simultaneously for $1\le d\le D$. Rank one is
settled. For $d\ge2$ and $2^d<n<2^{d+1}$, use Lemma~\ref{res:F4:4} at
$n=2^d+1$ and Lemma~\ref{res:F4:3} or list~\textup{(ii)} otherwise. For
prime $n>2^{d+1}$ use list~\textup{(iii)} or Theorem~\ref{res:F4:8}. If
$n>2^{d+1}$ is composite, let $p$ be its smallest prime divisor and put $n'\coloneqq n/p\ge p$. When $p<2^d$ take $k=\lfloor\log_2 p\rfloor$. Then
$1\le k<d$, $p>2^k$ and $n'>2^{d-k}$ since $p<2^{k+1}$. Otherwise take
$k=1$, for which $n'\ge p\ge2^d>2^{d-1}$ and $p>2$. Choose a subgroup
$C_p\le H$. Both $E_k\times C_p$ and the quotient $E_{d-k}\times(H/C_p)$
satisfy the torsion bound and have smaller odd part and positive rank at
most $D$. Induction and Lemma~\ref{res:F4:1} give the desired solution.
\end{proof}

\subsection{Two scalar rows}\label{aux:F5}\label{part:F5:1}

We construct solutions with one fixed point on $C_{sp}$, $s\in\{3,5,7\}$,
$67<p\le2^{29}$, from two scalar rows over $\mathbb F_p$.

\begin{lemma}\label{res:F5:1}
Let $p>7$ be prime and let $A,B$ be graphs of involutions of
$\mathbb F_p$, with one fixed point in $A$. Suppose that for the ordered
patterns
\[
 AAA,\quad BBB,\quad BAB,\quad ABB,\quad BBA
\]
three points in the indicated graphs satisfy the vector midpoint equation
only for three identical points with identical tags. Then the three
required cyclic groups at $p$ have one-fixed-point AP-destroying
involutions.
\end{lemma}

\begin{proof}
Use the odd-system construction of Theorem~\ref{res:F4:8}: on $C_s\times\mathbb F_p$ apply respectively
$(0,2,1)$, $(0,2,1,4,3)$, $(0,3,5,1,6,2,4)$ to the first coordinate, $A$
over $0$ and $B$ elsewhere. Each list is involutive with sole fixed point
$0$ and preserves row types. As shown there, the nonconstant projected
survivors have middle $0$ and opposite endpoints, together with the other
two choices of middle for $s=3$. These give precisely tests among the
mixed patterns, even for constant scalar coordinates. Constant
projections require the single-row tests. The fixed count is that of $A$,
and the product is cyclic since $s$ and $p$ are distinct primes.
\end{proof}

For $c\ne0$ write $H_c=\{(x,y):xy=c\}$. A row of multiplier $c$ will
consist of ordinary points from $H_c$ and a finite transposition-closed
list of exceptions, called marks. We \emph{do not} mark a retained fixed
point of $H_c$. All graph tests use the weights $(1,-2,1)$, allowing
permutations of the slots together with their weights.

\begin{lemma}\label{res:F5:2}
Fix a point $(x,y)$ of weight $a$, and let the remaining weights be $b,e$
and the corresponding backgrounds $H_j,H_k$. A completion with first
remaining abscissa $X$ requires
\begin{equation}\label{eq:F5:2}
 ab yX^2+(a^2xy+b^2j-e^2k)X+abjx=0.
\end{equation}
If $X$ and $Z=(-ax-bX)/e$ are nonzero this is also sufficient on the full
backgrounds. For $y\ne0$ its discriminant is
\begin{equation}\label{eq:F5:3}
 (a^2xy-b^2j-e^2k)^2-4b^2e^2jk.
\end{equation}
For $j=k=c$, the middle and endpoint discriminants, respectively, are
$16w(w-c)$ and $(w-c)(w-9c)$ at $w=xy$. Three points of the same
background can satisfy the equation only if identical.
\end{lemma}

\begin{proof}
Substitute $Z$ and multiply $ay+bj/X+dk/Z=0$ by $XZ$ and then by $-e$.
Expanding the discriminant of the quadratic gives~\eqref{eq:F5:3}. In one
background write the abscissas as $u-v,u,u+v$; the ordinate equation gives
$u^2=u^2-v^2$, since all three denominators and $2c$ are nonzero.
\end{proof}

\subsection{Seeds for large primes}\label{part:F5:2}

For $p>3\,000\,000$ character sums give the multipliers, the initial marks
and two supplies of repair parameters.

\begin{lemma}\label{res:F5:3}
Let $p>3\,000\,000$ be prime and $\eta=\chi(-1)$. There is $r\ne0$,
$h=r^2$, such that
\begin{equation}\label{eq:F5:4}
 \chi(1-h)=-1,\qquad \chi(1-9h)=1,\qquad
 0,1,9,1/9,h,9h,1/h,1/(9h)\text{ are distinct}.
\end{equation}
Use multipliers $1,h$ for $A,B$, and in a row of scale $q=1,r$ replace
$(q,q)$ by the two marks $(0,q),(q,0)$ to make a graph on the whole field.
The choice can be made with all these extra properties:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Neither $3r^2/2$ nor $3r^2$ belongs to $\{r,-r\}$.
\item No two initial $B$ marks, allowing repetitions, complete to a point
 in $H_1$ in any role.
\item No point of $P=\{(0,1),(1,0),(-1,-1)\}$ and initial $B$ mark
 complete to a point of $H_h$ or an initial $B$ mark in any role.
\end{enumerate}
There are more than $185\,000$ parameters $t\ne0,1$ for which the two
discriminants in Lemma~\ref{res:F5:2} are strict nonsquares for $w=ht,h/t$
with $c=h$. There are more than $6\,500$ for which they are strict
nonsquares for $w=t,1/t$ with \emph{both} $c=1,h$.
\end{lemma}

\begin{proof}
For $k$ distinct shifts and any strict signs on the associated monic
linear polynomials, Lemma~\ref{res:D13:1} gives at least
\[
 L_k(p)=p/2^k-(k/2-1+2^{-k})\sqrt p-k
\]
parameters. Indeed, every subproduct has private simple roots, the
absolute Fourier coefficients are $2^{-k}$, and the weighted sum of the
nonempty subset sizes minus one per nonempty subset is $k/2-1+2^{-k}$. The
error for zeros is at most $k$. The expressions $L_4$ and $L_8$ increase
for $p\ge3\,000\,000$ (differentiate in $\sqrt p$), and at this endpoint
they exceed $185\,655$ and $6\,507$, respectively.

For~\eqref{eq:F5:4} assign the four signs of $r-1,r+1,r-1/3,r+1/3$ so that
their two pair products are $-\eta$ and $\eta$, respectively, which
accounts for the factors $-1$ and $-9$. Delete $r=0$. The eight listed
shifts are distinct Laurent polynomials: within each equal exponent the
coefficients differ, since $p>3\,000\,000$. Clearing $r^2$ in each
difference costs at most four roots, hence at most $112$ deletions.
Property~1 costs at most eight more. For property~2 the forced point is
$r$ times a constant vector, so its product minus $1$ has nonzero constant
term; there are at most $6\cdot 2^2$ choices of weights and marks, costing
at most $48$ roots. In property~3, for a protected axis point and a $B$
mark, the forced product is zero or a constant times $r$, never
identically $r^2$, and for $(-1,-1)$ the forced product has nonzero
constant term. This costs at most $6\cdot3\cdot2\cdot2=72$ roots. A triple
with the protected point and two $B$ marks has a coordinate defect with
nonzero constant term, costing at most $6\cdot3\cdot 2^2=72$ more. Thus
the choices exist.

For the first supply prescribe on $t$ minus the first four shifts
in~\eqref{eq:F5:4} the signs $(\eta,-\eta,\eta,\eta)$. Divide the
discriminant products by $h^2$ to use $c=1$ and $w=t,1/t$. At $t$ the two
signs are the products of the first and second, and of the second and
third signs. At $1/t$ use $\chi(1-t)=-1$ and $\chi(1-9t)=1$, with
denominators $t^2$. For the second supply append the signs
$(-\eta,\eta,-\eta,\eta)$ on the last four shifts. This gives
$\chi(t-h)=-\eta$, $\chi(t-9h)=\eta$, $\chi(1-ht)=-1$ and
$\chi(1-9ht)=1$, using that $h$ is a square, so it also works for $c=h$.
All requirements are strict, and $L_4,L_8$ apply.
\end{proof}

\begin{lemma}\label{res:F5:4}
Under Lemma~\ref{res:F5:3} there are no mixed triples on the full
backgrounds. Within either seeded row, up to endpoint reversal and
coordinate transposition, the only possible violation is the axis endpoint
$(0,q)$ with middle abscissa $3q/2$ and other endpoint abscissa $3q$. In a
mixed triple whose $A$ point lies in $P$, the only possible initial
violation up to these symmetries has endpoint $(0,1)$ in $A$, middle
abscissa $3h/2$ and other endpoint abscissa $3h$ in $B$.
\end{lemma}

\begin{proof}
For an $A$ background point use~\eqref{eq:F5:3} with $w=1$, $c=h$
and~\eqref{eq:F5:4}. For a point $(0,q)$ with two points from $H_c$, a
middle placement forces opposite abscissas and hence opposite ordinates,
which is impossible. An endpoint placement forces abscissas $X,2X$ and
$q+c/(2X)=2c/X$, giving $X=3c/(2q)$. The transposed point is covered by
symmetry. In one row the two distinct axis marks force a third product
$q^2/4$ or $-2q^2$, neither $q^2$ nor zero, and a repeated mark forces the
identical triple. In the protected mixed tests involving a $B$ mark use
property~3. For $(-1,-1)$ with two ordinary $B$ points the
full-background test applies.
\end{proof}

\subsection{Asymmetric repair}\label{part:F5:3}

We repair first the row $B$, which occurs twice in each mixed pattern.
A switch in $B$ may create a mixed violation provided it contains an
ordinary point of $A$ that a later switch can move. Once $B$ is frozen,
each remaining mixed violation contains exactly one mark of $B$, so the
number of switches needed in $A$ is bounded independently of $p$.

\begin{lemma}\label{res:F5:5}
In a row with multiplier $c$, take an ordinary two-cycle $(u,v),(v,u)$,
$uv=c$, $u\ne v$. For $t\ne0,1$ with $ut$ in a different ordinary
two-cycle, conjugate by exchanging $u$ and $ut$. The four new points to
mark are
\begin{equation}\label{eq:F5:6}
 (u,v/t),\quad(v,ut),\quad(v/t,u),\quad(ut,v).
\end{equation}
In a seeded row as modified by such switches, if there are $E$ old marks
then at most $E+3$ choices fail the partner condition. For testing
triples the following bounds hold per choice of slots, weights and named
point types, independently of the prior switches:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item One new point, one specified old point and one point in a specified
 old graph cost at most one $t$.
\item Two new occurrences and a specified old point or a point in a
 specified full background cost at most two $t$.
\item Three new occurrences of specified types cost at most two $t$ for
 nonidentical triples.
\end{enumerate}
\end{lemma}

\begin{proof}
The formula follows by tracing the two exchanged two-cycles.
The bad abscissas are among the old mark sites, the retained fixed point
and $u,v$. Call the first two types in~\eqref{eq:F5:6} vertical and the
others horizontal. With one new point, its fixed coordinate forces that
coordinate of the last old graph point, and thus the whole point by
bijectivity. The varying coordinate determines $t$ if possible. Deletions
from the old graph can be ignored for this bound.

For two new occurrences in the same orientation, their weighted varying
sum is a nonconstant Laurent polynomial: either the exponents are
opposite, or the same point type is repeated with nonzero weight sum. Thus
a specified third point costs at most two roots after clearing $t$. For a
third point on a background, the product of the two weighted coordinate
sums must be the nonzero multiplier times the square of the third weight.
The sum of the fixed coordinates must therefore be nonzero, giving the
same bound. In opposite orientations a specified third point fixes $t$ by
one coordinate. For a background the product is $(U+Vt^e)(W+Yt^f)$ with
all four coefficients nonzero and $e,f\in\{-1,1\}$. For $e=f$ the extreme
coefficient $VY$ is nonzero, and for $e=-f$ the two nonconstant terms have
coefficients $UY$ and $VW$. Equating to a constant gives at most two
roots. With three new occurrences of both orientations a coordinate has
just one varying term. With a single orientation the two available fixed
coordinates are distinct and no proper nonempty subset of the three
weights sums to zero, so only an identical triple is possible.
\end{proof}

\begin{lemma}\label{res:F5:6}
For the data of Lemma~\ref{res:F5:3} one can perform at most two switches
in $B$, leaving at most ten $B$ marks, so that $BBB$ is safe, no mixed
triple uses an $A$ point in $P$, and two $B$ marks cannot complete to any
point of $H_1$.
\end{lemma}

\begin{proof}
Test only these three requirements. At the start the last holds, and
the other two have at most two violation classes in total by
Lemma~\ref{res:F5:4}. Each class has an ordinary nonfixed $B$ point, by
Lemma~\ref{res:F5:3}\textup{(1)} and $3r/2,3r\notin\{r,-r\}$. Choose one
such cycle from a surviving violation and use the first supply of
Lemma~\ref{res:F5:3}. By~\eqref{eq:F5:6} the new products are $ht$ and
$h/t$, so a $BBB$ triple with a single new point and two ordinary points
is impossible. We exclude all other new violations of the three
requirements, with the following overcounts, where $E\le6$ before a
switch.

In $BBB$, one new point with an old mark costs at most $3\cdot4\cdot2E$,
two new points at most $3\cdot16\cdot2(E+1)$, and three new points at
most $2\cdot4^3$, by Lemma~\ref{res:F5:5}. For the protected mixed tests
choose the $A$ slot and the protected point in $3\cdot3$ ways; per choice,
one new $B$ point with any old $B$ point costs at most $2\cdot4$, and two
new ones at most $16\cdot2$. For two $B$ marks with $H_1$, choose the $A$
slot in three ways; per choice, one new point with an old mark costs at
most $2\cdot4E$, since the background is a partial bijection, and two new
points at most $16\cdot2$.

Including $E+3$ for partners, the sum is below $2000$, so a parameter
exists. The chosen violation class disappears, since deletion and
insertion respect transposition and endpoint reversal, and no new tested
violation arises. Any surviving violation uses only original points
untouched so far, with the original movable cycle still available. This
proves the bound of two switches.
\end{proof}

\begin{lemma}\label{res:F5:7}
For every prime $p>3\,000\,000$ the graphs required by
Lemma~\ref{res:F5:1} exist.
\end{lemma}

\begin{proof}
With $B$ frozen by Lemma~\ref{res:F5:6}, every remaining mixed violation
contains an ordinary nonfixed $A$ point and exactly one $B$ mark: two marks
are excluded, and two ordinary $B$ points are excluded
by~\eqref{eq:F5:4}. Up to transposition there are at most five $B$ marks
to consider. Choose the weight $-2$ among the $A$ point, the $B$ mark and
the ordinary $B$ point in three ways (endpoint reversal is immaterial).
For each choice, \eqref{eq:F5:2} has at most two solutions, since the
leading and constant coefficients cannot both vanish when no mark is
$(0,0)$. Thus there are at most $30$ mixed violation classes, plus at most
one $AAA$ class by Lemma~\ref{res:F5:4}, and each contains a movable $A$
cycle.

Switch such an $A$ cycle using the second supply of Lemma~\ref{res:F5:3}.
Both $AAA$ triples and mixed triples with one new and two ordinary
occurrences are excluded by the product tests. Before a switch let $E$ be
the current number of $A$ marks, at most $2+4\cdot30=122$ through the first
$31$ switches. For one new point and an old mark, transpose to make the
new point vertical (two choices) and assign the middle weight to the new
point, the old mark or the remaining point. This costs at most $6E$ for
$AAA$ and $6\cdot10$ for mixed triples, using the old graph for the
remaining point, and covers two old marks too. Two new points occur only
in $AAA$. Up to reversal the old slot is the middle or an endpoint. Put
the first new occurrence in a prescribed one of the two remaining slots,
made vertical by transposition; the second occurrence has four choices,
repeats included, and the old point is either a specified mark or lies in
the full background. This costs at most $2\cdot2\cdot4\cdot2(E+1)=32(E+1)$
by Lemma~\ref{res:F5:5}. Three new points cost at most $2\cdot4^3$. With
the partner cost the total is at most
\[
 125+6\cdot122+60+32\cdot123+128=4981<6500.
\]

The choices counted after transposition are valid since each graph and
its marks are closed under transposition, including the inserted set at
the same $t$. Every switch kills the selected class without creating a new
one. As in Lemma~\ref{res:F5:6} any survivor consists of untouched points,
so the process ends within $31$ steps. Both rows still have one fixed
point, since the initial rows did and every switch was a conjugation.
\end{proof}

\subsection{Primes below three million}\label{part:F5:4}

For $67<p\le3\,000\,000$ the solutions are checked by computer
\cite{code}.

\begin{lemma}\label{res:F5:8}
For $67<p\le270$ prime and $s=3,5,7$ all $114$ cyclic groups in question
admit one-fixed-point AP-destroying involutions.
\end{lemma}

\begin{proof}
The program \program{F5/oddmatch.c} finds an involution of each group by a
local search on matchings, and then checks, independently of the search,
involutivity, the fixed count and the progression condition for every
ordered pair of distinct first and middle terms. These are all the
required tests, since the first and middle terms determine the third and
equality of the first two forces equality throughout. All $97\,711\,840$
tests pass.
\end{proof}

\begin{lemma}\label{res:F5:9}
For every prime $271\le p\le3\,000\,000$ there is a pair of graphs
satisfying Lemma~\ref{res:F5:1}, each with exactly one fixed point.
\end{lemma}

\begin{proof}
For each such prime, \program{F5/oddrow.c} produces two rows, each given by
a nonzero square multiplier $c$ and a finite list of exceptional sites,
every other nonzero input $x$ being mapped to $c/x$. The program
\program{F5/oddverify.c} checks independently that the list of primes is
complete, that each row is an involution with exactly one fixed point,
and that no forbidden triple of Lemma~\ref{res:F5:1} occurs. Triples
without exceptional points are excluded by the discriminants of
Lemma~\ref{res:F5:2}, triples with one exceptional point by
solving~\eqref{eq:F5:2}, and triples with two by locating the forced third
point. All $216\,759$ primes pass, with $10\,345\,324$ exceptional sites
in total and at most $66$ in any row $A$; the script \program{F5/run.sh}
runs both programs, and \program{F5/oddverify-checks.md} lists the tests in
detail.
\end{proof}

\subsection{The classification in odd order}\label{sec:111}\label{part:F5:5}

We now complete the proof of Theorem~\ref{th:16}.

\begin{theorem}\label{res:F5:main}
For each $s\in\{3,5,7\}$ and each prime $67<p\le 2^{29}$ the group
$C_{sp}$ has an AP-destroying involution with exactly one fixed point.
Consequently a finite odd-order abelian group has such an involution if
and only if it is not $C_3,C_5,C_7$; the same classification holds for
AP-destroying involutions with no fixed-count requirement.
\end{theorem}

\begin{proof}
Lemma~\ref{res:F5:8} covers $67<p\le270$ directly. For $271\le p\le
3\,000\,000$ Lemma~\ref{res:F5:9}, and for $p>3\,000\,000$
Lemma~\ref{res:F5:7}, supply the graphs of Lemma~\ref{res:F5:1}, which
then gives the groups. This covers the full range $67<p\le2^{29}=B(2)$ and
proves the first assertion.

These groups form the odd test list of Theorem~\ref{res:F4:9}, whose
proof multiplies fixed counts by Lemma~\ref{res:F4:1}, so it gives a
solution with one fixed point on every odd-order group other than
$C_3,C_5,C_7$; for $p>3\,000\,000$ Lemmas~\ref{res:F5:1}
and~\ref{res:F5:7} also replace Theorem~\ref{res:F4:8} for the sections
$C_{sp}$. The groups $C_3,C_5,C_7$ admit no AP-destroying permutation, by
the proof of Theorem~\ref{res:F4:9}. The construction with one fixed
point gives unrestricted existence, so both classifications follow.
\end{proof}

\begin{theorem}\label{th:16}
A finite abelian group of odd order admits an AP-destroying involution
with exactly one fixed point if and only if it is not isomorphic to
$C_3$, $C_5$ or $C_7$. The same criterion holds for AP-destroying
involutions with no restriction on the number of fixed points and for
arbitrary AP-destroying permutations. In particular, the trivial group
is included.
\end{theorem}

\begin{proof}
If $G$ is not isomorphic to $C_3$, $C_5$ or $C_7$,
Theorem~\ref{res:F5:main} gives the required involution, built from
Theorem~\ref{th:A.5} on the prime factors $p>7$, from
Lemma~\ref{res:F4:3} and from the groups $C_{sp}$; for the trivial group it
is the identity. Conversely $C_3$, $C_5$, $C_7$ admit no AP-destroying
permutation, by the proof of Theorem~\ref{res:F4:9}. The three criteria
therefore coincide.
\end{proof}

\section{Involutions of even order}\label{sec:even-involutions}

This section proves Theorems~\ref{th:17} and~\ref{th:18} and Corollary~\ref{th:deficit10}. Theorem~\ref{th:17} decides when a group of even order and deficit at most one admits an AP-destroying involution, and Corollary~\ref{th:deficit10} extends this to deficit at most ten. Theorem~\ref{th:17} also shows that the torsion criterion is exact for $2$-groups, and shows that when $|G[2]|^2=|G|$ every AP-destroying involution has exactly $|G[2]|$ fixed points. Theorem~\ref{th:18} constructs fixed-point-free AP-destroying involutions of $C_2^d\times H$ and gives Theorem~\ref{h:fixedfree}. All three are proved at the end of the section.

\subsection{Lifting involutions}\label{aux:F6}

We construct an AP-destroying involution on $C_2\times(F,+)$ for every finite field $F$ of odd order $q>25$. Recall that a map $f$ destroys APs if $x+z=2y$ and $f(x)+f(z)=2f(y)$ imply $x=y=z$; the case $x=z$ is included.

For a graph entry $f(i,x)=(j,y)$ call $(i,j)$ its label and $(x,y)$ its projection. In a simultaneous AP the two endpoints have the same label, since twice either middle bit is zero in $C_2$, and the projected middle is the coordinatewise average of the projected endpoints. We use the diagonal labels for reciprocal graphs and the off-diagonal labels only for the exceptions, so an exceptional endpoint is never paired with an ordinary one.

\begin{lemma}\label{res:F6:1}
Let $F$ have odd order $q>25$, and let $\chi$ be its quadratic character extended by $\chi(0)=0$. There exist $h,t\in F^*$ with $1,h,t$ distinct such that
\[
\chi(1-h)=\chi(1-1/h)=\chi(1-1/t)=\chi(1-h/t)=-1,
\qquad \frac{h}{4t}\notin\{0,1,h,t\}.
\]
\end{lemma}

\begin{proof}
Put $\eta=\chi(-1)$. The nonzero squares form a subgroup of index two, since squaring is two-to-one, so $\chi$ is multiplicative and sums to zero. For distinct $r,s\in F$,
\[
\sum_{x\in F}\chi((x-r)(x-s))=-1,
\]
because the term at $s$ vanishes and elsewhere the summand equals $\chi((x-r)/(x-s))$, whose argument runs bijectively over $F\setminus\{1\}$.

For $h\ne0,1$ the first two signs are equivalent to $\chi(h)=\eta$ and $\chi(1-h)=-1$, by $1-1/h=-(1-h)/h$. Summing $(1+\eta\chi(h))(1-\chi(1-h))$ over $F$ gives $q+1$, since $\sum_h\chi(h(1-h))=-\eta$. The terms at $0$ and $1$ are $0$ and $1+\eta$. Hence exactly $(q-\eta)/4$ choices of $h$ work. Fix one.

For $u=1/t$ sum $(1-\chi(1-u))(1-\chi(1-hu))$ over $F$. The product of the two linear arguments has distinct roots $1,1/h$ and leading coefficient $h$, so the sum is $q-\chi(h)=q-\eta$. At $u=0$ the summand is zero, and at $1$ and $1/h$ it is $2$ by the first two signs. Thus $(q-\eta)/4-1$ nonzero values of $t$ give both remaining signs, none equal to $1$ or $h$. The last condition removes at most four values, namely $h/4$, $1/4$ and the roots of $4t^2=h$. Since $(q-\eta)/4-1>4$, a choice remains.
\end{proof}

\begin{lemma}\label{res:F6:2}
Let $F,h,t$ satisfy Lemma~\ref{res:F6:1} and put $D=\{0,1,h,t\}$. There exists $b\in F^*$ such that, setting
\[
a=1/b,\qquad c=hb/t,\qquad \ell=t/b,
\qquad P=(0,c),\quad Q=(a,0),\quad R=(b,\ell),
\]
we have $a\ne b$, $c\ne \ell$, $a\ne c$, $b\ne \ell$. Moreover the product of the coordinates of the midpoint of any two distinct members of $\{P,Q,R\}$ lies outside $D$.
\end{lemma}

\begin{proof}
Choose a nonzero square $w=b^2$. The four inequalities exclude, respectively, the values $1,t^2/h,t/h,t$ for $w$. The midpoint products are
\[
\begin{array}{c|ccc}
\text{pair}&P,Q&P,R&Q,R\\ \hline
\text{product}& ac/4 & b(c+\ell)/4 &(a+b)\ell/4\\
 &h/(4t)&(hw/t+t)/4&(t/w+t)/4 .
\end{array}
\]
The first lies outside $D$ by Lemma~\ref{res:F6:1}. The other two are injective functions of $w\in F^*$, so excluding $D$ removes at most eight more values. There are $(q-1)/2>12$ nonzero squares.
\end{proof}

\begin{theorem}\label{res:F6:3}
For any finite field $F$ of odd order $q>25$, the additive group $C_2\times(F,+)$ admits an AP-destroying involution.
\end{theorem}

\begin{proof}
Take the parameters of Lemmas~\ref{res:F6:1} and~\ref{res:F6:2}, and use the three transpositions
\[
(0,0)\longleftrightarrow(1,c),\qquad
(0,a)\longleftrightarrow(1,0),\qquad
(0,b)\longleftrightarrow(1,\ell).
\]
On all remaining sites put
\[
f(i,x)=(i,C_i/x),\qquad C_0=1,\quad C_1=h.
\]
The transpositions are disjoint by nonvanishing and $a\ne b$, $c\ne \ell$. The omitted nonzero pair of each row is closed under its reciprocal rule, since $ab=1$ and $c\ell=h$. Hence the remaining sites are permuted involutively, and $f$ is an involution.

All graph projections are distinct. The two ordinary rows have products $1$ and $h$, distinct from one another and from the exceptional products $0$ and $t$, and within an ordinary row the first coordinate distinguishes entries. The label $(0,1)$ has projections $P,Q,R$, and $(1,0)$ has their transposes. The four axis points are distinct by $a\ne c$ and nonvanishing, and $R$ differs from its transpose by $b\ne \ell$. In particular the origin is not a projection. If the endpoints coincide, the projected middle is their common projection, and uniqueness forces the same middle entry.

Suppose next that two distinct endpoints occur in a simultaneous AP. They have equal labels. For an off-diagonal label Lemma~\ref{res:F6:2} excludes the midpoint, because transposition commutes with averaging and preserves the coordinate product, and every projection has product in $D$.

For a diagonal label $(i,i)$ the projections are $(u,C_i/u)$ and $(v,C_i/v)$ with $u,v$ distinct and nonzero, and their midpoint is
\[
(\mu,\nu)=\left(\frac{u+v}{2},\frac{C_i \mu}{uv}\right).
\]
If $\mu=0$ this is the origin. Otherwise $s=\mu\nu\ne0$, and
\[
1-\frac{C_i}{s}=1-\frac{uv}{\mu^2}=\left(\frac{u-v}{2\mu}\right)^2
\]
is a nonzero square. A projection would need $s\in\{1,h,t\}$. If $s=C_i$ the left side is zero, and in every other case its character is $-1$ by Lemma~\ref{res:F6:1}.
\end{proof}

\begin{corollary}\label{res:F6:4}
Every $C_{2p}$ with $p$ an odd prime admits an AP-destroying involution. More generally, let $G$ be a finite abelian group of even order with odd part $H$ and Sylow $2$-subgroup
\[
C_2^e\times\prod_{j=1}^r C_{2^{a_j}},\qquad a_j\ge2,\qquad
\delta=e-\sum_{j=1}^r(a_j-2).
\]
For $\delta\le1$, existence of an AP-destroying involution is equivalent to $|G[2]|^2\le |G|$, or equivalently $|H|\ge 2^\delta$. In particular, at $\delta=1$ it is equivalent to $H$ being nontrivial.
\end{corollary}

\begin{proof}
For $p>25$, reduction modulo $2$ and $p$ identifies $C_{2p}$ with $C_2\times(\mathbb F_p,+)$, since the kernel is zero by coprimality and the orders agree. Transport Theorem~\ref{res:F6:3} through this isomorphism; this covers in particular every $67<p\le2^{29}$. The odd primes $p\le 67$ are covered by Lemma~\ref{res:F4:3}.

For necessity, distinct elements $x,y$ of one $G[2]$-coset cannot have images in one $G[2]$-coset, by the test $(x,y,x)$. Thus $|G[2]|\le |G|/|G[2]|$. Substituting $|G[2]|=2^{e+r}$ and $|G|=2^{e+\sum_j a_j}|H|$ gives the stated inequality on $H$.

For sufficiency apply Theorem~\ref{res:F4:9} with ceiling one. Its finite inputs, with their prescribed fixed counts, are Lemma~\ref{res:F4:3}, and its large-prime inputs on $C_s\times C_p$ and $E_d\times C_p$ are Theorem~\ref{res:F4:8}. At ceiling one only the list of groups $C_{2p}$ with $67<p\le2^{29}$ remains, and these were treated above. Since $|H|$ is odd, $|H|\ge2$ means $|H|\ge3$.
\end{proof}

\subsection{Symmetric sets and matching windows}\label{aux:F7}\label{part:F7:1}\label{part:F7:2}\label{part:F7:3}\label{part:F7:4}\label{part:F7:5}

We give a sufficient condition for a fixed-point-free AP-destroying involution on $E_d\times H$, where $E_d=C_2^d$ and $H$ is finite abelian of odd order, in terms of pairings inside the translates of a symmetric subset of $H$. Write $m=2^d$ and $k=|H|-m$. The main uniform consequence is existence whenever $1\le k<m$ and $H$ contains a cyclic subgroup of order at least $2k$. This includes every cyclic $H$ with $m<|H|<2m$.

Call a subset $B\subseteq H$ \emph{admissible} if $B=-B$, $0\in B$, and the following pairing condition holds. Write $A=H\setminus B$, and for each $u\in H$ put
\[
W_u=A\cap(u+B).
\]
There must be involutions $P_u$ of $W_u$ (fixed points allowed, and the empty map on the empty set) such that for each $i\in A$ the partners $P_u(i)$ over $u\in i-B$ are distinct and include $i$. Here $|A|$ is arbitrary. In particular, $B=H$ is admissible vacuously.

\begin{lemma}\label{res:F7:1}
If $B$ is admissible with $|A|=m=2^d$, then $E_d\times H$ has a fixed-point-free AP-destroying involution, including the repeated-endpoint test.
\end{lemma}

\begin{proof}
Use $A$ as the $m$ names of the elements of $E_d$ via any bijection. Define a symmetric relation $R$ on $A$ by $iRj$ when $P_u(i)=j$ for some $u$; symmetry follows from involutivity. Each row of $R$ has $|B|$ entries, including the diagonal, and for each $iRj$ the witnessing $u$ is unique and also witnesses $jRi$.

Take the loopless graph on $H$ with all edges between $A$ and $B$, none within $B$, and the pairs outside $R$ within $A$. A port is a name at one end of an edge. On $\{i,j\}$ inside $A$ use port $j$ at $i$ and $i$ at $j$. On $\{i,b\}$ with $i\in A$, $b\in B$ use $P_{i-b}(i)$ at $i$ and $i$ at $b$. Each vertex uses each port exactly once: at $i$ the two kinds of edge give the complement of its $R$-row and the row itself, and at $b$ this follows from complete adjacency to $A$. Exchanging the two port-vertex pairs of each edge gives a fixed-point-free involution.

For an oriented edge $x\to y$, record its two ports in that order. In a surviving progression of the graph the two endpoint records coincide, since $E_d$ has exponent two, and the middle pair of odd coordinates is the coordinatewise midpoint in $H^2$, since doubling is bijective. Identical endpoint arcs force the same middle arc by simplicity, hence the same graph point; this covers repeated endpoints. Records outside $R$ occur only once. For a record $(j,i)$ in $R$ the only arcs are
\[
i\longrightarrow i-u,\qquad j-u\longrightarrow j,\qquad P_u(i)=j.
\]
Their midpoint has both coordinates $(i+j-u)/2$, which is impossible as there are no loops; this includes $i=j$. Thus $x+z=2y$ and $f(x)+f(z)=2f(y)$ force $x=y=z$.
\end{proof}

\begin{lemma}\label{res:F7:2}
In $C_s$ for $s$ odd, every centered interval $B=[-(k-1)/2,(k-1)/2]$ of odd size $k$ with $2k<s$ is admissible.
\end{lemma}

\begin{proof}
Translating $A$ and $B$ by the same element preserves the pairing condition, since the windows translate without changing $u$. We may therefore compute with $A=[0,M-1]$ and $B=[-k,-1]$, where $M=s-k>k$. For $u=1,\ldots,s-1$ the window is the integer interval
\[
[L_u,U_u]=[\max(0,u-k),\min(M-1,u-1)],
\]
because $i-b$ lies between $1$ and $s-1$ for these representatives, with no wrap. The window at $u=0$ is empty. Reflect each window by $P_u(i)=L_u+U_u-i$. The sums $L_u+U_u$ are strictly increasing and are
\[
0,1,\ldots,k-1;\qquad k+1,k+3,\ldots,2M-k-1;\qquad 2M-k,\ldots,2M-2,
\]
for $u\le k$, $k<u\le M$ and $M<u<s$ respectively, the last range being empty if $k=1$. Hence each $i$ has distinct partners as integers in $[0,M-1]$. Every even sum $2i$ in $[0,2M-2]$ occurs because $k$ is odd, and the window with that sum contains its center $i$, which supplies the self-partner.
\end{proof}

\begin{lemma}\label{res:F7:3}
If $B$ is admissible in a subgroup $K\le H$, it is admissible in $H$.
\end{lemma}

\begin{proof}
Keep the old maps for $u\in K$. For $u\notin K$ the window is the whole translate $u+B$, and the reflection $i\mapsto 2u-i$ preserves it because $B=-B$. For $i\notin K$ these partners are $i-2b$ with $u=i-b$, $b\in B$. They are distinct because $H$ has odd order, and include $i$ because $0\in B$. No such window meets $K$.
\end{proof}

Lemmas~\ref{res:F7:1}--\ref{res:F7:3} give the uniform consequence stated above, because a cyclic subgroup of order at least $2k$ has odd order and hence order greater than $2k$.

\begin{lemma}\label{res:F7:4}
If $B_i$ is admissible in $H_i$ for $i=1,2$, then $B_1\times B_2$ is admissible in $H_1\times H_2$.
\end{lemma}

\begin{proof}
Write $u=(u_1,u_2)$ and split its window according to whether the first coordinate lies outside or inside $B_1$. The two pieces are
\[
W^1_{u_1}\times(u_2+B_2),\qquad [B_1\cap(u_1+B_1)]\times W^2_{u_2}.
\]
On the first piece use $P^1_{u_1}$ and the reflection $x_2\mapsto 2u_2-x_2$. On the second use $x_1\mapsto u_1-x_1$ and $P^2_{u_2}$; this coordinate map interchanges the two membership conditions by symmetry of $B_1$. Both products are involutions. For a fixed vertex the piece is fixed and the choices of $u_1,u_2$ are independent. Each reflection gives distinct partners as its parameter varies, with self-partner at $u_2=x_2$ on the first piece and at $u_1=2x_1$ on the second, where $x_1\in B_1=-B_1$. The other coordinates have the required property by assumption.
\end{proof}

\begin{lemma}\label{res:F7:5}
With the hypotheses of Lemma~\ref{res:F7:4}, if at least one $B_i$ has no nonzero element killed by $3$, then
\[
B=(B_1\times\{0\})\cup(\{0\}\times B_2)
\]
is admissible in $H_1\times H_2$.
\end{lemma}

\begin{proof}
For a parameter $u$ on one coordinate axis, use on that axis the given window involution (the window for $u=0$ is empty). The remaining points of the window occur in pairs $u\pm b$ for nonzero $b$ in $B$ on the other axis, and we exchange those points. For $u=(a,b)$ off both axes start with reflection about $u$, keeping each pair whose two members lie outside $B$, including the singleton $u$. An element of $u+B$ belongs to $B$ only when one coordinate is cancelled and the surviving coordinate lies in the corresponding $B_i$. This happens exactly when $a\in B_1$ and $b\in B_2$, and then the two removed points are $(0,b)$ and $(a,0)$. Pair their orphaned partners
\[
(2a,b)\quad\text{and}\quad (a,2b),
\]
which are distinct and off both axes. This gives involutions of all windows.

For uniqueness regard each orbit as an unordered pair, with equal entries for a singleton. Call the pairs supplied by the original window involutions of the factors \emph{internal}. Each such pair lies on one axis and determines its parameter by the distinct-partner property in that factor. The two axes meet only at the origin, which lies in $B$ and hence in no window.

No other pair lies on a single axis. Indeed, a reflection pair $x,y$ with off-axis center $u$ satisfies $x+y=2u$; if both points lay on one axis, the coordinate vanishing there would vanish in $2u$, hence in $u$ because the factors have odd order. For a nonzero center on an axis, the other pairs are obtained by adding and subtracting a nonzero vector on the other axis, so both points are off the axes, and the same holds for the orphan pairs. Thus internal pairs coincide with no other pair.

Among the remaining pairs, a reflection pair determines its parameter by its midpoint, and its difference has at most one nonzero coordinate because each offset lies in $B$. An orphan pair has difference $(a,-b)$ in the displayed order, with both coordinates nonzero, so its ordered display determines $a$ and $b$. The same pair displayed in the opposite order for another center $(a',b')$ would require $a'=2a$, $b'=2b$, $2a'=a$, $2b'=b$, hence $3a=3b=0$, which the hypothesis excludes since $a\in B_1$ and $b\in B_2$ are nonzero. Thus no pair repeats across parameters. Self-partners on the axes come from the original systems, and off the axes from the center itself.
\end{proof}

The hypothesis on $3$-torsion is needed: in $C_3\times C_3$ with $B_1=B_2=C_3$, the centers $(1,1)$ and $(2,2)$ would both use the pair $\{(2,1),(1,2)\}$.

\begin{lemma}\label{res:F7:6}
For $1\le d\le10$ and $2^d<|H|<2^{d+1}$ all odd abelian types have fixed-point-free AP-destroying involutions on $E_d\times H$.
\end{lemma}

\begin{proof}
Induct on $d$. The case $|H|=m+1$ follows from Lemmas~\ref{res:F7:1}--\ref{res:F7:3} with $B=\{0\}$, or from Lemma~\ref{res:F4:4}. For any other order, suppose that a proper divisor $a>1$ of $|H|$ satisfies
\[
2^{\lfloor\log_2 a\rfloor}\,2^{\lfloor\log_2(|H|/a)\rfloor}=m,
\]
and let $K\le H$ be a subgroup of order $a$, which exists by the structure theorem for finite abelian groups. Both $a$ and $|H|/a$ are odd and greater than one, so the two ranks $\lfloor\log_2 a\rfloor$ and $\lfloor\log_2(|H|/a)\rfloor$ are positive, sum to $d$ and are smaller than $d$, and $K$ and $H/K$ lie strictly inside their bands. By induction and Lemma~\ref{res:F4:1}, applied to the subgroup $E_{\lfloor\log_2 a\rfloor}\times K$, the group $E_d\times H$ carries an involution with $0\cdot0=0$ fixed points. By symmetry it suffices to try $a\le\sqrt{|H|}$.

For the remaining orders write $H=C_{n_1}\times\cdots\times C_{n_r}$ with $3\le n_1\mid\cdots\mid n_r$. If $n_r\ge 2k$, the uniform consequence of Lemmas~\ref{res:F7:1}--\ref{res:F7:3} applies. Exactly $32$ types remain, none with $d\le4$; the smallest are $C_7^2$ for $d=5$ and $C_5\times C_{15}$ for $d=6$, and the full list is \program{F7/remaining_types.md}. For each of them \program{F7/port_witnesses.cpp} \cite{code} constructs ports on the arcs $x\to x+s$, for $s$ in a symmetric list of $m$ nonzero shifts, with the two orientations of each edge exchanged as in Lemma~\ref{res:F7:1}, and checks that the result is a fixed-point-free involution with distinct projections, and that for any two arcs with the same ordered pair of ports the midpoint of their projections is not the projection of an arc. As in the proof of Lemma~\ref{res:F7:1}, this covers all ordered tests, including repeated endpoints.
\end{proof}

The admissibility lemmas combine into a recursive test. For an odd abelian group $J$, let $\mathcal B(J)$ be the family of subsets of $J$ defined by recursion on $|J|$ as follows, with $\mathcal B(\{0\})=\{\{0\}\}$. It contains $J$ itself; the members of $\mathcal B(K)$ for every proper subgroup $K<J$; if $J$ is cyclic, the centered intervals of Lemma~\ref{res:F7:2}; and, for every internal direct product $J=J_1\oplus J_2$ with both factors nontrivial and all $B_i\in\mathcal B(J_i)$, the product $B_1\times B_2$, together with the union of the axis copies of $B_1$ and $B_2$ when the hypothesis of Lemma~\ref{res:F7:5} holds. Finally $\mathcal B(J)$ contains all images of these sets under automorphisms of $J$, and no other sets. Automorphisms transport windows and conjugate their involutions, so every member of $\mathcal B(J)$ is admissible, $J$ itself vacuously and the other members by Lemmas~\ref{res:F7:2}--\ref{res:F7:5}.

Define $T(e,J)$ to be false unless $e\ge1$ and $2^e<|J|<2^{e+1}$. Within this range $T(e,J)$ is true exactly when at least one of the following holds: (i) $e\le10$; (ii) some $B\in\mathcal B(J)$ has $|B|=|J|-2^e$; (iii) for some $1\le t<e$ and some nontrivial proper subgroup $K<J$, both $T(t,K)$ and $T(e-t,J/K)$ hold.

\begin{theorem}\label{res:F7:7}
If $T(d,H)$ holds, then $E_d\times H$ has a fixed-point-free AP-destroying involution. If $2^d<|H|<2^{d+1}$ and $T(d,H)$ fails, then $d\ge11$, $|H|>2^d+1$, and $H$ is noncyclic of exponent less than $2(|H|-2^d)$.
\end{theorem}

\begin{proof}
Cases (i) and (ii) are Lemma~\ref{res:F7:6} and Lemma~\ref{res:F7:1}. In case (iii) apply Lemma~\ref{res:F4:1} to the subgroup $E_t\times K$ of $E_e\times J$, with quotient $E_{e-t}\times(J/K)$, after applying induction to both smaller ranks; the result again has no fixed points. If $T(d,H)$ fails in the band, then $d\ge11$ by (i), and $|H|\ne2^d+1$ because $\{0\}\in\mathcal B(H)$. The largest invariant factor of $H$ is less than $2(|H|-2^d)$, since otherwise the corresponding cyclic subgroup would contain a centered interval of size $|H|-2^d$, which lies in $\mathcal B(H)$ by Lemmas~\ref{res:F7:2} and~\ref{res:F7:3}. In particular $H$ is noncyclic.
\end{proof}

The recursion does not capture every construction. Take $d=11$ and $H=C_3^7$, so that $|H|-2^{11}=139$. In an elementary abelian $3$-group every member of $\mathcal B(H)$ is a subgroup. Indeed, the only proper centered interval used in $C_3$ is $\{0\}$, in an axis union one factor set must be $\{0\}$ because every nonzero element has order three, and products, inclusions and automorphisms preserve subgroups. Hence no member of $\mathcal B(H)$ has size $139$, which is not a power of three. The ranks forced by the band for $3^j$, $1\le j\le6$, are $1,3,4,6,7,9$, so complementary ranks sum to $10$ and never to $11$. Thus $T(11,C_3^7)$ is false. Nevertheless $2^{11}<3^7<2^{12}$, and the rank-seven construction of Section~\ref{aux:F9} gives a fixed-point-free AP-destroying involution on $E_{11}\times C_3^7$.

\subsection{Elementary ternary groups}\label{aux:F9}\label{part:F9:1}\label{part:F9:2}\label{part:F9:3}\label{part:F9:4}\label{part:F9:5}

We now take the odd factor elementary abelian of exponent three. For $r\ge1$ put
\[
 H_r\coloneqq\mathbb F_3^r,\qquad
 d_r\coloneqq\lfloor\log_2(3^r)\rfloor,\qquad k_r\coloneqq3^r-2^{d_r}.
\]
Theorem~\ref{res:F9:main} gives, for every $r\ge1$, a permutation $f$ of $E_{d_r}\times H_r$ with $f^2=\mathrm{id}$ and $f(X)\ne X$ for every $X$, such that for all $X,Y,Z$ in this group
\[
X+Z=2Y,\qquad f(X)+f(Z)=2f(Y)\quad\Longrightarrow\quad X=Y=Z,
\]
including triples with $X=Z$.

We say that $r$ \emph{splits} if $d_i+d_{r-i}=d_r$ for some $1\le i<r$. At a split the product of the involutions for ranks $i$ and $r-i$ suffices. By Lemma~\ref{res:F9:6} the nonsplitting ranks through $52$ are $1,2,7,12$, and every nonsplitting rank $r>12$ has $k_r/3^r<1/70$.

\begin{lemma}\label{res:F9:1}\label{th:18a}
Let $H$ be finite abelian of odd order, let $0\in B=-B\subseteq H$, and define $A$ and $W_u$ as in Section~\ref{aux:F7}. If $B$ is admissible and $|A|=2^d$, there is a fixed-point-free AP-destroying involution on $E_d\times H$.

For $H=H_r$, the sets $V_u=W_u\setminus\{u\}$ are even. In this case pairwise edge-disjoint perfect matchings on the $V_u$ suffice for admissibility, allowing the empty matching.
\end{lemma}

\begin{proof}
The first assertion is Lemma~\ref{res:F7:1}. For the second, $B\cap(u+B)$ is preserved by $x\mapsto u-x$, which has a fixed point there exactly when $u/2=-u\in B$, that is, when $u\in B$. As $|B|$ is odd, $|W_u|=|B|-|B\cap(u+B)|$ is odd exactly when $u\notin B$, which is exactly when $u\in W_u$. The matchings on $V_u$ extend to involutions on $W_u$ by fixing $u$ when present. This gives exactly one self-partner at each $i\in A$, and any other repetition would repeat an unordered matching edge.
\end{proof}

\begin{lemma}\label{res:F9:2}
Let $k\ge4096$ be an integer. Suppose at most $210k$ even sets $V_j$ on a common ground set of at most $210k$ vertices satisfy
\[
|V_j|\ge 15k/16-1,\qquad |V_j\cap V_l|\le k/16\ (j\ne l),\qquad
|\{j:x\in V_j\}|\le k\quad\text{for every }x.
\]
Then one can choose a perfect matching on each $V_j$ with no edge repeated.
\end{lemma}

\begin{proof}
The argument is a finite version of the sequential random choice of edge-disjoint perfect matchings in Barber, Glock, K\"uhn, Lo, Montgomery and Osthus \cite[Lemma~3.10]{Barber}, whose hypotheses are asymptotic. We prove the bounds needed here directly by a switching count.

First, a simple graph on an even number $n$ of vertices with minimum degree at least $n/2$ has a perfect matching. Otherwise two unmatched vertices of a maximum matching have no unmatched neighbors, and their degree sum is at least $n$. Each matched edge contributes at most two to this sum, since three incidences would allow replacing it by two edges to the two unmatched vertices. The sum is therefore at most $n-2$, a contradiction.

If each vertex has at most $\Delta$ nonneighbors other than itself and $n-1-2\Delta>0$, then in a uniform perfect matching, when one exists, a given edge $xy$ occurs with probability at most
\[
\frac1{n-1-2\Delta}.
\]
Indeed, from any matching containing $xy$, orient another matched edge as $ab$ in one of $n-2$ ways. At most $2\Delta$ choices fail to allow $xa$ and $yb$. A switch from $xy,ab$ to $xa,yb$ has a unique inverse given the new matching and the ordered pair $x,y$, read off from their new partners. Counting matchings without $xy$ against those with it proves the bound.

Process the sets in a fixed order. At step $j$, if the previously used edges inside $V_j$ have maximum degree greater than $k/4$, declare a failure, take the empty edge set and continue. Otherwise choose a uniform perfect matching among the unused edges in $V_j$; this is possible because $n=|V_j|\ge15k/16-1$ gives $n-1-k/4\ge n/2$. Conditional on the past, for any later set $V_l$ and $x\in V_j\cap V_l$, the probability that step $j$ pairs $x$ into $V_l$ is at most
\[
\frac{k/16}{15k/16-2-k/2}\le\frac16,
\]
by summing the switching bound over candidate partners, and it is zero on a failed step.

Fix $l$ and $x\in V_l$. The number $S$ of previously used edges from $x$ into $V_l$ is a sum of at most $k$ indicators from the earlier sets containing $x$, each with conditional success probability at most $1/6$. Iterating conditional expectation, each step multiplies $\mathbb E(3/2)^S$ by at most $1+(1/2)/6$, so this moment is at most $e^{k/12}$. Thus
\[
\Pr(S>k/4)\le e^{k/12}(3/2)^{-k/4}\le e^{-k/60}.
\]
Here and below $\log$ is natural, and $\log t\ge 2(t-1)/(t+1)$ for $t\ge1$, by differentiation. The union bound over $(l,x)$ is at most $(210k)^2e^{-k/60}<1$. In fact even $3(210k)^2e^{-k/80}<1$ for $k\ge4096$: the expression decreases there, and at $k=4096$ the polynomial factor is less than $2^{42}$ while $e^{4096/80}>2^{51}$. With positive probability no step fails.
\end{proof}

\begin{lemma}\label{res:F9:3}
If $k\ge4096$ is odd and $3^r\ge70k$, there is an admissible set of size $k$ in $H_r$.
\end{lemma}

\begin{proof}
Take a subspace $K$ whose order is the smallest power of three at least $70k$, so that $70k\le |K|<210k$. We first find $0\in B=-B\subset K$ of size $k$ with
\[
C(w)\coloneqq |B\cap(w+B)|< k/16\qquad(0\ne w\in K).
\]
Include zero, and include each of the $(|K|-1)/2$ nonzero opposite pairs independently with probability $\rho=(k-1)/(|K|-1)\le1/70$. For fixed $w\ne0$, partition $K$ into cosets of $\langle w\rangle$. The line through zero contributes at most three to $C(w)$, and the other lines come in disjoint opposite pairs. On one line of such a pair the number $Y$ of selected points has distribution $\mathrm{Bin}(3,\rho)$, since its three points belong to different opposite pairs, and its negative has the same count. Each line contributes $\binom{Y}{2}$, because each unordered pair of distinct points has exactly one ordering with difference $w$. The contributions of different line pairs are independent. Therefore
\[
\begin{aligned}
\mathbb E\,2^{C(w)/2}
&\le 2^{3/2}\big(1+3\rho^2(1-\rho)+7\rho^3\big)^{(|K|-3)/6}\\
&\le 3\exp\big((|K|-3)(3\rho^2+4\rho^3)/6\big)\le 3e^{k/135},
\end{aligned}
\]
using $(|K|-3)\rho\le k$ and $1/140+2/(3\cdot70^2)<1/135$. Consequently
\[
\Pr(C(w)\ge k/16)\le3\exp(k/135-k\log(2)/32)\le3e^{-k/80}.
\]
The number of selected pairs is binomial with integral mean $(k-1)/2$, which is a mode: for $n_K\coloneqq(|K|-1)/2$ the ratio of consecutive masses at $j\to j+1$ is $(n_K-j)\rho/((j+1)(1-\rho))$, greater than one for $j\le n_K\rho-1$ and less than one for $j\ge n_K\rho$. Hence $\Pr(|B|=k)\ge1/(n_K+1)\ge1/|K|$. The probability that some $w$ is bad is at most $3|K| e^{-k/80}<1/|K|$ by the numerical estimate in the proof of Lemma~\ref{res:F9:2}, so a simultaneous choice exists.

Apply Lemma~\ref{res:F9:1} inside $K$, omitting $V_0=\varnothing$. For $u\ne0$ we have $|V_u|\ge k-C(u)-1\ge15k/16-1$, and for distinct centers $u,v$ the intersection $V_u\cap V_v$ has size at most $C(u-v)$ by translation. Every vertex lies in at most $k$ of the sets, since $i\in u+B$ implies $u\in i-B$. Lemma~\ref{res:F9:2} gives the required matchings, so $B$ is admissible in $K$, and Lemma~\ref{res:F7:3} shows that it is admissible in $H_r$.
\end{proof}

\begin{lemma}\label{res:F9:4}
If $k\ge7$ is odd and $3^r>k^5$, then $H_r$ has an admissible set of size $k$.
\end{lemma}

\begin{proof}
Choose $s=(k-1)/2$ vectors $e_1,\ldots,e_s$ such that every subset of at most six is linearly independent. At each step avoid all sums of five terms taken from zero and the signed vectors already chosen, repetitions allowed. There are at most $k^5$ such sums, and they include the span of any at most five earlier vectors because the only nonzero scalars are $\pm1$. This gives the independence inductively.

Let $B=\{0,\pm e_1,\ldots,\pm e_s\}$. An expression of weight $j$ is a sum of $j$ signed vectors with distinct indices. By the six-vector condition, two equal expressions of weight at most three have the same signed summands up to order; in particular weight, indices and signs are determined in this range.

Start with the reflection $i\mapsto 2u-i$ on the full translate $u+B$. If $u=0$ the window is empty. If $u$ has weight one, the deleted points $(u+B)\cap B$ are $0,u,-u$, a set stable under the reflection. If $u$ has no expression of weight at most two, nothing is deleted, since $B-B$ has only weights at most two. In these cases use the restricted reflection.

It remains to treat $u=a+b$ of weight two. Fix an ordering of the two signed vectors and a signed vector $c$ on a third index, which exists since $s\ge3$. Exactly $a$ and $b$ are deleted: adding $-a$ or $-b$ gives $b$ or $a$, adding $a$ or $b$ gives weight two, and adding any signed vector on a third index gives weight three. The reflection mates of the deleted points are $u+b$ and $u+a$. Break the intact reflection pair $u+c,u-c$ and use instead
\[
\{u+a,u+c\},\qquad \{u+b,u-c\},
\]
keeping all other intact reflection pairs and the central fixed point. This is an involution of the window.

Each remaining reflection edge determines its center by its midpoint. No new pair is a reflection edge at any center, since its difference has weight two whereas reflection differences lie in $2B=B$. A new pair also determines its center: its endpoint of weight two gives the indices of $a$ and $b$, with one sign reversed, and its endpoint of weight three on those indices gives their original signs. Thus no new pair repeats at distinct centers. Every $i\in A$ is its own partner exactly at the center $i$. This proves admissibility.
\end{proof}

\begin{lemma}\label{res:F9:5}
In $H_7$ there is an admissible $B$ of size $139$. Consequently $E_{11}\times H_7$ has a fixed-point-free AP-destroying involution.
\end{lemma}

\begin{proof}
The program \program{F9/rank_seven.py} \cite{code} gives an explicit set $B$ of size $139$ in the subgroup of the first six coordinates, with matchings on the windows inside that subgroup and reflections outside it. It checks the admissibility conditions of Lemma~\ref{res:F9:1} directly: each $P_u$ is an involution of $W_u$, and for each $i\in A$ the $139$ partners are distinct and include $i$, for $2048\cdot139=284672$ ordered incidences in all. Since $2187-139=2048=2^{11}$, Lemma~\ref{res:F9:1} gives the involution.
\end{proof}

\begin{lemma}\label{res:F9:6}
The nonsplitting ranks through $52$ are $1,2,7,12$. For every nonsplitting $r>12$, $k_r/3^r<1/70$.
\end{lemma}

\begin{proof}
The first assertion is checked with exact binary lengths by \program{F9/nonsplitting_ranks.py}.

For the second put $\alpha=\log_2 3$ and $\theta_j=j\alpha-d_j$. If $r>12$ and $\theta_r\ge\theta_{12}$, subtracting $12\alpha$ from $r\alpha$ gives $d_{r-12}=d_r-d_{12}$, a split. Thus at a nonsplitting rank $r>12$,
\[
\frac{k_r}{3^r}=1-2^{-\theta_r}<1-2^{-\theta_{12}}=\frac{7153}{531441}<\frac1{70},
\]
since $3^{12}=531441$, $2^{19}=524288$ and $70\cdot7153=500710$.
\end{proof}

\begin{theorem}\label{res:F9:main}
For all $r\ge1$, $E_{d_r}\times H_r$ admits a fixed-point-free AP-destroying involution in the stated repeated-endpoint sense.
\end{theorem}

\begin{proof}
Induct on $r$. At a split, the group is the direct product of the groups of the two smaller ranks. The product of their involutions has no fixed point, and the two progression equations hold componentwise, forcing equality in each factor. This is also the split case of Lemma~\ref{res:F4:1}.

For $r=1,2$ use $B=\{0\}$, whose nonempty windows are singletons and whose complement has size $2^{d_r}$. For $r=7$ apply Lemma~\ref{res:F9:5}, and for $r=12$ apply Lemma~\ref{res:F9:3} with $k=7153$ and then Lemma~\ref{res:F9:1}. Every other nonsplitting rank has $r\ge53$ by Lemma~\ref{res:F9:6}. Write $k=k_r$, a positive odd integer since $3^r$ lies strictly between consecutive powers of two. If $k\ge4096$, Lemmas~\ref{res:F9:6} and~\ref{res:F9:3} give an admissible set of size $k$. If $k<4096$, then $k^5<2^{60}<3^{53}\le3^r$. Moreover $k\equiv1$ or $3\pmod8$ since $d_r\ge3$, and $3\nmid k$ since $3\nmid 2^{d_r}$. Thus either $k=1$, handled by $B=\{0\}$, or $k\ge7$, handled by Lemma~\ref{res:F9:4}. In every case the complement has size $2^{d_r}$, and Lemma~\ref{res:F9:1} completes the induction.
\end{proof}

\subsection{Directed bijections and large ratios}\label{aux:F8}

We now construct AP-destroying involutions of $E_d\times C_p$ when the prime $p$ exceeds $2^{d+1}$. Throughout this subsection and the next, $d\ge2$, $m=2^d$, $Q=m/2$, $p>4Q$ is prime and $\kappa\coloneqq(p-1)/2$. As in Section~\ref{aux:F6}, the equation in each coordinate of $E_d$ says only that the endpoint labels agree, and arithmetic on labels is arithmetic on names.

Let $\mathcal D$ be the set of pairs $(d,p)$ with $d\ge2$ and $p$ prime satisfying $2^{d+1}<p\le B(2^d)$, where $B(m)=(m+1)^{1000(m+1)^2}$ is the bound of Section~\ref{aux:F4}. We use the following conditions on $(d,p)$.
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=3.2em]
\item[\textup{(W)}] $p\ge12096\max(Q,400)$.
\item[\textup{(S$_1$)}] $p\le5Q$, $5\lceil Q/6\rceil\le Q$ and $\kappa\ge35\lceil Q/18\rceil+34$.
\item[\textup{(S$_2$)}] For some integer $j\ge0$, the numbers $k=8\cdot2^j$ and $n=33\cdot3^j$ satisfy $k\le Q$, $p\le kQ$ and $\kappa\ge n\lceil Q/(2k)\rceil+n-1$.
\item[\textup{(C)}] $p\equiv1\pmod4$, $p-1>8m+8$ and
\[
 \frac{p}{2^{m+1}}-(m+1)(\sqrt p+1)>1+m(m-1)+\binom{m-1}{2}.
\]
\end{enumerate}
Let $\mathcal P$ be the set of pairs satisfying (W), (S$_1$), (S$_2$) or (C), or $p\le41$. We construct an AP-destroying involution for every pair in $\mathcal P$, without fixed points unless the pair satisfies only (C).

\begin{lemma}\label{res:F8:1}\label{part:F8:1}
Split the labels into $A,B$ of size $Q$. Let $g:A\times C_p\to B\times C_p$ be bijective. An entry $(i,x)\mapsto(j,y)$ has label pair $(i,j)$ and projection $(x,y)$. Suppose its support $U$ has no repeated projections, misses its transpose $U^t$, and the midpoint of distinct entries with the same label pair is outside $U\cup U^t$. Then $g$ on the first half and $g^{-1}$ on the second give a fixed-point-free AP-destroying involution.
\end{lemma}

\begin{proof}
This involution interchanges the halves. Equal endpoint labels force one orientation for both endpoints, and transposing all three entries if necessary gives forward endpoints. Distinct endpoints are covered by the midpoint condition. Identical endpoints force the same middle projection because $p$ is odd, hence the very same entry by simplicity and disjointness. This is the criterion of Lemma~\ref{res:F2:4} with the symmetry built in.
\end{proof}

\begin{lemma}\label{res:F8:2}
For every power of two $Q\ge2$ and $b\ge Q$ there is a bijection on $Q$ labels times the integer interval $[0,b)$ for which equal endpoint labels on both sides and both exact integer scalar midpoint equations imply constancy.
\end{lemma}

\begin{proof}
For $Q\ge4$ this is Lemma~\ref{res:F3:1} with rank $\log_2Q\ge2$. For $Q=2$ and $2\le b\le7$ the program \program{F8/two_labels.py} of~\cite{code} lists the images in order of the site number $ib+x$ and checks every entry.

For $b\ge8$ induct on $b$, writing $b=4c+r$ with $0\le r<4$. Map residues modulo four by $(0,1,3,2)$ in image order, adding one modulo four to all outputs if $r=3$. This preserves $[0,r)$ (for $r=3$ it fixes the excluded residue $3$), so matched classes have the same length $c$ or $c+1$, which is at least two and smaller than $b$. For odd step the output endpoints have opposite parities, and for step two the repeated endpoint and the middle have images of opposite parities, so the residue map destroys nonconstant progressions. Use the inductive bijection on labels and indices within matched classes. The exact equations force constant residues, and after subtracting the respective starts and dividing by four they become the inductive test.
\end{proof}

\begin{lemma}\label{res:F8:3}
Set $N\coloneqq12096=64\cdot7\cdot27$. There is an AP-destroying permutation $\varphi$ of $C_N$ with $\varphi(s)\equiv9s\pmod{16}$. For each $0<r<N$ coprime to $N$, some $c\in\{3,7,\ldots,63\}$ gives, with $\pi(s)=\varphi(s)+cr\pmod N$, integers $0\le\Lambda_s\le200$ satisfying
\begin{equation}\label{eq:F8:span}
 \Lambda_s-\Lambda_{s-r}=\mathbf1_{s<r}-\mathbf1_{\pi^{-1}(s)<r}.
\end{equation}
Subscripts are cyclic and comparisons use least nonnegative residues.
\end{lemma}

\begin{proof}
The program \program{F8/least_spans.c} defines $\varphi$ by a Chinese remainder formula whose first component gives $\varphi(s)\equiv9s\pmod{16}$. It checks that the $N$ images are distinct and that $\varphi(a)+\varphi(2b-a)\not\equiv2\varphi(b)\pmod N$ for every ordered endpoint--midpoint pair $(a,b)$ with $a\ne b$, including the step of order two, for which $2b-a=a$. Translating the images preserves this property.

For each admissible $r$ and each candidate $c$, take partial sums of the right side of \eqref{eq:F8:span} in the order $0,r,2r,\ldots,(N-1)r$. These residues exhaust $C_N$ because $r$ is a unit. Both indicators sum to $r$, so the last partial sum is zero. Subtracting the minimum partial sum from the sum through $s$ gives a nonnegative $\Lambda_s$ satisfying \eqref{eq:F8:span}, also at $s=0$. It therefore suffices that for each $r$ some $c$ makes the difference between the largest and smallest partial sums at most $200$. The same program computes these least spans for the $3456$ unit remainders; the largest is $200$.
\end{proof}

\begin{lemma}\label{res:F8:4}
Condition \textup{(W)} suffices for a fixed-point-free involution.
\end{lemma}

\begin{proof}
Write $p=bN+r$, so that $b\ge\max(Q,400)$ and $p>N$ is coprime to $N$. Choose $\pi,\Lambda,c$ by Lemma~\ref{res:F8:3}. Use the representatives $[0,p)$ on side $A$. On side $B$, in each residue $s$ modulo $N$ replace the first $\Lambda_s$ members $y=s+Nj$ by $y+p$. The additions to residue $s$ start, when nonempty, at $p+[s-r]_N$, the least integer $\ge p$ in that residue. Each class therefore remains a consecutive progression of step $N$, now of length
\[
 b+\mathbf1_{s<r}-\Lambda_s+\Lambda_{s-r}=b+\mathbf1_{\pi^{-1}(s)<r}.
\]
The $B$ representatives lie in $[0,p+200N)\subseteq[0,3p/2)$. Match $A$ residue $s$ to $B$ residue $\pi(s)$ using Lemma~\ref{res:F8:2} on indices and the $Q$ labels, identifying the two label sets independently. This defines a bijection $g$, and every forward projection satisfies $y\equiv9x+cp\pmod{16}$ in these representatives.

Take two forward endpoints with equal label pairs, possibly identical, and a middle in the doubled graph satisfying the scalar equations modulo $p$. Write the defects (endpoint sum minus twice the middle) as $ap,lp$ in the two coordinates, using the representatives of the respective halves at each slot.

For a forward middle, $|a|\le1$, $|l|\le2$ and $l\equiv9a\pmod{16}$ since $p$ is a unit, so $a=l=0$. The exact equations give simultaneous progressions modulo $N$ of the input residues and of their $\pi$-images, which forces constant residues. Subtracting the respective starts and dividing by $N$ gives constancy by Lemma~\ref{res:F8:2}. This also proves simplicity: if two entries shared a projection, take one twice as endpoints and the other as middle.

For a reverse middle the coordinates come from $B,A$, so $-2\le a\le1$ and $-1\le l\le2$. That middle satisfies $y\equiv9x-9cp\pmod{16}$ since $9^2\equiv1$, hence $l-9a\equiv20c\equiv12\pmod{16}$. For $a=-2,-1,0,1$ the possible residues of the left side are respectively $\{1,2,3,4\}$, $\{8,9,10,11\}$, $\{15,0,1,2\}$, $\{6,7,8,9\}$, and none is $12$. This excludes reverse middles even for repeated endpoints, so $U\cap U^t=\varnothing$. Apply Lemma~\ref{res:F8:1}.
\end{proof}

\begin{lemma}\label{res:F8:5}\label{part:F8:2}
Suppose $\mathcal O\subseteq[1,\kappa]$ has $Q$ members partitioned into classes of size at least $p/Q$ such that the midpoint modulo $p$ of two distinct members of one class is outside $\mathcal O\cup(-\mathcal O)$. Then a fixed-point-free AP-destroying involution exists.
\end{lemma}

\begin{proof}
Use as forward edges $x\to x+u$ for $u\in\mathcal O$. Their projections are distinct and disjoint from the reverses. We label the forward half as in Lemma~\ref{res:F2:6}. For each class of size $s$ reserve $s$ disjoint first labels and assign them by $x$ plus the index of $u$ modulo $s$, using the standard representatives modulo $p$. Each source gets each label once, and a given pair (first label, offset) occurs at most $\lceil p/s\rceil\le Q$ times. Form the bipartite multigraph joining these pairs to targets by the corresponding edges; its maximum degree is $Q$. To edge-color it with $Q$ colors, insert edges one at a time, choosing a common missing color if possible. Otherwise take colors missing at the two ends and swap them in the component of the first end in their two-colored subgraph. The other end is not in that component, since a path to it would have odd length and arrive in the color missing there, so the swap frees a common color. The colors give the second labels in $B$, all distinct at each target. Distinct entries with equal labels use different offsets of the same class, and subtracting the scalar midpoint equations would put the midpoint of these offsets in $\mathcal O\cup(-\mathcal O)$, a contradiction. Apply Lemma~\ref{res:F8:1}.
\end{proof}

\begin{lemma}\label{res:F8:6}
For odd $n$ and $s$ modulo $n$, take disjoint blocks of residues in $[0,n)$ with union $V$. Require for distinct $u,v$ in a single block that
\[
 M_s(u,v)=\begin{cases}(u+v)/2,&u+v\text{ even},\\ \bigl[s-\lfloor(u+v)/2\rfloor\bigr]_n,&u+v\text{ odd},\end{cases}
\]
is outside $V$, where $[\,\cdot\,]_n$ denotes the least nonnegative residue. If $\kappa\ge Ln+n-1$, then $L$ copies of the blocks can be placed in $[1,\kappa]$ so that within-block midpoints modulo $p$ avoid all copies and their negatives. Blocks can be independently shortened or dropped. Replacing every $u$ by both $3u,3u+1$ in its block gives another valid tile with parameters $(3n,3s+2)$.
\end{lemma}

\begin{proof}
Choose $1\le a\le n$ with $2a\equiv\kappa-s\pmod n$ and add $a+tn$ to the tile for $0\le t<L$. The largest value is at most $a+Ln-1\le\kappa$. For endpoints in one copied block with even sum, the midpoint is their ordinary average in $[1,\kappa]$, whose residue relative to $a$ is given by the first formula. For an odd sum the modular midpoint is the negative of $\kappa-a-tn-\lfloor(u+v)/2\rfloor\in[1,\kappa]$, whose residue relative to $a$ is given by the second formula. In either case it misses the symmetric support, and deletion preserves this.

For the enlargement consider endpoints $3u+e,3v+f$ with $e,f\in\{0,1\}$. If $e\ne f$, the even-sum formula gives residue $2$ modulo three, since its double is $\equiv1$; for the odd-sum formula twice the result is congruent to $2(3s+2)+1-(3u+3v+e+f)\equiv1\pmod3$, again giving residue $2$. Neither occurs in the enlarged tile. If $e=f$, then $u\ne v$ and the new formula gives $3M_s(u,v)+e$ for an even sum, or $3M_s(u,v)+1-e$ modulo $3n$ for an odd sum. Both are absent.
\end{proof}

\begin{lemma}\label{res:F8:7}
Conditions \textup{(S$_1$)} and \textup{(S$_2$)} each suffice for fixed-point-free involutions.
\end{lemma}

\begin{proof}
The first tile has $(n,s)=(35,33)$ and blocks $\{0,9,11,20,21,26\}$, $\{2,4,7,22,24,34\}$, $\{1,5,8,25,31,33\}$. The second has $(n,s)=(33,31)$ and blocks $\{0,1,9,11,23,25,28,29\}$, $\{2,4,7,8,21,22,30,32\}$. The program \program{F8/tiles.py} checks every within-block condition of Lemma~\ref{res:F8:6} for both tiles.

Under (S$_1$) place $\lceil Q/18\rceil$ copies of the first tile by Lemma~\ref{res:F8:6}. Keep $\lceil Q/6\rceil$ of the six-element blocks and shorten $6\lceil Q/6\rceil-Q$ of them by one each; (S$_1$) ensures that there are enough blocks to shorten and that $5\ge p/Q$. Under (S$_2$) apply the enlargement $j$ times to the second tile, giving two blocks of size $k$ in period $n$. Place $\lceil Q/(2k)\rceil$ copies and keep $Q/k$ blocks, an integer because $Q$ and $k$ are powers of two with $Q\ge k$. In each construction all size and fit requirements of Lemmas~\ref{res:F8:5} and~\ref{res:F8:6} hold.
\end{proof}

\begin{corollary}\label{res:F8:8}
Every $d\ge15$ and prime $p>2^{d+1}$ satisfies the inequalities of \textup{(W)}, \textup{(S$_1$)} or \textup{(S$_2$)}.
\end{corollary}

\begin{proof}
Here $Q\ge16384$. If $p\le5Q$, then $\kappa\ge2Q$ and $35\lceil Q/18\rceil+34\le35Q/18+69\le2Q$, while $5\lceil Q/6\rceil\le5Q/6+5\le Q$, so (S$_1$) holds. Otherwise, if (W) fails, then $5Q<p<12096Q$. Take the least $j\ge0$ with $p\le8\cdot2^jQ$. Then $j\le11$, so $k\le16384\le Q$. For $j=0$ one has $\kappa\ge5Q/2$, and otherwise $\kappa\ge kQ/4$. The program \program{F8/fit_inequality.py} verifies the fit inequality of (S$_2$) in integers at $Q=16384$ for $j=0,\ldots,11$. On doubling $Q$ the required length increases by a factor at most two, because $\lceil2x\rceil\le2\lceil x\rceil$, whereas the available bound doubles. This proves the full range.
\end{proof}

\begin{lemma}\label{res:F8:9}\label{part:F8:3}
Condition \textup{(C)} suffices for an AP-destroying involution.
\end{lemma}

\begin{proof}
Since $p\equiv1\pmod4$, $-1$ is a square (pairing inverses gives $(p-1)!=-1$, and pairing opposite factors gives $(p-1)!=((p-1)/2)!^2$). Select $m$ distinct nonzero squares $k_i\notin\{1,4\}$ with $\chi(k_i-1)=\chi(k_i-k_j)=-1$ for $i\ne j$ such that $k_ik_j/4\notin\mathcal K\coloneqq\{0,1,k_1,\ldots,k_m\}$ for $i\ne j$.

Such a selection exists. After $r<m$ choices prescribe the signs $+,-,-,\ldots,-$ on $x,x-1,x-k_1,\ldots,x-k_r$. Every nonempty product of these polynomials has a simple root since their roots are distinct, so Lemma~\ref{res:D13:1} applies with character order two, $r+2$ independent polynomials and $r+2$ distinct geometric roots. It gives at least $p/2^{r+2}-(r+2)(\sqrt p+1)$ strict choices before further exclusions. Exclude $4$, the at most $r(r+1)$ values with $xk_j/4$ equal to $1$ or to an earlier multiplier, and the at most $\binom r2$ earlier pair products divided by four. The possibility $xk_j/4=x$ is already excluded by $k_j\ne4$ and $x\ne0$. Condition (C) at the worst stage $r=m-1$ leaves a choice. The two orientations of each difference have the same sign since $-1$ is a square.

Pair the rows arbitrarily. For a pair $i,j$ of multipliers $U,V$ choose $b\ne0$ and write $a=U/b$, $c=Vb$, $e=1/b$. Make the three transpositions
\[
 (i,0)\leftrightarrow(j,c),\qquad(i,a)\leftrightarrow(j,0),\qquad(i,b)\leftrightarrow(j,e).
\]
Elsewhere in each row use $x\mapsto k_i/x$ with that row's multiplier. Impose $a\ne b$, $c\ne e$, $a\ne c$, $b\ne e$. The deleted nonzero sites in each row form a reciprocal pair since $ab=U$ and $ce=V$, so the map is an involution. Also require that neither $a$ nor $c$ equals an earlier axis value and that neither $b$ nor $e$ equals an earlier first coordinate of a non-axis exceptional projection. Finally impose
\[
 (Vb^2+1)/4\notin\mathcal K,\qquad (U/b^2+1)/4\notin\mathcal K.
\]
The four inequalities exclude at most eight values of $b$ by quadratic equations, the two product conditions exclude at most $4(m+2)$, and every earlier pair of rows costs at most eight more since each of $a,c,b,e$ is a bijective function of the nonzero parameter. The total is at most $8+4(m+2)+8(m/2-1)=8m+8<p-1$.

All projections are distinct: ordinary products are distinct across rows and lie outside $\{0,1\}$, and the choices separate both directions of all exceptional projections, whose products are zero or one. None is the origin, so identical endpoints are safe. Distinct ordinary endpoints with a common label pair lie in one row, of multiplier $K$, at distinct nonzero abscissas $u,v$. If $u+v=0$ their midpoint is the origin. Otherwise its product $s=K(u+v)^2/(4uv)$ is nonzero and
\[
 1-K/s=\bigl((u-v)/(u+v)\bigr)^2
\]
is a nonzero square. At $s=K$ the left side vanishes, and at every other $s\in\mathcal K\setminus\{0\}$ it is a nonsquare because $s$ is a square and $s-K$ is a nonsquare. Thus no midpoint lies in the support. Exceptional labels are off-diagonal and specific to one oriented pair of rows. Their three projections are $(0,c),(a,0),(b,e)$ or their transposes, and the three possible midpoint products of distinct endpoints are $UV/4$, $(Vb^2+1)/4$ and $(U/b^2+1)/4$, all excluded.
\end{proof}

\begin{lemma}\label{res:F8:10}\label{part:F8:4}
All 18 assigned pairs with $p\le41$ have fixed-point-free AP-destroying involutions.
\end{lemma}

\begin{proof}
No $m\ge32$ occurs, since then $2m>41$. For each of the $18$ pairs, the program \program{F8/small_involutions.py} lists the image of every site, numbering the site with scalar $x$ and label $i$ as $mx+i$. It checks that each map is a fixed-point-free involution and that it destroys all $1{,}264{,}212$ ordered nonconstant progressions, $32{,}404$ of them with repeated endpoints; the first endpoint and the middle determine the third term.
\end{proof}

\begin{theorem}\label{res:F8:11}\label{part:F8:5}
Every pair in $\mathcal P$ admits an AP-destroying involution on $E_d\times C_p$, without fixed points unless the pair satisfies only~(C). The set $\mathcal R\coloneqq\mathcal D\setminus\mathcal P$ is
\[
 \mathcal R=\Bigl\{(d,p):2\le d\le14,\ p\text{ prime},\ \max(41,2^{d+1})<p<12096\max(2^{d-1},400),\ \text{none of (S$_1$), (S$_2$), (C) holds}\Bigr\}.
\]
\end{theorem}

\begin{proof}
The first assertion is Lemmas~\ref{res:F8:4}, \ref{res:F8:7}, \ref{res:F8:9} and~\ref{res:F8:10}; these involutions have no fixed points except in Lemma~\ref{res:F8:9}. By Corollary~\ref{res:F8:8} no pair with $d\ge15$ lies in $\mathcal R$. For $d\le14$ the upper threshold is at most $12096\cdot8192=99090432<B(4)\le B(2^d)$, so the bound $p\le B(2^d)$ is redundant, and $\mathcal R$ is the displayed set since $Q=2^{d-1}$ and $4Q=2^{d+1}$. The set $\mathcal R$ is not empty: for instance $(2,43)$ satisfies none of the conditions defining $\mathcal P$. Theorem~\ref{res:F10:8} below gives a fixed-point-free AP-destroying involution for every pair in $\mathcal R$.
\end{proof}

\subsection{The prime intervals}\label{aux:F10}

We construct fixed-point-free AP-destroying involutions of $E_d\times C_p$ for every pair $(d,p)$ in the finite set $\mathcal R$ of Theorem~\ref{res:F8:11}. Scalar coordinates lie in $\mathbb F_p$ and labels name the elements of $C_2^d$. An arrow $(i,x)\mapsto(j,y)$ has record $(i,j)$ and projection $(x,y)$.

\begin{lemma}\label{res:F10:1}
A perfect matching of the sites gives a fixed-point-free AP-destroying involution by exchange if its directed projections are simple and the midpoint of any two distinct arrows of identical record is not a projection of any arrow.
\end{lemma}

\begin{proof}
Both label equations say just that the endpoint records agree, and the only possible middle projection is the coordinatewise midpoint. For repeated endpoints this is their own projection, which gives the very same arrow by simplicity; conversely, a repeated projection would violate this repeated-endpoint test. In particular, if all pairs join two disjoint label halves, it suffices to take endpoints directed from the first half to the second, provided the middle is still tested in both directions, since transposing a triple preserves the equations. This is the criterion of Lemma~\ref{res:F2:4}.
\end{proof}

\begin{lemma}\label{res:F10:2}\label{part:F10:1}
Let $Q$ be a power of two, $k=2^e$ with $64\le k\le Q$, $R=3^{e-2}$, and let an integer $b$ satisfy
\[
 R(8Q/k+1)\le b\le kQ/8.
\]
Partition each of two copies of the $Q$ labels into eight equal groups numbered modulo eight. For any $h\in C_8$ there is a bijection between the copies times the interval $[0,b)$ in which the output group minus input group is always $h$, and equal endpoint records and both \emph{integer} scalar midpoint equations force constancy.
\end{lemma}

\begin{proof}
Put $L\coloneqq4Q/k$ and let $\Sigma$ consist of the integers with $e-2$ ternary digits from $\{0,1\}$. As in Lemma~\ref{res:F3:1}, use the following $Q/k$ classes of $k$ offsets each in $C_b$:
\[
 \Sigma+R\{a,-a,a+1,-a-1\},\qquad a=1,3,\ldots,L/2-1.
\]
The low parts lie in $[0,(R-1)/2]$ and the high parts do not repeat. Twice the total span is $2RL+R-1<b$, so congruences of endpoint sums to twice a chosen offset are equalities, and all offsets are distinct. Reducing such an equality modulo $R$ gives equality of the low sums, and the absence of ternary carries forces constant low parts. Two different high parts in the same class are opposite or have different parities, so their mean is not a chosen high part. Hence different offsets in one class never sum to twice a chosen offset.

Use every edge $x\to x+u$ modulo $b$ for each offset $u$. We first give these edges group numbers so that each source and target has $k/8$ edges of each number in each class, and each offset occurs at most $\lceil b/8\rceil$ times with any number. Each class is a uniquely represented sum of $e$ two-element sets, namely the digit sets and $R\{0,1\}+R\{-a-1,a\}$. Fix all but six choices and write the resulting $64$ offsets as $v+w$, with two eight-element sets obtained by grouping three choices each, the fixed translation going into the first. For each $z\in C_b$ the edges $z-v\to z+w$ form a complete bipartite graph, and these graphs partition the edges of these offsets since the offset determines $v$ and $w$. Number $v,w$ independently from zero to seven and give the edge the sum of their numbers and the least representative of $z$, modulo eight. This proves the balancing assertions.

For each class and group number, assign $k/8$ private first labels from that group; the classes partition the label supply of the group. At each source use all these labels, balancing the occurrences of each offset among them as follows. Form the bipartite graph from sources to offsets with one edge per occurrence of this group number in this class, split each offset vertex into batches of size $k/8$ and possibly one smaller batch, and properly edge-color with $k/8$ colors, used as the first labels. Then each pair (first label, offset) occurs at most
\[
 \bigl\lceil\lceil b/8\rceil/(k/8)\bigr\rceil\le Q/8
\]
times. Finally, for each group number, together across classes, edge-color the bipartite multigraph from (first label, offset) to targets with $Q/8$ colors, namely the second labels in the group translated by $h$; the target degrees are exactly $Q/8$. Both edge colorings follow by the insertion argument in the proof of Lemma~\ref{res:F8:5}.

This gives a bijection. Distinct arrows of the same record have different offsets in the same class, and subtracting the integer midpoint equations modulo $b$ contradicts the offset property. Identical endpoints force the same scalar coordinates of the middle by integer equality, hence the same edge by simplicity.
\end{proof}

\begin{lemma}\label{res:F10:3}
Each of the following is sufficient for the desired fixed-point-free matching on $\mathcal R$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Short test}: for some $k=2^e$ with $64\le k\le Q$,
\[
 \lfloor p/112\rfloor\ge3^{e-2}(8Q/k+1),\qquad\lceil p/112\rceil\le kQ/8.
\]
\item \emph{Scaled test}: put $N=12096$, $r=[p]_N$ and $b=\lfloor p/N\rfloor$, where brackets give least residues, and let $\varphi$ be the permutation of Lemma~\ref{res:F8:3}. For some $0\le t<16$, take $u=1$ if $t$ is even and $u=r$ otherwise, $c=3+4t$, and
\[
 \pi(us)=u\varphi(s)+cr\pmod N.
\]
Define $M$ as the span (maximum minus minimum) of the partial sums, including zero, of $\mathbf1_{s<r}-\mathbf1_{\pi^{-1}(s)<r}$ in the cyclic order $0,r,2r,\ldots,(N-1)r$. Require $b\ge\max(Q,2M)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $N'$ for the modulus of the test, so that $N'=N=12096$ in the scaled test. For the short test set $N'=112$, $r=[p]_{N'}$, $b=\lfloor p/N'\rfloor$ and $c=3$, and define $\pi$ by
\[
 \pi(s)\equiv9s+cp\pmod{16},\qquad\pi(s)\equiv s+\omega([s]_{16})\pmod7,
\]
where $\omega$ takes the values $0,0,1,0,1,1,4,6,6,3,5,3,5,2,2,4$ at $0,1,\ldots,15$. It has no zero second difference modulo seven for nonzero steps modulo sixteen, as the exhaustive check \program{F10/second_differences.py} of~\cite{code} confirms.

These congruences are triangular and bijective. Define $M$ by the same rule as in the scaled test. Trivially $M\le N'$, while $b\ge81\cdot9>2N'$. In both tests $p>41$ is prime to $N'$. In the scaled test multiplication by $u$ is invertible, and $\varphi$ destroys nonconstant progressions on $C_{N'}$ and equals $9s$ modulo $16$ by Lemma~\ref{res:F8:3}, so $\pi$ also destroys them and satisfies $\pi(s)\equiv9s+cp\pmod{16}$, since $p\equiv r\pmod{16}$.

Split the $m$ labels into halves $A,B$ of size $Q$, and use the representatives $[0,p)$ on $A$. On $B$ let $\Lambda_s$ be the partial sum through $s$ minus the minimum partial sum. The total increment is zero, so $\Lambda_s-\Lambda_{s-r}=\mathbf1_{s<r}-\mathbf1_{\pi^{-1}(s)<r}$, also at the cyclic join. In residue $s$ replace the first $\Lambda_s$ representatives by themselves plus $p$. This removes a prefix and adds to residue $s$ a consecutive progression from residue $s-r$ beginning, if nonempty, at $p+[s-r]_{N'}$. The representatives of residue $s$ therefore remain consecutive at step $N'$, of length $b+\mathbf1_{\pi^{-1}(s)<r}$, and all lie in $[0,p+MN)\subseteq[0,3p/2)$. Match $A$ residue $s$ to $B$ residue $\pi(s)$ using an integer interval bijection on progression indices: Lemma~\ref{res:F8:2} in the scaled case (the length is at least $Q$), and Lemma~\ref{res:F10:2} with $h=[s]_7$ in the short case (both possible lengths satisfy its hypotheses, and the group partitions are fixed across residues).

Take forward endpoints of equal record, possibly identical, and a putative middle of either orientation. Write the two scalar defects (sum of endpoints minus twice the middle) as $ap,lp$ in these representatives. For a forward middle $|a|\le1$, $|l|\le2$ and $l\equiv9a\pmod{16}$, hence $a=l=0$. For a reverse middle $-2\le a\le1$ and $-1\le l\le2$, and its second coordinate is nine times its first minus $9cp$ modulo sixteen. Consequently $l-9a\equiv20c\equiv12\pmod{16}$, which is impossible as in the proof of Lemma~\ref{res:F8:4}.

Thus the forward equations hold exactly in the integers. In the scaled test reduction modulo $N'$ forces constant input residues because $\pi$ destroys progressions. In the short test, subtracting the two equations modulo seven and using the property of $\omega$ forces constant input residues modulo sixteen. Equal records give equal endpoint group differences, hence equal endpoint residues modulo seven, and the midpoint has the same residue since seven is odd. Thus both tests force constant input and output residues modulo $N'$. Subtracting the respective starts and dividing by $N'$ gives the interval test, which proves constancy even for repeated endpoints. Exchange each matched pair and apply Lemma~\ref{res:F10:1}.
\end{proof}

\begin{lemma}\label{res:F10:4}\label{part:F10:2}
Let $g$ generate $\mathbb F_p^*$, let $a$ generate the squares (of order $\kappa$), and take distinct nonsquares $c_i$, $i\in C_m$. For each square $x\ne0$ and row $i$ match
\[
 (i,x)\longleftrightarrow(i+J(y),y),\qquad y=c_i/x,
\]
where $J$ is a function of nonsquare scalars. This matches all nonzero sites with simple projections. Suppose that for any two distinct scalar points of one row whose coordinatewise midpoint has product one of the $c_k$, the nonsquare coordinates have different $J$-values. Then no distinct ordinary endpoints with equal records have an ordinary middle, provided either
\begin{enumerate}[label=\textup{(\alph*)}]
\item $1\le J\le Q-1$; or
\item $m=4$, $J\in\{0,1,2\}$, and for $i=0,1$ and each $k$ the element
\[
 (c_i+c_{i+2}-4c_k)^2-4c_ic_{i+2}
\]
is a strict nonsquare.
\end{enumerate}
\end{lemma}

\begin{proof}
Each nonsquare column $y$ receives every label once by translation, and products distinguish rows. Equal records with the same orientation determine the same row and the same $J$. Opposite orientations require opposite shifts, which is impossible in case (a). In case (b), two zero shifts give the same row, and two shifts of two give opposite rows $i,i+2$. For endpoint abscissas $x,z$ with products $c_i,c_j$, an ordinary middle of product $c_k$ requires $(1+z/x)(c_i+c_jx/z)=4c_k$. This quadratic in $z/x$ has exactly the displayed discriminant, so the last possibility is excluded too.
\end{proof}

\begin{lemma}\label{res:F10:5}
Write $[\,\cdot\,]_\kappa$ for least residues. The same-row hypothesis of Lemma~\ref{res:F10:4} is ensured by either of the following tests.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For $Q\ge4$ take $J(ga^s)=1+\lfloor(Q-1)[s]_\kappa/\kappa\rfloor$. For every $1\le j\le\lfloor(\kappa-1)/(Q-1)\rfloor$, the value $a^j+a^{-j}+2$ must differ from $4c_k/c_i$ for all $k\ne i$.
\item Take $m=4$ and $c_i=gR^i$, where $R$ is a square whose first four powers, starting at $1$, are distinct. If $p\equiv1\pmod4$, use $J=1$ and require $1-R^j$ to be a nonsquare for $1\le j\le3$. If $p\equiv3\pmod4$, set $J(ga^s)=\lfloor3[\lambda s]_\kappa/\kappa\rfloor$ for some integer $\lambda$. For each $j\in\{-3,-2,-1,1,2,3\}$ and $v^2=1-R^j$, write $(1+v)/(1-v)=a^w$ and require $\kappa\le3[\lambda w]_\kappa\le2\kappa$.
\end{enumerate}
\end{lemma}

\begin{proof}
For a common product $c_i$, the abscissas have the form $u(1\pm v)$, where $u\ne0$ is the middle abscissa and $v\ne0,\pm1$ for distinct points. Thus $1-v^2=c_i/c_k$, so $k\ne i$. Their ratio $t=(1+v)/(1-v)$ is a square since $1-v^2$ is, and the ordinates have the inverse ratio, so both arcs have the same orientation. The nonsquare coordinates have ratio $t$ or $t^{-1}$, and $t+t^{-1}+2=4c_k/c_i$. Equal colors in the first test give an ordinary exponent difference of absolute value less than $\kappa/(Q-1)$, which the test excludes. In the second test, for $p\equiv1\pmod4$ the signs for negative powers are the same since $-R^{-j}$ is a square. For $p\equiv3\pmod4$ the scaled exponent distance around the circle is at least $\kappa/3$, which precludes equal colors. Either sign of the root may be used, as it inverts the ratio.
\end{proof}

\begin{lemma}\label{res:F10:6}
Under the hypotheses of Lemma~\ref{res:F10:4}, including its same-row condition, one can complete the matching to all sites in the first case with $J$ as in Lemma~\ref{res:F10:5}\textup{(1)}, or with $m=4$, $J=1$. In the second case of Lemma~\ref{res:F10:4} it suffices to have two edges from rows $0,2$ of shift one, with scalar endpoints $b_i$ indexed by their four distinct labels, such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $p\equiv3\pmod4$, the $b_i$ are distinct and $2b_ib_j\ne-c_i$ for all $i,j$;
\item for all $i,k$ with $4c_k\ne c_i$, the nonsquare coordinate of
\[
 (u,c_i/u),\qquad u=(4c_k-c_i)/b_i,
\]
has nonzero $J$;
\item for each $b$ among the four $b_i$ and $i=0,1$, put $x=(c_i-c_{i+2})/(2b)$; the nonsquare coordinates of $(x,c_i/x)$ and $(-x,-c_{i+2}/x)$ do not both have $J=2$.
\end{enumerate}
In all cases the completion gives the required fixed-point-free involution; in the first case one can choose the ordering of the multipliers.
\end{lemma}

\begin{proof}
In the first case pair the labels $i,Q-1-i$ for $0\le i<Q/2$, and likewise after translation by $Q$, and direct each pair from smaller to larger. The required shifts are the odd numbers in $[1,Q-1]$, each twice. Each color has at least two nonsquare scalars since $\kappa\ge2Q$ (also for $Q=2$, $J=1$). Choose distinct such $y$ for all pairs, and assign distinct multipliers to their source rows in succession so that the $x=c_i/y$ are distinct too: after $l<Q$ pairs at most $2l$ multipliers are unavailable by prior use or collision. Assign the remaining multipliers arbitrarily; this does not affect the ratio test. The chosen edges meet every label once, and all their scalar endpoints are distinct since squares and nonsquares are disjoint. In the second case use the two stipulated edges.

Delete the chosen edges and match $(i,b_i)$ to $(i,0)$, where $b_i$ denotes the deleted endpoint with label $i$. This is a perfect matching with no loops in scalar projection, and the new projections are simple by distinctness. Lemma~\ref{res:F10:4} handles the tests with all three terms ordinary. For ordinary endpoints of the same product, opposite abscissas imply opposite ordinates and conversely, which excludes an axis middle since $(0,0)$ is absent. For ordinary endpoints of different products but equal record, only the opposite-orientation shift-two case of Lemma~\ref{res:F10:4} is possible. Transposing if necessary, the middle is $(0,b)$, the abscissas are opposite, and the sum of the ordinates forces exactly the $x$ of condition~(iii), which excludes this case.

Two distinct axis endpoints of equal record are reversals, with midpoint on the diagonal, which carries no projection. Mixed axis and ordinary endpoints require a diagonal record, so they occur only in the second case, in row $i$ with zero shift. Transpose so that the axis endpoint is $(0,b_i)$. For an ordinary endpoint $(u,c_i/u)$ the product of the means is $(b_iu+c_i)/4$, and condition~(ii) excludes an ordinary middle. An axis middle would have to be $(b_j,0)$, which implies $2b_ib_j=-c_i$, contrary to condition~(i). Lemma~\ref{res:F10:1} now gives the assertion.
\end{proof}

\begin{lemma}\label{res:F10:7}\label{part:F10:3}\label{cert:F10:intervals}\label{sec:B}\label{sec:B1}
The following table counts, by rank, the pairs in $\mathcal R$, then the pairs that pass neither test of Lemma~\ref{res:F10:3}, and then those among the latter for which \program{F10/core10.c} finds no reciprocal certificate in the sense of Lemmas~\ref{res:F10:4}--\ref{res:F10:6}. Every pair in the last column has a perfect matching satisfying Lemma~\ref{res:F10:1}.
\begin{center}
\begin{tabular}{rrrr}\hline
$d$ & assigned & reciprocal input & direct \\\hline
2 & 170469 & 43683 & 60 \\
3 & 337947 & 84266 & 66 \\
4 & 337947 & 84270 & 38 \\
5 & 337942 & 84333 & 45 \\
6 & 337899 & 84682 & 45 \\
7 & 337630 & 87536 & 30 \\
8 & 336345 & 118343 & 10 \\
9 & 331433 & 203355 & 15 \\
10 & 402192 & 271111 & 7 \\
11 & 729737 & 142202 & 0 \\
12 & 1256701 & 119237 & 0 \\
13 & 1897539 & 0 & 0 \\
14 & 1754316 & 0 & 0 \\
total & 8568097 & 1323018 & 316 \\\hline
\end{tabular}
\end{center}
\end{lemma}

\begin{proof}
The script \program{F10/run.sh} carries out the whole calculation. The census \program{F10/census10.py} enumerates $\mathcal R$ by rank with closed intervals: since $p=2\kappa+1$, condition (S$_1$) gives the lower endpoint $70\lceil Q/18\rceil+69$ and (S$_2$) gives $2n(\lceil Q/(2k)\rceil+1)-1$, and the short test removes $[112R(8Q/k+1),112kQ/8]$. Condition (C) is void for $d\ge3$, because it requires $\sqrt p>(m+1)2^{m+1}$, which is impossible for $m=8$ with $p<4838400$ and for $m\ge16$ with $p<99090432$. At $d=2$ the second inequality of (C) holds throughout the range, (S$_1$) and (S$_2$) cannot hold, and the last inequality of (C) becomes $p>672$ and $(p-672)^2>25600p$. After the short test, ranks $13$ and $14$ are empty and all remaining primes are below $10^7$.

The program \program{F10/core10.c} applies the scaled test with the permutation $\varphi$ of Lemma~\ref{res:F8:3}, and then the reciprocal construction to the pairs that remain. A primitive root $g$ is certified by $g^{(p-1)/l}\ne1$ for every prime $l\mid p-1$. In ranks $d\ge3$ the program searches for $m$ multipliers $ga^s$ satisfying every ordered condition of Lemma~\ref{res:F10:5}\textup{(1)}, which may then be ordered arbitrarily by Lemma~\ref{res:F10:6}. In rank two it checks Lemma~\ref{res:F10:5}\textup{(2)} with $J=1$ when $p\equiv1\pmod4$; when $p\equiv3\pmod4$ it checks the eight discriminant conditions of Lemma~\ref{res:F10:4} and conditions (i)--(iii) of Lemma~\ref{res:F10:6} for two explicit edges. Every success is an exact verification of these hypotheses.

The $316$ remaining pairs receive explicit matchings, which are verified directly against Lemma~\ref{res:F10:1}, the repeated-endpoint case included. For the $209$ pairs of ranks $2$--$5$, where $mp<100\,000$, the program \program{F10/match10.c} produces a matching of the sites and checks that it is a fixed-point-free involution with simple projections and that no two distinct arrows of one record have their midpoint among the projections. For the $107$ pairs of ranks $6$--$10$, where $mp<3\,000\,000$, the program \program{F10/small10.c} uses a common list of $m$ distinct nonzero offsets at every vertex, closed under negation, with labels permuted at the vertices; a midpoint projection then lies in the support exactly when the sum of the two offsets lies in the doubled list, which is checked for every pair of arrows of the same record. Both verifications succeed for all pairs. An account of the programs and of their integer bounds is in \program{F10/verification.md}.
\end{proof}

\begin{theorem}\label{res:F10:8}
Every pair in $\mathcal R$ admits a fixed-point-free AP-destroying involution on $C_2^d\times C_p$.
\end{theorem}

\begin{proof}
Lemma~\ref{res:F10:7} exhausts $\mathcal R$. Apply Lemma~\ref{res:F10:3} to the pairs passing a wrap test, Lemmas~\ref{res:F10:4}--\ref{res:F10:6} to the pairs with a reciprocal certificate, and Lemma~\ref{res:F10:1} to the remaining $316$ pairs.
\end{proof}

\subsection{Even order and fixed points}\label{sec:112}

We now prove the two main theorems on involutions of groups of even order. At equality in the necessary $2$-torsion bound, the number of fixed points of an AP-destroying involution is determined by the group.

\begin{theorem}\label{th:17}
Let $G=P\times H$ be a finite abelian group of even order, where $H$ is
its odd part. Write
\[
 P=C_2^e\times\prod_j C_{2^{a_j}},\qquad a_j\ge2,\qquad
 \delta\coloneqq e-\sum_j(a_j-2).
\]
We call $\delta$ the deficit of $G$. If $\delta\le1$, then $G$ admits
an AP-destroying involution if and only if $|H|\ge 2^\delta$. In particular, the torsion criterion is exact
for $2$-groups. If $|G[2]|^2=|G|$, an AP-destroying involution exists
and every such involution has exactly $|G[2]|$ fixed points.

Both $C_2\times(\mathbb F_q,+)$ for odd $q>25$ and $C_{2p}$ for every
odd prime $p$ admit AP-destroying involutions, with no prescribed number
of fixed points.
\end{theorem}

\begin{proof}
Put $K\coloneqq G[2]$. The repeated-endpoint test in
Theorem~\ref{th:11} gives $|K|^2\le|G|$. Each cyclic factor of $P$
contributes two elements to $K$, so
\[
 \frac{|K|^2}{|G|}=\frac{2^{e-\sum_j(a_j-2)}}{|H|}=\frac{2^\delta}{|H|}.
\]
For any two $K$-cosets $U,V$, the block $U\times V$ contains at most one
graph point: if two distinct points lay in that block, taking one twice
as the endpoints and the other as the midpoint would give a nonconstant
progression in both coordinates. At equality there are $|G|$ blocks, so
each contains exactly one point. Transposition fixes the unique point in
each diagonal block and exchanges the off-diagonal blocks in pairs, and
there are $|G|/|K|=|K|$ diagonal blocks. Lemma~\ref{res:F2:1} gives an
involution at equality.

For $\delta\le0$ we use Lemma~\ref{res:F4:2} and the nonpositive-deficit
case of Theorem~\ref{res:F4:9}. This settles all $2$-groups, since
$|H|=1$ rules out positive deficit whenever the necessary inequality
holds. For odd $q>25$, Theorem~\ref{res:F6:3} applies to
$C_2\times(\mathbb F_q,+)$, so for a prime $p>25$ we can use
$C_{2p}\cong C_2\times C_p$. For the smaller odd primes we use
Lemma~\ref{res:F4:3}. These prime cases exhaust the tests for deficit
one in Theorem~\ref{res:F4:9}, as in Corollary~\ref{res:F6:4}, and they
require no uniform fixed-point count.
\end{proof}

For the band $2^d<|H|<2^{d+1}$ we use the family $\mathcal B(J)$ and the
predicate $T(e,J)$ defined before Theorem~\ref{res:F7:7}, and for prime
odd parts the set $\mathcal R$ of Theorem~\ref{res:F8:11}.

\begin{theorem}\label{th:18}
The following groups admit AP-destroying involutions.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Let $H$ be abelian of odd order, $d\ge1$ and
      $2^d<|H|<2^{d+1}$. If $T(d,H)$ holds, then $E_d\times H$ admits
      a fixed-point-free AP-destroying involution. This includes all
      cyclic $H$, all cases with $d\le10$ and all cases with
      $|H|=2^d+1$ \textup{(}Sections~\ref{aux:F4} and~\ref{aux:F7}\textup{)}.
\item For every $r\ge1$ and $d=\lfloor\log_2(3^r)\rfloor$, the group
      $E_d\times C_3^r$ admits a fixed-point-free AP-destroying
      involution, regardless of the value of $T(d,C_3^r)$
      \textup{(}Section~\ref{aux:F9}\textup{)}.
\item For every $d\ge2$ and every prime $p>2^{d+1}$, the group
      $E_d\times C_p$ admits an AP-destroying involution. It can be
      chosen fixed-point-free for every $(d,p)\in\mathcal R$
      \textup{(}Section~\ref{aux:F10}\textup{)}.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{th:18}]
Part~(1) is Theorem~\ref{res:F7:7}. In case~(i) of the recursion it
rests on Lemma~\ref{res:F7:6}; in case~(ii) Lemma~\ref{th:18a} applies to
a member of $\mathcal B(H)$, admissible by
Lemmas~\ref{res:F7:2}--\ref{res:F7:5}, whose complement has size $2^d$;
and in case~(iii) Lemma~\ref{res:F4:1} lifts the involutions on
$E_t\times K$ and on its quotient without creating fixed points. If $H$
is cyclic, then $H$ itself is a cyclic subgroup of order at least
$2(|H|-2^d)$, so its centered interval of size $|H|-2^d$ gives
case~(ii) by Lemma~\ref{res:F7:2}. If $|H|=2^d+1$, then $B=\{0\}$
gives case~(ii), as in Lemma~\ref{res:F4:4}.

Part~(2) is Theorem~\ref{res:F9:main}, since $d=d_r$. Its proof takes
products of involutions at splitting ranks and, at the nonsplitting
ranks determined in Lemma~\ref{res:F9:6}, applies Lemma~\ref{th:18a} to
the sets of Lemmas~\ref{res:F9:3}--\ref{res:F9:5} or to $B=\{0\}$. It
does not use the recursion of part~(1).

For part~(3), $p>2^{d+1}=4Q$. When $d\ge15$, Corollary~\ref{res:F8:8}
places $p$ in case (W), (S$_1$) or (S$_2$), and Lemmas~\ref{res:F8:4}
and~\ref{res:F8:7} give a fixed-point-free involution. For $2\le d\le14$,
Lemmas~\ref{res:F8:10}, \ref{res:F8:4}, \ref{res:F8:7} and~\ref{res:F8:9}
treat respectively the primes $p\le41$, case (W), cases (S$_1$)
and~(S$_2$), and case (C). All of these constructions except the one for
(C) are fixed-point-free. By Theorem~\ref{res:F8:11} the remaining pairs
form exactly $\mathcal R$, and Theorem~\ref{res:F10:8} gives
fixed-point-free involutions for them.
\end{proof}

With the ceiling $D=10$ in Theorem~\ref{res:F4:9}, the first assertion of Theorem~\ref{th:17} extends to deficit ten.

\begin{corollary}\label{th:deficit10}
Let $G$ be a finite abelian group of even order whose deficit $\delta$,
defined as in Theorem~\ref{th:17}, satisfies $\delta\le10$. Then $G$
admits an AP-destroying involution if and only if
$|G[2]|^2\le|G|$, or equivalently $|H|\ge2^\delta$.
\end{corollary}

\begin{proof}
Necessity and the equivalence of the two inequalities are shown in the proof of Theorem~\ref{th:17}. For sufficiency apply Theorem~\ref{res:F4:9} with $D=10$. The groups $C_{2p}$ of list~(i) admit AP-destroying involutions by Theorem~\ref{th:17}. For $2\le d\le10$, the groups $E_d\times H$ of list~(ii) admit them by Lemma~\ref{res:F7:6}, and the groups $E_d\times C_p$ of list~(iii) admit them by part~(3) of Theorem~\ref{th:18}.
\end{proof}

\section{Open problems}\label{sec:open}

Theorem~\ref{th:10a} settles robust avoidance for every invariant family with $\alpha\ne1/2$, and shows that exact avoidance fails at all but finitely many orders when $\alpha<1/2$. The classification of exact avoidance at the boundary $\alpha=1/2$ remains open. For such a family it is not known in general whether permutations destroying all nontrivial solutions exist at all sufficiently large cyclic orders, at infinitely many orders, or at only finitely many.

Theorem~\ref{h:counts} determines the proportion of AP-destroying permutations of $C_n$ up to the constant in the exponent. Is $C(n)=n!\exp(-(1/2+o(1))n)$, so that the lower bound is sharp? On intervals the sharp rate is also unknown: by Theorem~\ref{h:counts} every limit point of $\frac1n\log(M(n)/n!)$ lies in $[-1/2,-b]$, and we do not know whether the limit exists or what it is.

For involutions the problem of fixed points is settled at equality $|G[2]|^2=|G|$ by Theorem~\ref{th:17}, and Theorem~\ref{th:18} constructs fixed-point-free AP-destroying involutions on $C_2^d\times H$ in the band $2^d<|H|<2^{d+1}$ whenever $T(d,H)$ holds, and for $H=C_3^r$. The remaining types in this band are the odd abelian groups $H$ with
\[
 d\ge11,\qquad 2^d+1<|H|<2^{d+1},\qquad \exp H<2(|H|-2^d)
\]
that are not elementary abelian of exponent three and for which the recursive test of Theorem~\ref{res:F7:7} fails. All of them are noncyclic. For these $H$ the existence of a fixed-point-free AP-destroying involution on $C_2^d\times H$ is open. More generally, Corollary~\ref{th:deficit10} classifies the finite abelian groups of even order and deficit at most ten that admit AP-destroying involutions. The classification is open for deficit at least eleven, and so is the determination of the possible numbers of fixed points of such involutions away from the equality case.


\begin{thebibliography}{Barber}

\bibitem{AP} Y. Aubry and M. Perret, \emph{A Weil theorem for singular curves}, in: Arithmetic, Geometry and Coding Theory (Luminy, 1993), de Gruyter, Berlin, 1996, 1--8.

\bibitem{Barber} B. Barber, S. Glock, D. K\"uhn, A. Lo, R. Montgomery and D. Osthus, \emph{Minimalist designs}, Random Structures Algorithms \textup{57} (2020), 47--63, arXiv:1808.06956.

\bibitem{Berg} J. Berg, C. Pagano, B. Poonen, M. Stoll, N. Triantafillou, B. Viray and I. Vogt, \emph{Brauer--Manin obstructions requiring arbitrarily many Brauer classes}, Bull. London Math. Soc. \textup{56} (2024), 1587--1604.

\bibitem{BW} A. Bors and Q. Wang, \emph{Cycle types of complete mappings of finite fields}, J. Algebra \textup{591} (2022), 577--610.

\bibitem{CFW} S. Costa, T. Feng and X. Wang, \emph{New 2-designs from strong difference families}, Finite Fields Appl. \textup{50} (2018), 391--405.

\bibitem{code} Axiom Math, \emph{Programs for the finite verifications on progression-destroying permutations}, GitHub repository, \url{https://github.com/AxiomMath/progression-destroying-permutations}, 2026.

\bibitem{ES} N. D. Elkies and A. A. Swaminathan, \emph{Permutations that destroy arithmetic progressions in elementary $p$-groups}, Electron. J. Combin. \textup{24} (2017), P1.20, arXiv:1601.07541v3, including the ancillary files.

\bibitem{H} P. Hegarty, \emph{Permutations avoiding arithmetic patterns}, Electron. J. Combin. \textup{11} (2004), R39.

\bibitem{HT} P. Hegarty, \emph{Permutations destroying arithmetic progressions in finite cyclic groups}, lecture slides, Journ\'ees Arithm\'etiques, Debrecen, July 6, 2015, joint work with A. Martinsson, \url{http://www.math.chalmers.se/~hegarty/ja_2015.pdf}.

\bibitem{HM} P. Hegarty and A. Martinsson, \emph{Permutations destroying arithmetic progressions in finite cyclic groups}, Electron. J. Combin. \textup{22} (2015), P4.39. Theorem and question numbers refer to arXiv:1506.05342v1.

\bibitem{JS} V. Jungi\'c and J. Sahasrabudhe, \emph{Permutations destroying arithmetic structure}, Electron. J. Combin. \textup{22} (2015), P2.5.

\bibitem{LN} R. Lidl and H. Niederreiter, \emph{Finite Fields}, 2nd ed., Encyclopedia of Mathematics and its Applications 20, Cambridge University Press, Cambridge, 1997.

\bibitem{Reis} L. Reis, \emph{Arithmetic constraints of polynomial maps through discrete logarithms}, J. Number Theory \textup{229} (2021), 432--443.

\bibitem{Ruzsa} I. Z. Ruzsa, \emph{Solving a linear equation in a set of integers I}, Acta Arith. \textup{65} (1993), 259--282.

\bibitem{SS} M. Sawhney and D. Stoner, \emph{On a conjecture regarding permutations which destroy arithmetic progressions}, Electron. J. Combin. \textup{25} (2018), P2.42, arXiv:1708.00144v4.

\bibitem{Slavov} K. Slavov, \emph{Square values of several polynomials over a finite field}, Finite Fields Appl. \textup{109} (2026), 102696.

\end{thebibliography}
\end{document}